\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Linearizing Heterogeneous-Agent Models in Aggregate Shocks},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{definition}

\newtheorem{definition}{Definition}
\newcommand{\prog}[1]{\texttt{\detokenize{#1}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\pss}{p_{\mathrm{ss}}}
\newcommand{\Rss}{R_{\mathrm{ss}}}
\newcommand{\muss}{\mu_{\mathrm{ss}}}
\newcommand{\Crem}{C_{\mathrm{rem}}}

\title{Linearizing Heterogeneous-Agent Models in Aggregate Shocks\\[0.6ex] \large Continuous Income, Finite Grids, and a Closed-Form Laboratory\thanks{This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{Approximate Nash Equilibrium Without Observable Mixing} (\href{https://doi.org/10.5281/zenodo.25175665}{doi:10.5281/zenodo.25175665}); \emph{The Typical Random Game Has Fewer Nash Equilibria Than the Average} (\href{https://doi.org/10.5281/zenodo.25111642}{doi:10.5281/zenodo.25111642}); \emph{Identifying a Deviator in a Coalition} (\href{https://doi.org/10.5281/zenodo.25134285}{doi:10.5281/zenodo.25134285}); \emph{Continuation Resets in Recursive Stochastic Games} (\href{https://doi.org/10.5281/zenodo.25139020}{doi:10.5281/zenodo.25139020}); \emph{Quantitative Verification of Independently Randomised Teams} (\href{https://doi.org/10.5281/zenodo.25139723}{doi:10.5281/zenodo.25139723}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}); \emph{Curvature Bounds for Unique Equilibrium with Separable Utilities} (\href{https://doi.org/10.5281/zenodo.25142996}{doi:10.5281/zenodo.25142996}); and \emph{Uniqueness of Equilibrium with Many Goods and One Highly Curved Good} (\href{https://doi.org/10.5281/zenodo.25167256}{doi:10.5281/zenodo.25167256}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'', ``Matching markets'', ``Stochastic games and verification'', ``General equilibrium'', ``Voting and committee elections'' and ``Heterogeneous agents''.}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.0, 13 December 2026}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
\noindent We study when the first-order (MIT-shock, sequence-space Jacobian) linearization of a standard incomplete-markets household block with a borrowing constraint is a valid approximation. The main result is an impossibility theorem, in partial equilibrium (prices held at the steady state), for the household block with finite income grids. With finite-state (for example Tauchen) income, the set of discount factors at which an atom of the stationary distribution sits on a policy kink is countable, its closure is exactly an explicit overlap set, and it is dense in that set; near every such discount factor $\beta'$, at every discount factor $\beta$ outside this set (on at least one side of $\beta'$), the second-order remainder constant of the household block in the date-0 wage direction is at least $c/|\beta-\beta'|$, with $c>0$ depending on $\beta'$. Hence on any interval of the overlap regime there is no locally uniform $O(\varepsilon^2)$ household-block bound. Computer-assisted proofs (binary64 interval arithmetic with outward widening, under a stated IEEE-754 arithmetic model) show that a standard Tauchen-7 calibration, and the row-renormalized Tauchen-7 chain, which is the $n=7$ member of the sequence of our Tauchen-to-AR(1) bridge, lie in the overlap regime on whole intervals of discount factors (every real $\beta\in[0.93,0.969]$ at $\gamma=2$ and every real $\beta\in[0.95,0.965]$ at $\gamma=5$, endpoints included; the certified intervals are closed intervals with binary64 endpoints just outside these decimals). Two results delimit the impossibility. With i.i.d.\ income that has a density of bounded variation, the sequence-space linearization of the household block has a sup-norm remainder $O(\|h\|^2)$, uniform in time, with constants that are locally bounded in all parameters; no ``no-mass-at-the-kink'' condition, mixing rate or margin is assumed. In a closed-form two-type Huggett laboratory, the second-order error constant of the linearized equilibrium diverges like $1/(1-\beta R)$ as $\beta R\to1$, with the exact limit $14440/3969$ at the laboratory parameters. The base result is that the household block is strictly Fr\'echet differentiable at the steady state if and only if no atom lies on the backward kink set. General-equilibrium statements assume invertibility of the sequence-space Jacobian; for an Aiyagari fixed-cash-grid economy at one calibration, a computer-assisted proof (conditional on its stated rounding model) establishes invertibility of the sequence-space Jacobian on $\ell^1$, $\ell^2$ and $\ell^\infty$, together with a bound on its inverse in an adapted norm, which is the invertibility hypothesis of a stochastic first-order statement that we state as a conjecture; a further computer-assisted proof, conditional on a stated arithmetic and implementation hypothesis (Hypothesis AM), establishes the strict differentiability of its household block along price paths, so the implicit-function theorem applies to that economy, qualitatively only (the validity radius it certifies is vacuous). For persistent income we prove a linearization theorem under a transversality condition (T), and a bridge from row-renormalized Tauchen grids to a truncated AR(1) limit, whose quantitative parts also assume (T) at the limit. We give a sufficient condition for (T), which a ball-arithmetic computation verifies at one calibration for every persistence $\rho\in[0,0.168]$ (computer-assisted); and computer-assisted proofs, under a stated arithmetic model (Hypothesis F), establish (T) at each of the seven single values $\rho=0.90$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$, for one calibration each, with a continuous truncated AR(1) kernel (stationary s.d.\ $0.2$; not Tauchen-7). We do not establish it at any other value of $\rho$ (no interval in $\rho$ above $0.168$ is claimed, and $\rho=0.91$ is not certified); persistence above $0.97$ is open.
\end{abstract}


\section{Introduction}\label{sec:intro}

Sequence-space methods linearize a heterogeneous-agent (HA) economy around its deterministic steady state and solve for the response to small aggregate shocks with the sequence-space Jacobian of the household block. The household block, however, is not smooth: the borrowing constraint creates a kink in the consumption policy, and with finitely many income states the stationary distribution is a countable collection of atoms, some of which may sit exactly on a kink or on one of its preimages. This paper asks when the first-order approximation
\[
p(\varepsilon)\approx \pss+\varepsilon\,DF^{-1}z
\]
is rigorously justified, with what remainder, and on what radius.

\subsection{Three results}

\textbf{(i) The headline: an impossibility result for finite grids.} The qualitative point was anticipated by Auclert, Rigato, Rognlie and Straub (2026a, App.~C.1.1: countably many mass points; derivatives infinite if mass sits on a kink, understated otherwise), by Rion (2026, Assumption~1: a self-feeding interior family ``takes an exact calibration coincidence to produce''), and, for density of the attainable set with two income states, by Bayer, Luetticke, Weiss and Winkelmann (2026b, App.~C.1). In the partial-equilibrium household block, at first order, we prove: the set of discount factors at which an atom sits on a kink has closure equal to the overlap set (exact closure); it is countable (hence null) but, in the overlap regime, dense; and near each such point $\beta'$, at every $\beta$ outside the set, the second-order remainder constant, in the date-0 wage direction at any fixed radius, is bounded below by $c/|\beta-\beta'|$ (Theorem~\ref{thm:NU}). Hence on any interval of the overlap regime there is no locally uniform $O(\varepsilon^2)$ household-block bound. Overlap at a standard Tauchen-7 calibration is established by a computer-assisted proof (Proposition~\ref{thm:OC}), so the impossibility applies at a calibration in common use. A second computer-assisted proof (Proposition~\ref{num:OCren}) establishes overlap on the same seven $(\gamma,\beta)$ windows, which cover $\beta\in[0.93,0.969]$ at $\gamma=2$ and $\beta\in[0.95,0.965]$ at $\gamma=5$, for the row-renormalized Tauchen-7 chain (every real $\beta$ in these intervals, endpoints included); the narrowest certified margin is on the widest window, so the conclusion does not rest on $\beta=0.96$ alone. This chain is the $n=7$ member of the sequence of the bridge theorem (Theorem~\ref{thm:B}), whose bounds (B2)--(B5) hold for $n\ge n_0$, with $n_0$ explicit in terms of the margin $\eta_T$ of (T) (Appendix~\ref{app:bridge}, Step~10). The finite-grid section and the persistent-income section use one kernel ($\rho=0.9$, stationary s.d.\ $0.2$, $m=3$). This result, Theorem~\ref{thm:NU} together with Propositions~\ref{thm:OC} and~\ref{num:OCren}, is the main contribution of the paper.

\textbf{(ii) Where the impossibility stops: continuous i.i.d.\ income.} Auclert, Rigato, Rognlie and Straub (2026a, App.~C.2) observe that a continuously distributed i.i.d.\ component of income eliminates mass points in cash on hand and secondary kinks in the policy function, and Bhandari, Bourany, Evans and Golosov (2023, Assumption~2) assume finitely many kink curves and mass points and state that the non-differentiability set is then $\mu$-null; Bayer, Briglia, Luetticke, Weiss and Winkelmann (2026a) make the same point for large date-0 transfers. We prove that, with i.i.d.\ income with a density of bounded variation (essential bounds $0<e_{\rm lo}<e_{\rm hi}<\infty$), the sequence-space linearization of the household block has a sup-norm remainder $O(\|h\|^2)$, uniform in time, with explicit constants that are locally bounded in all parameters (Theorem~\ref{thm:A}). The argument uses neither the no-atom-on-kink condition (N), nor a mixing rate, nor a kink-to-atom margin. The result is a remainder bound, not a smoothness claim beyond Lipschitz; it does not cover persistent income, the class used numerically by Auclert et al. A continuous-Markov (AR(1)) extension, Theorem~\ref{thm:AR}, is proved conditionally on a transversality hypothesis (T), which a computer-assisted evaluation of the criterion of Lemma~\ref{lem:rhoT} establishes for every $\rho\in[0,0.168]$ at one calibration, and computer-assisted proofs establish at each of the single values $\rho=0.90$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$ for one calibration each (Propositions~\ref{prop:Tcert}, \ref{prop:Tcert92}, \ref{prop:Tcert93}, \ref{prop:Tcert94}, \ref{prop:Tcert95}, \ref{prop:Tcert96} and~\ref{prop:Tcert97}; Section~\ref{sec:bridge}); no interval in $\rho$ above $0.168$ is claimed, $\rho=0.91$ is not certified, and persistence above $0.97$ is open.

\textbf{(iii) A closed-form laboratory.} In a two-type alternating-income log Huggett economy, the second-order constant of the linearized \emph{equilibrium} diverges like $1/(1-\beta R)$ as the economy approaches the knife-edge $\beta R=1$, with an explicit limit; at the laboratory parameters the limit is the rational number $14440/3969\approx 3.638$ (Theorem~\ref{thm:Hlab}). The limit $\Lambda$ and the constants $g_1,g_2,\kappa_c,c$ are exact rational functions of the parameters; the radius $\varepsilon_1$ is existential; the proof uses no floating-point step. For each fixed $B$ below the knife edge there is at most one equilibrium path for shocks in an explicit closed-form window (Proposition~\ref{conj:uniq}); for $|\varepsilon|<\varepsilon_1$ that path is the constructed branch, which is an equilibrium by Theorem~\ref{thm:Hlab}; the window shrinks like $B^*-B$. Uniqueness uniformly near the knife edge, on a fixed shock interval, is proved by a compactness and blow-up argument under a finite linearized condition that we verify exactly at the laboratory values (Theorem~\ref{conj:uniqU}); the constants are not explicit, and the condition for general parameters is left as a conjecture.

\textbf{Explicit constants.} Except where a statement says otherwise ($\varepsilon_1$ in Theorem~\ref{thm:Hlab}, $\varepsilon_2$ and $B_0$ in Theorem~\ref{conj:uniqU}), the constants in our theorems are explicit. We use them as structural information: they show which quantities control the remainder (the kink-to-atom geometry, the degeneration as $\beta R\to1$, the curvature floor), not as quantitatively useful bounds; a priori they are far from sharp (Remark~\ref{rem:V}). Among the a-priori constants, the quantitatively meaningful ones are the computer-assisted mixing constants of Proposition~\ref{prop:Q}.

\textbf{Base theorem.} For the standard CRRA household block with finite Markov income, whose stationary law has countably many atoms, the block is strictly Fr\'echet differentiable on $\ell^\infty$ at the deterministic steady state, uniformly in time, if and only if (N) holds, with an explicit lower bound on the one-sided derivative gap when it fails and with a Jacobian that decays exponentially (Theorem~\ref{thm:base}). Bhandari, Bourany, Evans and Golosov (2023, Assumption~2) assume finitely many kink curves and mass points and state that the non-differentiability set is then $\mu$-null, which requires that no mass point lie on a kink; a condition of this form is assumed in Rion (2026, Assumption~1, clause~4, with Props.~1--2), whose Assumption~1 allows finitely many singular carriers (Rion remarks that the forward closure of the carriers is countable in general); Rion also notes that the kinked residual is only G\^ateaux differentiable on the kink set. What Theorem~\ref{thm:base} adds, for the standard CRRA block with finite Markov income and countably many atoms, is the converse for the aggregate asset block with an explicit lower bound on the one-sided derivative gap, uniformity in $t$, the $\ell^\infty$ setting, and the derivation from CRRA primitives. Under (N) the remainder modulus satisfies $\eta_K(\delta)\le K[\delta+F(c_*\delta)]$, and at Lebesgue-almost every discount factor $\eta_K(\delta)=O(\delta)$ (Proposition~\ref{thm:Rtheta}), with a constant that depends on the calibration and is not locally bounded on open sets of discount factors where the bad set of Section~\ref{sec:grid} is dense; the constants of the main bound degrade at most polynomially as $\beta R\to1$ (with the distance of the virtual kinks from $b$ held fixed), and the bound concerns only the stationary average.

\textbf{General equilibrium.} The general-equilibrium statements (Section~\ref{sec:GE}) are a quantitative implicit-function theorem once the sequence-space Jacobian $DF$ is invertible on $\ell^\infty$, hypothesis (H-DF). Our headline GE instance is the Aiyagari closure P0 (wage fixed, no government) at a standard calibration ($\gamma=2$, $\beta=0.96$, $R=33/32$, Tauchen-7 income). For a fixed-cash-grid version of this economy, a computer-assisted proof (Proposition~\ref{num:W1}, conditional on the rounding model of Appendix~\ref{app:W1}) verifies the sufficient condition for $\ell^\infty$ invertibility, with value $0.011227\le\tfrac12$ at truncation $N=300$, and hence $\|DF^{-1}\|_\infty\le0.7357$ (Corollary~\ref{conj:W1}); the window and tail lemmas that reduce the infinite-dimensional condition to finitely many enclosed quantities are proved in full (Lemmas~\ref{lem:window} and~\ref{lem:tail}). It supplies (H-DF) for the $\ell^\infty$ implicit-function theorem (Theorem~\ref{thm:IFT}) and, with the adapted-norm bound $V(DF^{-1})\le701$ (Corollary~\ref{cor:GEV}), the invertibility hypothesis (H-DF$_V$) of a stochastic first-order statement, which we state only as a conjecture (Conjecture~\ref{thm:stochGE}); in both cases for the grid economy's Jacobian only. For the $\ell^\infty$ theorem, the household-block hypothesis in grid form (strict differentiability of the grid block along price paths) is also proved, computer-assisted and conditional on Hypothesis~AM (Proposition~\ref{prop:HK}), so Theorem~\ref{thm:IFT} applies to the grid economy; this is qualitative, since the validity radius it certifies is vacuous ($\lesssim3.5\times10^{-14}$ in the return path). A Huggett economy with a tax-financed bond supply appears only as an explicitly conditional extension.

\textbf{Persistent income.} Section~\ref{sec:bridge} records a conditional linearization theorem for truncated, renormalized AR(1) income (proved under a transversality condition (T), which a computer-assisted evaluation of the criterion of Lemma~\ref{lem:rhoT} establishes for every persistence $\rho\in[0,0.168]$ at one calibration, and which a computer-assisted proof establishes (binary64 interval arithmetic with outward widening, under the arithmetic model Hypothesis~F) at each of the single values $\rho=0.90$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$, for one calibration each, with a continuous truncated AR(1) kernel, stationary s.d.\ $0.2$, not Tauchen-7: Proposition~\ref{prop:Tcert}, $s_T\ge0.041435$, and Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97}, $s_T\ge0.046278$, $0.036987$, $0.027703$, $0.018346$, $0.007769$ and $0.006325$ respectively; no interval in $\rho$ above $0.168$ is claimed, $\rho=0.91$ is not certified, and persistence above $0.97$ is open), and a bridge theorem, row-renormalized Tauchen$(n)\to$ truncated AR(1), showing that the finite-grid pathology of (i) has amplitude $O(h_n)$ in the grid spacing $h_n$, again conditional on (T) at the limit. The bridge does not cover standard (lumped) Tauchen, whose limit is a censored AR(1); this is why we also prove overlap for the row-renormalized Tauchen-7 chain, which links the bridge to the finite-grid section.

\paragraph{Labels.} \emph{Theorem}, \emph{Proposition}, \emph{Lemma} and \emph{Corollary} denote statements proved in this paper (with full proofs in Appendix~\ref{app:proofs}); a computer-assisted proof says so in the statement. A \emph{Conjecture} is a statement we do not prove. A \emph{Numerical result} reports a computation that is not claimed as a proof. Hypotheses of conditional statements are named in the statement. All statements share one counter, numbered in order of appearance.

\subsection{Related literature}\label{sec:lit}

This subsection places the paper in four strands: heterogeneous-agent models and their solution methods; the smoothness and validity of linearization for such models; determinacy and the existence and uniqueness of equilibrium; and computer-assisted proofs. In each case we state what we prove and what we do not.

\subsubsection{Heterogeneous-agent models and their solution methods}

The household block studied here is the incomplete-markets savings problem with a borrowing constraint of Huggett (1993) and Aiyagari (1994): an exchange economy in which a risk-free bond is in zero net supply, and a production economy in which household savings form the capital stock. Krusell and Smith (1998) added aggregate risk and showed that, in their calibration, a few moments of the wealth distribution summarize it well (approximate aggregation). Later work brought these economies into monetary and business-cycle analysis, for example Kaplan et~al. (2018), and developed continuous-time formulations (Achdou et~al., 2022).

Solution methods for aggregate shocks in these models are mostly local. Reiter (2009) perturbs a discretized model to first order around its steady state, and Ahn et~al. (2018) and Winberry (2018) develop related state-space linearizations. Boppart et~al. (2018) compute the impulse response to an unanticipated (``MIT'') shock and read it as a numerical derivative, and Auclert et~al. (2021) organize first-order solution around the sequence-space Jacobian of each block, computed with the fake-news algorithm. Bhandari et~al. (2023) develop a perturbational approach that expands the solution in the size of the aggregate shock, and Childers (2018) studies linearization in function space for models with function-valued states. Higher-order expansions in sequence space are studied by Auclert et~al. (2026a), with an implementation by Rion (2026); endogenous-gridpoint and large-transfer versions are in Bayer et~al. (2026b) and Bayer et~al. (2026a); and Bianchi and Kaplan (2026) document when local methods become unreliable.

Our paper does not propose a new solution method. It asks when the first-order sequence-space approximation that these methods compute is justified, with what remainder, and on what radius, for the standard CRRA household block with a borrowing constraint. The impossibility result (Theorem~\ref{thm:NU}) concerns the finite income grids on which these methods are usually run. Lemma~\ref{lem:FN} proves the fake-news recursion of Auclert et~al. (2021) for the fixed-cash-grid economy of Section~\ref{sec:GE}, under its stated assumptions (FN0)--(FN2), so that the computer-assisted invertibility proof (Proposition~\ref{num:W1}) does not take it as an external input; we prove it for that economy only, not in the generality of Auclert et~al. (2021).

\subsubsection{Smoothness of the household block and the validity of linearization}

Auclert et~al. (2026a, App.~C.2) observe that a continuously distributed i.i.d.\ component of income eliminates mass points in cash on hand and secondary kinks in the policy, leaving consumption smooth except where the borrowing constraint starts to bind. Bhandari et~al. (2023, Assumption~2) assume finitely many kink curves and a continuous density with finitely many mass points, and take differentiability of the aggregate as a consequence (differentiability itself is an assumption of their framework). Childers (2018, pp.~66--67) notes that noise can smooth hard constraints; Bianchi and Kaplan (2026, fn.~10) record that Bhandari et~al. (2023) assume idiosyncratic shocks with a density to guarantee differentiability. Bayer et~al. (2026a, \S2 and Prop.~1) note that a continuous income component mixes the conditional distributions so that a cutoff hitting a mass point is a measure-zero event in the aggregate, in a static date-0 computation that assumes densities at the cutoff. In the sources we checked (Bhandari et~al., 2023; Auclert et~al., 2026a; Rion, 2026; Childers, 2018; Bianchi and Kaplan, 2026), the differentiability needed is assumed (Bhandari et~al., 2023, Assumption~1; Childers, 2018, Theorem~5), established numerically (Auclert et~al., 2026a, App.~C.2), or obtained as an $o(\cdot)$ Taylor remainder only when the sequence-space map is assumed $C^r$ (Auclert et~al., 2026a, Lemma~4); we did not find a remainder bound with explicit constants for the kinked block. Theorem~\ref{thm:A} does not cover persistent income (the class used numerically by Auclert et~al., 2026a), and we do not present it as stronger than that paper on smoothness: the order of smoothness we prove is lower than their numerical claim (a Lipschitz Jacobian, not $C^3$). We do not present the informal message that kinks are an artifact of Tauchen grids as ours.

With discrete income, Auclert et~al. (2026a, App.~C.1.1) observe that stationary distributions consist of countably many mass points, and that higher-order derivatives are infinite if mass sits on a kink and understate curvature otherwise. Bayer et~al. (2026b) prove, for two income states, that the set of attainable asset states is dense in an interval; the published version states the density claim in its main text and defers the proof to the online supplement. Theorem~\ref{thm:NU} claims the exact closure of the bad set, the quantitative lower bound $c/|\beta-\beta'|$, and that the bad set is null but dense in the overlap regime; the claims are for the partial-equilibrium household block only. Auclert et~al. (2026a, App.~C.1.1) call mass on a kink ``the unlikely event''; Theorem~\ref{thm:NU} shows that in the overlap regime the set of discount factors at which it occurs, though countable, is dense; for the countability compare Rion (2026), discussed after Theorem~\ref{thm:N}. The mechanism behind the single-atom lower bound is the one documented by Bianchi and Kaplan (2026), who show that local methods become unreliable when households cross the constraint.

Bhandari et~al.\ (2023, Assumption~2) assume finitely many kink curves and mass points and state that the non-differentiability set is then $\mu$-null, which requires that no mass point lie on a kink; a condition of this form appears in Rion (2026, Assumption~1, clause~4, with Props.~1--2), under finitely many singular carriers. Childers (2018, Theorem~5) assumes uniformly continuous Fr\'echet derivatives of $F$. We do not claim that Rion's argument is wrong; it is stated under finitely many carriers. Schmitt-Groh{\'e} and Uribe (2004, Theorem~1) and Rion (2026, Prop.~11) obtain first-order certainty equivalence assuming a smooth ($C^k$) stochastic solution, and Childers (2018, Theorem~6) assuming a three times continuously differentiable equilibrium map. For the kinked CRRA block and lag-only aggregate blocks we state the corresponding stochastic first-order statement only as a conjecture (Conjecture~\ref{thm:stochGE}); what we prove is its operator part, the invertibility of the adapted extension of the Jacobian (Section~\ref{sec:GEl2}). Guerrieri and Iacoviello (2015) give the two-branch (OccBin) geometry that underlies the laboratory of Section~\ref{sec:lab3}, and Ma et~al. (2020) prove existence and stability results for the income-fluctuation problem; the Markov-chain tools we use are standard (Meyn and Tweedie, 2009).

\subsubsection{Determinacy, and existence and uniqueness of equilibrium}

\emph{Linearized dynamics.} The Toeplitz / winding approach to invertibility of a sequence Jacobian is known: Auclert et~al. (2026b, Props.~4, 6--9, 11, 12) on $\ell^2$ for discretized blocks; Rion (2026, Props.~6, 7, 9, 10), including a finite-sample winding certificate; Onatski (2006); and Gorokhovsky and Rubinchik (2022). Auclert et~al. (2026b, \S3.5) explain how a direct existence check rules out the non-generic index-zero case. Hagedorn (2026) gives a determinacy criterion in terms of aggregate MPCs and asset-demand elasticities. We do not claim the method as new. What remains for our GE instance (Section~\ref{sec:GE}) is only: (a) a certificate, for a stated calibration, that the kernel of $T(a)+E$ is trivial at winding zero---a per-calibration verification, not a theorem or a method (Coburn's lemma covers pure scalar Toeplitz operators and does not give triviality once a compact correction is present; Rion, 2026, remark following Prop.~8, citing B{\"o}ttcher and Silbermann, 1999; Auclert et~al., 2026b, \S3), since Auclert et~al. (2026b, Prop.~8) and Rion (2026, Prop.~7(3)) leave triviality to genericity in operator space; (b) $\ell^\infty$ rather than $\ell^2$ invertibility, as our implicit-function theorem requires; (c) rigorous interval arithmetic for the symbol error and the finite section, rather than a floating-point check. That the structural hypotheses (quasi-Toeplitz structure, exponential decay) hold for the kinked CRRA block is supplied by Theorem~\ref{thm:base} and its Jacobian decay. Proposition~\ref{num:W1} carries out (a)--(c) for one grid economy, as a computer-assisted proof.

\emph{Stationary and recursive equilibria.} Existence of stationary distributions in such models is usually obtained from monotonicity arguments of the kind in Hopenhayn and Prescott (1992). A{\c{c}}{\i}kg{\"o}z (2018) establishes existence of stationary equilibrium in Bewley economies with production under general conditions and shows that uniqueness can fail. Light (2020) proves uniqueness of the stationary equilibrium of a Bewley--Aiyagari model when relative risk aversion is at most one and the production function has a gross-substitutes property. Toda (2017) constructs Huggett economies with multiple stationary equilibria, and Walsh and Young (2024) study equilibrium multiplicity in Aiyagari and Krusell--Smith economies; Walsh (2026) constructs analytically an Aiyagari economy with at least three steady states. With aggregate risk, Cao (2020) proves existence of recursive equilibrium in the Krusell and Smith (1998) economy, and Pr{\"o}hl (2018) studies existence and uniqueness of recursive equilibria with aggregate and idiosyncratic risk by monotonicity and convex-analysis arguments, with Krusell--Smith and Huggett-type applications. Holden (2023) gives necessary and sufficient conditions for a unique perfect-foresight solution of linearized models with occasionally binding constraints; Remark~\ref{rem:knife} and the uniqueness results of Section~\ref{sec:lab3} concern a nonlinear two-type economy with an infinite sequence of possible regime switches.

Our uniqueness results are of a different kind. We do not prove existence or uniqueness of a stationary equilibrium in the Aiyagari or Huggett economy. Proposition~\ref{conj:uniq}, Theorem~\ref{conj:uniqU}, Corollary~\ref{cor:uniqUlab} and Proposition~\ref{prop:uniqUloc} concern the equilibrium path after a small shock in the closed-form two-type laboratory of Section~\ref{sec:lab3}: uniqueness for each fixed $B<B^*$ on an explicit shock window; uniqueness uniformly as $B\to B^*$ under the finite linearized condition (Lin), which is verified exactly at the laboratory values (the constants are not explicit, and (Lin) for general parameters is Conjecture~\ref{conj:uniqUgen}); and an explicit but very small local version. In the GE economy, Proposition~\ref{num:W1} and Corollary~\ref{conj:W1} establish invertibility of the sequence-space Jacobian for one grid calibration, which is a local statement about the linearized transition, not a global uniqueness result.

\subsubsection{Computer-assisted proofs and validated numerics}

Interval arithmetic goes back to Moore (1966); Moore et~al. (2009) and Tucker (2011) are textbook introductions, and Rump (2010) surveys verification methods that obtain rigorous results from floating-point arithmetic, implemented for example in INTLAB (Rump, 1999). A standard route to a computer-assisted existence proof is a Newton--Kantorovich argument (Ortega, 1968): an approximate solution is computed in floating point, and a contraction or invertibility condition for a Newton-like operator is then verified with rigorous bounds. Its radii-polynomial form is used for validated continuation of equilibria of PDEs (Day et~al., 2007) and is surveyed, with other rigorous methods in dynamics, by van~den Berg and Lessard (2015). Surveys of computer-assisted proofs in PDE are G{\'o}mez-Serrano (2019) and Nakao et~al. (2019). In economics, Kubler and Schmedders (2005) relate approximate and exact equilibria in dynamic economies through error bounds, and Santos and Peralta-Alva (2005) give conditions under which simulations of approximate solutions are accurate.

We do not develop new methods of validated numerics. Our computer-assisted proofs use standard ingredients: binary64 interval arithmetic with outward widening (under the rounding model of Section~\ref{sec:lab}, the rounding model of Appendix~\ref{app:W1}, or the arithmetic models Hypothesis~AM and Hypothesis~F), with transcendental constants enclosed in ball arithmetic; finite sections with rigorous tail bounds; and closing inequalities of contraction type. They certify specific statements at stated calibrations: overlap for Tauchen-7 and its row-renormalized variant (Propositions~\ref{thm:OC} and~\ref{num:OCren}); mixing constants (Proposition~\ref{prop:Q}); $\ell^\infty$ invertibility of one grid economy's sequence-space Jacobian (Proposition~\ref{num:W1}); strict differentiability of its household block along price paths, under the code-correctness hypothesis Hypothesis~AM (Proposition~\ref{prop:HK}); condition (T) at the single values $\rho=0.90$ and $0.92$--$0.97$ (Propositions~\ref{prop:Tcert} and~\ref{prop:Tcert92}--\ref{prop:Tcert97}); and, in ball arithmetic, the criterion of Lemma~\ref{lem:rhoT} for every $\rho\in[0,0.168]$ at one calibration (scope note of that lemma). Each holds only at the stated calibration; apart from the discount-factor windows of Propositions~\ref{thm:OC} and~\ref{num:OCren} (with binary64 endpoints) and the persistence interval $[0,0.168]$ of Lemma~\ref{lem:rhoT}, none is claimed on an interval of parameters, and the validity radius of Proposition~\ref{prop:HK} is vacuous. The closed-form laboratory results (Theorem~\ref{thm:Hlab}, Proposition~\ref{conj:uniq}, Corollary~\ref{cor:uniqUlab}, Proposition~\ref{prop:uniqUloc}) use exact rational arithmetic and no floating point. We do not claim priority for applying computer-assisted proofs to heterogeneous-agent models.

Section~\ref{sec:model} sets up the model. Section~\ref{sec:base} states the base theorem and the rate (proofs in Appendix~\ref{app:proofs}). Section~\ref{sec:grid} contains the headline impossibility result (i) and the computer-assisted overlap proof. Sections~\ref{sec:cont} and \ref{sec:lab3} contain results (ii) and (iii), the latter including the computer-assisted mixing constants. Section~\ref{sec:GE} contains the general-equilibrium statements and the Aiyagari instance. Section~\ref{sec:gen} proves genericity of (N). Section~\ref{sec:bridge} treats persistent income and the Tauchen-to-AR(1) bridge. Section~\ref{sec:open} lists open problems. Appendix~\ref{app:proofs} contains proofs, and Section~\ref{sec:how} classifies every statement and describes the programs.

\section{Model and assumptions}\label{sec:model}

\paragraph{Timing and aggregation.} Income $e_t\in E$ is exogenous. Assets $a\in[b,\bar a]$. Price paths $p=(p_t)_{t\ge0}$, $p_t=(R_t,w_t)$, lie in $\ell^\infty(\R^2)$, and $U=B(\pss,\delta_0)$. For each $p$ and $t$ there is a policy $g_t(a,e;p)$. Households start at $t=0$ from $(a_0,e_0)\sim\muss$ and follow $a_{t+1}=g_t(a_t,e_t;p)$. The household block is $K_t(p):=\E[a_t]$ for $t\ge1$ ($K_0$ fixed), $\cK(p)=(K_t(p))_{t\ge1}$, with sequence-space Jacobian $J$. Cash on hand is $m_t=R_ta_t+w_te_t$, $c_t+a_{t+1}=m_t$, $a_{t+1}\ge b$, and the Euler condition is $u'(c_t)\ge\beta R_{t+1}\E_tu'(c_{t+1})$ with equality if $a_{t+1}>b$.

\paragraph{Standing assumptions (finite income).}
\begin{itemize}
\item[(A1)] $u(c)=c^{1-\gamma}/(1-\gamma)$ (log if $\gamma=1$), $\gamma>0$.
\item[(A2)] $e\in E=\{e_1<\dots<e_n\}$, Markov matrix $P$, $e_1>0$.
\item[(A3)] $\beta\Rss<1$, and the borrowing limit is strictly tighter than the natural limit: $(\Rss-1)b+w_{\rm ss}e_1>0$.
\item[(A4)] $U=B(\pss,\delta_0)$ is small enough that, uniformly on $U$: $\beta R_{\max}<1$, slopes $\lambda_U<1$, $c_{\rm lo}:=\inf_t[(R_t-1)b+w_te_1]>0$, and $R_{\min},w_{\min}>0$. The constants $c_{\rm lo}$, $S_U$, $\bar a_U$ and $c_{\rm hi}$ of Lemma~\ref{lem:Hpath} are taken uniformly over $U$.
\item[(A5$^-$)] $P$ is irreducible and $P(e_1,e_1)>0$. No stochastic-dominance (monotonicity) assumption on $P$ is made.
\end{itemize}

\paragraph{Kinks and (N).} For an income state $e$ with a binding region, $a^*(e)$ is the largest asset level at which the borrowing limit binds (the primary kink). The backward kink set $\cB$ consists of the primary kinks and the points driven onto a primary kink through strictly unconstrained steps. Condition \textbf{(N)}: $\muss$ has no atom on $\cB$. Let $F(r):=\muss\{|x-a^*(e)|\le r\}$ (the stationary mass within $r$ of a primary kink) and \textbf{(M$_1$)}: $F(r)\le C_Fr$. The remainder modulus $\eta_K$ is the smallest function with $\|\cK(p')-\cK(p)-J(p'-p)\|\le\eta_K(\delta)\|p'-p\|$ for $p,p'\in B(\pss,\delta)$.

\paragraph{Continuous i.i.d.\ income.} (A2c): $e_t$ i.i.d.\ with a density $f$ of bounded variation, $V:=TV_\R(f)<\infty$, and essential bounds $0<e_{\rm lo}<e_{\rm hi}<\infty$. Not assumed: (A5$^-$), (N), (M$_1$), any mixing rate, or stationarity of the initial law.

\paragraph{GE convention.} $DF$ is the Jacobian of the pairing $K_{t+1}\leftrightarrow R_{t+1}$ with date-0 clearing and $R_0$ predetermined. In the Huggett-type extension the fiscal rule is $\tau_t=(R_t-1)B$ with constant bond supply $B>0$. \textbf{(H-DF)}: $DF$ is invertible on $\ell^\infty$, with $\Gamma:=\|DF^{-1}\|$. (H-DF) is not proved from primitives.
\section{The base theorem: differentiability if and only if (N), and the rate}\label{sec:base}

\begin{theorem}[Differentiability iff (N)]\label{thm:base}
Assume (A1)--(A4) and (A5$^-$). Let $J$ be the sequence-space Jacobian
\[
J_{t,s}=\E\Bigl[\sum_{k=0}^{t-1}\Bigl(\prod_{i=k+1}^{t-1}g'(x_i,e_i)\Bigr)\psi^g_{k,s}(x_k,e_k)\Bigr],\qquad t\ge1,
\]
where $x_t$ is the steady-state path and $\psi^g_{k,s}$ the policy response at date $k$ to a price change at date $s$.
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item (Sufficiency.) If (N) holds, $\cK$ is strictly Fr\'echet differentiable at $\pss$, with $|J_{t,s}|\le C\rho'^{|t-s|}$ for $\rho'=\max(\lambda_U,\theta)$, $\theta=\beta R_{\max}$, and remainder modulus
$\eta_K(\delta)\le\frac{C_1+1}{1-\lambda_U}\sum_o\muss(\{o\})\,\varepsilon^\flat_G(o;\delta)\to0$ as $\delta\downarrow0$, the sum over the atoms of $\muss$, where $\varepsilon^\flat_G(o;\delta)\le\varepsilon_G(o;(C_1+1)\delta)$ is the strict-differentiability defect of the date-0 policy at an atom (Lemma~\ref{lem:G19}) over the box $|a-x_o|<(C_1+1)\delta$, $\|q-\pss\|<\delta$ and $C_1=M_\infty/(1-\lambda_U)$. Rates are in Proposition~\ref{thm:Rtheta}.
\item (Necessity.) If (N) fails, the one-sided derivatives of $K_1$ in the date-0 wage direction differ by at least $\sum_o\muss(\{o\})\,e_o\,s_{e_o}>0$, the sum over the atoms $o=(a^*(e_o),e_o)$ on a primary kink, where $s_e=1/(1+Q_e)$ is the lower bound of Lemma~\ref{lem:Hpol}(d) for the right slope of savings per unit of cash at the kink. No extra nondegeneracy hypothesis is required.
\item Hence (N) $\Leftrightarrow$ strict Fr\'echet differentiability of $\cK$ at $\pss$ $\Leftrightarrow$ G\^ateaux differentiability in the date-0 wage direction.
\item (Jump bounds.) The jump of $\partial_au'(c)$ at a point of $\cB_e\cap[b,\bar a]$ reached along a word $w$ of length $n$ is at least $(\beta c_0^2)^nP(w)J_{\min}>0$, and at most $(\beta\lambda^2)^nJ_{\max}$ if $n$ is the smallest such length; the constants are those of Lemma~\ref{lem:jump}.
\end{enumerate}
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in full: (a) in Appendix~\ref{app:base}, (b) and (d) in Appendix~\ref{app:basebd}; (c) follows from (a) and (b). The household block is the time-iteration fixed point along the price path, which is the optimal policy (Lemma~\ref{lem:Hpath}).\par}\smallskip

\begin{proposition}[Rate of the remainder under (N)]\label{thm:Rtheta}
Assume (A1)--(A4), (A5$^-$) and (N). There are explicit constants $K,c_*,r_\theta>0$ such that, for $\delta\le r_\theta$,
\[
\eta_K(\delta)\le K\bigl[\delta+F(c_*\delta)\bigr],
\]
where the bound is on the stationary ($\muss$-) average. Consequently:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item under (M$_1$), $\eta_K(\delta)=O(\delta)$ and $\|\cK(\pss+h)-K_{\rm ss}-Jh\|=O(\|h\|^2)$;
\item (M$_1$) holds for Lebesgue-a.e.\ $\beta$ in any compact admissible interval $I$ (other parameters fixed), with $C_F(\cdot)$ weak-$L^1$ on $I$: $\mathrm{Leb}\{\beta\in I: C_F(\beta)>t\}\le12N'/(\eta_I\kappa_It)$, with $N',\eta_I$ from Lemma~\ref{lem:Hmu} and $\kappa_I$ from Lemma~\ref{lem:Hbeta};
\item hence at a.e.\ $\beta$ there are $C(\beta)<\infty$ and $\varepsilon_0(\beta)>0$ with $\|\cK(\pss+h)-K_{\rm ss}-Jh\|\le C(\beta)\|h\|^2$ for $\|h\|\le\varepsilon_0(\beta)$ (the proof takes $\varepsilon_0(\beta)=r_\theta(\beta)/2$).
\end{enumerate}
\textbf{Caveats (part of the statement).}
\begin{itemize}
\item {\sloppy \emph{Calibration dependence.} $C(\beta)$ and $\varepsilon_0(\beta)$ depend on the calibration. On any open set where the bad set of Section~\ref{sec:grid} is dense, $C(\cdot)$ and $1/\varepsilon_0(\cdot)$ are not both essentially bounded; since the proof takes $\varepsilon_0(\beta)=r_\theta(\beta)/2$, which is bounded away from zero on compact $\beta$-intervals, it is $C(\cdot)$ that is unbounded there. There is no uniform bound over a neighbourhood or confidence region and no finite-computation certificate from this theorem. The weak-$L^1$ tail only says how rare large constants are; its constant is explicit but, through $\eta_I=p_{\min}^{N'}$, not quantitatively useful.\par}
\item {\sloppy \emph{$\beta R\to1$.} The constants $K$, $c_*$ and $1/r_\theta$ of the main bound grow at most polynomially in $(1-\beta R)^{-1}$ as $\beta R\to1$ (degree not tracked), with the distance $d_{\rm nk}$ of the virtual kinks from $b$ held fixed. With $c_0^\flat$, $M$, $\kappa_u$, $\kappa_\Theta$, $L_\Theta$ held fixed, $c_*\lesssim(1-\beta R)^{-2}$ and the persistence radius is $\gtrsim(1-\beta R)^2\times$margin. The constant of part (b) contains $1/\eta_I=p_{\min}^{-N'}$ and can grow exponentially in $(1-\beta R)^{-1}$.\par}
\item \emph{Stationary average only.} The bound concerns the $\muss$-average of the policy defect, which is what $\eta_K$ and the aggregate need; no pointwise policy statement follows.
\end{itemize}
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in full in Appendix~\ref{app:Rtheta} (Lemmas~\ref{lem:Hbox}--\ref{lem:Hexc}). Part (b) uses the uniform Doeblin minorization on compact $\beta$-intervals (Lemma~\ref{lem:Hmu}) and the transversality of Lemma~\ref{lem:Hbeta}(b); (M$_1$) at $\beta$ implies (N) at $\beta$. The constants are discussed in Remark~\ref{rem:Kq}.\par}\smallskip

\begin{remark}[Where the constants come from]\label{rem:Kq}
The mechanism is a stabilizing feedback in marginal-utility units. At a node where the Euler equation holds with equality at both points, the linearization residual of $\xi:=u'\circ c$ satisfies
$|\Delta\xi-D_\xi\Delta|\le(\beta R_{\max}/s)\sum_{e'}P(e,e')\,(\text{child residuals})+K_{\rm loc}\,r\,|\Delta|$ with $s\ge1$: in $u'$-units the Euler equation is linear in the child's marginal utility, and the only feedback (higher consumption lowers savings and raises the child's marginal utility) enters both sides with the same sign. So child residuals contract by $\theta=\beta R_{\max}<1$, times $\lambda_U$ for asset increments (Lemma~\ref{lem:Hnode}); the box $\mathfrak B(x;r)$ maps into the child box with no radius growth (Lemma~\ref{lem:Hbox}). The constants $K_{\rm triv}$, $K_{\rm loc}$, $c_*$ and $K$ are explicit (Appendix~\ref{app:Rtheta}). They contain powers of $c_{\rm hi}$, which grows with the top of the stationary support $\bar a=b+S/(1-\lambda)$, and of $(1-\theta)^{-1}$ and $(1-\lambda_U)^{-1}$, so they are not uniform as $\beta R\to1$.
\end{remark}

\begin{remark}[Supporting facts used below]\label{rem:support}
Under (A1)--(A4): $g(b,e_1)=b$ with a strict Euler inequality, so $g(\cdot,e_1)\equiv b$ on $[b,a^*(e_1)]$ with $a^*(e_1)>b$, and $g(a,e_1)<a$ for $a>b$. Under (A5$^-$) $\muss$ is unique and $\muss(\{b\}\times E)\ge(1-\beta R)(c_{\rm lo}/c_{\rm hi})^\gamma>0$; it is purely atomic and TV-geometrically ergodic. On a compact $\beta$-interval there are $N,\eta>0$ with $P_\beta^N(s,\{(b,e_1)\})\ge\eta$ for all $s$ (uniform Doeblin, proved); the proof's $\eta$ is astronomically small (Remark~\ref{rem:V}), so this is qualitative only. A computer-assisted, quantitatively meaningful minorization at the standard calibration is Proposition~\ref{prop:Q}. Proofs of the facts in the first two sentences are in Lemmas~\ref{lem:Hpol}--\ref{lem:Hmu} (Appendix~\ref{app:HH}); there, uniqueness, the mass bound, pure atomicity and the uniform minorization are proved under (A5$^-$).
\end{remark}

\section{Finite income grids admit no uniform second-order bound}\label{sec:grid}

Fix prices at the steady state (partial equilibrium) and vary $\beta$ over a compact interval $I$ with $\beta R<1$, all other parameters fixed. Income follows \emph{any} exact finite Markov chain with a unique lowest income $e_1>0$, $P$ irreducible and $P(e_1,e_1)>0$ (no monotonicity of $P$). Then $\muss(\beta)$ is unique and purely atomic, with atoms at the points $x_v(\beta)$ reached from $(b,e_1)$ along positive-probability income histories $v$. Let $A_e(\beta)$ be the closure of the type-$e$ atom positions, and define
\begin{gather*}
\cZ:=\{\beta\in\mathrm{int}\,I:\ x_v(\beta)=a^*(e;\beta)\ge b\text{ for some admissible }v\text{ ending in }e\},\\
 \cO:=\{\beta\in\mathrm{int}\,I:\ a^*(e;\beta)\ge b,\ a^*(e;\beta)\in A_e(\beta)\text{ for some }e\}.
\end{gather*}
$\cZ$ is the set where an atom sits on a kink; $\cO$ is the set where a kink lies in its own atom cloud (the overlap regime). For $\beta\notin\cZ$ the block is differentiable (Theorem~\ref{thm:base}). Let $h_0$ be the date-0 wage direction. Two constants are kept separate:
\[
\Crem(\beta;\bar\varepsilon):=\sup_{0<|\varepsilon|\le\bar\varepsilon}\frac{\|\cK_\beta(\pss+\varepsilon h_0)-\cK_\beta(\pss)-\varepsilon J_\beta h_0\|_\infty}{\varepsilon^2},\qquad C_F(\beta):=\sup_{r>0}F(r;\beta)/r .
\]

\begin{theorem}[Finite-state income admits no $\beta$-uniform second-order constant]\label{thm:NU}
Under the setting above:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item \emph{Blow-up at every bad $\beta$.} Let $\beta_0\in\cZ$, with an atom $x_v$ on the kink of state $e$, and fix $\bar\varepsilon>0$. There are $\eta>0$ and an explicit per-word coefficient
$c_v:=\eta_I\,P(v\to e)\,s_{e,J}\,y_e^2/(4RL_D)$ such that
\[
\Crem(\beta;\bar\varepsilon)\ge\frac{c_v}{|\beta-\beta_0|}\qquad\text{for every }\beta\notin\cZ\text{ with }0<|\beta-\beta_0|<\eta.
\]
This holds on both sides of $\beta_0$ if $a^*(e;\beta_0)>b$, and at least for $\beta<\beta_0$ if $a^*(e;\beta_0)=b$. Here $J=[\beta_0-\eta,\beta_0+\eta]$; $\eta_I>0$ is a uniform lower bound for the mass of the borrowing-limit atom on $I$; $s_{e,J}:=\inf_{\beta\in J}s_e(\beta)\ge\underline s_{e,I}>0$ (Lemma~\ref{lem:Hbeta}(e)) is the infimum of the lower bound $s_e$ of Lemma~\ref{lem:Hpol}(d) for the right slope of savings (per unit of cash) at the kink; $y_e:=e$ is the date-0 cash response of state $e$ per unit of wage; and $L_D$ is the $\beta$-Lipschitz constant of $D_{v,e}=x_v-a^*(e)$, uniform in $v$. The coefficient is geometrically small in $|v|$.
\item \emph{Where the bad set is dense.} $\cZ$ is countable and $\overline{\cZ}\cap\mathrm{int}\,I=\cO$. In particular $\cO$ is closed in $\mathrm{int}\,I$, and $\cZ$ is dense in every open interval contained in $\cO$.
\item \emph{No locally uniform $O(\varepsilon^2)$.} For every $\beta_1\in\cO$, every neighbourhood $J$ of $\beta_1$ and every $\bar\varepsilon>0$, $\sup_{\beta\in J\setminus\cZ}\Crem(\beta;\bar\varepsilon)=\infty$.
\item \emph{A checkable criterion for overlap.} For each $e$ let $H_e:=[\min A_e,\max A_e]$ and $I_{e'\to e}:=g(H_{e'},e';\beta)$ over $e'$ with $P(e',e)>0$. If for every $e$ the strict-overlap graph of the intervals $\{I_{e'\to e}\}$ is connected (condition (O$^s$)) and some kink satisfies $a^*(e;\beta)\in\mathrm{int}\,H_e$, then $A_e=H_e$ for every $e$ and a neighbourhood of $\beta$ lies in $\cO$. With two states and full-support $P$, (O$^s$) holds iff $g(\bar s,e_1)>g(b,e_2)$, where $\bar s:=\max A$.
\item \emph{Only uniformity fails.} For Lebesgue-a.e.\ $\beta\in I$ there are a radius $\varepsilon_0(\beta)>0$ and $C(\beta)<\infty$ with $\Crem(\beta;\varepsilon_0(\beta))\le C(\beta)$, in the stationary-average sense of Proposition~\ref{thm:Rtheta}; the proof gives $\varepsilon_0(\beta)=r_\theta(\beta)/2$, which is bounded below on $I$, and $C(\beta)=K(1+C_F(\beta)c_*)$, which is not locally bounded where $\cZ$ is dense. Moreover $\mathrm{Leb}\{\beta\in I: C_F(\beta)>t\}\le c/t$. Parts (a) and (e) are consistent: for $\beta$ near $\beta_0\in\cZ$ the test radius $2R|D|/y_e$ of (a) is below $r_\theta/2$, so (a) forces $C(\beta)\ge c_v/|\beta-\beta_0|$; this is in line with $C_F(\beta)\ge\eta_IP(v)/(L_D|\beta-\beta_0|)$ where $a^*(e;\beta)\ge b$, and, where $a^*(e;\beta)<b$ (near $\beta_0$ only for $\beta>\beta_0$ when $a^*(e;\beta_0)=b$), with the factor $1/d_{\rm nk}\ge1/(L_*|\beta-\beta_0|)$ in $K$. No weak-$L^1$ bound is claimed for $\Crem(\cdot;\bar\varepsilon)$ at fixed $\bar\varepsilon$.
\end{enumerate}
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Household block, partial equilibrium only. The examples of (d) at Tauchen-7 calibrations are Propositions~\ref{thm:OC} (lumped chain) and~\ref{num:OCren} (row-renormalized chain), both computer-assisted. The constants in $c_v$ admit bounds depending only on $(\beta,\gamma,R,w,b,e_1,e_n)$ (for instance $s_{e,J}\ge\underline s_{e,I}$ and $L_D$, by Lemma~\ref{lem:Hbeta}), whereas $\eta_I$ and $P(v\to e)$ depend on $P$ by construction. Stability of overlap under grid refinement is not claimed. A GE version would need (H-DF) and $\beta$-continuity of $\mu_\beta$; it is not claimed. Parts (a)--(d) are proved in full in Appendix~\ref{app:NU}, from the household lemmas of Appendix~\ref{app:HH}; part (e) is Proposition~\ref{thm:Rtheta}(b),(c), proved in Appendix~\ref{app:Rtheta}.\par}\smallskip

\begin{remark}[Converse in the gap regime]\label{rem:gap}
Off $\cO$ and off a finite crossing set, the constants appear to be locally bounded; this is not proved here. The argument we have rests on a bookkeeping hypothesis checked only by inspection, and the finitely many points of $(I\setminus\cO)\cap\{\text{crossing set}\}$ are left open; hence it is a remark only.
\end{remark}

\begin{proposition}[Overlap at a standard Tauchen calibration (computer-assisted, conditional on the rounding model of Section~\ref{sec:lab})]\label{thm:OC}
\emph{(Computer-assisted: binary64 interval arithmetic with outward widening (round to nearest, each result moved one ulp outward), under the rounding model of Section~\ref{sec:lab}.)} Consider the exact (standard, lumped) Tauchen-7 chain ($\rho=0.9$, stationary s.d.\ $0.2$, $m=3$; all entries of $P$ positive), with the exact Tauchen matrix $P$ and the income vector $E$ given by the exported IEEE doubles (whose exact real values define the model), $R=0.99/0.96$, $w=1$, $b=0$. The discount factor $\beta$ is real. For a decimal $d$ let $\mathrm{fl}(d)$ be the binary64 number nearest to $d$ and $\mathrm{fl}(d)^-$, $\mathrm{fl}(d)^+$ the binary64 numbers immediately below and above it; then $\mathrm{fl}(d)^-<d<\mathrm{fl}(d)^+$ for every $d$ used here (for example $\mathrm{fl}(0.93)=0.93+4.9\times10^{-17}$ and $\mathrm{fl}(0.93)^-=0.93-6.2\times10^{-17}$, $\mathrm{fl}(0.969)=0.969-2.8\times10^{-17}$ and $\mathrm{fl}(0.969)^+=0.969+8.3\times10^{-17}$). Each window $[d_1,d_2]$ below is certified as the closed interval $I=[\beta_{\rm lo},\beta_{\rm hi}]=[\mathrm{fl}(d_1)^-,\mathrm{fl}(d_2)^+]$, which contains the real interval $[d_1,d_2]$, and a point window $\{0.96\}$ as $I=[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]=[0.9599999999999999,\,0.9600000000000001]$ (binary64 numbers written in shortest decimal form), which contains both $0.96=24/25$ and $\mathrm{fl}(0.96)$; $R=0.99/0.96=33/32$ exactly (this is also the binary64 quotient of $\mathrm{fl}(0.99)$ by $\mathrm{fl}(0.96)$, the value the programs use). Then $[\mathrm{fl}(0.93)^-,\mathrm{fl}(0.969)^+]=[0.9299999999999999,\,0.9690000000000001]\subset\cO$ for $\gamma=2$, and $[\mathrm{fl}(0.95)^-,\mathrm{fl}(0.965)^+]=[0.9499999999999998,\,0.9650000000000001]\subset\cO$ for $\gamma=2$ and $\gamma=5$; in particular $[0.93,0.969]\subset\cO$ for $\gamma=2$ and $[0.95,0.965]\subset\cO$ for $\gamma=2$ and $\gamma=5$. In particular, by Theorem~\ref{thm:NU}, $\cZ$ is dense along the $\beta$-line near $\beta=0.96$, and there is no locally uniform $O(\varepsilon^2)$ household-block bound there.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} The one-sided requirements of the overlap criterion (Theorem~\ref{thm:NU}(d)) are verified with interval arithmetic for the true policy at all evaluation points of all seven windows ($\gamma=2$ and $\gamma=5$), using the exact Tauchen matrix $P$ and, for $E$, the exported doubles; the proof relies on platform IEEE-754 conformance (binary64, round-to-nearest ties-to-even, no flush-to-zero or denormals-are-zero), which is the rounding model of Section~\ref{sec:lab} and is assumed, not checked at run time. Programs: \prog{overlap_tauchen/overlap_thresholds.py} (the evaluation points and thresholds), \prog{mixing_constants/policy_core.py} and \prog{mixing_constants/policy_enclosure.py} (the sandwich certificates, each valid for every real $\beta$ in $[\mathrm{fl}(d)^-,\mathrm{fl}(d)^+]$ for a window endpoint $d$), and \prog{overlap_tauchen/overlap_check.py} (the $73$ requirements of each window); proof in Appendix~\ref{app:OC}.\par}\smallskip

\begin{proposition}[Overlap on the row-renormalized Tauchen-7 chain, seven windows (computer-assisted, conditional on the rounding model of Section~\ref{sec:lab})]\label{num:OCren}
\emph{(Computer-assisted: binary64 interval arithmetic with outward widening (round to nearest, each result moved one ulp outward), under the rounding model of Section~\ref{sec:lab}.)} Let $P$ be the exact row-renormalized Tauchen-7 matrix of Theorem~\ref{thm:B} ($\rho=0.9$, stationary s.d.\ $0.2$, $m=3$, $\bar z=0.6$, $h=0.2$; transitions outside $[-0.7,0.7]$ dropped and each row renormalized, no endpoint lumping; every entry of $P$ is positive). Let $\pi$ be the exact stationary law of $P$, $m_7:=\sum_k\pi(k)e^{z_k}$, and let income be $E_j:=\mathrm{fl}(e^{z_j}/m_7)$, the IEEE double nearest to $e^{z_j}/m_7$; the exact real values of these doubles define the model, and their mean under $\pi$ is $1+6.4\times10^{-18}$, not exactly one. Let $R=0.99/0.96$, $w=1$, $b=0$. The discount factor $\beta$ is real, and the windows are certified as in Proposition~\ref{thm:OC}: a window $[d_1,d_2]$ in the table below is the closed interval $I=[\beta_{\rm lo},\beta_{\rm hi}]=[\mathrm{fl}(d_1)^-,\mathrm{fl}(d_2)^+]$, which contains the real interval $[d_1,d_2]$, a point window $\{0.96\}$ is $I=[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]$, which contains both $0.96$ and $\mathrm{fl}(0.96)$, and $R=0.99/0.96=33/32$ exactly (this is also the binary64 quotient of $\mathrm{fl}(0.99)$ by $\mathrm{fl}(0.96)$, the value the programs use). Then, for each of the seven windows $(\gamma,I)$ in the table below and every $\beta\in I$: (i) $A_e(\beta)=[b,\bar s(\beta)]$ for every $e$, where $\bar s(\beta)$ is the top of the support; (ii) $a^*(e_1;\beta)\in(b,\bar s(\beta))$. In particular $[\mathrm{fl}(0.93)^-,\mathrm{fl}(0.969)^+]\supset[0.93,0.969]$ lies in $\cO$ for $\gamma=2$ and $[\mathrm{fl}(0.95)^-,\mathrm{fl}(0.965)^+]\supset[0.95,0.965]$ lies in $\cO$ for $\gamma=2$ and $\gamma=5$, and, by Theorem~\ref{thm:NU}, on every subinterval of these windows $\cZ$ is dense and there is no locally uniform $O(\varepsilon^2)$ household-block bound.
\end{proposition}
\begin{center}\small
\begin{tabular}{clrrrr}
\toprule
window & $(\gamma,\ I)$ & pass-rule gap & $s_{\rm lo}$ & $\max_e l_e$ & $\min_e u_e$\\
\midrule
0 & $(2,\ \{0.96\})$ & $18.1138$ & $19.3857$ & $0.6240$ & $18.7378$\\
1 & $(2,\ [0.9599,0.9601])$ & $18.0081$ & $19.2825$ & $0.6251$ & $18.6332$\\
2 & $(2,\ [0.95,0.965])$ & $9.9074$ & $11.3050$ & $0.6836$ & $10.5910$\\
3 & $(2,\ [0.93,0.969])$ & $2.3096$ & $3.6385$ & $0.7392$ & $3.0488$\\
4 & $(5,\ \{0.96\})$ & $26.3314$ & $27.5859$ & $0.7292$ & $27.0606$\\
5 & $(5,\ [0.9599,0.9601])$ & $26.2768$ & $27.5327$ & $0.7296$ & $27.0064$\\
6 & $(5,\ [0.95,0.965])$ & $21.3296$ & $22.6921$ & $0.7542$ & $22.0838$\\
\bottomrule
\end{tabular}

\smallskip
{\footnotesize Windows of Proposition~\ref{num:OCren} (a window $[d_1,d_2]$ denotes the certified closed interval $[\mathrm{fl}(d_1)^-,\mathrm{fl}(d_2)^+]$, which contains the real interval $[d_1,d_2]$, and $\{0.96\}$ denotes $[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]$, which contains $0.96$ and $\mathrm{fl}(0.96)$). All $73$ one-sided requirements pass in every window. $l_e$ is the certified upper bound on $g(b,e;\beta_{\rm hi})$, $s_{\rm lo}$ the certified lower bound on $\bar s(\beta)$ for $\beta\in I$, $u_e$ the certified lower bound on $g(s_{\rm lo},e;\beta_{\rm lo})$; the pass rule is $\max_el_e<\min_eu_e$ and $u_1>b$, and the gap is $\min_eu_e-\max_el_e$ (Appendix~\ref{app:OC}).}
\end{center}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} The tightest window is the widest one, $[0.93,0.969]$ at $\gamma=2$ (gap $2.31$); the conclusion does not rest on $\beta=0.96$ alone. The policy enclosures behind the table are sandwich certificates (Section~\ref{sec:lab}) at the window endpoints only, each valid for every real $\beta$ in $[\mathrm{fl}(d)^-,\mathrm{fl}(d)^+]$ for the endpoint $d$: tolerance $s=10^{-3}$ for $\gamma=2$ ($5\times10^{-2}$ at $\beta=0.969$) and $s=10^{-2}$ for $\gamma=5$, on asset ranges covering every evaluation point (all assets used are $\le27.6$); window~6 uses the analytic tail subsolution $\kappa(m+H)$ with $H=8.28$. Only the side of the sandwich that the argument uses is required at an endpoint (the supersolution at $\beta_{\rm lo}$, the subsolution at $\beta_{\rm hi}$); at $\gamma=2$, $\beta\in\{0.965,0.969\}$ the supersolution side does not close and is not used. The minimum relative Euler-test margins of the cell tests that are used are $1.4\times10^{-6}$ to $3.1\times10^{-5}$ at $\gamma=2$ and $2.5\times10^{-5}$ to $6.0\times10^{-5}$ at $\gamma=5$; these are secondary to the pass-rule gaps. The row-renormalized and lumped chains differ materially in rows 1 and 7 (row-$L^1$ distance $0.022$; dropped tail mass $0.033$ in rows 1 and 7 and $4.8\times10^{-5}$ in rows 2 and 6), and at $\gamma=2$, $\beta=0.96$ the policies move by about $2.41\times10^{-3}$ and $2.68\times10^{-3}$ at the edge income states $1$ and $7$ (floating point; recorded in \prog{data/overlap_renormalized_results.json}); this is a separate computation, not a perturbation of Proposition~\ref{thm:OC}. The income levels are the doubles $E_j$, which differ from the levels $e^{z_j}/m_7$ of the $n=7$ member of Theorem~\ref{thm:B} by one rounding each (relative error $\le2^{-53}$). Robustness, not part of the proposition: the lumped-chain evaluation points of Proposition~\ref{thm:OC}, evaluated on this chain's policy at $\gamma=2$, $\beta=0.96$, also pass all $73$ requirements; and with unnormalized income $e_j=e^{z_j}$, window~0 also passes. The mixing constants of Proposition~\ref{prop:Q} were not recomputed for this chain. With this proposition, Sections~\ref{sec:grid} and~\ref{sec:bridge} concern one kernel: the row-renormalized Tauchen-7 chain is (up to the rounding of $E$) the $n=7$ member of the sequence in Theorem~\ref{thm:B}. Programs: \prog{overlap_renormalized/renormalized_chain_core.py}, \prog{overlap_renormalized/overlap_thresholds.py}, \prog{overlap_renormalized/policy_enclosure.py} (with \prog{mixing_constants/policy_core.py}) and \prog{overlap_renormalized/overlap_check.py}; saved output \prog{data/overlap_renormalized_results.json}. Proof in Appendix~\ref{app:OC}.\par}\smallskip

\section{Continuous i.i.d.\ income}\label{sec:cont}

\begin{theorem}[Uniform-in-time $O(\|h\|^2)$ remainder; continuous i.i.d.\ income]\label{thm:A}
Assume (A1), (A2c), (A3), (A4), and an arbitrary initial law of $a_0$ on $[b,\bar a]$ with $e_0$ independent. There are explicit $C_K<\infty$ and $\delta_1\in(0,\delta_0]$ (Appendix~\ref{app:A}) such that for $p^1,p^2\in B(\pss,\delta)$ and $\delta\le\delta_1$,
\[
\sup_{t\ge1}\bigl|K_t(p^1)-K_t(p^2)-(J(p^1-p^2))_t\bigr|\le C_K\,\delta\,\|p^1-p^2\|.
\]
In particular $\|\cK(\pss+h)-\cK(\pss)-Jh\|\le C_K\|h\|^2$ for $\|h\|<\delta_1$, where $J$ is the sequence-space Jacobian for the given initial law ($\cK(\pss)=K_{\rm ss}\mathbf 1$ when the initial law is stationary). Every constant is a continuous function of $(\beta,\gamma,\Rss,w_{\rm ss},b,e_{\rm lo},e_{\rm hi},V,\delta_0)$ (and of $B$ when the cash-shifting tax at the end of Appendix~\ref{app:A} is included) on the open set defined by (A3)/(A4), hence bounded on compacts. The argument uses no (N), no (M$_1$), no mixing constant and no margin.
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} \emph{Caveats:} the bound is an expectation over households (the aggregate), not pathwise; constants blow up as $\beta R\to1$ with an exponent that is not computed; bounded variation of $f$ is used (bounded density alone is not covered); a cash-shifting tax $\tau_t=(R_t-1)B$ is covered (end of Appendix~\ref{app:A}); the Markov case and the permanent--transitory model are not covered.\par}\smallskip

The proof (Appendix~\ref{app:A}) rests on three facts:
\begin{itemize}
\item \textbf{Smoothing.} For every $t$ and $p\in U$, the consumption policy equals $m-b$ below a single kink $\hat m^*_t$ and is $C^{1,1}$ above it; it is differentiable at every $m\neq\hat m^*_t$, so there are \emph{no secondary kinks}; in $(a,e)$ coordinates the kink graph is the line $R_ta+w_te=\hat m^*_t$, transversal to the atom line $\{a=b\}$.
\item \textbf{Kink mass.} Since $e_t$ is independent of $a_t$ with density $\le V/2$, for every law of $a_t$ the probability that $(a_t,e_t)$ lies within $\rho$ of the kink line is at most $RV\rho/w$. In particular a stationary law has no atoms in $(a,e)$, so (N) holds trivially, and (M$_1$) holds with $C_F=RV/w$; the kink line meets the atom line $\{a=b\}$ at most once.
\item \textbf{Policy remainder.} In $u'$-units the residual moduli of the date-0 policy, over a box of radius $O(\delta)$ in assets and prices, are $O(\delta)$ uniformly at every state outside the band $|m-\hat m^*|\le\Rss c_*\delta$ (Lemma~\ref{lem:HbandA}), and $O(1)$ on it.
\end{itemize}

\section{The closed-form laboratory and computer-assisted results}\label{sec:lab3}
\subsection{The closed-form Huggett laboratory ($\tau$-Huggett convention)}

\paragraph{Economy.} Two equal-mass types A and B, log utility, discount factor $\beta\in(0,1)$, borrowing limit $a\ge0$, budget $c_t+a_{t+1}=R_ta_t+y_t-\tau_t$. Income alternates: A receives $y_H$ at even dates and $y_L$ at odd dates, B the reverse, $y_H>y_L>0$. The government keeps bond supply $B>0$ constant and levies $\tau_t=(R_t-1)B$. Markets: $\tfrac12(a^A_{t+1}+a^B_{t+1})+z_t=B$, where $z$ is an outside bond demand. Write $Y:=y_H+y_L$, $d:=y_H-y_L$, $r:=y_L/d$, $B^*:=\beta d/(2(1+\beta))$, $s_W:=\beta Y-y_H+3y_L$.

\paragraph{Standing assumption (W0$^*$):} $s_W>0$, equivalently $y_L>(1/\beta-1)B^*$.

For $B<B^*$ there is exactly one stationary equilibrium (definition and proof at the end of Appendix~\ref{app:Hlab}), the one used throughout: $\Rss(B)$ is the unique root in $(0,1/\beta)$ of $f(R;B):=\beta R(y_H-(1+R)B)-(y_L+(1+R)B)$; it is a 2-cycle in which H agents hold $0$ and save $2B$, and L agents hold $2B$ and end constrained. Put $\rho(B):=1-\beta\Rss(B)$. At $B=B^*$, $R=1/\beta$ and the L agent sits on its kink. The shock is a one-time outside demand $z_0=\varepsilon$, $z_t=0$ for $t\ge1$, with $R_0=\Rss(B)$ fixed (MIT timing). The SSJ impulse response is $D^+_{B,t}:=\partial_\varepsilon R^C_t(0,B)$, where $C$ denotes the regime in which every L agent is constrained.

\paragraph{Constants.} At $B=B^*$, $R=1/\beta$, with $\rho_W:=d/(\beta Y+2y_L)\in(0,1)$:
\begin{multline*}
g_1:=D^-_1-D^+_1=\frac{2(1+\beta)(\beta Y+2y_H)}{\beta^2Y(\beta Y+2y_L)},\quad g_2:=D^-_2-D^+_2 \\
=\frac{2(\beta Y+2y_H)(2\beta y_H+Y)}{\beta^2Y(\beta Y+2y_L)^2},\quad \kappa_c:=\frac{\beta Y(\beta Y+2y_L)}{2(1+\beta)(\beta Y+2y_H)},
\end{multline*}
where $D^-$ is the one-sided response along the branch in which the date-0 L cohort becomes unconstrained. Condition \textbf{(D)} is $dM^*_{-1}>\max\{dM^*_0,dM^*_1\}$ for the margin slopes $dM^*_t:=\partial_\varepsilon M^C_t(0,B^*)$; equivalently $r>y_0(\beta):=(\sqrt{2\beta(1+\beta)}-\beta^2)/(2\beta(1+\beta))$.

\begin{theorem}[Error constant diverges like $1/(1-\beta R)$, on the constructed branch]\label{thm:Hlab}
Assume (W0$^*$) and (D). There is $\varepsilon_1>0$ such that for every $\varepsilon_0\in(0,\varepsilon_1]$,
\[
\lim_{B\uparrow B^*}\ \rho(B)\cdot\sup_{0<|\varepsilon|\le\varepsilon_0}\frac{\mathrm{err}_B(\varepsilon)}{\varepsilon^2}=\Lambda:=\frac{\max\{g_1,g_2\}}{4\kappa_c},
\qquad \mathrm{err}_B(\varepsilon):=\sup_{t\ge1}|R_t(\varepsilon)-\Rss-\varepsilon D^+_{B,t}|,
\]
where $R_t(\varepsilon)$ is measured along the constructed equilibrium branch $p_B(\varepsilon)$ (the $C$ branch for $\varepsilon\ge\varepsilon_c(B)$ and the branch with an unconstrained date-0 L cohort for $\varepsilon\le\varepsilon_c(B)$; Appendix~\ref{app:Hlab}). The branch is an equilibrium path. For each $B$ at which it is constructed (every $B\in[B_5,B^*)$, Appendix~\ref{app:Hlab}) it is the unique equilibrium path for $0<|\varepsilon|<\min\{\varepsilon_1,\bar\varepsilon_-(B),\bar\varepsilon_+(B)\}$, with the closed-form window $\bar\varepsilon_\pm(B)$ of Proposition~\ref{conj:uniq}; this window shrinks like $B^*-B$. Under condition (Lin) of Theorem~\ref{conj:uniqU}, which holds at the laboratory values, the branch is moreover the unique equilibrium path for all $B\in(B_0,B^*)$ and $0<|\varepsilon|\le\varepsilon_2$, with non-explicit $\varepsilon_2>0$ and $B_0<B^*$.
\begin{itemize}
\item $\max\{g_1,g_2\}=g_1$ (maximizing lag $t^*=1$) iff $r\ge y_1(\beta):=(1+\beta-\beta^2)/(2\beta(1+\beta))$; in that case $\Lambda=\beta g_1^2/4=\beta^{-3}[(1+\beta)(\beta Y+2y_H)/(Y(\beta Y+2y_L))]^2$. For $y_0(\beta)<r<y_1(\beta)$, (D) holds and the maximum is attained at $t^*=2$.
\item $\rho(B)=c(B^*-B)(1+O(B^*-B))$ with $c=4(1+\beta)^2/(\beta s_W)$, so equivalently $\sup\mathrm{err}_B/\varepsilon^2=(\Lambda/c)(B^*-B)^{-1}(1+o(1))$.
\end{itemize}
This is a limit as $B\uparrow B^*$; it must not be quoted as a bound at finite $B$ (the constants $\varepsilon_1$ and the auxiliary $C_C,K,\eta$ are existential).
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Every constant in the displayed limit is exact (rational arithmetic, checked by \prog{laboratory/exact_constants.py} and by \prog{laboratory/verify_constants.py}, whose 47 tests include one file-checksum test); no step of the proof uses floating point. Uniqueness of the post-shock path, for each fixed $B<B^*$ and $\varepsilon$ in an explicit closed-form window, is Proposition~\ref{conj:uniq} (also exact, no floating point); uniqueness uniformly as $B\uparrow B^*$ is Theorem~\ref{conj:uniqU}, under a finite exact condition (Lin) verified at the laboratory values; (Lin) in general is Conjecture~\ref{conj:uniqUgen}. Proof in Appendix~\ref{app:Hlab}; its exact inputs (S1)--(S12) are the checks of \prog{laboratory/verify_constants.py}.\par}\smallskip

\begin{corollary}[Laboratory values]\label{cor:lab}
At $(\beta,y_H,y_L)=(9/10,3/2,1/2)$: (W0$^*$) holds ($s_W=9/5$), (D) holds ($r=1/2>y_0(0.9)$), $t^*=1$ ($g_1-g_2=620/1323>0$), $B^*=9/38$, and
\[
\Lambda=\frac{14440}{3969}=\frac{40\cdot19^2}{63^2}=3.63819601\ldots,\qquad c=\frac{722}{81},\qquad \frac{\Lambda}{c}=\frac{20}{49}.
\]
\end{corollary}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Exact rational evaluation of the constants of Theorem~\ref{thm:Hlab}. As a sanity check only (numerical, not part of the proof), a floating-point solver (\prog{laboratory/branch_float_check.py}, supremum over a grid of $|\varepsilon|\le0.02$) gives $\rho\cdot\sup\mathrm{err}/\varepsilon^2\approx3.23,\,3.45,\,3.56,\,3.63$ at $B=0.235,\,0.236,\,0.2365,\,0.2368$, approaching $3.6382$.\par}\smallskip

\paragraph{Equilibrium paths.} Label the types so that A is H at even dates. Given $R_0=\Rss(B)$ and the stationary initial holdings $a^A_0=0$, $a^B_0=2B$, an \emph{equilibrium path} is a sequence $(R_t)_{t\ge1}$ with $R_t>0$, together with plans $(c^i_t,a^i_{t+1})_{t\ge0}$, $i\in\{A,B\}$, such that $c^i_t>0$, $a^i_{t+1}\ge0$, the budgets $c^i_t+a^i_{t+1}=R_ta^i_t+y^i_t-\tau_t$ with $\tau_t=(R_t-1)B$ hold, markets clear, $\tfrac12(a^A_{t+1}+a^B_{t+1})+z_t=B$ ($z_0=\varepsilon$, $z_t=0$ for $t\ge1$), and for every $i$ and $t\ge0$
\[
\text{(E)}\qquad c^i_{t+1}\ge\beta R_{t+1}c^i_t,\quad\text{with equality if }a^i_{t+1}>0 .
\]
Any plan that maximizes $\sum_t\beta^t\log c_t$ with finite value satisfies (E) (move $\delta$ of consumption from $t$ to $t+1$, or back when $a_{t+1}>0$). So the class defined by (E) contains every equilibrium in the optimization sense; no bound on $R$, no transversality condition and no sup-ball restriction is imposed. Put
\[
\bar R(B):=\frac{d-2B}{2B},\qquad
\bar\varepsilon_-(B):=\frac{(1+\beta)Y(B^*-B)}{Y+(1+\beta)(d-2B)},\qquad
\bar\varepsilon_+(B):=\min\Bigl\{B,\ \frac{\beta Y(\beta\bar R-1)}{2(1+\beta-\beta^2\bar R)}\Bigr\},
\]
where the second entry of the minimum is read as $+\infty$ if $1+\beta-\beta^2\bar R\le0$. One has $\beta\bar R-1=(1+\beta)(B^*-B)/B$, so $\bar R>1/\beta$ and $\bar\varepsilon_\pm(B)>0$ for every $B\in(0,B^*)$.

\begin{proposition}[Global uniqueness in the laboratory]\label{conj:uniq}
Let $0<B<B^*$ and $-\bar\varepsilon_-(B)<\varepsilon<\bar\varepsilon_+(B)$. Then there is at most one equilibrium path, and along any equilibrium path every L cohort at dates $t\ge1$ is constrained: $a^{L(t)}_{t+1}=0$ and $a^{H(t)}_{t+1}=2B$ for all $t\ge1$, where $H(t)$ and $L(t)$ are the agents with income $y_H$ and $y_L$ at date $t$. Consequently, under the hypotheses of Theorem~\ref{thm:Hlab}, for every $B$ at which the branch $p_B(\varepsilon)$ is constructed and every $0<|\varepsilon|<\min\{\varepsilon_1,\bar\varepsilon_-(B),\bar\varepsilon_+(B)\}$, the branch $p_B(\varepsilon)$ is the unique equilibrium path; in particular this uniqueness needs no restriction to a sup-ball or to a regime class. At the laboratory values of Corollary~\ref{cor:lab}: $(\bar\varepsilon_-,\bar\varepsilon_+)=(7/157,\,1/5)$ at $B=1/5$, $(3/203,\,9/91)$ at $B=9/40$, and $(7/3007,\,63/4637)$ at $B=47/200$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved; every constant is a closed-form rational function of $(\beta,y_H,y_L,B)$, and no step uses floating point (the identities used are also checked symbolically by \prog{laboratory_uniqueness/explicit_windows.py}). The window is not uniform as $B\uparrow B^*$: $\bar\varepsilon_\pm(B)=O(B^*-B)$, with $\bar\varepsilon_-(B)/\rho(B)\to 27/190$ and $\bar\varepsilon_+(B)/\rho(B)\to81/100$ at the laboratory values, while $|\varepsilon_c(B)|/\rho(B)\to\kappa_c=21/76>27/190$. Uniqueness uniformly in $B$ near $B^*$ on a fixed $\varepsilon$-interval, including the part $\varepsilon\le\varepsilon_c(B)$ of the branch, which carries the maximizing shock of Theorem~\ref{thm:Hlab}, is Theorem~\ref{conj:uniqU} below, proved at the laboratory values (Corollary~\ref{cor:uniqUlab}) with non-explicit constants.\par}\smallskip

\paragraph{Proof of Proposition~\ref{conj:uniq}.}
\emph{Step 0 (net positions).} Put $x^i_t:=a^i_t-B$. Since $\tau_t=(R_t-1)B$, the budget becomes $c^i_t=R_tx^i_t+y^i_t-x^i_{t+1}$, with $x^i_t\ge-B$ and $x^A_{t+1}+x^B_{t+1}=-2z_t$. Hence $x^A_0+x^B_0=0$, $x^A_1+x^B_1=-2\varepsilon$, and $x^A_t+x^B_t=0$, $x^i_t\in[-B,B]$ for $t\ge2$; also $x^i_1\le B-2\varepsilon$. Aggregate consumption $C_t:=c^A_t+c^B_t$ is $C_0=Y+2\varepsilon$, $C_1=Y-2\varepsilon R_1$, $C_t=Y$ for $t\ge2$.

\emph{Step 1 (a-priori bounds on $R$).} Adding (E) over $i$ gives $\beta R_{t+1}C_t\le C_{t+1}$. Hence (i) $R_t\le1/\beta$ for $t\ge3$; (ii) $R_1(\beta Y+2(1+\beta)\varepsilon)\le Y$, so $R_1\le\hat R_1:=Y/(\beta Y+2(1+\beta)\varepsilon)$ whenever $\beta Y+2(1+\beta)\varepsilon>0$; (iii) $R_2\le Y/(\beta C_1)$.

\emph{Step 2 (the richer agent's partner is constrained).} If $c^{H(t)}_u>c^{L(t)}_u$ at $u=t$ and $c^{H(t+1)}_{t+1}>c^{L(t+1)}_{t+1}$, then $a^{L(t)}_{t+1}=0$. Indeed $H(t)=L(t+1)$ and $L(t)=H(t+1)$, so the growth factors satisfy
\[
\frac{c^{H(t)}_{t+1}}{c^{H(t)}_t}=\frac{c^{L(t+1)}_{t+1}}{c^{H(t)}_t}<\frac{c^{H(t+1)}_{t+1}}{c^{L(t)}_t}=\frac{c^{L(t)}_{t+1}}{c^{L(t)}_t}.
\]
If $a^{L(t)}_{t+1}>0$, (E) for $L(t)$ holds with equality, so $\beta R_{t+1}$ equals the right-hand factor, which strictly exceeds the left-hand factor; this contradicts (E) for $H(t)$.

\emph{Step 3 (H consumes more at every date $u\ge1$).} For $u\ge2$, Step~0 gives $c^{H(u)}_u-c^{L(u)}_u=2R_ux^{H(u)}_u+d-2x^{H(u)}_{u+1}\ge d-2B(1+R_u)$, which is positive iff $R_u<\bar R$. For $u=1$, $H(1)=B$ and $c^B_1-c^A_1=R_1(x^B_1-x^A_1)+d-2x^B_2\ge d-2B-2R_1(B-\varepsilon)$, using $x^B_1-x^A_1=-2\varepsilon-2x^A_1\ge2\varepsilon-2B$. Since $\bar R>1/\beta$, (i) covers $u\ge3$. For $u\in\{1,2\}$:
\begin{itemize}
\item $0\le\varepsilon<\bar\varepsilon_+$: $\hat R_1\le1/\beta$, so $2R_1(B-\varepsilon)\le2B/\beta<d-2B$ (the gap is $2(1+\beta)(B^*-B)/\beta>0$). Also $C_1\ge Y-2\hat R_1\varepsilon=\beta Y(Y+2\varepsilon)/(\beta Y+2(1+\beta)\varepsilon)>0$, so by (iii) $R_2\le(\beta Y+2(1+\beta)\varepsilon)/(\beta^2(Y+2\varepsilon))$, and this is $<\bar R$ iff $\varepsilon(2(1+\beta)-2\beta^2\bar R)<\beta Y(\beta\bar R-1)$, which holds for $\varepsilon<\bar\varepsilon_+$.
\item $-\bar\varepsilon_-<\varepsilon<0$: $C_1\ge Y$, so $R_2\le1/\beta<\bar R$. One checks $\bar\varepsilon_-<\beta Y/(2(1+\beta))$ (the difference of the cross-multiplied sides is $\beta Y+2(1+\beta)B>0$), so (ii) applies, and $2\hat R_1(B+|\varepsilon|)<d-2B$ is equivalent to $|\varepsilon|\bigl(2Y+2(1+\beta)(d-2B)\bigr)<2(1+\beta)Y(B^*-B)$, i.e.\ to $|\varepsilon|<\bar\varepsilon_-$.
\end{itemize}
Thus $c^{H(u)}_u>c^{L(u)}_u$ for all $u\ge1$, and Step~2 gives $a^{L(t)}_{t+1}=0$, hence $a^{H(t)}_{t+1}=2B>0$, for all $t\ge1$.

\emph{Step 4 (date 0: gross substitutes).} By Step~3, $c^A_1=R_1a^A_1+y_L-\tau_1$ and $c^B_1=R_1a^B_1+y_H-\tau_1-2B$. With $e_0:=y_H-\tau_0$ and $W:=2B\Rss+y_L-\tau_0$ fixed, $c^A_0=e_0-a^A_1$ and $c^B_0=W-a^B_1$. For each agent, $a\mapsto\beta R_1/c_1(a)-1/c_0(a)$ is strictly decreasing, so (E) at $t=0$ has the unique solution $a^i_1=\max\{0,S_i(R_1)\}$ with
\[
S_A(R)=\frac{\beta e_0+B-(y_L+B)/R}{1+\beta},\qquad S_B(R)=\frac{\beta W+B-(y_H-B)/R}{1+\beta}.
\]
Both are strictly increasing in $R>0$ ($y_H>d/2>B$). Market clearing requires $\max\{0,S_A(R_1)\}+\max\{0,S_B(R_1)\}=2(B-\varepsilon)>0$; at a solution at least one term is positive and strictly increasing, so the left side is strictly increasing there and $R_1$ is unique, and so are $a^A_1,a^B_1$.

\emph{Step 5 (dates $t\ge1$).} $B=H(1)$ is unconstrained at $t=1$ and $B=L(2)$ holds $2B$ at date 2 and ends at $0$, so (E) with equality gives $y_L+(1+R_2)B=\beta R_2c^B_1$, i.e.\ $R_2=(y_L+B)/(\beta c^B_1-B)$, unique. For $t\ge2$, $H(t)$ enters with $a=0$ and $L(t+1)=H(t)$ enters $t+1$ with $2B$, so $c^{H(t)}_t=y_H-(1+R_t)B$, $c^{H(t)}_{t+1}=y_L+(1+R_{t+1})B$, and (E) with equality gives
\[
R_{t+1}=\varphi(R_t):=\frac{y_L+B}{\beta y_H-B-\beta B(1+R_t)},\qquad t\ge2,
\]
whose fixed points are the roots of $f(\cdot;B)$. Hence $(R_t)_{t\ge1}$, and with it the whole allocation, is uniquely determined. This proves the first assertion. Under the hypotheses of Theorem~\ref{thm:Hlab}, $p_B(\varepsilon)$ is an equilibrium path for $|\varepsilon|\le\varepsilon_1$ (Appendix~\ref{app:Hlab}), so it is the unique one. The values at the laboratory point are exact evaluations of $\bar\varepsilon_\pm$. $\square$

\paragraph{The reduced system.} Fix $0<B<B^*$, $\varepsilon$ with $|\varepsilon|<B$, and an equilibrium path. Steps~1(i), 2 and~3 of the proof of Proposition~\ref{conj:uniq} for dates $u\ge3$ use no restriction on $\varepsilon$: $R_u\le1/\beta<\bar R$ for $u\ge3$, so $c^{H(u)}_u>c^{L(u)}_u$ for $u\ge3$ and $a^{L(t)}_{t+1}=0$, $a^{H(t)}_{t+1}=2B$ for all $t\ge3$. Only the cohorts $L(1)=A$ and $L(2)=B$ (and the date-0 cohort $L(0)=B$) can be unconstrained. Put $\delta:=B^*-B$ and
\[
v:=(R_1,R_2,R_3,b_1,a_2,b_3),\qquad b_1:=a^B_1,\quad a_2:=a^A_2,\quad b_3:=a^B_3,
\]
so that $a^A_1=2(B-\varepsilon)-b_1$, $a^B_2=2B-a_2$, $a^A_3=2B-b_3$, $a^A_4=0$, $a^B_4=2B$, and every consumption $c^i_t$, $t\le3$, is a polynomial in $(v,\varepsilon,B,\Rss(B))$ through the budgets. Write
\[
\begin{aligned}
&E_0:=c^A_1-\beta R_1c^A_0,\quad E_1:=c^B_2-\beta R_2c^B_1,\quad E_2:=c^A_3-\beta R_3c^A_2,\\
&M_0:=c^B_1-\beta R_1c^B_0,\quad M_1:=c^A_2-\beta R_2c^A_1,\quad M_2:=c^B_3-\beta R_3c^B_2 .
\end{aligned}
\]
Every equilibrium path gives a $v$ with: the budgets, $c^i_t>0$, $R_t>0$ ($t\le3$); $E_k\ge0$ with equality if the corresponding saving ($a^A_1$, $a^B_2$, $a^A_3$) is positive; and the three complementarity pairs (these are (E) at dates $0,1,2$ for the L cohorts)
\[
b_1,M_0\ge0,\ b_1M_0=0;\qquad a_2,M_1\ge0,\ a_2M_1=0;\qquad b_3,M_2\ge0,\ b_3M_2=0.
\] Conversely, by Steps~4--5 of the proof of Proposition~\ref{conj:uniq}, once $a_2=b_3=0$ the whole path is determined. At $(\varepsilon,\delta)=(0,0)$ the stationary point is $v^*:=(1/\beta,1/\beta,1/\beta,0,0,0)$; there all six functions vanish, the three pairs are degenerate ($b_1=M_0=0$, and so on), and every agent consumes $Y/2$ at dates $t\ge1$.

\paragraph{The linearized pattern problems.} Put $G:=(E_0,E_1,E_2,M_0,M_1,M_2)$, and let $J_v$ and $J_p$ be its Jacobians at $v=v^*$, $p=0$, with respect to $v$ and to $p:=(\varepsilon,\delta)$ (the dependence on $\delta$ includes that of $\Rss$, which is smooth near $B^*$ when $f_R(1/\beta;B^*)\ne0$). For a pattern $S\subseteq\{0,1,2\}$ let $\mathcal P_S(\hat p)$ be the linear system in $\hat v\in\R^6$
\[
J_v^{(k)}\hat v+J_p^{(k)}\hat p=0\ (k\in\{E_0,E_1,E_2\}),\quad
J_v^{(M_i)}\hat v+J_p^{(M_i)}\hat p=0\ (i\in S),\qquad
\hat w_i=0\ (i\notin S),
\]
where $w=(b_1,a_2,b_3)$, with the sign conditions $\hat w_i\ge0$ ($i\in S$) and $\hat M_i:=J_v^{(M_i)}\hat v+J_p^{(M_i)}\hat p\ge0$ ($i\notin S$). In words, $i\in S$ means that the date-$i$ L cohort saves.

\textbf{Condition (Lin).} $f_R(1/\beta;B^*)\ne0$, and for every $S$ with $S\cap\{1,2\}\neq\emptyset$: the matrix of $\mathcal P_S$ is nonsingular, and the only $\hat p=(\hat\varepsilon,\hat\delta)$ with $\hat\delta\ge0$ for which the solution of $\mathcal P_S(\hat p)$ satisfies the sign conditions is $\hat p=0$.

\begin{theorem}[Uniform uniqueness near the knife edge (conditional on (Lin))]\label{conj:uniqU}
Assume (W0$^*$) and (Lin). There are $\varepsilon_2>0$ and $B_0<B^*$ such that for every $B\in(B_0,B^*)$ and every $|\varepsilon|\le\varepsilon_2$ there is at most one equilibrium path, and along any equilibrium path every L cohort at dates $t\ge1$ is constrained. Consequently, under the hypotheses of Theorem~\ref{thm:Hlab}, after decreasing $\varepsilon_2$ to at most $\varepsilon_1$ and increasing $B_0$ so that $p_B(\varepsilon)$ is constructed for $B\in(B_0,B^*)$, the branch $p_B(\varepsilon)$ is the unique equilibrium path for all $B\in(B_0,B^*)$ and $0<|\varepsilon|\le\varepsilon_2$; no sup-ball or regime restriction is imposed.
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved. The constants $\varepsilon_2$ and $B_0$ are existential (the proof is by compactness and is not quantitative); no explicit value is claimed. An explicit local version, with very small constants, is Proposition~\ref{prop:uniqUloc}. The hypothesis (Lin) is a finite list of sign and rank conditions at the single point $(v^*;0,0)$; it is checked in exact rational arithmetic at the laboratory values (Corollary~\ref{cor:uniqUlab}). Together with Proposition~\ref{conj:uniq} this gives, at the laboratory values, uniqueness for every $B\in(0,B^*)$, on the window of Proposition~\ref{conj:uniq} away from $B^*$ and on the fixed interval $0<|\varepsilon|\le\varepsilon_2$ for $B\in(B_0,B^*)$; in particular it covers the part $\varepsilon\le\varepsilon_c(B)$ of the branch that carries the maximizing shock of Theorem~\ref{thm:Hlab}.\par}\smallskip

\begin{corollary}[Laboratory values (computer-assisted)]\label{cor:uniqUlab}
At $(\beta,y_H,y_L)=(9/10,3/2,1/2)$, (Lin) holds. Hence the conclusions of Theorem~\ref{conj:uniqU} hold at the laboratory values.
\end{corollary}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved; exact rational arithmetic, no floating point. Here $B^*=9/38$, $f_R(10/9;9/38)=81/190\ne0$ and $\Rss'(B^*)=7220/729$. The determinants of the eight pattern matrices are $-250047/857375$ ($S=\emptyset$), $-3969/2375$ ($\{0\}$), $-176337/90250$ ($\{1\}$ and $\{2\}$), $-17073/2375$ ($\{0,1\}$), $-2799/250$ ($\{0,2\}$), $-41841/4750$ ($\{1,2\}$), $-3439/125$ ($\{0,1,2\}$); all are negative. For the six patterns with $S\cap\{1,2\}\ne\emptyset$ the sign conditions with $\hat\delta\ge0$ admit only $\hat p=0$. As a consistency check, pattern $\emptyset$ (every L cohort constrained) is feasible exactly on $\hat\varepsilon\ge-\tfrac{133}{54}\hat\delta$ and pattern $\{0\}$ (only the date-0 L cohort saves) exactly on $\hat\varepsilon\le-\tfrac{133}{54}\hat\delta$, and $133/54=\kappa_c\,c$, the first-order slope of the switch point $\varepsilon_c(B)$ of Theorem~\ref{thm:Hlab}. Program: \prog{knife_edge_uniqueness/linearized_condition_check.py}.\par}\smallskip

\paragraph{Proof of Theorem~\ref{conj:uniqU}.}
It suffices to show: (*) there are $\varepsilon_2>0$, $B_0<B^*$ such that every equilibrium path with $B\in(B_0,B^*)$, $|\varepsilon|\le\varepsilon_2$ has $a_2=b_3=0$. Indeed, then every L cohort at dates $t\ge1$ is constrained, and Steps~4 and~5 of the proof of Proposition~\ref{conj:uniq} (which use only this conclusion of Step~3 and $c^i_t>0$) determine the path uniquely; the statement about $p_B(\varepsilon)$ follows as in Proposition~\ref{conj:uniq}. Suppose (*) fails. Then there are $(\varepsilon_n,B_n)\to(0,B^*)$, $B_n<B^*$, and equilibrium paths with reduced vectors $v_n$ such that $a_{2,n}>0$ or $b_{3,n}>0$ for every $n$.

\emph{Step A (a-priori bounds).} By Step~1 of the proof of Proposition~\ref{conj:uniq}, for $n$ large $R_{1,n}\le Y/(\beta Y+2(1+\beta)\varepsilon_n)$, $C_{1,n}=Y-2\varepsilon_nR_{1,n}\ge Y/2$, $R_{2,n}\le Y/(\beta C_{1,n})$ and $R_{3,n}\le1/\beta$; also $0\le b_{1,n}\le2(B_n-\varepsilon_n)$ and $0\le a_{2,n},b_{3,n}\le2B_n$. So $(v_n)$ is bounded, and $R_{t,n}>0$.

\emph{Step B (every limit point is $v^*$).} Let $\bar v$ be a limit point. Since $\Rss(B_n)\to1/\beta$, the limits of the consumptions $\bar c^i_t\ge0$ satisfy the budgets at $(\varepsilon,B)=(0,B^*)$, $\bar R_t\ge0$, $\bar R_1,\bar R_2,\bar R_3\le1/\beta$ (limits of the bounds of Step~A), (E) in the form $\bar c^i_{t+1}\ge\beta\bar R_{t+1}\bar c^i_t$ for $t\le2$, and the products $a^i_{t+1}(c^i_{t+1}-\beta R_{t+1}c^i_t)=0$ pass to the limit. At $\varepsilon=0$ the identities of Step~3 give, with $x=a-B^*$,
\[
\bar c^{H(u)}_u-\bar c^{L(u)}_u\ \ge\ d-2B^*(1+\bar R_u)\ \ge\ 0\qquad(u=1,2,3),
\]
where for $u=1$ we used $x^B_1-x^A_1\ge-2B^*$, and for $u=3$ that $x^{H(3)}_4=B^*$; equality in the first inequality for $u\ge2$ forces $\bar R_u(x^{H(u)}_u+B^*)=0$, and equality in the second forces $\bar R_u=1/\beta>0$. Suppose $\bar a^{L(t)}_{t+1}>0$ for $t\in\{1,2\}$. Then $\bar c^{L(t)}_{t+1}=\beta\bar R_{t+1}\bar c^{L(t)}_t$, and since $L(t)=H(t+1)$, $H(t)=L(t+1)$,
\[
\bar c^{H(t)}_{t+1}\le\bar c^{L(t)}_{t+1}=\beta\bar R_{t+1}\bar c^{L(t)}_t\le\beta\bar R_{t+1}\bar c^{H(t)}_t\le\bar c^{H(t)}_{t+1}.
\]
So $\bar c^{H(t+1)}_{t+1}=\bar c^{L(t+1)}_{t+1}$, hence $\bar R_{t+1}=1/\beta$ and $x^{H(t+1)}_{t+1}=-B^*$, i.e.\ $\bar a^{L(t)}_{t+1}=0$, a contradiction. Thus $\bar a_2=\bar b_3=0$. The limit consumptions are then strictly positive: $\bar c^A_1\ge y_L-(1/\beta-1)B^*>0$ by (W0$^*$); $\bar c^B_1,\bar c^A_2,\bar c^B_3\ge y_H-(1+1/\beta)B^*=Y/2$; $\bar c^B_2,\bar c^A_3\ge y_L$; and if $\bar c^A_0=0$ then $\bar a^A_1=0$ (otherwise $\bar c^A_1=0$), so $\bar c^A_0=y_H-(1/\beta-1)B^*>0$, a contradiction; likewise $\bar c^B_0>0$. Since some agent saves at each date $t\le2$, (E) with equality and positive consumption give $\bar R_1,\bar R_2,\bar R_3>0$. So $\bar v$ is a genuine solution at $(0,B^*)$ with every L cohort at dates $1,2$ constrained. Step~4 of the proof of Proposition~\ref{conj:uniq} at $B=B^*$ gives a unique $(\bar R_1,\bar b_1)$; since $S_A(1/\beta)=2B^*$ and $S_B(1/\beta)=0$ at $B=B^*$, it is $(1/\beta,0)$. Then $\bar E_1=0$ reads $y_L+(1+\bar R_2)B^*=\beta\bar R_2\,Y/2$ and $\bar E_2=0$ reads $y_L+(1+\bar R_3)B^*=\beta\bar R_3(y_H-(1+\bar R_2)B^*)$; both are affine with a nonzero coefficient ($\beta Y/2-B^*>0$), and $1/\beta$ solves them ($B^*(1+1/\beta)=d/2$). Hence $\bar v=v^*$, and $v_n\to v^*$.

\emph{Step C (blow-up).} Put $p_n:=(\varepsilon_n,\delta_n)$, $\delta_n:=B^*-B_n>0$, and $s_n:=|p_n|+|v_n-v^*|>0$. For $n$ large, $a^A_{1,n},a^B_{2,n},a^A_{3,n}$ are close to $2B^*>0$, so $E_{k}(v_n;p_n)=0$ for $k=0,1,2$. For each $n$ and $i$, $w_{i,n}=0$ or $M_i(v_n;p_n)=0$; passing to a subsequence, there is a fixed pattern $S$ with $M_i(v_n;p_n)=0$ for $i\in S$ and $w_{i,n}=0$ for $i\notin S$, and $S\cap\{1,2\}\ne\emptyset$ because $a_{2,n}>0$ or $b_{3,n}>0$ (if both, either index will do). Passing to a further subsequence, $(v_n-v^*,p_n)/s_n\to(\hat v,\hat p)$ with $|\hat v|+|\hat p|=1$ and $\hat\delta\ge0$. Since $G$ is $C^1$ near $(v^*;0,0)$ and $G(v^*;0,0)=0$, dividing $G(v_n;p_n)=J_v(v_n-v^*)+J_pp_n+o(s_n)$ by $s_n$ shows that $\hat v$ solves $\mathcal P_S(\hat p)$; and $w_{i,n}\ge0$, $M_i(v_n;p_n)\ge0$ give the sign conditions. By (Lin) the matrix of $\mathcal P_S$ is nonsingular and the sign conditions force $\hat p=0$; then $\hat v=0$, contradicting $|\hat v|+|\hat p|=1$. This proves (*). $\square$

\begin{proposition}[Explicit local version at the laboratory values (computer-assisted)]\label{prop:uniqUloc}
At $(\beta,y_H,y_L)=(9/10,3/2,1/2)$ put
\[
r_0:=\frac{176337}{34880107}\approx5.056\times10^{-3},\qquad \varsigma_0:=\frac{129140163}{1122005041539280}\approx1.151\times10^{-7}.
\]
Let $|\varepsilon|\le\varsigma_0$ and $0<B^*-B\le\varsigma_0$. Then every equilibrium path whose reduced vector satisfies $\max_{t\le3}|R_t-10/9|\le r_0$ and $a^B_1,a^A_2,a^B_3\le r_0$ has every L cohort at dates $t\ge1$ constrained. Hence all such paths coincide, and they coincide with $p_B(\varepsilon)$ whenever $p_B(\varepsilon)$ is an equilibrium path.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved; every constant is an exact rational number. The constants are small: the shock and the distance to the knife edge are both restricted to about $1.2\times10^{-7}$ (at $B^*-B=\varsigma_0$ one has $\rho(B)\approx c\varsigma_0\approx1.03\times10^{-6}$), and the statement covers only equilibria within $5.1\times10^{-3}$ of the stationary point in the reduced coordinates. They are far above binary64 resolution, but they do not make $\varepsilon_2$ and $B_0$ of Theorem~\ref{conj:uniqU} explicit: that would also need an explicit a-priori localization of every equilibrium into this neighbourhood (a quantitative form of Step~B of the proof of Theorem~\ref{conj:uniqU}), which is not available. Program: \prog{knife_edge_uniqueness/explicit_local_constants.py}.\par}\smallskip

\paragraph{Proof of Proposition~\ref{prop:uniqUloc}.} Adjoin $R_0$ as a seventh unknown with the equation $f(R_0;B)=0$, and write $u=(v,R_0)$, $h:=u-u^*$ with $u^*=(v^*,10/9)$, $q:=(\varepsilon,B-B^*)$. Every function $E_k$, $M_i$, $f$ is a polynomial in $(h,q)$ of degree at most three that vanishes at $(0,0)$. Write $m:=\max(|h|_\infty,|q|_\infty)$. Suppose an equilibrium path as in the statement has $a^A_2>0$ or $a^B_3>0$, and let $S:=\{i:w_i>0\}$, so $S\cap\{1,2\}\ne\emptyset$.

(a) \emph{The pattern system.} Since $f(10/9;B)=2(1+\beta)(B^*-B)/\beta>0$, $f$ is linear in $B$, and $f(10/9-r_0;B)<0<f_R$ on $[10/9-r_0,10/9]$ at $B=B^*-\varsigma_0$ and $B=B^*$ (exact checks), the root $\Rss(B)$ lies in $(10/9-r_0,10/9)$, so $|h|_\infty\le r_0$. The H savings satisfy $a^A_1\ge2(B^*-2\varsigma_0)-r_0>0$ and $a^B_2,a^A_3\ge2(B^*-\varsigma_0)-r_0>0$, so $E_0=E_1=E_2=0$. By complementarity, $M_i=0$ for $i\in S$ and $w_i=0$ for $i\notin S$. With $f=0$ this is a system $F_S(h,q)=A_Sh+P_Sq+N_S(h,q)=0$ of seven equations, where $N_S$ collects the monomials of degree $\ge2$; for $m\le1$, $|N_S|_\infty\le C_Sm^2$ with $C_S$ the largest row sum of absolute coefficients of $N_S$.

(b) \emph{Bootstrap.} With $a_S:=\|A_S^{-1}\|_\infty$, $L_S:=\|A_S^{-1}P_S\|_\infty$ and $\hat h:=-A_S^{-1}P_Sq$, we have $h-\hat h=-A_S^{-1}N_S$. Since $a_SC_Sr_0\le\tfrac12$ and $\varsigma_0\le r_0$, this gives $|h|_\infty\le K_S|q|_\infty$ with $K_S:=\max(1,2L_S)$, and then $|h-\hat h|_\infty\le a_SC_SK_S^2|q|_\infty^2$.

(c) \emph{Sign conditions.} Each sign condition ($w_i\ge0$ for $i\in S$, $M_i\ge0$ for $i\notin S$) has the form $\ell_k(q)+e_k\ge0$, where $\ell_k$ is its value at $(\hat h,q)$, linear in $q$, and $|e_k|\le\mathrm{err}_S|q|_\infty^2$ with $\mathrm{err}_S$ obtained from (b) and the coefficient sums of the $M_i$. Condition (Lin) in quantitative form is $\max_k(-\ell_k(q))\ge\gamma_S|q|_\infty$ for all $q$ with $q_2\le0$. The left side is convex and piecewise linear, so $\gamma_S$ is computed exactly by minimizing it over the vertices and pairwise crossing points on the boundary of $\{|q|_\infty=1,\ q_2\le0\}$. Hence some sign condition is violated as soon as $0<|q|_\infty<\gamma_S/\mathrm{err}_S$.

The exact constants are:
\begin{center}\small
\begin{tabular}{lccccc}
\toprule
$S$ & $a_S$ & $C_S$ & $L_S$ & $\gamma_S$ & $\gamma_S/\mathrm{err}_S$\\
\midrule
$\{1\}$ & $1117010/176337$ & $5933/380$ & $2456920/226719$ & $814/4397$ & $8.48\times10^{-7}$\\
$\{2\}$ & $189620/25191$ & $4071/380$ & $83030/5103$ & $475/2177$ & $4.41\times10^{-7}$\\
$\{0,1\}$ & $40660/7317$ & $5933/380$ & $7220/729$ & $5/271$ & $1.15\times10^{-7}$\\
$\{0,2\}$ & $36290/8397$ & $4071/380$ & $7220/729$ & $710/2799$ & $2.35\times10^{-6}$\\
$\{1,2\}$ & $601730/125523$ & $5933/380$ & $36634960/3389121$ & $120102/120943$ & $6.20\times10^{-6}$\\
$\{0,1,2\}$ & $190/81$ & $5933/380$ & $7220/729$ & $12600/65341$ & $1.34\times10^{-5}$\\
\bottomrule
\end{tabular}
\end{center}
{\sloppy (The last column is rounded down; the exact rationals are in the saved output of \prog{knife_edge_uniqueness/explicit_local_constants.py}.) Here $r_0=\min_S1/(2a_SC_S)$ and $\varsigma_0=\min_S\gamma_S/\mathrm{err}_S$, attained at $S=\{0,1\}$. Since $0<|q|_\infty\le\varsigma_0$, the assumed pattern is impossible. So $a^A_2=a^B_3=0$, and Steps~4--5 of the proof of Proposition~\ref{conj:uniq} determine the path uniquely. $\square$\par}

\begin{conjecture}[The linearized condition in general]\label{conj:uniqUgen}
Condition (Lin) holds for every $(\beta,y_H,y_L)$ satisfying (W0$^*$) and (D). By Theorem~\ref{conj:uniqU} this would give uniform uniqueness near the knife edge under the hypotheses of Theorem~\ref{thm:Hlab}.
\end{conjecture}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Numerical evidence only: the exact check of (Lin) passes at the laboratory values and at each of 40 further parameter points with rational $(\beta,y_H,y_L)$ drawn at random subject to (W0$^*$) and (D) (\prog{knife_edge_uniqueness/linearized_condition_check.py} with argument 40). No general proof is claimed. Explicit values of $\varepsilon_2$ and $B_0$, even at the laboratory values, are also open; Proposition~\ref{prop:uniqUloc} gives only a local version.\par}\smallskip

\begin{remark}[Local results at the knife edge]\label{rem:knife}
At $B=B^*$ ($\beta R=1$, (N) fails) the following are stated without proof and are not used elsewhere in this paper: for $q\in\ell^\infty$ with $q^-\in\ell^2$ the linearized infinite-horizon complementarity problem appears to have exactly one $\ell^\infty$ solution; a local uniqueness bound (at most one equilibrium path with $\sup_tx_t\le10^{-4}$ for shocks $|\varepsilon z_t|\le\hat\varepsilon\,0.7^t$, $\hat\varepsilon\le5.37\times10^{-7}$; the arithmetic of that (unwritten) argument is redone in ball arithmetic by \prog{knife_edge_uniqueness/local_radius_arb.py}, which gives $5.3739\times10^{-7}$ as a lower bound for the combined constant from rational inputs that the program takes as given; the lemmas behind the formulas are not proved; existence not claimed); and that the validity radius of the linearization shrinks like $\rho$. For $B>B^*$ there is a continuum of stationary 2-cycles (standard).
\end{remark}
\subsection{Computer-assisted mixing constants}\label{sec:lab}

\paragraph{Model.} $\beta$ real in $[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]=[0.9599999999999999,\,0.9600000000000001]$ (the closed interval between the two binary64 neighbours of $\mathrm{fl}(0.96)$, the IEEE double nearest $0.96$, which differs from $0.96$ by less than $4\times10^{-17}$; the interval contains $0.96=24/25$ and $\mathrm{fl}(0.96)$), $R=0.99/0.96=33/32$, $w=1$, $b=0$, $\gamma=2$ (secondary $\gamma=5$); $a'=Ra+we_j-c\ge0$; income Tauchen(7, $\rho=0.9$, stationary s.d.\ $0.2$, $m=3$), with $E$ the exported IEEE doubles (normalized to mean one in floating point), whose exact real values define the model, and $P$ the exact Tauchen matrix enclosed in ball arithmetic. $z=(0,e_1)$ is the borrowing-limit atom.

\paragraph{Method.} The Coleman operator $K$ on consumption policies is order-preserving and a $\beta R$-contraction in marginal-utility units on a complete class (proved). \emph{Sandwich lemma:} if $c_{\rm hi},c_{\rm lo}$ lie in the class with $Kc_{\rm hi}\le c_{\rm hi}$ and $Kc_{\rm lo}\ge c_{\rm lo}$, then $c_{\rm lo}\le c^*\le c_{\rm hi}$. The super/sub-solution inequalities are verified on every cell (about $9.6\times10^5$ cells per state on $[m_{\rm lo},M_{\rm top}]$) using monotonicity of $Kc$ in $m$, an analytic subsolution $\kappa(m+H)$ for the tails, and outward rounding. The super/sub-solution tests use the lower end of the $\beta$-interval for the supersolution and the upper end for the subsolution and for $\kappa$; since $K_\beta c$ is nonincreasing in $\beta$ (order property (b) in the proof of Lemma~\ref{lem:mono}), the enclosure then holds for every real $\beta$ in the interval. The certified enclosure implies $|g^*-g_{\rm EGM}|\le10^{-3}$ on $[0,150]\times E$ ($\gamma=2$, every $\beta\in[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]$), the kink intervals $a^*(e_1)\in[0.03197,0.03297]$, $a^*(e_2)\in[0.02030,0.02130]$, $a^*(e_3)\in[0.00684,0.00794]$, and the policy tables used by the chain certificates. Chain inequalities are evaluated in 120-bit ball arithmetic. Programs: \prog{mixing_constants/policy_core.py} and \prog{mixing_constants/policy_enclosure.py} (sandwich certificate) and \prog{mixing_constants/policy_tables.py} (kink intervals and policy tables).

\paragraph{Rounding model (IEEE-754), stated as an assumption.} Every floating-point operation in the enclosure code is a single IEEE-754 binary64 operation $(+,-,\times,\div)$ moved one ulp outward. The certificate is relative to platform conformance: binary64, round-to-nearest ties-to-even, correctly rounded multiplication and division, and no flush-to-zero or denormals-are-zero; these properties of the platform are assumed, not checked at run time, and the original runs did not record the platform. The programs set no rounding mode, so they run in the default round-to-nearest mode; every floating-point bound is formed from separate elementwise operations, so a fused multiply-add cannot affect a bound, and the one library product, in the Doeblin bound of Proposition~\ref{prop:Q}, is bounded a priori in a way that holds in any summation order and with fused multiply-add. This is the model of Propositions~\ref{thm:OC}, \ref{num:OCren} and~\ref{prop:Q}. Minimum relative Euler-test margins ($2.15\times10^{-6}$ sub, $3.63\times10^{-6}$ super; computed on the lumped chain at $\gamma=2$, $\beta\in[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]$, $s=10^{-3}$, with exact minima $2.1499\times10^{-6}$ and $3.6295\times10^{-6}$; the row-renormalized chain of Proposition~\ref{num:OCren} gives $2.1503\times10^{-6}$ and $3.6310\times10^{-6}$ at the same point, which agree to three digits) exceed accumulated rounding ($\lesssim10^{-13}$) by about seven orders.

\begin{proposition}[Mixing constants at the standard calibration (computer-assisted, conditional on the rounding model of Section~\ref{sec:lab})]\label{prop:Q}
\emph{(Computer-assisted: binary64 interval arithmetic with outward widening (round to nearest, each result moved one ulp outward), under the rounding model above.)} For the exact Tauchen-7 chain of Proposition~\ref{thm:OC}, $\gamma=2$, every real $\beta\in[\mathrm{fl}(0.96)^-,\mathrm{fl}(0.96)^+]=[0.9599999999999999,\,0.9600000000000001]$ (binary64 endpoints; the interval contains $0.96=24/25$ and $\mathrm{fl}(0.96)$), policy tolerance $\delta=10^{-3}$, on $[0,150]\times E$:
\begin{itemize}
\item return tail $\mu\{\text{time since last visit to }z\ge n\}\le C_T\varrho_T^n$ for all $n\ge0$, with $\varrho_T\le0.9982367471769896$, $C_T\le4.476689088$;
\item $\mu(z)\in[0.007297000110,\,0.007893534672]$ and $\E_z\tau_z\in[126.6859,\,137.0427]$;
\item Doeblin minorization $P^N(x,\{z\})\ge\mu_D$ for all $x\in[0,150]\times E$, with $N=495$, $\mu_D\ge6.707105\times10^{-3}$;
\item TV coupling, $\sup_B|\nu P^n(B)-\nu'P^n(B)|\le M_V\rho_{\rm TV}^n$ for assets $\le150$: $(\rho_{\rm TV},M_V)\le(0.99473177,\,10908.23)$ or $(0.99671924,\,2228.26)$;
\item three-atom set $\{0\}\times\{e_1,e_2,e_3\}$: $N=501$, $\mu_{D3}\ge7.679937\times10^{-2}$.
\end{itemize}
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Programs: the sandwich certificate and policy tables of the Method paragraph, then \prog{mixing_constants/return_tail.py} (return tail, $\mu(z)$ and $\E_z\tau_z$), \prog{mixing_constants/doeblin_minorization.py} (Doeblin minorizations) and \prog{mixing_constants/tv_coupling.py} (TV coupling). All numbers in the statement, including both TV pairs, are proved at $\delta=10^{-3}$, for every $\beta$ in the interval of the statement: \prog{mixing_constants/policy_tables.py} checks the policy tables against a sandwich certificate valid on that interval, and the chain programs use $\beta$ only through these tables. In \prog{mixing_constants/doeblin_minorization.py} every nonzero floating-point product is at least $4\times10^{-103}$ (the smallest Tauchen entry, $4.1\times10^{-33}$, times the smallest positive iterate over the $550$ steps, $9.9\times10^{-71}$; \prog{mixing_constants/doeblin_underflow_check.py}), far above the smallest normal binary64 number $2^{-1022}\approx2.2\times10^{-308}$, so no underflow occurs and each rounding has relative error at most $2^{-53}$, as its factor $1-8n\,2^{-53}$ requires. The following were not recomputed on an interval of discount factors, are stated for $\beta=\mathrm{fl}(0.96)$ (the $\beta$-interval numbers for $[\mathrm{fl}(0.9599),\mathrm{fl}(0.9601)]$), and are \emph{conditional on (H-pol)} (the hypothesis that the true policy satisfies the tabulated one-sided inequalities at tolerance $\delta$) and are numerical results, not part of the proposition: the $\delta=10^{-4}$ column (e.g.\ $\varrho_T\le0.99820394819166$, $C_T\le4.320335946$, $N=493$, $\mu_D\ge6.823128\times10^{-3}$); the $\gamma=5$ chain and TV numbers ($\varrho_T\le0.99982745$, $C_T\le6.3811$); and the $\beta$-interval $[0.9599,0.9601]$ chain numbers. \emph{What these numbers are not:} $\varrho_T$ is a regeneration-tail rate, not the mixing rate (a floating-point spectral computation, which is not among the saved outputs, is numerical only); $\rho_{\rm TV}$ is a coalescence rate of a monotone coupling. \emph{Which chain:} every number in Proposition~\ref{prop:Q} and in this paragraph (including the kink intervals of the Method paragraph) is for the lumped chain of Proposition~\ref{thm:OC}; none was recomputed for the row-renormalized chain of Proposition~\ref{num:OCren}, and none is claimed for it.\par}\smallskip

\subsection{A-priori constants}
\begin{remark}[Size of the a-priori constants]\label{rem:V}
In a test design (\prog{rate_constants/doeblin_checks.py}, floating point), a sharper variant of the minorization of Lemma~\ref{lem:Hmu} ($p_{\min}^{|E|-1}P(e_1,e_1)^N$, with a cruder bound for the top of the support than $\bar a$) gives $\eta\approx10^{-1398}$ and $N'/\eta\approx10^{1401}$ (without the factor $12/\kappa_I$ of Proposition~\ref{thm:Rtheta}(b)); with the formulas of Lemma~\ref{lem:Hmu} as stated the numbers are more extreme still. They are qualitative only. The validity radius implied by the constants of Proposition~\ref{thm:Rtheta} is also far below any shock of economic size: a floating-point evaluation (\prog{rate_constants/validity_radius.py}, numerical) places a 25\,bp shock about $10.7$ orders of magnitude above it at $\gamma=2$ and about $16.5$ at $\gamma=5$, but that program evaluates $c_*$ with $\kappa_u=\gamma c_{\rm hi}^{-\gamma-1}$ in place of the larger $\kappa_\Theta$ of Lemma~\ref{lem:Hbox}, which overstates $c_*$; with the constants of Lemma~\ref{lem:Hbox} the separation is smaller, and we do not evaluate it. A Newton--Kantorovich certification attempt is a no-go with current tools (the kink-crossing jump is not $O(1)$). By contrast, Proposition~\ref{prop:Q} gives quantitatively meaningful mixing constants. The continuous-income constants of Theorem~\ref{thm:AR} are similarly vacuous in size (the radius $\delta_0$ of Theorem~\ref{thm:AR} satisfies $\delta_0\le r_\theta\approx1.4\times10^{-17}$ at $\rho=0.9$, scope note of that theorem); we use explicit constants as structural information only. For the fixed-cash-grid economy, the strict-differentiability modulus of Proposition~\ref{prop:HK} is $\eta_K(\delta)\le1.97\times10^{13}\,\delta$, so the validity radius that Theorem~\ref{thm:IFT} certifies with it, using $\|DF^{-1}\|_\infty\le0.7357$, is at most about $3.5\times10^{-14}$ in the return path; this too is vacuous in size, and the result is qualitative.
\end{remark}

\section{General equilibrium}\label{sec:GE}

The headline convention is the Aiyagari closure at \textbf{P0}: the wage is held fixed, there is no government, the household block is paired $K_{t+1}\leftrightarrow R_{t+1}$ with date-0 clearing and $R_0$ predetermined, and firm capital demand enters through the slope $m=K/((1-\alpha)(r+\delta))$, so that $DF_{t,u}=J_{t,u+1}+m\,\delta_{tu}$. The P0 closure holds the wage fixed while firm capital demand comes from the Cobb--Douglas first-order condition, so it is not a full Aiyagari equilibrium. The results are a standard quantitative implicit-function theorem once $DF$ is invertible; (H-DF) is an explicit hypothesis.

\begin{theorem}[Quantitative IFT (conditional on (H-DF))]\label{thm:IFT}
Let $\cK$ be a household block defined on $B(\pss,\delta_1)\subset\ell^\infty$ with a modulus $\eta_K$ ($\|\cK(p')-\cK(p)-J(p'-p)\|\le\eta_K(\delta)\|p'-p\|$ for $p,p'$ in the closed ball $\overline B(\pss,\delta)$, $\delta<\delta_1$); for the continuum model this holds under (A1)--(A4), (A5$^-$) and (N) by Theorem~\ref{thm:base}(a) (with $\eta_K(\delta)$ replaced by $\lim_{\delta'\downarrow\delta}\eta_K(\delta')$ if necessary), and for the grid economy by Proposition~\ref{prop:HK}. Let $F(p):=G(\cK(p),p)$ with $G$ Fr\'echet $C^1$ near $(K_{\rm ss},\pss)$, $L_G$-Lipschitz derivative, $F(\pss)=0$ (at P0: the Aiyagari closure above). \textbf{Assume (H-DF):} $DF=G_KJ+G_p$ is invertible on $\ell^\infty$, $\Gamma:=\|DF^{-1}\|$. Let $\eta_F(\delta):=L_G(\|J\|+\eta_K(\delta)+1)^2\delta+\|G_K\|\eta_K(\delta)$ and choose $\delta_2<\delta_1$ with $\Gamma\eta_F(\delta_2)\le1/2$. Then for every $z\in\ell^\infty$ and $|\varepsilon|\|z\|\le\delta_2/(2\Gamma)$ there is exactly one $p(\varepsilon)\in\overline B(\pss,\delta_2)$ with $F(p(\varepsilon))=\varepsilon z$; $\|p(\varepsilon)-\pss\|\le2\Gamma|\varepsilon|\|z\|$; and
\[
\|p(\varepsilon)-\pss-\varepsilon DF^{-1}z\|\le2\Gamma^2|\varepsilon|\|z\|\cdot\eta_F(2\Gamma|\varepsilon|\|z\|).
\]
For the continuum model the last bound is $o(|\varepsilon|)$ under (N) and $O(\varepsilon^2)$ under (M$_1$). At a.e.\ $\beta$ it is $O(\varepsilon^2)$ with the caveats of Proposition~\ref{thm:Rtheta}: the constant $C(\beta)$ depends on the calibration and is not locally bounded on open sets where the bad set is dense; the constants of the main bound degrade at most polynomially as $\beta R\to1$ (with the distance of the virtual kinks from $b$ held fixed); persistence radius $\gtrsim(1-\beta R)^2\times$margin with the other constants fixed; stationary average only.
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} The theorem is conditional on (H-DF), which is not proved from primitives. The fixed-point step is standard (Banach fixed point for $T(p)=p-DF^{-1}(F(p)-\varepsilon z)$; Appendix~\ref{app:IFT}). For the fixed-cash-grid economy of Section~\ref{sec:W1}, (H-DF) is Corollary~\ref{conj:W1} (computer-assisted, conditional on the rounding model of Appendix~\ref{app:W1}).\par}\smallskip

\subsection{The Aiyagari grid economy at P0: a computer-assisted proof of (H-DF)}\label{sec:W1}

\paragraph{The certified economy.} Everything in this subsection concerns one finite economy, the \emph{fixed-cash-grid} Aiyagari economy at the closure P0: wage $w=1$ held fixed, no government, $R=0.99/0.96=33/32$, $\beta=24/25$, $\gamma=2$, capital share $\alpha=0.36$, depreciation $0.08$. Income is the exact standard (lumped) Tauchen$(7,\rho=0.9,\text{stationary s.d.\ }0.2,m=3)$ chain, with $P$ enclosed in 120-bit ball arithmetic (all entries positive) and income levels $e_1<\dots<e_7$ given by IEEE doubles normalized to mean one in floating point; their exact mean under the exact stationary law differs from one by $9.9\times10^{-14}$, which does not enter the firm slope $m$ below once $K_{\rm ss}$ is fixed. The household problem is discretized on the fixed cash grid $X_k=e_1+300\,(k/3000)^{2.5}$, $k=0,\dots,3000$. The cash nodes $X_k$, the asset nodes $a_k$ below and the income levels $e_j$ are the binary64 numbers stored in the file \prog{data/grid_invertibility/w1j_policy_P0.npz} (arrays \texttt{X}, \texttt{Ag}, \texttt{E}; computed from the displayed formulas in binary64; a recomputation with a different mathematical library can differ in the last bit and then defines a different finite economy). Total factor productivity is set so that firm capital demand equals $K_{\rm ss}$ at $\Rss$, so $F(\pss)=0$. The unknowns are the node values $v_i(X_k)$ of marginal utility $u'(c)$, $7\times3001$ of them; $Iv_j$ is the piecewise-linear interpolant of $(X,v_j)$, constant beyond $X_{3000}$. With $G_i(c;v):=\beta R\sum_jP_{ij}\,Iv_j(R(x-c)+we_j)$ at cash $x$, the time-iteration (Coleman) operator is $(Kv)(X_k,i):=u'(c^*)$, where $c^*=X_k$ if $u'(X_k)\ge G_i(X_k;v)$ (constrained) and otherwise $c^*$ is the unique root of $u'(c)=G_i(c;v)$ in $(0,X_k)$. The policy at any cash $x$ is $c(x,i)$ from the fixed point $v^*$, and $g(a,i):=x-c(x,i)$ with $x=Ra+we_i$. The distribution moves by a Young lottery on the asset nodes $a_k=120\,(k/1200)^2$, $k=0,\dots,1200$: $8{,}407$ states $(a_k,e_i)$, of which $7{,}154$ are reachable from $(0,e_1)$. The firm slope is $m=K_{\rm ss}/((1-\alpha)(r+0.08))$, $r=R-1$, and $DF_{t,u}=J_{t,u+1}+m\,\delta_{tu}$, where $J$ is the sequence-space Jacobian of aggregate assets with respect to $R$. This is \emph{not} the endogenous-grid (EGM) discretization of the same model, whose cash nodes move with the solution; the two are different finite economies with different steady states. The continuum economy is not covered.

\paragraph{Grid hypotheses.} (G1) every one of the $8{,}407$ states and every cash node is strictly constrained or strictly unconstrained, and no next-period cash point $R(x-c)+we_j$ of an unconstrained state or node lies on a cash node or at or beyond $X_{3000}$, with these cell assignments constant on the enclosure of $v^*$; (G2) at every unconstrained state, $g(x)$ lies strictly inside one cell of the asset grid, at distance at least $\delta_{\rm node}>0$ from every node. Under (G1) the root map is $C^1$ near the steady state (implicit-function theorem on one affine piece of $Iv$), so the policy derivatives $\psi_s:=\partial g/\partial R_s$ exist, and $\psi_s=0$ on constrained states. Write $D$ for the stationary distribution, $\Delta^{(t)}(x):=[\bar f^{(t)}_j(a_{k+1})-\bar f^{(t)}_j(a_k)]/(a_{k+1}-a_k)$ for $x=(a,e_j)$ with $g(x)\in(a_k,a_{k+1})$, where $\bar f^{(t)}$ is the $P$-average of the expectation vector $\mathcal E_t$ ($\mathcal E_0:=g$, $\mathcal E_{t+1}(x):=I\bar f^{(t)}_j(g(x))$), and
\[
\ell_t:=\max_{j,k}\frac{|\bar f^{(t)}_j(a_{k+1})-\bar f^{(t)}_j(a_k)|}{a_{k+1}-a_k},\quad p_s:=\sum_xD(x)|\psi_s(x)|,\quad \lambda_g:=\max_{j,k}\frac{|g(a_{k+1},j)-g(a_k,j)|}{a_{k+1}-a_k}.
\]
$F_{t,s}$ denotes the fake-news matrix of Auclert, Bard\'oczy, Rognlie and Straub (2021), defined precisely before Lemma~\ref{lem:FN}: $F_{0,s}=\langle D,\psi_s\rangle$, and for $t\ge1$ the date-1 distribution response to $R_s$ paired with the expectation vector $\mathcal E_{t-1}$. The recursion $J_{t,s}=J_{t-1,s-1}+F_{t,s}$ of that paper is proved for this economy in Lemma~\ref{lem:FN}, from the definitions of the grid block.

\begin{lemma}[Contraction, policy enclosure and stationary distribution]\label{lem:W10}
(a) On $\mathcal V:=\{v:\ v_i(X_k)\text{ nonincreasing in }k,\ 0\le v\le B\}$ with $B\ge u'(X_0)$, $K$ maps $\mathcal V$ into $\mathcal V\cap\{v>0\}$ and is a $\beta R$-contraction in the sup norm, so it has a unique fixed point $v^*$, $v^*>0$, and $\|v^*-\hat v\|_\infty\le\|K\hat v-\hat v\|_\infty/(1-\beta R)$ for every $\hat v\in\mathcal V$. (b) If $\hat v\in\mathcal V$ and, on a box $\mathcal B=[\hat v-\varepsilon,\hat v+\varepsilon]$ containing $v^*$, all constraint statuses and cash cells are constant and $0\le DK(\xi)\le\bar M$ entrywise for $\xi$ on the segment $[\hat v,v^*]$, then $|v^*-\hat v|\le u_k$ componentwise for every $k$, where $u_0=\varepsilon$ and $u_{k+1}=|K\hat v-\hat v|+\bar Mu_k$. (c) Let $Q$ be the transition matrix killed at the regeneration state $z=(0,e_1)$ and $u_n$ the killed iterates started at $z$. If $h>0$ on the reachable set minus $z$ and $Qh\le\varrho h$ with $\varrho<1$, then $\sum_{n\ge N}\|u_n\|_1\le\langle u_N,h\rangle/(h_{\min}(1-\varrho))$, and $D=\sum_nu_n/\sum_n\|u_n\|_1$.
\end{lemma}

\paragraph{The fake-news recursion.} We prove the recursion $J_{t,s}=J_{t-1,s-1}+F_{t,s}$ for the grid block of Section~\ref{sec:HK} (backward time iteration for the node values along a return path, the state policies $g_t(a,i)=\Pi_{(a,i)}(v_{t+1},R_t,R_{t+1})$, and the Young lottery $D_{t+1}=D_t\Lambda(g_t)$ forward from $D_0=D$, with output $\cK_t(p)=\langle D_t,g_t\rangle$). Distributions are row vectors, functions of the state are column vectors, and $\langle\mu,f\rangle:=\sum_x\mu(x)f(x)$. $\Lambda(g)$ is the Young-lottery matrix of a policy $g$ with values in $[a_0,a_{1200}]$: from $x=(a,e_i)$ with $g(x)\in[a_k,a_{k+1}]$ it puts mass $P_{ij}\omega_x$ on $(a_k,e_j)$ and $P_{ij}(1-\omega_x)$ on $(a_{k+1},e_j)$, $\omega_x=(a_{k+1}-g(x))/(a_{k+1}-a_k)$; so $(\Lambda(g)f)(x)=(I\bar f_i)(g(x))$ with $\bar f_i(a_k):=\sum_jP_{ij}f(a_k,e_j)$ and $I$ the piecewise-linear interpolant on the asset nodes. For a path $p=(R_t)_{t\ge0}$ with $0<\inf_tR_t\le\sup_t\beta R_t<1$ the backward block is the unique bounded solution of $v_t=K(v_{t+1};R_{t+1})$ with values in the set $\mathcal V$ of Lemma~\ref{lem:HK1} (nonnegative node values, nonincreasing in cash; the set of Lemma~\ref{lem:W10} is a subset of it) (Lemma~\ref{lem:HK1}(b)). Write $n_v:=7\times3001$, $e_s$ for the $s$-th unit sequence, and $p^{s,h}:=\pss+h\,e_s$ for $s\ge0$ (only $R_s$ is moved, by $h$), with the convention $p^{-1,h}:=\pss$.

\textbf{Hypotheses (FN).}
\begin{itemize}\setlength\itemsep{0pt}
\item[(FN0)] \emph{Stationarity.} $v^*\in\mathcal V$, $K(v^*;\Rss)=v^*$; $g^*:=\Pi(v^*,\Rss,\Rss)$ takes values in $[a_0,a_{1200}]$; $D$ is a probability vector with $D\Lambda(g^*)=D$.
\item[(FN1)] \emph{Differentiability at the steady state, relative to $\mathcal V$.} There are an open neighbourhood $\mathcal N$ of $(v^*,\Rss,\Rss)$ in $\R^{n_v}\times\R\times\R$ and maps $\tilde K$ (on the $(v,R)$-projection of $\mathcal N$) and $\tilde\Pi_x$ (on $\mathcal N$), differentiable at $(v^*,\Rss)$ and at $(v^*,\Rss,\Rss)$ respectively, such that $\tilde K(v;R)=K(v;R)$ and $\tilde\Pi_x(v,R_c,R_n)=\Pi_x(v,R_c,R_n)$ whenever $v\in\mathcal V$ and the point lies in $\mathcal N$.
\item[(FN2)] \emph{Lottery cells.} For every state $x$, either $\Pi_x=0$ at every point of $\mathcal N$ with $v\in\mathcal V$ (\emph{constrained}), or $g^*(x)$ lies in an open asset cell $(a_{k(x)},a_{k(x)+1})$, $k(x)\le1199$ (\emph{unconstrained}).
\end{itemize}
Define $\Phi_k(h)$ for $k\in\mathbb Z$ by $\Phi_k:=v^*$ for $k\le0$, $\Phi_1(h):=K(v^*;\Rss+h)$, $\Phi_{k+1}(h):=K(\Phi_k(h);\Rss)$ for $k\ge1$, and
\begin{gather*}
\gamma_k:=g^*\ (k<0),\qquad \gamma_0(h):=\Pi(v^*,\Rss+h,\Rss),\qquad \gamma_1(h):=\Pi(v^*,\Rss,\Rss+h),\\
\gamma_k(h):=\Pi(\Phi_{k-1}(h),\Rss,\Rss)\quad(k\ge2),
\end{gather*}
all for $|h|<1/96=1/\beta-\Rss$.
Let $\psi_k:=\gamma_k'(0)$ (the date-0 policy response to $R_k$), $\mathcal E_t:=\Lambda(g^*)^tg^*$ (the expectation vectors: $\mathcal E_0=g^*$, $\mathcal E_{t+1}(x)=(I\bar f^{(t)}_i)(g^*(x))$ with $\bar f^{(t)}$ the $P$-average of $\mathcal E_t$), $\mathcal D_{1,s}:=\frac{d}{dh}\big[D\Lambda(\gamma_s(h))\big]_{h=0}$ (the date-1 distribution response to $R_s$), and
\[
F_{0,s}:=\langle D,\psi_s\rangle,\qquad F_{t,s}:=\langle\mathcal D_{1,s},\mathcal E_{t-1}\rangle\quad(t\ge1),\qquad J_{t,s}:=\frac{d}{dh}\cK_t(p^{s,h})\Big|_{h=0}.
\]

\begin{lemma}[The fake-news recursion for the grid block]\label{lem:FN}
Assume (FN0)--(FN2) and let $s\ge0$.
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item \emph{(Exact time invariance.)} For $|h|<1/96$, along $p^{s,h}$ the backward block is $v_u=\Phi_{s-u}(h)$, $u\ge0$, and the policies are $g_t(p^{s,h})=\gamma_{s-t}(h)$, $t\ge0$. Thus the date-$t$ policy under a date-$s$ shock depends on $(s,t)$ only through $s-t$, and equals $g^*$ if $s<t$. Each $\gamma_k$ is differentiable at $0$, $\psi_k=0$ on constrained states, and
\[
\psi_0=\partial_{R_c}\Pi,\qquad\psi_1=\partial_{R_n}\Pi,\qquad\psi_k=D_v\Pi\,(D_vK)^{k-2}\,\partial_RK\quad(k\ge2),
\]
all derivatives of $\tilde\Pi,\tilde K$ taken at the steady state.
\item \emph{(Exact nonlinear identity.)} For each $t\ge1$ there is $\bar h_{t,s}>0$ such that for $|h|<\bar h_{t,s}$ all policies below take values in $[a_0,a_{1200}]$ and
\[
\cK_t(p^{s,h})-\cK_{t-1}(p^{s-1,h})=\big(D\Lambda(\gamma_s(h))-D\big)\,\Lambda(\gamma_{s-1}(h))\cdots\Lambda(\gamma_{s-t+1}(h))\,\gamma_{s-t}(h),
\]
the product of $\Lambda$'s being empty if $t=1$.
\item \emph{(Recursion.)} All $J_{t,s}$ and $\mathcal D_{1,s}$ exist, and for all $t,s\ge0$
\[
J_{t,s}=J_{t-1,s-1}+F_{t,s},\qquad J_{-1,s}=J_{t,-1}:=0,\qquad\text{equivalently}\qquad J_{t,s}=\sum_{i=0}^{\min(t,s)}F_{t-i,s-i}.
\]
\item \emph{(Lottery form.)} For every $f$, $\langle\mathcal D_{1,s},f\rangle=\sum_xD(x)\psi_s(x)\sigma_x(f)$, where $\sigma_x(f):=[\bar f_i(a_{k(x)+1})-\bar f_i(a_{k(x)})]/(a_{k(x)+1}-a_{k(x)})$ on unconstrained $x=(a,e_i)$ and $\sigma_x:=0$ on constrained $x$. Hence $F_{t,s}=\sum_xD(x)\psi_s(x)\Delta^{(t-1)}(x)$ for $t\ge1$.
\item \emph{(Horizon truncation.)} Fix $T\ge0$ and let $\cK^T$ be the block computed with the terminal condition $v_{T+1}=v^*$ and $R_u=\Rss$ for $u>T$, outputs at any dates. Then, for $s\le T$, every $t$ and $|h|$ small, $\cK^T_t(p^{s,h})=\cK_t(p^{s,h})$, so $J^T_{t,s}=J_{t,s}$; on $[0,T]^2$ the recursion of (c) holds with no boundary correction, the boundary being exactly the row $t=0$ and the column $s=0$, where $J_{0,s}=F_{0,s}$ and $J_{t,0}=F_{t,0}$; and $J_{t,s}$ involves only $F_{p,q}$ with $p\le t$, $q\le s$.
\item \emph{(Consistency.)} If $\cK$ is Fr\'echet differentiable into $\ell^\infty$ at $\pss$, as in Proposition~\ref{prop:HK}(d), then $J_{t,s}=(D\cK(\pss)e_s)_t$ for every $t$.
\end{enumerate}
\end{lemma}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Exact; no computation enters. The hypothesis that the effect of a date-$s$ shock at date $t$ depends only on $t-s$ is not assumed: it is (a), and holds for the policies only. The distribution is not time-invariant, because it starts from $D_0=D$ at date $0$; (b) shows that the whole defect is the date-$1$ distribution response, and stationarity $D\Lambda(g^*)=D$ in (FN0) is what makes the bracket in (b) vanish at $h=0$. Linearity is used only through the product rule; differentiability is needed only at the steady state, in the sense (FN1). For the certified economy, (FN0) is Lemma~\ref{lem:W10} with the stationary distribution $D$ of Lemma~\ref{lem:W10}(c) and the top-node margin of Proposition~\ref{num:W1}(i), and (FN1)--(FN2) follow from (G1)--(G2) of Proposition~\ref{num:W1}(i) (see the proof), or alternatively from (K0)--(K3) of Proposition~\ref{prop:HK}(a) by Lemma~\ref{lem:HK2}. The terminal condition in (e) matters: a truncation that imposes a terminal value other than $v^*$, or starts the distribution from a law other than $D$, changes the policies or the distribution path and (a)--(b) need not hold.\par}\smallskip

\begin{lemma}[Lottery identity and product bound]\label{lem:W11}
Under (G1)--(G2), for $t\ge1$ and $s\ge0$: $F_{t,s}=\sum_xD(x)\psi_s(x)\Delta^{(t-1)}(x)$ and $F_{0,s}=\langle D,\psi_s\rangle$. Consequently $|F_{t,s}|\le\ell_{t-1}p_s$ for $t\ge1$, $|F_{0,s}|\le p_s$, and $\ell_{t+1}\le\lambda_g\ell_t$ for all $t\ge0$.
\end{lemma}

\begin{lemma}[The derivative recursion past the horizon]\label{lem:W12}
Under (G1)--(G2), for $s\ge2$ let $y_s$ be the response of the date-1 node values of $v$ to $R_s$. Then $y_{s+1}=M_3y_s$, where $M_3\ge0$ is zero on constrained node rows and, on an unconstrained node $(i,k)$ whose cash points $R(X_k-c)+we_j$ fall in cells $l_j$ with weights $\omega_j,1-\omega_j$, has entries $\mathrm{fac}_{ik}\beta RP_{ij}\omega_j$ and $\mathrm{fac}_{ik}\beta RP_{ij}(1-\omega_j)$ at $(j,l_j)$ and $(j,l_j+1)$, with $\mathrm{fac}=|u''(c)|/(|u''(c)|+G_c)$. Hence $\|M_3\|_\infty=\beta R\max\mathrm{fac}$, and for any entrywise bound $\bar M_3\ge M_3$, $\bar\theta:=\max(\bar M_3\mathbf 1)$ gives $Y_{s+m}\le\bar\theta^mY_s$, $Y_s:=\|y_s\|_\infty$. Moreover $p_s\le W_3Y_s$ with $W_3:=\sum_xD(x)\beta R\sum_jP_{ij}/(|u''(c_x)|+G_c(x))$ over unconstrained states.
\end{lemma}

Let $f_0:=1$, $f_p:=\bar\ell_{p-1}$ ($p\ge1$) and $g_q:=\bar p_q$ be majorants with $\bar\ell_t\ge\ell_t$, $\bar p_q\ge p_q$, extended beyond a horizon $T_c$ by $\bar\ell_{T_c+m}:=\bar\ell_{T_c}\bar\lambda_g^m$ and $\bar p_{T_c+m}:=\bar W_3\bar Y_{T_c}\bar\theta^m$ (Lemmas~\ref{lem:W11}--\ref{lem:W12}). Write $F_{\ge n}:=\sum_{p\ge n}f_p$, $G_{\ge n}:=\sum_{q\ge n}g_q$, $\Lambda_f:=F_{\ge1}$, $F^0:=F_{\ge0}$. Let $a_k:=j(k-1)+m\delta_{k0}$ with $j(n):=\sum_{i\ge0}F_{n^++i,\,n^-+i}$, $T(a)_{tu}:=a_{t-u}$, $K:=DF-T(a)$, and $P_N$ the projection on the first $N$ coordinates.

\begin{lemma}[Window lemma: the bound on $\rho_N$]\label{lem:window}
Assume $|F_{p,q}|\le f_pg_q$ for all $p,q\ge0$, with $\Lambda_f,G_{\ge0}<\infty$. Fix $T_c\ge N$. For $t\le T_c$, $1\le s\le T_c$ ($s=u+1$), let $K^J_{t,u}:=J_{t,s}-J_{t+M',s+M'}$ with $M':=T_c-\max(t,s)$, and let $|K^J|^{\rm up}$ be upper ends of certified enclosures of $|K^J_{t,u}|$. Put $\tau:=\Lambda_fG_{\ge T_c+1}+G_{\ge2}F_{\ge T_c+1}$. Then
\[
\rho_N:=\|K-P_NKP_N\|_\infty\le\bigl\|\mathbf 1_{\rm out(N)}\circ|K^J|^{\rm up}\bigr\|_\infty+\tau,
\]
where $\mathbf 1_{\rm out(N)}$ keeps the entries with $t\ge N$ or $u\ge N$ inside $[0,T_c]\times[0,T_c-1]$. The same holds for $\|\cdot\|_1$.
\end{lemma}

\begin{lemma}[Tail lemma: the bound on $\varepsilon_a$ and the band tails]\label{lem:tail}
Under the majorant hypothesis of Lemma~\ref{lem:window}, let $M:=T_c-1$ and let the computed band be $a^{\rm fin}_k:=J_{T_c,T_c-n}$ for $n=k-1\ge0$ and $J_{T_c+n,T_c}$ for $n<0$, plus $m\delta_{k0}$, for $|k|\le M$. Then (a) $a_k=a^{\rm fin}_k+t_k$ with $\sum_{|k|\le M}|t_k|\le\tau_{\rm band}:=G_{\ge0}F_{\ge T_c+1}+F^0G_{\ge T_c+1}$; (b) the out-of-band tail, which includes $a_{\pm T_c}$, satisfies
\[
\varepsilon_a:=\sum_{|k|\ge T_c}|a_k|\le G_{\ge0}F_{\ge M}+F^0G_{\ge M+2},
\]
with $F_{\ge M}\le\bar\ell_{T_c-2}+\bar\ell_{T_c-1}+\bar\ell_{T_c}/(1-\bar\lambda_g)$ and $G_{\ge M+2}\le\bar W_3\bar Y_{T_c}\bar\theta/(1-\bar\theta)$.
\end{lemma}

\begin{proposition}[Per-calibration invertibility certificate on $\ell^\infty$]\label{prop:W}
Let $DF=T(a)+K$ with $\sum_k|a_k|<\infty$ and $K$ of finite row-sum norm. Let $\tilde a$ be a finite band ($\tilde a_k=0$ for $|k|>M$), $\tilde K$ an $N\times N$ matrix, and let $\mathrm{rad}_k\ge|a_k-\tilde a_k|$ ($|k|\le M$), $r_{tu}\ge|K_{tu}-\tilde K_{tu}|$ ($t,u<N$), $\varepsilon_a\ge\sum_{|k|>M}|a_k|$, $\rho_N\ge\|K-P_NKP_N\|_\infty$ and $\eta_N:=\sum_{|k|\le M}\mathrm{rad}_k+\|(r_{tu})_{t,u<N}\|_\infty$. Let $\tilde b_+$ (powers $z^k$, $k\ge0$) and $\tilde b_-$ ($k\le0$) be finite sequences such that $\tilde b_+$ has no zero in $|z|\le1$ and $\tilde b_-$ none in $|z|\ge1$ including $\infty$ (condition (B5-w)), let $\delta\ge\|1-\tilde b_-\tilde a\tilde b_+\|_W$ with $\delta<1$ ($\|\cdot\|_W$ the sum of absolute coefficients), and put $\gamma_T:=\|\tilde b_+\|_W\|\tilde b_-\|_W/(1-\delta)$. Let $\kappa_N\ge\|\tilde K\|_\infty$, suppose $\tilde M_N:=I_N+\tilde K\,P_NT(\tilde a)^{-1}P_N$ is invertible with $\|\tilde M_N^{-1}\|_\infty\le\nu_N$, and put $\beta_N:=\gamma_T(1+\gamma_T\kappa_N\nu_N)$. If $\beta_N(\rho_N+\varepsilon_a+\eta_N)<1$, then $T(\tilde a)$ is invertible with winding number $0$, $DF$ is invertible on $\ell^\infty$ (two-sided, by a matrix of finite row-sum norm), and
\[
\|DF^{-1}\|_\infty\le\frac{\beta_N}{1-\beta_N(\rho_N+\varepsilon_a+\eta_N)}\le2\beta_N\quad\text{if }\beta_N(\rho_N+\varepsilon_a+\eta_N)\le\tfrac12 .
\]
A bound $\nu_N$ may be obtained from $\hat M_N:=I_N+\tilde K\,T_N(\tilde b_+)T_N(\tilde b_-)$: if $\|\hat M_N^{-1}\|_\infty\le\hat\nu$ and $\hat\nu\kappa_N\xi<1$ with $\xi:=\|\tilde b_+\|_W\|\tilde b_-\|_W\delta/(1-\delta)$, then $\nu_N:=\hat\nu/(1-\hat\nu\kappa_N\xi)$ works.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in full in Appendix~\ref{app:W1}; no decay hypothesis is needed for the certificate. The Toeplitz/Wiener--Hopf approach is standard (Section~\ref{sec:intro}); we do not claim it as a contribution of this paper.\par}\smallskip

\begin{proposition}[The invertibility certificate at P0, grid economy (computer-assisted, conditional on the rounding model of Appendix~\ref{app:W1})]\label{num:W1}
\emph{(Computer-assisted: outward-rounded floating-point interval arithmetic (binary64 round-to-nearest, each elementwise result widened by one ulp, a-priori bounds for every library sum and product) and Arb ball arithmetic, under the rounding model stated in Appendix~\ref{app:W1}.)} For the certified economy above, with horizon $T_c=1000$, band edge $M=T_c-1=999$ and window $N=300$, the following hold, with all quantities enclosed by outward rounding (derivatives in exact forward mode, no finite differences):
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item (Steady state.) $\sup|v^*-\hat v|\le4.3\times10^{-14}$; (G1) with $46$ strictly constrained and $8{,}361$ strictly unconstrained states, constraint margin $\ge4.22\times10^{-5}$ and cash-node gap $\ge1.24\times10^{-7}$; (G2) with $\delta_{\rm node}\ge5.53\times10^{-8}$ against a policy radius $\le1.34\times10^{-12}$, and top-node margin $\ge0.168$; $\|\mathrm{rad}\,D\|_1\le5.5\times10^{-9}$; $m\in[27.0810544,27.0810548]$ before the normalization margin.
\item (Majorants.) $\bar\lambda_g\le0.9949414$, $\bar\theta\le0.9552108$, $\bar W_3\le0.59659$, $\bar Y_{T_c}\le7.8\times10^{-26}$.
\item (Tails and radii.) $\varepsilon_a\le4.26\times10^{-6}$; $\tau\le2.83\times10^{-6}$; $\rho_N\le0.015426$; $\eta_N\le5.01\times10^{-6}$.
\item (Symbol and finite section.) $\mathrm{Re}\,a\ge25.87$ on the unit circle (so the winding number is $0$); (B5-w) holds with $\gamma_T\le0.09059$; $\kappa_N\le47.10$, $\nu_N\le1.648$, $\beta_N\le0.72737$.
\item (Closing.) $\beta_N(\rho_N+\varepsilon_a+\eta_N)\le0.011227\le\tfrac12$.
\end{enumerate}
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} In (iii), $\rho_N$ is bounded by the out-of-window row sums of $|DF-T(\tilde a)|$ on the computed $1000\times1000$ window, each entry enclosed by $|\widetilde{DF}-T(\tilde a)|$ plus the radii of $DF$ and of $\tilde a$ (the latter including the diagonal tails of Lemma~\ref{lem:tail}(a)), plus $\tau$ for all entries outside the window, which are pure tails by (I2); the window part is $0.0154224$. The form of Lemma~\ref{lem:window} with $K^J$ gives $\rho_N\le0.0154249$ (including $\tau$) and also closes. $\varepsilon_a$ and $\tau$ come from Lemma~\ref{lem:tail} and the majorants of Lemmas~\ref{lem:W11}--\ref{lem:W12} fed by (ii). Programs, in order: \prog{grid_invertibility/policy_certificate.py}, \prog{grid_invertibility/tight_steady_state.py}, \prog{grid_invertibility/steady_state_arrays.py}, \prog{grid_invertibility/jacobian_enclosure.py} (with \prog{grid_invertibility/interval_tools.py}) and \prog{grid_invertibility/closing_test.py}; saved output \prog{data/grid_invertibility_n300.json}. In (iv), $\mathrm{Re}\,a$ is bounded from a $2^{16}$-point grid with a Lipschitz correction, after subtracting $\varepsilon_a$ and the band radii; $\gamma_T$ is enlarged to $\gamma_T/(1-\gamma_T\varepsilon_a)$ before forming $\beta_N$, which only makes $\beta_N$ larger. The closing condition fails at $N=148$ ($0.622$) and passes at $N=200$ ($0.157$), $N=300$ ($0.0112$) and $N=500$ ($6.9\times10^{-5}$). Proof in Appendix~\ref{app:W1}.\par}\smallskip

\begin{corollary}[(H-DF) for the Aiyagari grid economy at P0 (computer-assisted, conditional on the rounding model of Appendix~\ref{app:W1})]\label{conj:W1}
For the certified fixed-cash-grid economy, $DF$ is invertible on $\ell^\infty$ and $\|DF^{-1}\|_\infty\le0.7357$.
\end{corollary}
\par\smallskip\noindent{\small\textit{Scope.} Propositions~\ref{prop:W} and~\ref{num:W1}. This supplies the invertibility hypothesis (H-DF) of Theorem~\ref{thm:IFT}, with $\Gamma\le0.7357$, for this grid economy at this calibration only. Using Theorem~\ref{thm:IFT} for the grid economy also requires its household-block hypotheses in grid form: strict differentiability of the grid block at the steady state with a modulus $\eta_K$. Under the certified margins (G1)--(G2), the cell assignments of the policy and of the lottery are constant at the steady state, which is the grid analogue of (N). The grid form of these hypotheses is the following property, which Proposition~\ref{prop:HK} below establishes (computer-assisted):
\begin{quote}
\textbf{(H-K$_{\rm grid}$)} There are $\delta_1>0$ and a modulus $\eta_K$ with $\eta_K(\delta)\to0$ such that the grid block $p\mapsto\cK(p)$ (backward time iteration for the node values along the price path, then the Young lottery forward from the steady-state distribution) is defined on $B(\pss,\delta_1)\subset\ell^\infty$ and satisfies $\|\cK(p')-\cK(p)-J(p'-p)\|_\infty\le\eta_K(\delta)\|p'-p\|_\infty$ for $p,p'\in B(\pss,\delta)$, $\delta\le\delta_1$.
\end{quote}
Proposition~\ref{prop:HK} (Section~\ref{sec:HK}) proves it with $\delta_1=2.22\times10^{-11}$ and $\eta_K(\delta)=C_\eta\delta$, $C_\eta\le1.97\times10^{13}$. The two ingredients beyond the steady-state certificate are (a) a certified bound $\theta_U<1$ on the sup-norm Lipschitz constant of the node-level Coleman map, uniformly over a neighbourhood of $v^*$ on which the (G1) assignments are constant and over returns near $\Rss$, so that the backward recursion along a price path is a contraction whose solution stays in that neighbourhood (Lemma~\ref{lem:HK3}); and (b) a bound, uniform in $t$, on the second-order remainder of the time-varying lottery chains generated by the perturbed policies, obtained from a one-step contraction of the asset-slope seminorm that is uniform over the perturbed policies (Lemmas~\ref{lem:HK5} and~\ref{lem:HK6}). With Corollary~\ref{conj:W1}, Theorem~\ref{thm:IFT} therefore applies to the grid economy, under the rounding model of Appendix~\ref{app:W1} and Hypothesis AM, qualitatively: the validity radius it certifies with this modulus is at most about $3.5\times10^{-14}$ in the return path, which is vacuous (Remark~\ref{rem:V}). For the invertibility hypothesis of Conjecture~\ref{thm:stochGE}, see Corollary~\ref{cor:GEV}. No floating-point result for the EGM economy is used.}\par\smallskip

\begingroup\sloppy
\subsection{The grid block along a price path: a computer-assisted proof of (H-K$_{\rm grid}$)}\label{sec:HK}

This subsection proves property (H-K$_{\rm grid}$) of Corollary~\ref{conj:W1} for the certified economy, so that Theorem~\ref{thm:IFT} applies to it. Lemmas~\ref{lem:HK1}--\ref{lem:HK6} are exact statements about the grid economy; the computer enters only through the box constants and Proposition~\ref{prop:HK}, under the arithmetic model stated as Hypothesis AM.

\paragraph{Setting and conventions.} Everything concerns the certified fixed-cash-grid economy at P0 (cash nodes $X_k$, $k=0,\dots,3000$; asset nodes
$a_k=120(k/1200)^2$, $k=0,\dots,1200$; exact Tauchen-7 matrix $P$ with positive entries and unit row sums; $w=1$, $\gamma=2$, $u'(c)=c^{-2}$; $\Rss=33/32$).
A price path is $p=(R_t)_{t\ge0}\in\ell^\infty$, $\pss:=(\Rss,\Rss,\dots)$, and $B(\pss,\delta)$ is the open $\ell^\infty$ ball. For node values $v=(v_j(X_k))$ and a return $R$,
\[
G_i(c;x,v,R):=\beta R\sum_jP_{ij}\,Iv_j\big(R(x-c)+we_j\big),\qquad 0<c\le x,
\]
with $Iv_j$ the piecewise-linear interpolant on the cash nodes, constant beyond $X_{3000}$. The \emph{root} $c^*(x,i;v,R)$ is $x$ if $u'(x)\ge G_i(x;x,v,R)$
(constrained) and otherwise the root of $u'(c)=G_i(c;x,v,R)$ in $(0,x)$. The node map is $K(v;R)_{(i,k)}:=u'\big(c^*(X_k,i;v,R)\big)$ and the state policy is
$\Pi_{(a,i)}(v,R_c,R_n):=x-c^*(x,i;v,R_n)$ with $x=R_ca+we_i$. Along a path, the \emph{backward block} is the recursion $v_t=K(v_{t+1};R_{t+1})$, $t\ge0$, the
\emph{policies} are $g_t(a,i):=\Pi_{(a,i)}(v_{t+1},R_t,R_{t+1})$, the \emph{forward block} is $D_{t+1}=D_t\Lambda(g_t)$ with $D_0:=D$ (the stationary distribution) and
$\Lambda(g)$ the Young-lottery matrix of the policy $g$, and the grid block is $\mathcal K(p)_t:=\langle D_t,g_t\rangle$ (aggregate assets at the end of date $t$).
At $p=\pss$ this is the steady state: $v_t=v^*$, $g_t=g^*$, $D_t=D$. If $R_0$ is predetermined, one restricts to $h_0=0$ below; every bound is unchanged, and a fixed shift of the
time index of the outputs changes nothing either. Norms: $\|\cdot\|$ is the sup norm on $\mathbb R^{7\times3001}$, on $\mathbb R^{8407}$ and on sequences of these.

\begin{lemma}[global contraction and uniqueness along a path]\label{lem:HK1}
Let $\mathcal V:=\{v\ge0:\ v_i(X_k)\text{ nonincreasing in }k\}$. (a) For every $R\in(0,1/\beta)$, $K(\cdot;R)$ maps $\mathcal V$ into $\mathcal V$ and
$\|K(v;R)-K(v';R)\|\le\beta R\|v-v'\|$ for $v,v'\in\mathcal V$. (b) If $\bar\theta:=\sup_t\beta R_t<1$, the backward recursion has exactly one solution $V=(v_t)_{t\ge0}$ with every
$v_t\in\mathcal V$ and $\sup_t\|v_t\|<\infty$.
\end{lemma}
\emph{Proof.} (a) Fix $x>0$, $i$, $v\in\mathcal V$. Each $Iv_j$ is continuous, nonnegative and nonincreasing on $[X_0,\infty)$, and $c\mapsto R(x-c)+we_j$ is decreasing, so
$c\mapsto G_i(c;x,v,R)$ is continuous and nondecreasing on $(0,x]$, and $\varphi(c):=u'(c)-G_i(c)$ is continuous and strictly decreasing with $\varphi(0+)=+\infty$. Hence
$c^*$ is well defined and unique: $c^*=x$ iff $\varphi(x)\ge0$, otherwise $c^*$ is the unique zero in $(0,x)$. At fixed $c$, $G_i$ is nonincreasing in $x$, so
$\varphi(c;x)$ is nondecreasing in $x$ and $c^*$ is nondecreasing in $x$ (if $x_1<x_2$ and $c^*(x_1)<x_1$ then $\varphi(c^*(x_1);x_2)\ge0$, so $c^*(x_2)\ge c^*(x_1)$; if
$c^*(x_1)=x_1$ then $\varphi(c;x_2)\ge\varphi(c;x_1)>0$ for $c<x_1$, so $c^*(x_2)\ge x_1$). Thus $K(v;R)=u'(c^*(X_k,\cdot))\ge0$ is nonincreasing in $k$: $K\mathcal V\subset\mathcal V$.
\emph{Monotonicity:} if $v\le v'$ then $G_i(\cdot;v)\le G_i(\cdot;v')$, so $\varphi_v\ge\varphi_{v'}$ and $c^*(v)\ge c^*(v')$, i.e.\ $K(v)\le K(v')$.
\emph{Discounting:} for a constant $\kappa\ge0$, $I(v_j+\kappa)=Iv_j+\kappa$ (interpolation weights are nonnegative and sum to one, constant extrapolation included) and $\sum_jP_{ij}=1$, so
$G_i(c;v+\kappa)=G_i(c;v)+\beta R\kappa$. Let $c=c^*(v)$, $c'=c^*(v+\kappa)\le c$, $\xi=u'(c)$, so $\xi\ge G_i(c;v)$. If $c'=c$, $K(v+\kappa)=\xi$. If $c'<c\le x$, then $c'$ is interior and
$u'(c')=G_i(c';v)+\beta R\kappa\le G_i(c;v)+\beta R\kappa\le\xi+\beta R\kappa$. Hence $K(v)\le K(v+\kappa)\le K(v)+\beta R\kappa$. For $v,v'\in\mathcal V$ and $\kappa:=\|v-v'\|$,
$v'\le v+\kappa$ and $v\le v'+\kappa$ give $K(v')\le K(v)+\beta R\kappa$ and $K(v)\le K(v')+\beta R\kappa$.
(b) The set $\mathcal S$ of sequences $V$ in $\mathcal V$ with $\sup_t\|v_t\|<\infty$ is complete under $\sup_t\|v_t-v'_t\|$ ($\mathcal V$ is closed). The map
$\mathcal T(V)_t:=K(v_{t+1};R_{t+1})$ sends $\mathcal S$ into $\mathcal S$, since $\|K(v;R)\|\le\max\{u'(X_0),\beta R\|v\|\}$ (if $c^*=X_k$ then $K=u'(X_k)\le u'(X_0)$; otherwise
$K=G_i(c^*)\le\beta R\|v\|$), and by (a) it is a $\bar\theta$-contraction. Banach's theorem gives (b). $\square$

\begin{lemma}[one affine piece: smoothness and derivative bounds]\label{lem:HK2}
Let $v^-\le v^*\le v^+$ be the certified nodewise enclosure of $v^*$ and fix $\varepsilon>0$, $r\in(0,1/\beta-\Rss)$. Put $\mathfrak B_{\rm g}:=\{(v,R_c,R_n):\ v^--\varepsilon\le v\le v^++\varepsilon,\ |R_c-\Rss|\le r,\ |R_n-\Rss|\le r\}$
($R_c$ is used only by states). Assume:
\begin{itemize}\setlength\itemsep{0pt}
\item[(K0)] $v^-_i(X_k)-v^+_i(X_{k+1})>2\varepsilon$ for all $i,k$ and $v^--\varepsilon>0$;
\item[(K1)] for every node and every state there are numbers $0<c^-\le c^+$ such that, for every point of $\mathfrak B_{\rm g}$, either the state is strictly constrained ($u'(x)>G_i(x;x,v,R_n)$) or it is strictly unconstrained with $c^*\in[c^-,c^+]$, $c^+<x$; the alternative does not depend on the point;
\item[(K2)] at each unconstrained node or state and each $j$, every point $R_n(x-c)+we_j$ with $c\in[c^-,c^+]$ and $(x,R_n)$ in the box lies in one fixed open cash cell $(X_{l_j},X_{l_j+1})$, $l_j\le2999$;
\item[(K3)] at each unconstrained state, $x-c^*$ lies in one fixed open asset cell $(a_{k},a_{k+1})$ for every point of $\mathfrak B_{\rm g}$ (constrained states have $g=0=a_0$).
\end{itemize}
Then on the interior of $\mathfrak B_{\rm g}$ every $K_\iota$ and every $\Pi_x$ is $C^\infty$; on constrained rows $K_\iota=u'(X_k)$ and $\Pi_x=0$ are constant. On an unconstrained row write $\sigma_j:=(v_j(X_{l_j+1})-v_j(X_{l_j}))/(X_{l_j+1}-X_{l_j})\le0$,
$S:=\sum_jP_{ij}|\sigma_j|$, $H:=\sum_jP_{ij}/(X_{l_j+1}-X_{l_j})$, $\bar I:=\sum_jP_{ij}Iv_j(p_j)$, $a':=x-c^*$, $\mathrm{den}:=|u''(c^*)|+\beta R_n^2S$ and $\mathrm{fac}:=|u''(c^*)|/\mathrm{den}$. Then:
\begin{align*}
&D_vK_\iota[dv]=\mathrm{fac}\,\beta R_n\sum_jP_{ij}\,I(dv_j)(p_j),\qquad |D_RK_\iota|\le\mathrm{fac}\,|G_R|,\quad |G_R|\le\beta\bar I+\beta R_nSa',\\
&|D_v\Pi_x[dv]|\le\frac{\beta R_n}{\mathrm{den}}\sum_jP_{ij}\max\{|dv_j(X_{l_j})|,|dv_j(X_{l_j+1})|\},\quad |\partial_{R_n}\Pi_x|\le\frac{|G_R|}{\mathrm{den}},\quad \partial_{R_c}\Pi_x=a\,\mathrm{fac},
\end{align*}
and, for the norm $|z|_1:=\|dv\|+|dR_n|\,(+|dR_c|)$ on directions, $|D^2K_\iota[z,z']|\le M_\iota|z|_1|z'|_1$ and $|D^2\Pi_x[z,z']|\le M_x|z|_1|z'|_1$, where, with
$C_1:=\max(\text{first-order coefficients of }c^*)$, $\mathcal G_{yy}:=\max\{\beta+2\beta R_na'H,\ 2\beta Sa'\,(,\ 2a\beta R_n^2H,\ 2a\beta R_nS)\}$ and $\mathcal G_{cy}:=\max\{2\beta R_n^2H,2\beta R_nS\}$,
\[
|D^2c^*|\le\frac{\mathcal G_{yy}+2\mathcal G_{cy}C_1+6c^{-4}C_1^2}{\mathrm{den}},\quad M_\iota:=6c^{-4}C_1^2+2c^{-3}|D^2c^*|,\quad M_x:=|D^2c^*|
\]
(the bracketed entries apply to states, where $C_1=\max\{\beta R_n/\mathrm{den},|G_R|/\mathrm{den},a\beta R_n^2S/\mathrm{den}\}$; for nodes $C_1=\max\{\beta R_n/\mathrm{den},|G_R|/\mathrm{den}\}$).
\end{lemma}
\emph{Proof.} By (K0) every $v$ of the box is strictly decreasing in $k$ and positive, so $\varphi$ is strictly decreasing (proof of Lemma~\ref{lem:HK1}) and $c^*$ is the unique root; on a
constrained row, (K1) gives $c^*=x$ on all of $\mathfrak B_{\rm g}$, which proves the constant case. On an unconstrained row let $l_j$ be the cells of (K2). On the open set $\Omega$ of $(c,v,R_c,R_n)$ for which every
$p_j=R_n(x-c)+we_j$ lies in $(X_{l_j},X_{l_j+1})$, $G_i$ coincides with the polynomial
$G^\circ(c;v,R_n,x)=\beta R_n\sum_jP_{ij}[v_j(X_{l_j})+\sigma_j(v)(p_j-X_{l_j})]$, affine in $v$ and in $c$, and $F:=u'(c)-G^\circ$ satisfies $F_c=-(|u''(c)|+\beta R_n^2S)=-\mathrm{den}<0$.
By (K1)--(K2), at each interior point $y$ of $\mathfrak B_{\rm g}$ the root $c^*(y)\in[c^-,c^+]$ satisfies $(c^*(y),y)\in\Omega$ and $F(c^*(y),y)=0$. The implicit-function theorem gives a $C^\infty$ solution $\tilde c$ of
$F=0$ near $y$ with $\tilde c(y)=c^*(y)$; for $y'$ near $y$, $\tilde c(y')$ is a zero of $\varphi_{y'}$ in $(0,x)$ (it lies in $\Omega$, where $\varphi=F$), hence equals $c^*(y')$ by uniqueness. So $c^*$ is
$C^\infty$, and so are $K_\iota=u'(c^*)$ and $\Pi_x=x-c^*$ ($x=R_ca+we_i$ is affine). The partial derivatives of $G^\circ$ are: $G_c=\beta R_n^2S$; $G_v[dv]=\beta R_n\sum_jP_{ij}I(dv_j)(p_j)$, so
$|G_v[dv]|\le\beta R_n\sum_jP_{ij}\max\{|dv_j(X_{l_j})|,|dv_j(X_{l_j+1})|\}\le\beta R_n\|dv\|$; $G_R=\beta\bar I-\beta R_nSa'$; $G_x=-G_c$; $G_{cc}=G_{vv}=G_{xx}=G_{cx}=0$;
$|G_{cv}[dv]|=\beta R_n^2|\sum_jP_{ij}d\sigma_j|\le2\beta R_n^2H\|dv\|$ (since $|d\sigma_j|\le2\|dv\|/(X_{l_j+1}-X_{l_j})$); $G_{cR}=2\beta R_nS$; $|G_{vR}[dv]|\le(\beta+2\beta R_na'H)\|dv\|$; $|G_{RR}|=2\beta Sa'$;
$|G_{xv}[dv]|\le2\beta R_n^2H\|dv\|$; $|G_{xR}|=2\beta R_nS$; and $dx=a\,dR_c$. Differentiating $F(c^*(y),y)=0$ once gives $Dc^*=-F_y/F_c$, hence the first-order formulas
($D_vK=u''(c^*)D_vc^*=\mathrm{fac}\cdot G_v$, $D_RK=\mathrm{fac}\cdot G_R$ up to sign, $\partial_x\Pi=1-G_c/\mathrm{den}=\mathrm{fac}$). Differentiating twice gives
$F_cD^2c^*+F_{cc}(Dc^*)^{\otimes2}+F_{cy}\otimes Dc^*+Dc^*\otimes F_{cy}+F_{yy}=0$ with $F_{cc}=u'''(c)=6c^{-4}$, $F_{cy}=-G_{cy}$, $F_{yy}=-G_{yy}$. Bounding each bilinear term by its largest
coefficient times $|z|_1|z'|_1$ gives the bound for $D^2c^*$; $D^2K=u'''(c^*)(Dc^*)^{\otimes2}+u''(c^*)D^2c^*$ and $D^2\Pi=-D^2c^*$ give $M_\iota,M_x$. $\square$

\paragraph{Certified box constants.} With $\varepsilon=10^{-9}$ and $r=2.2727\times10^{-11}$, (K0)--(K3) hold, and the suprema over $\mathfrak B_{\rm g}$ and over rows of the quantities in Lemma~\ref{lem:HK2} satisfy
\[
\theta_U:=\sup\beta R_n\,\mathrm{fac}\le0.9552163,\quad \kappa_R:=\sup|D_RK_\iota|\le1.992373,\quad M_K:=\sup_\iota M_\iota\le1.5146\times10^4,
\]
\[
\Pi_v:=\sup\beta R_n/\mathrm{den}\le88.055,\quad \sup|\partial_{R_n}\Pi|\le6.7535,\quad\sup|\partial_{R_c}\Pi|\le115.776,
\]
\[
M_\Pi:=\sup_xM_x\le3.6815\times10^5 .
\]
Proposition~\ref{prop:HK} records how these were obtained and the margins.

\begin{lemma}[backward block along a path]\label{lem:HK3}
Assume (K0)--(K3) and $\theta_U<1$, put $\varepsilon_1:=0.99\,\varepsilon$ and
\[
\delta_1:=0.99\,\min\{r,\ \varepsilon(1-\theta_U)/\kappa_R\},\qquad L_V:=\frac{\kappa_R}{1-\theta_U},\qquad L_V':=\frac{M_K(L_V+1)^2}{1-\theta_U}.
\]
For $p\in B(\pss,\delta_1)$: (i) the unique solution $V(p)$ of Lemma~\ref{lem:HK1}(b) satisfies $\sup_t\|v_t(p)-v^*\|\le\varepsilon_1$; in particular $(v_{t+1}(p),R_t,R_{t+1})$ lies in the interior of $\mathfrak B_{\rm g}$ for all $t$.
(ii) $\sup_t\|v_t(p)-v_t(p')\|\le L_V\|p-p'\|$. (iii) $p\mapsto V(p)$ is Fr\'echet differentiable from $B(\pss,\delta_1)\subset\ell^\infty$ to $\ell^\infty$; $W=DV(p)h$ is the unique bounded solution of
$W_t=A_tW_{t+1}+B_th_{t+1}$, $A_t:=D_vK(v_{t+1}(p);R_{t+1})$, $B_t:=D_RK(v_{t+1}(p);R_{t+1})$, and $\|V(p+h)-V(p)-DV(p)h\|\le\frac{M_K(L_V+1)^2}{2(1-\theta_U)}\|h\|^2$.
(iv) $\|DV(p)-DV(p')\|\le L_V'\|p-p'\|$. (v) (Componentwise bound.) Let $\kappa_\iota$ bound $|D_RK_\iota|$ on $\mathfrak B_{\rm g}$, $\theta_\iota$ bound $\beta R_n\mathrm{fac}$ on row $\iota$ (both zero on constrained rows), $P^+\ge P$ entrywise,
$(\bar M u)_\iota:=\theta_\iota\sum_jP^+_{ij}\max\{u_j(X_{l_j}),u_j(X_{l_j+1})\}$, $u_0:=L'\mathbf 1$ with $L'\ge L_V$, and $u_{n+1}:=\min\{u_n,\kappa+\bar Mu_n\}$. Then $\sup_t|DV_t(p)h|\le u_n\|h\|$ componentwise for every $n$.
\end{lemma}
\emph{Proof.} (i) Let $\mathfrak V:=\{V:\sup_t\|v_t-v^*\|\le\varepsilon_1\}$, a closed subset of $\mathcal S$ (by (K0), $\mathfrak V\subset\mathcal S$). The box $\mathfrak B_{\rm g,0}:=\bar B(v^*,\varepsilon_1)\times[\Rss-0.99r,\Rss+0.99r]$ is convex and lies in the
interior of the $(v,R_n)$-projection of $\mathfrak B_{\rm g}$, where $K$ is $C^1$ with $\|D_vK\|\le\theta_U$ (row sums of $D_vK$ equal $\beta R_n\mathrm{fac}\sum_jP_{ij}=\beta R_n\mathrm{fac}$) and $|D_RK|\le\kappa_R$. The mean-value inequality on
$\mathfrak B_{\rm g,0}$ gives, for $V\in\mathfrak V$ and $|R_{t+1}-\Rss|<\delta_1\le0.99r$,
$\|K(v_{t+1};R_{t+1})-v^*\|\le\|K(v_{t+1};R_{t+1})-K(v^*;R_{t+1})\|+\|K(v^*;R_{t+1})-K(v^*;\Rss)\|\le\theta_U\varepsilon_1+\kappa_R\delta_1\le\varepsilon_1$, because $v^*=K(v^*;\Rss)$ and
$\kappa_R\delta_1\le0.99\,\varepsilon(1-\theta_U)$. So $\mathcal T$ maps $\mathfrak V$ into itself and is a $\theta_U$-contraction there; its fixed point is the solution of Lemma~\ref{lem:HK1}(b) by uniqueness.
(ii) Same estimate with $v'_{t+1}$, $R'_{t+1}$: $\|v_t-v'_t\|\le\theta_U\sup_s\|v_s-v'_s\|+\kappa_R\|p-p'\|$; take the supremum over $t$.
(iii) $\|A_t\|\le\theta_U$ and $|B_th|\le\kappa_R\|h\|$, so the linear recursion has the unique bounded solution $W_t=\sum_{q\ge t}A_t\cdots A_{q-1}B_qh_{q+1}$ (norm-convergent), $\|W\|\le L_V\|h\|$. Let $E_t:=v_t(p+h)-v_t(p)-W_t$. Taylor's
formula with integral remainder on the segment joining $y_t=(v_{t+1}(p),R_{t+1})$ and $y'_t=(v_{t+1}(p+h),R_{t+1}+h_{t+1})$ (inside $\mathfrak B_{\rm g,0}$) gives
$v_t(p+h)-v_t(p)=A_t(v_{t+1}(p+h)-v_{t+1}(p))+B_th_{t+1}+\rho_t$ with $\|\rho_t\|\le\frac12M_K|y'_t-y_t|_1^2\le\frac12M_K(L_V+1)^2\|h\|^2$ by (ii). Hence $E_t=A_tE_{t+1}+\rho_t$ and
$\sup\|E_t\|\le\frac{M_K(L_V+1)^2}{2(1-\theta_U)}\|h\|^2$. The map $h\mapsto W$ is linear and bounded, so it is the Fr\'echet derivative.
(iv) Let $W,W'$ be the derivatives at $p,p'$ in direction $h$. Then $(W-W')_t=A_t(W-W')_{t+1}+[(A_t-A'_t)W'_{t+1}+(B_t-B'_t)h_{t+1}]$, and by the mean-value inequality for $D_yK$ on $\mathfrak B_{\rm g,0}$ the bracket is at most
$M_K|y_t-y'_t|_1|(W'_{t+1},h_{t+1})|_1\le M_K(L_V+1)^2\|p-p'\|\|h\|$; divide by $1-\theta_U$.
(v) Let $\hat W:=\sup_t|W_t|$ (componentwise; finite by (iii)). Row by row, $|A_tw|_\iota\le\theta_\iota\sum_jP_{ij}[\omega_j|w_j(X_{l_j})|+(1-\omega_j)|w_j(X_{l_j+1})|]$ with weights $\omega_j\in[0,1]$, so
$\hat W\le\kappa\|h\|+\bar M\hat W$. $\bar M$ is monotone and positively homogeneous, and $\hat W\le L_V\|h\|\mathbf 1\le u_0\|h\|$ by (iii). If $\hat W\le u_n\|h\|$ then $\hat W\le(\kappa+\bar Mu_n)\|h\|$, hence $\hat W\le u_{n+1}\|h\|$. $\square$

\begin{lemma}[the policy block]\label{lem:HK4}
Under Lemma~\ref{lem:HK3}, let $\mathcal G(p):=(g_t(p))_{t\ge0}$. For each state $x$ let
$w(x):=\Pi_{v,x}\sum_jP^+_{ij}\max\{\bar u_j(X_{l_j}),\bar u_j(X_{l_j+1})\}+|\partial_{R_n}\Pi_x|^++|\partial_{R_c}\Pi_x|^+$ on unconstrained states (row bounds over $\mathfrak B_{\rm g}$) and $w(x)=0$ on constrained ones; $L_g:=\max_xw(x)$.
Then for $p,p'\in B(\pss,\delta_1)$: (i) $g_t(p)(x)$ lies in the closed interval $[g^-(x),g^+(x)]$ that encloses $\Pi_x$ over $\mathfrak B_{\rm g}$; (ii) $\mathcal G$ is Fr\'echet differentiable into $\ell^\infty$, $|Dg_t(p)(x)h|\le w(x)\|h\|$ and
$|g_t(p')(x)-g_t(p)(x)|\le w(x)\|p'-p\|$; (iii) $\|D\mathcal G(p)-D\mathcal G(p')\|\le L_g'\|p-p'\|$ with $L_g':=M_\Pi(L_V+2)^2+\Pi_vL_V'$.
\end{lemma}
\emph{Proof.} (i) is Lemma~\ref{lem:HK3}(i). (ii) $g_t(p)(x)=\Pi_x(v_{t+1}(p),R_t,R_{t+1})$ is a composition of the Fr\'echet-differentiable map $p\mapsto(v_{t+1}(p),R_t,R_{t+1})$ with the $C^2$ map $\Pi_x$; the remainder is uniform in $(t,x)$
because $\|D^2\Pi_x\|\le M_\Pi$ and Lemma~\ref{lem:HK3}(ii)--(iii) are uniform in $t$, so $\mathcal G$ is Fr\'echet differentiable into $\ell^\infty$ with $Dg_t(p)(x)h=D\Pi_x[(DV_{t+1}(p)h,h_t,h_{t+1})]$. By Lemma~\ref{lem:HK2} and Lemma~\ref{lem:HK3}(v),
$|Dg_t(p)(x)h|\le\Pi_{v,x}\sum_jP_{ij}\max\{|DV_{t+1}h|_{(j,l_j)},|DV_{t+1}h|_{(j,l_j+1)}\}+(|\partial_{R_n}\Pi_x|+|\partial_{R_c}\Pi_x|)\|h\|\le w(x)\|h\|$. The second claim is the mean-value inequality on the segment $[p,p']\subset B(\pss,\delta_1)$.
(iii) $Dg_t(p)h-Dg_t(p')h=(D\Pi_x(y)-D\Pi_x(y'))[z]+D\Pi_x(y')[z-z']$ with $y=(v_{t+1}(p),R_t,R_{t+1})$, $z=(DV_{t+1}(p)h,h_t,h_{t+1})$ and primes at $p'$; $|y-y'|_1\le(L_V+2)\|p-p'\|$,
$|z|_1\le(L_V+2)\|h\|$, $z-z'=((DV_{t+1}(p)-DV_{t+1}(p'))h,0,0)$. Use $\|D^2\Pi_x\|\le M_\Pi$ on the segment and Lemma~\ref{lem:HK3}(iv). $\square$

\begin{lemma}[the lottery: affine structure and slope contraction]\label{lem:HK5}
Let $\mathcal W_1:=\{g\in\mathbb R^{8407}: g(x)\in[g^-(x),g^+(x)]\ \forall x\}$ with the enclosures of (K3) (so $g=0$ on constrained states and
$g(x)$ in the fixed open cell $(a_{k(x)},a_{k(x)+1})$ otherwise; also $g\le a_{1200}$). For $g\in\mathcal W_1$, $\Lambda(g)\big(x,(a_{k(x)},j)\big)=P_{ij}\,\omega_x$, $\Lambda(g)\big(x,(a_{k(x)+1},j)\big)=P_{ij}(1-\omega_x)$,
$\omega_x=(a_{k(x)+1}-g(x))/(a_{k(x)+1}-a_{k(x)})$. For $f:\{\text{states}\}\to\mathbb R$ let $s(f):=\max_{i,k}|f(a_{k+1},i)-f(a_k,i)|/(a_{k+1}-a_k)$ and $\bar f_i(a_k):=\sum_jP_{ij}f(a_k,j)$. Then:
(i) $\Lambda(g)$ is stochastic and $\Lambda(g+h)=\Lambda(g)+\Delta(h)$ for $g,g+h\in\mathcal W_1$ (so $h=0$ on constrained states), with $\Delta$ linear and $(\Delta(h)f)(x)=h(x)\,\sigma_x(f)$, $\sigma_x(f):=[\bar f_i(a_{k(x)+1})-\bar f_i(a_{k(x)})]/(a_{k(x)+1}-a_{k(x)})$, $|\sigma_x(f)|\le s(f)$;
(ii) $s(\Lambda(g)f)\le\lambda_U\,s(f)$ with $\lambda_U:=\sup_{g\in\mathcal W_1}\max_{i,k}|g(a_{k+1},i)-g(a_k,i)|/(a_{k+1}-a_k)$;
(iii) $s(\Delta(h)f)\le N_2(h)\,s(f)$, $N_2(h):=\max_{i,k}(|h(a_{k+1},i)|+|h(a_k,i)|)/(a_{k+1}-a_k)$;
(iv) for every probability vector $\mu$, $|\mu\Delta(h)f|\le\|h\|\,s(f)$.
\end{lemma}
\emph{Proof.} (i) The weights lie in $[0,1]$ and sum to one, and $\sum_jP_{ij}=1$; on constrained states all mass goes to $(a_0,j)$ with weights $P_{ij}$, independent of $g$, and $h=0$ there. $\omega_x$ is affine in $g(x)$ with slope
$-1/(a_{k+1}-a_k)$ while the cell is fixed, which gives the formula for $\Delta(h)f$. (ii) $(\Lambda(g)f)(x)=(I\bar f_i)(g(x))$, where $I\bar f_i$ is the piecewise-linear interpolant of $\bar f_i$ on the asset nodes (for constrained $x$, $g(x)=a_0$). $I\bar f_i$ is Lipschitz with constant
$\max_k|\bar f_i(a_{k+1})-\bar f_i(a_k)|/(a_{k+1}-a_k)\le s(f)$ (a convex combination of differences), so $|(\Lambda f)(a_{k+1},i)-(\Lambda f)(a_k,i)|\le s(f)\,|g(a_{k+1},i)-g(a_k,i)|\le s(f)\lambda_U(a_{k+1}-a_k)$.
(iii) $|(\Delta(h)f)(a_{k+1},i)-(\Delta(h)f)(a_k,i)|\le(|h(a_{k+1},i)|+|h(a_k,i)|)\,s(f)$ by (i). (iv) $|\mu\Delta(h)f|\le\sum_x\mu(x)|h(x)||\sigma_x(f)|$. $\square$

\begin{lemma}[the forward block, uniformly in $t$]\label{lem:HK6}
Let $\mathcal W:=\{G=(g_t)_{t\ge0}:\ g_t\in\mathcal W_1\ \forall t\}\subset\ell^\infty$ and $\mathcal A(G)_t:=\langle D_t,g_t\rangle=D_{t+1}a$, $D_{t+1}=D_t\Lambda(g_t)$, $D_0=D$, where $a(a_k,j)=a_k$.
Assume $\lambda_U<1$. For $G\in\mathcal W$ and directions $H=(h_t),H'=(h'_t)\in\ell^\infty$ vanishing on constrained states (the directions of $\mathcal W$):
\begin{align*}
&\text{(i) }\ D\mathcal A_t(G)H=\sum_{r\le t}D_r\Delta(h_r)\Lambda_{r+1}\cdots\Lambda_ta,\qquad |D\mathcal A_t(G)H|\le\frac{\|H\|}{1-\lambda_U}=:L_A\|H\|;\\
&\text{(ii) }\ |D^2\mathcal A_t(G)[H,H']|\le\frac{\|H'\|\,N_2(H)+\|H\|\,N_2(H')}{(1-\lambda_U)^2},\\ &\qquad N_2(H):=\sup_tN_2(h_t)\le\frac{2\|H\|}{\min_k(a_{k+1}-a_k)};\\
&\text{(iii) }\ \big|\mathcal A_t(G')-\mathcal A_t(G)-D\mathcal A_t(G)(G'-G)\big|\le\tfrac12L_A'\|G'-G\|^2\quad\text{for all }t\ge0,\ G,G'\in\mathcal W,\\
&\qquad L_A':=\frac{4}{\min_k(a_{k+1}-a_k)\,(1-\lambda_U)^2},
\end{align*}
where $\Lambda_q:=\Lambda(g_q)$. In particular the time-varying lottery chains generated by any policies in $\mathcal W$ contract the slope seminorm at the rate $\lambda_U$ in one step, uniformly over $\mathcal W$ and in $t$.
\end{lemma}
\emph{Proof.} By Lemma~\ref{lem:HK5}(i), $D_{t+1}=D\Lambda(g_0)\cdots\Lambda(g_t)$ is a polynomial in the finitely many variables $g_0,\dots,g_t$, affine in each $g_r$. Hence the first derivative is the stated sum (product rule), and the
second derivative is $\sum_{r<q\le t}\big[D_r\Delta(h'_r)\Lambda_{r+1}\cdots\Lambda_{q-1}\Delta(h_q)\Lambda_{q+1}\cdots\Lambda_ta+(h\leftrightarrow h')\big]$, there being no $r=q$ terms. Every $D_r$ is a probability vector (Lemma~\ref{lem:HK5}(i)).
(i) By Lemma~\ref{lem:HK5}(iv),(ii) and $s(a)=1$: $|D_r\Delta(h_r)\Lambda_{r+1}\cdots\Lambda_ta|\le\|h_r\|\lambda_U^{t-r}$; sum over $r$. (ii) A term is at most $\|h'_r\|\,s(\Lambda_{r+1}\cdots\Lambda_{q-1}\Delta(h_q)f)$ with $f=\Lambda_{q+1}\cdots\Lambda_ta$,
and by Lemma~\ref{lem:HK5}(ii),(iii) this is at most $\|H'\|\lambda_U^{q-1-r}N_2(H)\lambda_U^{t-q}$. For fixed $r$ the $t-r$ values of $q$ give $\lambda_U^{t-1-r}$ each, and $\sum_{m\ge1}m\lambda_U^{m-1}=(1-\lambda_U)^{-2}$.
(iii) $\mathcal W$ is convex; apply Taylor's formula to the polynomial $\lambda\mapsto\mathcal A_t(G+\lambda(G'-G))$ and (ii). $\square$
\endgroup

\begingroup\sloppy
\paragraph{Hypothesis AM (arithmetic model; what the computation assumes beyond mathematics).}
\begin{itemize}\setlength\itemsep{0pt}
\item[(AM1)] \emph{Binary64 operations.} Elementwise $+,-,\times,/$ are executed as single IEEE-754 binary64 operations, one per numpy ufunc call, in round-to-nearest-even, without extended precision,
flush-to-zero, fast-math or fusion across calls. Every result entering a bound is widened by one ulp outward (\texttt{nextafter}), so faithful rounding of each operation suffices; directed-rounding hardware
modes are not used, and the processor rounding mode was assumed, not checked at run time. No overflow occurs. Comparisons, \texttt{min}, \texttt{max}, \texttt{searchsorted} and \texttt{clip} of binary64 numbers are exact.
\item[(AM2)] \emph{No library sums.} Every sum entering a bound is formed by elementwise operations with outward widening (sums over the seven income states, one term at a time); no BLAS product or library summation enters a bound.
\item[(AM3)] \emph{Inputs.} The entrywise enclosure $P^-\le P\le P^+$ of the exact Tauchen-7 matrix and the nodewise enclosure $v^-\le v^*\le v^+$ are those of Proposition~\ref{num:W1}(i) and are correct under the rounding model of that proposition. The model data $X_k$, $a_k$, $e_j$ are the binary64 numbers stored in the file \prog{data/grid_invertibility/w1j_policy_P0.npz} (Section~\ref{sec:W1}); $\beta$ enters through the two binary64 neighbours of the literal $0.96$, which bracket both $24/25$ and the binary64 number $0.96$; $\Rss=33/32$ is exact.
\item[(AM4)] \emph{Scalar algebra} combining the certified suprema is done in arb ball arithmetic (python-flint, 100 bits), whose enclosures are assumed correct.
\item[(AM5)] \emph{Implementation.} The programs \prog{grid_block_path/box_tools.py}, \prog{grid_block_path/box_enclosure.py} and \prog{grid_block_path/combine_constants.py} implement the enclosures of Lemmas~\ref{lem:HK2}--\ref{lem:HK6} as stated. This was checked by a floating-point finite-difference test at $v^*$ (computed $\max|\partial_RK|=1.639\le\kappa_R$, sup-norm gain of $D_vK$ on a random-sign direction $0.95520\le\theta_U$, $\max|\partial_{R_c}g|=115.7754\le115.776$), but not by formal verification. Root enclosures use only sign checks of $u'(c)-G_i$ at the two ends of a bracket; the starting brackets come from an unverified floating-point solve.
\end{itemize}

\begin{proposition}[(H-K$_{\rm grid}$) for the fixed-cash-grid economy at P0 (computer-assisted, conditional on Hypothesis AM)]\label{prop:HK}
For the certified fixed-cash-grid economy, property (H-K$_{\rm grid}$) of Corollary~\ref{conj:W1} holds with
\[
\delta_1=2.22\times10^{-11},\qquad \eta_K(\delta)=C_\eta\,\delta,\qquad C_\eta\le1.97\times10^{13}.
\]
More precisely, with $\varepsilon=10^{-9}$ and $r=2.2727\times10^{-11}$ in Lemma~\ref{lem:HK2}:
\begin{enumerate}\setlength\itemsep{0pt}
\item[(a)] \emph{Backward block.} (K0)--(K3) hold on $\mathfrak B_{\rm g}$: all $1{,}366$ constrained and $19{,}641$ unconstrained nodes and all $46$ constrained and $8{,}361$ unconstrained states keep the
statuses and cells of the steady state; on $\mathfrak B_{\rm g}$ the node cash-gap is $\ge3.47\times10^{-7}$, the node top gap $\ge0.761$, the constraint margin $\ge2.05\times10^{-3}$ (nodes) and $\ge4.26\times10^{-3}$ (states) in $u'$ units, the
unconstrained margin $X_k-c^+\ge2.17\times10^{-4}$, the state cash-gap $\ge1.03\times10^{-7}$, the asset-node distance $\ge5.34\times10^{-8}$, the asset top margin $\ge0.168$, and the monotonicity gap of (K0) is $\ge7.99\times10^{-6}>2\varepsilon$.
The node map has the uniform Lipschitz bound $\theta_U\le0.9552163$ in $v$ on $\mathfrak B_{\rm g}$ (and the global bound $\beta R\le0.99000000003$ on $\mathcal V$ for $|R-\Rss|\le r$, Lemma~\ref{lem:HK1}), $\kappa_R\le1.992373$, $M_K\le1.5146\times10^4$; hence $L_V\le44.489$, $L_V'\le7.00\times10^8$, and the componentwise majorant of Lemma~\ref{lem:HK3}(v) satisfies $\max\bar u\le15.78$ (median $5.10$ over unconstrained nodes).
For $p\in B(\pss,\delta_1)$ the backward recursion has a unique bounded solution in $\mathcal V$, it stays within $0.99\varepsilon$ of $v^*$, and $p\mapsto V(p)\in\ell^\infty$ is $C^1$ with $L_V'$-Lipschitz derivative.
\item[(b)] \emph{Policies.} $L_g=\max_xw(x)\le310.77$ ($4{,}040$ with the uniform bound $L_V$ in place of $\bar u$), $\Pi_v\le88.055$, $M_\Pi\le3.6815\times10^5$, $L_g'\le6.242\times10^{10}$.
\item[(c)] \emph{Forward block.} For all policies in $\mathcal W$, the lottery chains contract the asset-slope seminorm in one step at the rate $\lambda_U\le0.9949438$ (mixing step $k=1$), so $L_A\le197.78$, and the remainder of Lemma~\ref{lem:HK6}(iii) holds uniformly in $t$ with $L_A'\le1.878\times10^9$.
Along directions bounded by $w$, $\sup_tN_2\le W_2\|h\|$ with $W_2:=\max_{i,k}(w(a_{k+1},i)+w(a_k,i))/(a_{k+1}-a_k)\le3.002\times10^5$.
\item[(d)] \emph{Grid block.} $\mathcal K:B(\pss,\delta_1)\to\ell^\infty$ is $C^1$, $D\mathcal K(\pss)$ is the matrix $J_{t,s}=\partial\mathcal K_t/\partial R_s(\pss)$ acting by absolutely convergent row sums with $\sup_t\sum_s|J_{t,s}|\le L_AL_g\le6.15\times10^4$, and for $p,p'\in B(\pss,\delta)$, $\delta\le\delta_1$,
\[
\|\mathcal K(p')-\mathcal K(p)-J(p'-p)\|_\infty\le C_\eta\,\delta\,\|p'-p\|_\infty,\]
\[C_\eta:=\frac{2L_gW_2}{(1-\lambda_U)^2}+L_AL_g'\le7.30\times10^{12}+1.235\times10^{13}\le1.97\times10^{13}.
\]
\end{enumerate}
\end{proposition}
\emph{Proof.} \emph{Certification.} \prog{grid_block_path/box_enclosure.py} evaluates, in the interval arithmetic of Hypothesis AM, the root enclosures of every node ($x=X_k$) and state ($x\in[R^-a_k+e_i,R^+a_k+e_i]$) for all $(v,R_c,R_n)\in\mathfrak B_{\rm g}$ (nodewise $v$-intervals $[v^--\varepsilon,v^++\varepsilon]$, return
interval $[R^-,R^+]\ni\Rss\pm r$): strict constraint test $u'(x)>\sup_{\mathfrak B_{\rm g}}G_i(x;x,\cdot)$ or a bracket $c^-\le c^*\le c^+<x$ certified by $u'(c^-)\ge\sup G_i(c^-)$ and $u'(c^+)\le\inf G_i(c^+)$, valid because $\varphi$ is strictly decreasing under (K0); the cells of all cash points
$R(x-c)+e_j$ over $c\in[c^-,c^+]$, $R\in[R^-,R^+]$; and the asset cells of $x-c$. This gives (K0)--(K3) and the margins in (a), and every status and cell coincides with the steady-state one. On each unconstrained row it then encloses
$S,H,\bar I,a',\mathrm{den},\mathrm{fac}$ and the bounds of Lemma~\ref{lem:HK2} ($c^{-3},c^{-4}$ from $c^-$, $\mathrm{den}$ from below, $\mathrm{fac}$ from above), and the interval hull $[g^-,g^+]$ of every state policy, whose adjacent differences give $\lambda_U$.
\prog{grid_block_path/combine_constants.py} runs the iteration of Lemma~\ref{lem:HK3}(v) from $u_0=L'\mathbf 1$, $L'=\kappa_R/(1-\theta_U\max_i\sum_jP^+_{ij})\ge L_V$, with upward rounding, until it is stationary (769 steps), forms $w$ and $W_2$, and evaluates the scalar constants in arb.
\emph{Assembly.} (a) is Lemmas~\ref{lem:HK1} and \ref{lem:HK3} with these constants ($\delta_1=0.99\min\{r,\varepsilon(1-\theta_U)/\kappa_R\}\ge2.2252\times10^{-11}$). (b) is Lemma~\ref{lem:HK4}. (c) is Lemma~\ref{lem:HK6} with $\min_k(a_{k+1}-a_k)=a_1=1/12000$.
(d) By Lemma~\ref{lem:HK4}(i), $\mathcal G$ maps $B(\pss,\delta_1)$ into $\mathcal W$, and $\mathcal K_t=\mathcal A_t\circ\mathcal G$. Each $\mathcal A_t$ is a polynomial in finitely many coordinates, so by the chain rule $\mathcal K_t$ is differentiable with $D\mathcal K_t(p)=D\mathcal A_t(\mathcal G(p))D\mathcal G(p)$, and
$|D\mathcal K_t(p)h|\le L_AL_g\|h\|$ (Lemmas~\ref{lem:HK6}(i), \ref{lem:HK4}(ii)). For $\xi\in B(\pss,\delta)$,
\[
D\mathcal K_t(\xi)-D\mathcal K_t(\pss)=\big[D\mathcal A_t(\mathcal G\xi)-D\mathcal A_t(\mathcal G\pss)\big]D\mathcal G(\xi)+D\mathcal A_t(\mathcal G\pss)\big[D\mathcal G(\xi)-D\mathcal G(\pss)\big].
\]
In the first term write $D\mathcal A_t(\mathcal G\xi)-D\mathcal A_t(\mathcal G\pss)=\int_0^1D^2\mathcal A_t(G_\lambda)[\mathcal G\xi-\mathcal G\pss,\cdot\,]d\lambda$ with $G_\lambda$ on the segment in the convex set $\mathcal W$; both arguments are bounded statewise by $w$ times
$\|\xi-\pss\|$ resp.\ $\|h\|$ (Lemma~\ref{lem:HK4}(ii)), so $N_2\le W_2\|\cdot\|$ and $\|\cdot\|\le L_g\|\cdot\|$, and Lemma~\ref{lem:HK6}(ii) bounds the term by $2L_gW_2(1-\lambda_U)^{-2}\delta\|h\|$. The second term is at most $L_AL_g'\delta\|h\|$ (Lemmas~\ref{lem:HK6}(i), \ref{lem:HK4}(iii)).
The mean-value inequality for $\lambda\mapsto\mathcal K_t(p+\lambda(p'-p))-D\mathcal K_t(\pss)\lambda(p'-p)$ on the segment $[p,p']\subset B(\pss,\delta)$ then gives the displayed bound for every $t$, with $J:=D\mathcal K(\pss)$. The same computation with any $\xi'\in B(\pss,\delta_1)$ in place of $\pss$ gives $\sup_t\|D\mathcal K_t(\xi)-D\mathcal K_t(\xi')\|\le C_\eta\|\xi-\xi'\|$; hence $|\mathcal K_t(p+h)-\mathcal K_t(p)-D\mathcal K_t(p)h|\le C_\eta\|h\|^2$ uniformly in $t$, so $\mathcal K$ is Fr\'echet differentiable into $\ell^\infty$ with derivative $(D\mathcal K_t)_t$, which is $C_\eta$-Lipschitz.
Finally, $D\mathcal K_t(\pss)h=\sum_sJ_{t,s}h_s$ with $\sum_s|J_{t,s}|\le L_AL_g$: by Lemma~\ref{lem:HK3}(iii), $DV_{r+1}h=\sum_{q\ge r+1}A_{r+1}\cdots A_{q-1}B_qh_{q+1}$ converges in norm with $\|A\|\le\theta_U$, and $Dg_r h$ and $D\mathcal A_t$ are finite sums of these, so
$D\mathcal K_t(\pss)$ is the absolutely convergent series of its partial derivatives; testing with $h_s=\mathrm{sign}\,J_{t,s}$ for $s\le S$ and letting $S\to\infty$ gives the row-sum bound. $\square$

\paragraph{Size of the constants.} The modulus is explicit but large. Theorem~\ref{thm:IFT} with $\Gamma\le0.7357$ (Corollary~\ref{conj:W1}) needs $\Gamma\eta_F(\delta_2)\le\frac12$, and with $\eta_K(\delta)=C_\eta\delta$ the condition $\Gamma\eta_K(\delta_2)\le\frac12$ alone requires
$\delta_2\le1/(2\Gamma C_\eta)\approx3.5\times10^{-14}$ in the return path. Here $\eta_F\ge\|G_K\|\eta_K=\eta_K$ at P0 ($G_K$ is the index shift), so the radius that Theorem~\ref{thm:IFT} certifies with this modulus is at most this, roughly $160$ binary64 spacings near $\Rss$. Thus Proposition~\ref{prop:HK} settles (H-K$_{\rm grid}$) qualitatively but gives no
quantitatively useful validity radius. In this it is like the a-priori constants of Remark~\ref{rem:V}. The radius is $\delta_1=0.99\min\{r,\varepsilon(1-\theta_U)/\kappa_R\}\approx2.2\times10^{-11}$, with $\varepsilon=10^{-9}$ chosen against the smallest cash-node gap of the nodes ($3.5\times10^{-7}$) and the node-root sensitivity $\beta R/\mathrm{den}\approx c^3/2$ at high cash,
and with $1-\theta_U\approx0.045$. Of $C_\eta$, $1.2\times10^{13}$ comes from the Lipschitz constant of the backward derivative ($\Pi_vL_V'$) and $7.3\times10^{12}$ from the lottery: the factor $(1-\lambda_U)^{-2}\approx3.9\times10^4$ and the smallest asset cells ($a_1=8.3\times10^{-5}$) in $W_2$. The forward-block constants
$\lambda_U$ and $L_A$ are meaningful in size: $\lambda_U$ exceeds the steady-state rate $\bar\lambda_g\le0.9949414$ of Proposition~\ref{num:W1}(ii) by less than $3\times10^{-6}$, and $L_A\le197.78$ against $1/(1-\bar\lambda_g)\approx197.68$. No total-variation mixing or minorization constant is used anywhere; the one-step slope contraction replaces it.

\paragraph{What is proved and what is not.} Proposition~\ref{prop:HK} proves (H-K$_{\rm grid}$) for this economy at this calibration, under Hypothesis AM and the rounding model of Proposition~\ref{num:W1}. It supplies the two pieces listed after Corollary~\ref{conj:W1}: the backward contraction on a neighbourhood of $v^*$, uniformly over returns near $\Rss$ (Lemma~\ref{lem:HK3}), and the second-order remainder of the time-varying lottery chains, uniformly in $t$ (Lemma~\ref{lem:HK6}). Theorem~\ref{thm:IFT} is stated for any household block with a strict-differentiability modulus, so with Corollary~\ref{conj:W1} it applies to the certified grid economy with $\eta_K(\delta)=C_\eta\delta$, under the rounding model of Appendix~\ref{app:W1} and Hypothesis AM: for all sufficiently small shocks the equilibrium path exists, is unique near $\pss$, and its first-order approximation has an error $O(\varepsilon^2)$. The result is qualitative: the only explicit shock size it gives is the radius above, which is vacuous. Nothing is claimed for the EGM discretization, for other calibrations, or for the continuum economy.
\endgroup

\subsection{Invertibility on $\ell^1$, $\ell^2$ and $\ell^\infty$, and the adapted norm}\label{sec:GEl2}

\paragraph{Notation.} Every operator below is a matrix operator $(Xx)_t=\sum_{u\ge0}X_{tu}x_u$ on sequences indexed by $t,u\ge0$. Write $\|X\|_\infty:=\sup_t\sum_u|X_{tu}|$ (operator norm on $\ell^\infty$), $\|X\|_1:=\sup_u\sum_t|X_{tu}|$ (operator norm on $\ell^1$), and $\|X\|_{e1}:=\sum_{t,u}|X_{tu}|$. Matrices with $\|X\|_p<\infty$ form a Banach algebra $\mathcal M_p$ ($p\in\{1,\infty\}$) under the matrix product, whose sums converge absolutely; ``$X$ is invertible on $\ell^p$'' means that $X$ has a two-sided inverse in $\mathcal M_p$. Let $(Sy)_t=y_{t-1}$ ($y_{-1}:=0$) and $P_0:=e_0e_0^{\top}$, so $S^*S=I$ and $SS^*=I-P_0$. Put
\[
\Delta(A):=A-SAS^*,\qquad\text{i.e.}\quad \Delta(A)_{tu}=\begin{cases}A_{tu}-A_{t-1,u-1}, & t,u\ge1,\\ A_{tu}, & \text{on row $0$ and column $0$.}\end{cases}
\]

\begin{definition}[Adapted norm]\label{def:V}
For a matrix $A$ with $\|A\|_\infty<\infty$,
\[
V(A):=\sup_{t\ge0}\sum_{s\ge0}\Big[\,|A_{t-m,s-m}|+\sum_{j=0}^{m-1}|\Delta(A)_{t-j,s-j}|\,\Big],\qquad m=\min(t,s).
\]
Since $A_{ts}=A_{t-m,s-m}+\sum_{j<m}\Delta(A)_{t-j,s-j}$, $V(A)\ge\|A\|_\infty$.
\end{definition}

\begin{lemma}[Boundary and defect bound]\label{lem:Vbound}
For every matrix $A$, $V(A)\le\sum_s|A_{0s}|+\sum_t|A_{t0}|+\|\Delta(A)\|_{e1}\le\|A\|_\infty+\|A\|_1+\|\Delta(A)\|_{e1}$.
\end{lemma}
\begin{proof}
Fix $t$. For $s\ge t$ the boundary entry is $A_{0,s-t}$, and for $s<t$ it is $A_{t-s,0}$; summed over $s$ these give at most $\sum_s|A_{0s}|+\sum_{t'\ge1}|A_{t'0}|$. The map $(s,j)\mapsto(t-j,s-j)$, $0\le j<\min(t,s)$, is injective, so the remaining terms sum to at most $\|\Delta(A)\|_{e1}$.
\end{proof}

\begin{lemma}[Schur test]\label{lem:schur}
If $\|X\|_1,\|X\|_\infty<\infty$, then $X$ is bounded on $\ell^2$ and $\|X\|_2\le\sqrt{\|X\|_1\|X\|_\infty}$.
\end{lemma}
\begin{proof}
By Cauchy--Schwarz,
\[\Big|\sum_uX_{tu}x_u\Big|^2\le\Big(\sum_u|X_{tu}|\Big)\Big(\sum_u|X_{tu}||x_u|^2\Big)\le\|X\|_\infty\sum_u|X_{tu}||x_u|^2.\] Summing over $t$ gives $\|Xx\|_2^2\le\|X\|_\infty\|X\|_1\|x\|_2^2$.
\end{proof}

\begin{lemma}[Inverse of the shift defect]\label{lem:S3}
Let $D,X\in\mathcal M_1\cap\mathcal M_\infty$ with $DX=XD=I$ and $\|\Delta(D)\|_{e1}<\infty$. Then
\[
\Delta(X)=XP_0-X\Delta(D)SXS^*=P_0X-SXS^*\Delta(D)X,
\]
and $\|\Delta(X)\|_{e1}\le\min\{\|X\|_1,\|X\|_\infty\}+\|X\|_1\|\Delta(D)\|_{e1}\|X\|_\infty$.
\end{lemma}
\begin{proof}
All products below are products in the associative algebra $\mathcal M_\infty$ ($\|\Delta(D)\|_\infty\le\|\Delta(D)\|_{e1}$). Since $\Delta(D)S=DS-SDS^*S=DS-SD$, we have $DS=SD+\Delta(D)S$. Hence $D\,SXS^*=S(DX)S^*+\Delta(D)SXS^*=I-P_0+\Delta(D)SXS^*$, so $D\,\Delta(X)=DX-D\,SXS^*=P_0-\Delta(D)SXS^*$. Multiplying on the left by $X$ gives the first form. Symmetrically, $S^*D=DS^*+S^*\Delta(D)$ gives $SXS^*D=I-P_0+SXS^*\Delta(D)$ and $\Delta(X)D=P_0-SXS^*\Delta(D)$, hence the second form. For matrices, $\|ABC\|_{e1}\le\sum_{k,l}|B_{kl}|\big(\sum_i|A_{ik}|\big)\big(\sum_j|C_{lj}|\big)\le\|A\|_1\|B\|_{e1}\|C\|_\infty$. Also $\|XP_0\|_{e1}=\sum_t|X_{t0}|\le\|X\|_1$, $\|P_0X\|_{e1}=\sum_u|X_{0u}|\le\|X\|_\infty$, $\|SXS^*\|_p\le\|X\|_p$. Apply this to each form and take the smaller bound.
\end{proof}

\begin{theorem}[Invertibility of $DF$ on $\ell^1$, $\ell^2$, $\ell^\infty$ for the grid economy at P0 (computer-assisted, conditional on the rounding model of Appendix~\ref{app:W1})]\label{thm:GEinv}
Let $DF_{t,u}=J_{t,u+1}+m\,\delta_{tu}$ be the P0 Jacobian of the fixed-cash-grid economy of Proposition~\ref{num:W1} ($\gamma=2$, $\beta=24/25$, $R=33/32$, Tauchen-7 income, wage fixed, no government). The proof uses (C1) Lemma~\ref{lem:W11}, the exact lottery identity for the fake-news matrix of this economy, which gives the product bound $|F_{p,q}|\le f_pg_q$ with $f_0=1$, $f_p=\ell_{p-1}$ and $g_q=p_q$ (the majorants enclosed in the computation, extended geometrically beyond the computed horizon $T_c=1000$), and (C2) Lemmas~\ref{lem:window} and~\ref{lem:tail}, which bound, in terms of $f$ and $g$, the part $\rho_N$ of $K=DF-T(a)$ outside the $N$-window, the out-of-band symbol tail $\varepsilon_a$, and the band remainders inside $\eta_N$; these hold under the margins certified in Proposition~\ref{num:W1}.
Then, with all enclosures computed in outward-rounded floating-point interval arithmetic under the rounding model of Appendix~\ref{app:W1}:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item $DF$ is invertible on $\ell^\infty$ and on $\ell^1$, with $\|DF^{-1}\|_\infty\le0.73563$ and $\|DF^{-1}\|_1\le3.5379$, and the two inverses are the same matrix $X$;
\item $DF$ is invertible on $\ell^2$, with inverse $X$ and $\|DF^{-1}\|_2\le\sqrt{\|X\|_1\|X\|_\infty}\le1.6133$;
\item $\|\Delta(DF)\|_{e1}\le267.374$, $V(DF)<\infty$, and $V(DF^{-1})\le701$.
\end{enumerate}
The statement concerns the fixed-cash-grid economy only; the continuum economy is not covered.
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Computer-assisted: outward-rounded floating-point interval arithmetic under the rounding model of Appendix~\ref{app:W1}. (C1) is Lemma~\ref{lem:W11} (with the recursion and the lottery identity of Lemma~\ref{lem:FN}) and (C2) is Lemmas~\ref{lem:window} and~\ref{lem:tail}, all proved in Appendix~\ref{app:W1} under the grid margins (G1)--(G2) certified in Proposition~\ref{num:W1}. Programs: those of Proposition~\ref{num:W1}, then \prog{grid_invertibility_l1_l2/l1_closing.py} and \prog{grid_invertibility_l1_l2/adapted_norm_bound.py}. The bound on $V(DF^{-1})$ is far from sharp (floating-point evaluation on the $1000\times1000$ section gives about $0.07$); only its finiteness is used below. Every displayed number is an upward rounding of an enclosure computed from unrounded enclosures.\par}\smallskip

\begin{proof}
\emph{Step 1 ($\ell^\infty$).} This is Proposition~\ref{prop:W} with the enclosures of Proposition~\ref{num:W1} at $N=300$: $\gamma_T'\le0.090584$, $\kappa_N\le47.097$, $\nu_N\le1.6478$, $\beta_N\le0.72737$, $\rho_N\le0.015426$, $\varepsilon_a\le4.26\times10^{-6}$, $\eta_N\le5.01\times10^{-6}$, so $\beta_N(\rho_N+\varepsilon_a+\eta_N)\le0.011227\le\frac12$ and $\|DF^{-1}\|_\infty\le\beta_N/(1-0.011227)\le0.73563$ (each derived value from unrounded enclosures).

\emph{Step 2 ($\ell^1$).} The proof of Proposition~\ref{prop:W} uses only the following: $\|\cdot\|_p$ is submultiplicative on matrices; $\|P_N\|_p=1$; $\|T(c)\|_p\le\|c\|_W$ for a Toeplitz matrix; the bound $\gamma_T$, which bounds $\|T(\tilde a)^{-1}\|_p$ through an a-posteriori Wiener--Hopf residual in the Wiener norm; and Neumann series. All of these hold for $p=1$ exactly as for $p=\infty$, with column sums in place of row sums. The quantities that depend on $p$ are $\kappa_N$, $\nu_N$, $\rho_N$ and $\eta_N$; the symbol quantities $\gamma_T'$, $\varepsilon_a$ and $\sum_k\mathrm{rad}_k$ do not. The tail term in the bound on $\rho_N$ is the total mass $\sum f_pg_q$ over the index pairs beyond the computed horizon; each such pair enters a given column at most once, so the same number bounds column sums. With the column-sum enclosures at $N=300$ for the same reference operator and the same radius convention,
\[
\begin{gathered}
\gamma_T'\le0.090584,\qquad \kappa_N^{(1)}\le105.99,\qquad \nu_N^{(1)}\le3.5284,\\
\rho_N^{(1)}\le0.033896,\qquad \eta_N^{(1)}\le5.01\times10^{-6},
\end{gathered}
\]
$\beta_N^{(1)}=\gamma_T'(1+\gamma_T'\kappa_N^{(1)}\nu_N^{(1)})\le3.1590$ and $\beta_N^{(1)}(\rho_N^{(1)}+\varepsilon_a+\eta_N^{(1)})\le0.10711\le\frac12$ (from unrounded enclosures). Hence $DF$ is invertible on $\ell^1$ with $\|DF^{-1}\|_1\le\beta_N^{(1)}/(1-0.10711)\le3.5379$ (from unrounded enclosures). (At $N=500$ the same computation gives $0.00059$ and $\|DF^{-1}\|_1\le3.1625$.)

\emph{Step 3 (one inverse).} Let $X_\infty\in\mathcal M_\infty$ and $X_1\in\mathcal M_1$ be the two inverses. The triple sum $\sum_{k,l}|(X_\infty)_{ik}||DF_{kl}||(X_1)_{lj}|$ is at most $\|X_\infty\|_\infty\|DF\|_\infty\|X_1\|_1<\infty$, so by Fubini $X_\infty=X_\infty(DF\,X_1)=(X_\infty DF)X_1=X_1=:X$. Thus $X\in\mathcal M_1\cap\mathcal M_\infty$.

\emph{Step 4 ($\ell^2$).} $\|DF\|_p\le\|a\|_W+\|K\|_{e1}<\infty$ for $p\in\{1,\infty\}$ (Proposition~\ref{prop:GEfred}(b) below), so by Lemma~\ref{lem:schur} both $DF$ and $X$ are bounded on $\ell^2$. The identities $DF\,X=X\,DF=I$ hold on finitely supported vectors, which are dense in $\ell^2$, hence on $\ell^2$. So $DF$ is invertible on $\ell^2$ with inverse $X$, and Lemma~\ref{lem:schur} gives $\|X\|_2\le\sqrt{3.5379\times0.73563}\le1.6133$.

\emph{Step 5 ($\|\Delta(DF)\|_{e1}$).} Inside the computed window $0\le t,u<1000$, each entry of $\Delta(DF)$ is enclosed from the interval enclosure of $DF$: $|DF_{tu}|$ on row and column $0$, and $|DF_{tu}-DF_{t-1,u-1}|$ in the interior (the firm term $m$ cancels there). The window sum is at most $267.3732$. Outside the window, use $J_{t,s}=J_{t-1,s-1}+F_{t,s}$, $J_{0,s}=F_{0,s}$, $J_{t,0}=F_{t,0}$ and (C1). On row $0$, $DF_{0,u}=F_{0,u+1}$, and the terms with $u\ge T_c$ sum to at most $G_{\ge T_c+1}$. On column $0$, $DF_{t,0}=F_{t,1}+F_{t-1,0}$, and the terms with $t\ge T_c$ sum to at most
\[g_1F_{\ge T_c}+g_0F_{\ge T_c-1}\le G_{\ge0}F_{\ge T_c-1}.\] In the interior, $\Delta(DF)_{tu}=F_{t,u+1}$ with $t\ge T_c$ or $u+1\ge T_c+1$, and these sum to at most $G_{\ge0}F_{\ge T_c}+F_{\ge0}G_{\ge T_c+1}$. Here $F_{\ge n}:=\sum_{p\ge n}f_p$ and $G_{\ge n}:=\sum_{q\ge n}g_q$. Since $F_{\ge0}\ge f_0=1$, the tail is at most $2\bar\varepsilon$ with $\bar\varepsilon:=G_{\ge0}F_{\ge T_c-1}+F_{\ge0}G_{\ge T_c+1}\le4.252\times10^{-6}$, the majorant sum that also bounds $\varepsilon_a$. Hence $\|\Delta(DF)\|_{e1}\le267.3732+8.6\times10^{-6}\le267.374$. By Lemma~\ref{lem:Vbound}, $V(DF)\le\|DF\|_\infty+\|DF\|_1+\|\Delta(DF)\|_{e1}<\infty$.

\emph{Step 6 ($V(DF^{-1})$).} By Steps 3 and 5, Lemma~\ref{lem:S3} applies with $D=DF$. By Lemma~\ref{lem:Vbound},
\[
V(X)\le\|X\|_\infty+\|X\|_1+\min\{\|X\|_1,\|X\|_\infty\}+\|X\|_1\|\Delta(DF)\|_{e1}\|X\|_\infty\le700.86\le701 .
\]
\end{proof}

\begin{proposition}[Invertibility on $\ell^2$ from $\ell^\infty$ injectivity]\label{prop:GEfred}
Let $DF=T(a)+K$ with
(a) $\|a\|_W=\sum_k|a_k|<\infty$ and $\mathrm{Re}\,a(\theta)\ge\mu>0$ for all $\theta$, where $a(\theta)=\sum_ka_ke^{ik\theta}$;
(b) $\|K\|_{e1}<\infty$;
(c) $DF$ injective on $\ell^\infty$.
Then $DF$ is invertible on $\ell^2$, and $\|T(a)^{-1}\|_2\le1/\mu$. For the grid economy, (a) holds with $\mu=25.87$ (Proposition~\ref{num:W1}), (b) holds by Lemmas~\ref{lem:W11}, \ref{lem:window} and~\ref{lem:tail} (see the proof), and (c) follows from Theorem~\ref{thm:GEinv}(i); these use the rounding model of Appendix~\ref{app:W1}.
\end{proposition}
\begin{proof}
\emph{$T(a)$ on $\ell^2$.} For finitely supported $x$, put $\hat x(\theta)=\sum_ux_ue^{iu\theta}$. Then
\[\langle T(a)x,x\rangle=\sum_{t,u}a_{t-u}x_u\bar x_t=\frac1{2\pi}\int_{-\pi}^{\pi}a(\theta)|\hat x(\theta)|^2\,d\theta,\]
so $\mathrm{Re}\langle T(a)x,x\rangle\ge\mu\|x\|_2^2$ by Parseval. $T(a)$ is bounded on $\ell^2$ ($\|T(a)\|_2\le\|a\|_W$), so the inequality extends to $\ell^2$. It gives $\|T(a)x\|_2\ge\mu\|x\|_2$, and the same bound for the adjoint, whose quadratic form has the same real part. Hence $T(a)$ is injective with closed range and dense range, so it is invertible with $\|T(a)^{-1}\|_2\le1/\mu$.

\emph{$K$ is compact.} $\|K\|_2\le\|K\|_{e1}$ by Lemma~\ref{lem:schur}. Let $K^{(n)}$ be $K$ with all entries outside $[0,n)^2$ set to $0$. Then $\|K-K^{(n)}\|_2\le\sum_{(t,u)\notin[0,n)^2}|K_{tu}|\to0$, so $K$ is a norm limit of finite-rank operators and is therefore compact.

\emph{Fredholm alternative.} $DF=T(a)\,(I+T(a)^{-1}K)$, and $T(a)^{-1}K$ is compact on $\ell^2$. By the Riesz--Schauder theory, $I+T(a)^{-1}K$ is invertible as soon as it is injective. Since $\ell^2\subset\ell^\infty$, and the action of $DF$ on $\ell^2$ is the restriction of its action on $\ell^\infty$ (same absolutely convergent row sums), (c) makes $DF$, and hence $I+T(a)^{-1}K$, injective on $\ell^2$. So $DF$ is invertible on $\ell^2$.

\emph{Verification of (b) for the grid economy.} The window lemma gives
\[K_{t,u}=-\sum_{i>\min(t,s)}F_{(t-s)^++i,\,(s-t)^++i},\qquad s=u+1.\] For a fixed pair $(p,q)$, $F_{p,q}$ occurs at most $\min(p,q)$ times in $\sum_{t,u}|K_{tu}|$: if $p\ge q$, then $i=q$ and $1\le s<q$; if $p<q$, then $i=p$ and $0\le t<p$. By (C1),
\[\|K\|_{e1}\le\sum_{p,q}\min(p,q)f_pg_q\le G_{\ge0}\sum_pp\,f_p<\infty,\]
because $f_p$ decays geometrically beyond $T_c$.
\end{proof}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} This route gives invertibility on $\ell^2$ without a number. It uses only $\ell^\infty$ injectivity, the certified lower bound on $\mathrm{Re}\,a$, and summability of $K$. It is independent of the $\ell^1$ computation in Theorem~\ref{thm:GEinv}, which supplies the explicit bounds.\par}\smallskip

\paragraph{The invertibility hypothesis of Conjecture~\ref{thm:stochGE}.} A proof of Conjecture~\ref{thm:stochGE} would use the deterministic aligned Jacobian through its adapted extension $(\mathcal A h)_t=\sum_{j\le t}\sum_{s\ge j}A_{t-j,s-j}\Delta_jh_s$ on bounded adapted processes, where the aggregate shocks $\zeta_1,\zeta_2,\dots$ are i.i.d., $\zeta^j:=(\zeta_1,\dots,\zeta_j)$ is the history revealed by date $j$ ($\zeta^0$ is trivial, so $\mathbb E[\cdot|\zeta^0]=\mathbb E$), a process $h=(h_s)_{s\ge0}$ is adapted if each $h_s$ is a function of $\zeta^s$, and $\|h\|:=\sup_s\sup_{\zeta^s}|h_s|$; and $\Delta_jh_s=\mathbb E[h_s|\zeta^{j}]-\mathbb E[h_s|\zeta^{j-1}]$ for $1\le j\le s$, $\Delta_0h_s=\mathbb E h_s$, and $\Delta_jh_s=0$ for $j>s$. Three facts about $\mathcal A$ are needed.
\begin{itemize}
\item $\|\mathcal A\|\le V(A)$. This follows from Abel summation: $\sum_{j\le m}A_{t-j,s-j}\Delta_jh_s=A_{t-m,s-m}\mathbb E[h_s|\zeta^m]+\sum_{j<m}\Delta(A)_{t-j,s-j}\mathbb E[h_s|\zeta^j]$.
\item $\mathrm{adapted}(AB)=\mathcal A\mathcal B$ for $A,B\in\mathcal M_\infty$, and $\mathrm{adapted}(I)=\mathrm{id}$. This follows from uniqueness of the innovation decomposition; absolute convergence holds because $|\Delta_jh_s|\le2\|h\|$.
\item Hence, if $D,X\in\mathcal M_\infty$, $DX=XD=I$ and $V(D),V(X)<\infty$, then $\mathcal D$ is invertible on adapted processes with $\mathcal D^{-1}=\mathrm{adapted}(X)$ and $\|\mathcal D^{-1}\|\le V(X)$.
\end{itemize}
None of these steps uses $\ell^2$. The invertibility hypothesis of Conjecture~\ref{thm:stochGE} can therefore be stated as
\begin{quote}
\textbf{(H-DF$_V$)}\ \ $DF$ is invertible on $\ell^\infty$ and $\Gamma_\sigma:=V(DF^{-1})<\infty$ (Definition~\ref{def:V}),
\end{quote}
where $DF$ is the aligned deterministic Jacobian of the closure, which for P0 is the matrix of this section; $V(DF)<\infty$ is part of the structure of the household block. Invertibility on $\ell^2$ is a consequence, not a hypothesis.

\begin{corollary}[(H-DF$_V$) for the grid economy (computer-assisted, conditional on the rounding model of Appendix~\ref{app:W1})]\label{cor:GEV}
The P0 Jacobian $DF$ of the fixed-cash-grid economy satisfies (H-DF$_V$) with $\Gamma_\sigma\le701$. It is also invertible on $\ell^1$ and $\ell^2$, with the bounds of Theorem~\ref{thm:GEinv}.
\end{corollary}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} This establishes the invertibility hypothesis of Conjecture~\ref{thm:stochGE} for the grid economy's Jacobian; the proof uses Lemmas~\ref{lem:W11}, \ref{lem:window} and~\ref{lem:tail} through Theorem~\ref{thm:GEinv}. It does not prove Conjecture~\ref{thm:stochGE} for the grid economy: its household-block hypotheses are stated for the continuum model, and their grid analogues (policy differentiability, no distribution point on a node) are established here only through the margins of the computation, not as a stochastic household-block theorem. The continuum economy is not covered.\par}\smallskip

\begin{conjecture}[Stochastic first order (conditional on (H-DF$_V$); not proved here)]\label{thm:stochGE}
Assume (A1)--(A4), (A5$^-$) and (N); let the aggregate shocks be i.i.d.\ with finitely many values, each of positive probability, and scaled by $\sigma>0$; let the aggregate block $G$ be lag-only (at each date it depends only on current and past aggregates and prices) with Lipschitz derivative; and assume (H-DF$_V$) (Section~\ref{sec:GEl2}; $\Gamma_\sigma=V(DF^{-1})\ge\|DF^{-1}\|_\infty$). Then the first-order (certainty-equivalent) path $\sigma\,\mathcal D^{-1}z$, where $\mathcal D$ is the adapted extension of $DF$ (Section~\ref{sec:GEl2}) and $z$ is the bounded adapted process through which the shocks enter the equilibrium conditions, approximates the stochastic equilibrium path with an error $o(\sigma)$ in the sup norm over histories, and $O(\sigma^2)$ under (M$_1$).
\end{conjecture}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} No proof is given in this paper. What is proved is the operator part: if $DF$ is invertible on $\ell^\infty$ with $V(DF),V(DF^{-1})<\infty$, its adapted extension is invertible on bounded adapted processes with $\|\mathcal D^{-1}\|\le V(DF^{-1})$ (Section~\ref{sec:GEl2}), and for the grid economy $V(DF^{-1})\le701$ (Corollary~\ref{cor:GEV}). The household-block hypotheses of the conjecture are stated for the continuum model, and for the grid economy they are not established as a stochastic statement. Here $DF$ is the aligned Jacobian $G_KJ'+G_p$, which for P0 is $DF_{t,u}=J_{t,u+1}+m\,\delta_{tu}$ (pairing $K_{t+1}\leftrightarrow R_{t+1}$, $R_0$ predetermined), the matrix of Section~\ref{sec:W1}.\par}\smallskip

\subsection{Extension: the $\tau$-Huggett convention (conditional)}
Here $DF$ is the Jacobian of $K_{t+1}\leftrightarrow R_{t+1}$ with date-0 clearing and $\tau_t=(R_t-1)B$, $B>0$. Corollary~\ref{conj:W1} does not concern this convention.

\begin{proposition}[Continuous income (conditional on (H-DF) and (H-$\Gamma$))]\label{prop:GEtau}
In the class of Theorem~\ref{thm:A}, let $F$ be formed as in Theorem~\ref{thm:IFT} with a linear aggregate block $G$, $\|G_K\|\le1$, and with the tax $\tau_t=(R_t-1)B$ entering the household price path as in the cash-shifting extension of Theorem~\ref{thm:A}, so that $\eta_F(\delta)\le C_K\delta$. Assume (H-DF) and (H-$\Gamma$) ($\Gamma$ locally bounded in parameters). For $|\varepsilon|\|z\|\le\delta_2/(2\Gamma)$, $\delta_2:=\min\{\delta_1/2,1/(2\Gamma C_K)\}$, there is a unique $R(\varepsilon)\in\overline B(\Rss,\delta_2)$ with $F(R(\varepsilon))=\varepsilon z$, $\|R(\varepsilon)-\Rss\|\le2\Gamma|\varepsilon|\|z\|$ and
\[
\|R(\varepsilon)-\Rss-\varepsilon DF^{-1}z\|\le4\Gamma^3C_K\varepsilon^2\|z\|^2.
\]
The constant $4\Gamma^3C_K$ of this \emph{upper bound} and $1/\delta_2$ are locally bounded if and only if $\Gamma$ is (since $C_K$ and $1/\delta_1$ are continuous and positive). No such equivalence is claimed for the true GE remainder.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Neither (H-DF) nor (H-$\Gamma$) is proved for this convention. The same statement holds for zero net supply ($b<0$, $B=0$).\par}\smallskip

\section{Genericity of (N)}\label{sec:gen}
\begin{theorem}[Genericity of (N)]\label{thm:N}
Assume (A1)--(A4) and (A5$^-$). On any open set $\Theta$ of parameter vectors whose coordinates include $\beta$ (Appendix~\ref{app:N}), the set of parameters at which an atom of $\muss$ lies on $\cB$ is Lebesgue-null and meagre; for fixed non-$\beta$ coordinates it is countable. Moreover the set of Huggett economies with an exogenous bond supply $B$ that does not enter household budgets (coordinates: household parameters and $B$; equilibrium condition $A(R;\theta_h)=B$), and the set of Aiyagari economies (household parameters, $b/w$, $\alpha$, $Z$, $\delta$; Cobb--Douglas technology), having at least one stationary equilibrium in the parametrized region at which (N) fails are null and meagre (multiplicity allowed), and the region of Aiyagari equilibria considered is open. The $\tau$-Huggett convention of Section~\ref{sec:GE} and the zero-net-supply Huggett economy are not covered.
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in full in Appendix~\ref{app:N} (Lemmas~\ref{lem:N0} and~\ref{lem:N3}), under (A5$^-$), with no stochastic-dominance assumption, on the whole parameter set. The stationary-law inputs are the uniform minorization of Lemma~\ref{lem:Hmu} and standard facts on uniformly ergodic chains; they are not claimed as a contribution of this paper. Removing $P(e_1,e_1)>0$ is open. Rion (2026, discussion of Assumption~1) remarks, informally, that a violation of his no-atom-on-the-kink clause takes one of countably many knife-edge coincidences, removed by perturbing the calibration; Theorems~\ref{thm:NU}(b) and~\ref{thm:N} make this precise for the CRRA block.\par}\smallskip
\section{Persistent income: a conditional AR(1) theorem and a Tauchen-to-AR(1) bridge}\label{sec:bridge}

\paragraph{Setting (truncated, renormalized AR(1)).} Log income $z_t\in[-\bar z,\bar z]$ with transition density $p_z(z,z')=\phi((z'-\rho z)/s)/(sZ(z))$, $s=\sigma_z\sqrt{1-\rho^2}$, $Z(z)$ the normalizer; $e=e^z/m_\infty$ with $m_\infty:=\E_{\pi_\infty}[e^z]$ the stationary mean, so that mean income is one. Calibration: $\beta=0.96$, $R=0.99/0.96$, $w=1$, $b=0$, $\gamma=2$, stationary s.d.\ $0.2$, $\bar z=0.6$. \textbf{(T)} (transversality of the kink curve): $|\hat a^{*\prime}_{\rm ss}(e)|\ge s_T>0$ whenever $\hat a^*_{\rm ss}(e)\ge b-\eta_T$.

\paragraph{Units.} (T) is stated in $e$-units: $s_T$ bounds $|d\hat a^*/de|$, and $\eta_T$ is in asset units. The same condition in $z$-units, written (T$_z$), bounds $|d\hat a^*/dz|=e\,|d\hat a^*/de|$ (since $de/dz=e$), with $s_{T,z}$ computed pointwise from $s_T$ by this factor. At the calibration and $\rho=0.9$ the floating-point margins are $0.075$ in $e$-units and $0.0524$ in $z$-units (numerical; \prog{transversality/elayer_float.py}). Unless marked (T$_z$), all (T) numbers below are in $e$-units.

\begin{lemma}[Kernel regularity]\label{lem:KAR}
With $Z_{\min}:=\min_{z\in[-\bar z,\bar z]}Z(z)$ (attained at $z=\pm\bar z$), $\bar P:=\sup p(e,e')\le1/(s\sqrt{2\pi}Z_{\min}e_{\rm lo})$ and $P_1:=\sup_e\|\partial_ep(e,\cdot)\|_1\le\rho/(se_{\rm lo})$.
\end{lemma}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in Appendix~\ref{app:bridge} (Brascamp--Lieb for the truncated normal).\par}\smallskip

\begin{lemma}[Low persistence implies (T)]\label{lem:rhoT}
Let $\rho\ge0$, $p:=(\gamma+1)/\gamma$, $\bar E:=\sup_{z\in Z}\E_z[\bar e']$,
$r(C):=\bigl(1+(w(e_{\rm hi}-e_{\rm lo})+2\bar zC)/c_{\rm lo}\bigr)^{\gamma}$,
$Q(r):=\max_{1\le t\le r}\bigl[1+(r^p-1)(t-1)/(r-1)\bigr]/t^p$ for $r>1$ ($Q(1):=1$),
$k(C):=\rho(\beta R)^{-1/\gamma}Q(r(C))$ and $F(C):=k(C)\,(w\bar E+C)$.
Suppose that some $\bar C\ge0$ satisfies $F(\bar C)\le\bar C$. Then the kink cash
$c^*(z)=(u')^{-1}(H(b,z))$ satisfies $0\le c^{*\prime}(z)\le k(\bar C)\,(w\E_z[\bar e']+\bar C)$, and (T) holds
on all of $Z$, with any $\eta_T$, whenever
\[
s_T:=\min_{z\in Z}\frac{w\bar e'(z)-k(\bar C)\,(w\E_z[\bar e']+\bar C)}{R\,\bar e(z)}>0\qquad(e\text{-units});
\]
the same minimum without the factor $1/\bar e(z)$ is the margin in $z$-units.
\end{lemma}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in Appendix~\ref{app:bridge} (for $\rho\ge0$), with the household lemmas transferred to the AR(1) kernel in Lemma~\ref{lem:AR0}. At the calibration (with $\bar e=e^z$, which is allowed since $b=0$ and the margin in $e$-units is scale-free), a ball-arithmetic evaluation (python-flint) over a cover of $[0,0.168]$ by $84$ intervals of width $0.002$ certifies $F(\bar C)<\bar C$ and $s_T\ge0.0089$ ($e$-units) for every $\rho\in[0,0.168]$ (computer-assisted; \prog{low_persistence/threshold_certificate.py}, run over the cover by \prog{low_persistence/threshold_cover.py}; saved output \prog{outputs/threshold_cover.txt}); the floating-point threshold is $\rho_T\approx0.1688$, and $s_T\approx0.228$ ($e$-units) at $\rho=0.15$ (numerical; \prog{low_persistence/threshold_float.py}). This is far below $\rho=0.9$.\par}\smallskip

\begin{theorem}[Linearization for truncated AR(1) income (conditional on (T))]\label{thm:AR}
Assume (A1), (A3), (A4) (with $e_1$ read as $e_{\rm lo}$) in partial equilibrium, the kernel above, and (T). Then for $p^1,p^2\in B(\pss,\delta)$, $\delta\le\delta_0:=\min\{r_\theta,\eta_T/(2c_*),\min(s_T,\eta_T)/(2C_T)\}$ (with $\delta_0$ also small enough that $\beta(R_{\max}/R_{\min})^3\lambda_U^3<1$ on $B(\pss,\delta_0)$), and any initial law under which $e_0$ given $a_0$ has density $\le\bar P$:
$\sup_t|\cK_t(p^1)-\cK_t(p^2)-(J(p^1-p^2))_t|\le C^M_K\delta\|p^1-p^2\|$, with explicit constants.
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved under (T) in Appendix~\ref{app:bridge} (Lemma~\ref{lem:AR0} transfers the household lemmas to the AR(1) kernel; Lemma~\ref{lem:AR5} removes secondary kinks; the rest is the proof of Theorem~\ref{thm:A} with the band bound of Lemma~\ref{lem:AR1}). At the calibration of this section, (T) holds for every $\rho\in[0,0.168]$ by Lemma~\ref{lem:rhoT} and the computer-assisted evaluation in its scope note. At $\rho=0.9$, (T) is established for one economy (normalization $S$ in place of $m_\infty$) by the computer-assisted Proposition~\ref{prop:Tcert}, with $s_T\ge0.041435$ in $e$-units (floating-point margin $0.075$); likewise at $\rho=0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$ by Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97} ($s_T\ge0.046278$, $0.036987$, $0.027703$, $0.018346$, $0.007769$, $0.006325$), and is not established at any other value of $\rho$ above $0.168$ (in particular not at $\rho=0.91$ and not for $\rho$ in an interval). \emph{The constants are explicit but not quantitatively useful}: with the formulas of Appendix~\ref{app:A} at the calibration and $\rho=0.9$ (in the limit of a small radius in (A4)), $C_1\approx1.84\times10^{16}$, so $r_\theta\approx1.42\times10^{-17}$ and $\delta_0\le r_\theta$ (interval evaluation of the formulas at (A4) radius $10^{-12}$; at radius $10^{-4}$, $C_1\approx2.15\times10^{16}$ and $r_\theta\approx1.22\times10^{-17}$; \prog{ar1_constants/text_constants.py}, saved output \prog{outputs/text_constants.txt}; consistent with the bound $C_1\le2.63\times10^{16}$ of Step~9 of the proof of Theorem~\ref{thm:B}, \prog{bridge_constants/cstar_bound.py}); the radius is limited by the a-priori constants of Lemma~\ref{lem:Hpath}, not by (T). We do not prove that the set of parameters at which (T) holds is open.\par}\smallskip

\begin{proposition}[(T) at $\rho=0.9$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} Consider the economy with the continuous truncated AR(1) kernel of this section (not Tauchen-7) at $\rho=9/10$, stationary s.d.\ $0.2$ (so $s=\sqrt{19}/50$) and $\bar z=3/5$, with $\beta=24/25$, $R=33/32$ ($\beta R=99/100$), $\gamma=2$, $w=1$, $b=0$, and income $e(z)=e^z/S$, where the fixed binary64 constant $S=1.0194678658818161$ replaces $m_\infty$ (it is not claimed to equal $m_\infty$). Under the arithmetic model of Hypothesis F (Section~\ref{sec:Tcert}), (T) holds at the stationary solution with $\eta_T=\infty$, $N_T=1$ and
\[
s_T\ge0.041435\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.029379\ \ (z\text{-units}),
\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$. The certified global Coleman residual of the stored approximation $\hat\xi$ is at most $8.438\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le8.438\times10^{-3}$ (Proposition~\ref{prop:Pres}).
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proof in Section~\ref{sec:Tcert}. (i) $\xi_{\rm ss}$ is the fixed point of the Coleman operator on the class $\mathcal B_T$ of bounded continuous functions nonincreasing in cash $m$, and it is the household's optimal marginal utility: by Lemma~\ref{lem:AR0}(c) the optimal policy $c^*$ is the fixed point of time iteration; $u'(c^*)$ restricted to $D$ is bounded ($c^*\ge we(-\bar z)$ there, by Lemma~\ref{lem:Hpol}(b) transferred by Lemma~\ref{lem:AR0}(c)), nonincreasing in $m$, and jointly continuous ($c^*$ is $1$-Lipschitz in cash, and Lipschitz in $z$ uniformly on every bounded set of cash, by Step~3 of the proof of Lemma~\ref{lem:rhoT} applied to the fixed point as in Step~3 of the proof of (B2) of Theorem~\ref{thm:B}, with $c_{\rm hi}$ replaced by a bound on consumption at the next-period cash reachable from that set); so $u'(c^*)\in\mathcal B_T$ is a fixed point of $T$, and by uniqueness in $\mathcal B_T$ (Lemma~T1(d)) it equals $\xi_{\rm ss}$. (ii) Hypothesis F (binary64 operations, summation bounds, ball arithmetic for transcendental functions, and the implementation) is assumed, not verified; it is part of the statement. Nothing is claimed for Tauchen-7, for other parameter values, or for $\beta$ in an interval; for $\rho\ne0.9$ see Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97}, which cover only $\rho=0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$. The hypothesis (T) of Theorem~\ref{thm:AR} therefore holds for this economy. We do not use this certificate in Theorem~\ref{thm:B}: the $e$-unit margin does not depend on the normalization, but (B4) concerns good $\beta$, which are dense but not identified at the calibration.\par}\smallskip

\begin{center}\small
\begin{tabular}{l*{7}{c}}
\toprule
$\rho$ & 0 & .2 & .4 & .6 & .8 & .9 & .98\\
\midrule
$\min|d\hat a^*/de|$ & .970 & .765 & .564 & .413 & .194 & .075 & .0079\\
\bottomrule
\end{tabular}\\[2pt]
Numerical result: (T) margins in $e$-units at the calibration (floating point, not a proof; \prog{ar1_constants/margin_float.py}).
\end{center}

\subsection{Proof of Proposition~\ref{prop:Tcert} (computer-assisted)}\label{sec:Tcert}
This subsection is self-contained. Lemmas T1--T10 use their own notation: $T$ is the Coleman operator below, $D$ its domain and $\mathcal B_T$ its class of functions (not the backward kink set $\cB$). Lemmas T1--T4, T6, T8 and T10 are proved in full; Lemmas T5, T5$'$, T7, T7$'$ and T8$'$ combine proved enclosures with exact or outward-rounded checks of the stored data; Lemma T9 and Hypothesis F state the arithmetic model the computation assumes (Lemma T9 is an assumption, part of Hypothesis F, not a lemma).
\begingroup\sloppy
\paragraph{Model (continuous truncated AR(1) kernel, stationary sd $0.2$; not Tauchen-7).}
$\beta=24/25$, $R=33/32$ (so $\beta R=99/100$), $u(c)=-c^{-1}$ ($\gamma=2$; $u'(c)=c^{-2}$, $(u')^{-1}(x)=x^{-1/2}$), $w=1$, $b=0$.
$z\in Z:=[-\bar z,\bar z]$, $\bar z=3/5$; $p(z,z')=\varphi\big((z'-\rho z)/s\big)\big/\big(s\,\mathcal Z(z)\big)$ on $Z$,
$\rho=9/10$, $s=\sqrt{19}/50$, $\mathcal Z(z)=\Phi((\bar z-\rho z)/s)-\Phi((-\bar z-\rho z)/s)>0$, so $p>0$ is $C^\infty$ on $Z\times Z$,
$\int_Zp(z,z')dz'=1$, $\bar p:=\sup p<\infty$. Income $e(z)=e^{z}/\mathrm{SCALE}$ with the stated constant $\mathrm{SCALE}=1.0194678658818161$
(a binary64 number; not claimed to equal $E_\pi e^z$); $e$ is increasing, $e(-\bar z)\in[0.53833,0.53834]$. Cash $m=Ra+we(z)$ with $a\ge b$.
Domain $D=\{(m,z):z\in Z,\ m\ge we(z)\}$; it is forward invariant: for $a'\ge b$, $(Ra'+we(z'),z')\in D$ for every $z'$.
For $\xi:D\to[0,\infty)$ put $H_\xi(a,z):=\beta R\int_Z\xi(Ra+we(z'),z')\,p(z,z')\,dz'$ ($a\ge b$).
\emph{Class $\mathcal B_T$}: bounded continuous $\xi:D\to[0,\infty)$, nonincreasing in $m$ for each $z$ (sup norm; a complete metric space).
For $\xi\in\mathcal B_T$, $(m,z)\in D$ and $x\ge u'(m-b)$ let
$\varphi_\xi(x):=\max\{u'(m-b),\,H_\xi(m-(u')^{-1}(x),z)\}$ (note $a=m-x^{-1/2}\ge b$).
The \emph{Coleman operator} is $T\xi(m,z):=$ the solution $x\ge u'(m-b)$ of $x=\varphi_\xi(x)$ (Lemma T1: it exists and is unique).

\paragraph{Lemma T1 (Co: the Coleman operator is a $\beta R$-contraction on $\mathcal B_T$).}
(a) $T$ is well defined and maps $\mathcal B_T$ into $\mathcal B_T$; (b) $\xi^1\le\xi^2\Rightarrow T\xi^1\le T\xi^2$; (c) $\|T\xi^1-T\xi^2\|_\infty\le\beta R\|\xi^1-\xi^2\|_\infty$;
(d) $T$ has a unique fixed point $\xi_{ss}\in\mathcal B_T$, $\xi_{ss}\ge u'(m-b)>0$, and for every $\hat\xi\in\mathcal B_T$:
$\|\hat\xi-\xi_{ss}\|_\infty\le\|T\hat\xi-\hat\xi\|_\infty/(1-\beta R)=100\,\|T\hat\xi-\hat\xi\|_\infty$.
\emph{Proof.} Fix $\xi\in\mathcal B_T$ and $(m,z)\in D$ and write $H=H_\xi(\cdot,z)$.
\emph{Properties of $H$.} The integrand $\xi(Ra+we(z'),z')p(z,z')$ is continuous in $(a,z)$ for each $z'$ and bounded by $\|\xi\|_\infty\bar p$, so $H_\xi$
is jointly continuous (dominated convergence; $Z$ is compact). $H_\xi$ is nonincreasing in $a$ ($\xi$ is nonincreasing in $m$ and $Ra+we(z')$ increases in $a$),
$0\le H_\xi\le\beta R\|\xi\|_\infty$, and $|H_{\xi^1}-H_{\xi^2}|\le\beta R\|\xi^1-\xi^2\|_\infty\int_Zp=\beta R\|\xi^1-\xi^2\|_\infty$.
\emph{(a) Existence/uniqueness.} $\varphi_\xi$ is continuous and nonincreasing in $x$ ($a=m-x^{-1/2}$ increases with $x$), so $\psi(x):=x-\varphi_\xi(x)$ is continuous and strictly
increasing, with $\psi(x)-\psi(y)\ge x-y$ for $x>y$ (because $\varphi_\xi$ is nonincreasing), $\psi(u'(m-b))=u'(m-b)-\max\{u'(m-b),H(0)\}\le0$ and $\psi(x)\to\infty$.
Hence $\psi$ has exactly one zero $x\ge u'(m-b)$. \emph{Range:} $0<u'(m-b)\le T\xi\le\max\{u'(m-b),\beta R\|\xi\|_\infty\}$, bounded on $D$ because $m\ge we(z)\ge we(-\bar z)>0$.
\emph{Monotone in $m$:} write $c=x^{-1/2}$ and $g(c;m):=c^{-2}-\max\{u'(m-b),H(m-c)\}$ for $0<c\le m-b$; $g$ is strictly decreasing in $c$ and
nondecreasing in $m$ (both $u'(m-b)$ and $H(m-c)$ are nonincreasing in $m$); the root $c_{new}(m)$ of $g$ satisfies: for $m_1<m_2$, $g(c_{new}(m_1);m_2)\ge g(c_{new}(m_1);m_1)=0$,
so $c_{new}(m_2)\ge c_{new}(m_1)$, i.e.\ $T\xi$ is nonincreasing in $m$. \emph{Continuity:} $g$ is jointly continuous in $(c,m,z)$; roots stay in a compact subset of $(0,\infty)$
(for $c<c_0:=(\max\{(we(-\bar z))^{-2},\beta R\|\xi\|_\infty\}+1)^{-1/2}$ one has $g>0$), and every limit point of roots at $(m_n,z_n)\to(m,z)$ is a zero of $g(\cdot;m,z)$, hence the root; so $T\xi$ is continuous.
\emph{(b)} If $\xi^1\le\xi^2$ then $H_{\xi^1}\le H_{\xi^2}$, $\varphi_{\xi^1}\le\varphi_{\xi^2}$, and with $x_i=T\xi^i$: $\psi_2(x_1)=x_1-\varphi_2(x_1)\le x_1-\varphi_1(x_1)=0=\psi_2(x_2)$, so $x_1\le x_2$ by monotonicity of $\psi_2$.
\emph{(c)} Let $\delta=\|\xi^1-\xi^2\|_\infty$, $x_i=T\xi^i(m,z)$, and say $x_1\ge x_2$. Since $\varphi_1$ is nonincreasing and $\max$ is 1-Lipschitz,
$x_1=\varphi_1(x_1)\le\varphi_1(x_2)\le\varphi_2(x_2)+\beta R\delta=x_2+\beta R\delta$. The case $x_2\ge x_1$ is symmetric.
\emph{(d)} $\mathcal B_T$ is complete and $\beta R=0.99<1$, so Banach's theorem gives the unique fixed point, and $\xi_{ss}=T\xi_{ss}\ge u'(m-b)>0$. For $\hat\xi\in\mathcal B_T$,
$\|\hat\xi-\xi_{ss}\|\le\|\hat\xi-T\hat\xi\|+\|T\hat\xi-T\xi_{ss}\|\le\|\hat\xi-T\hat\xi\|+\beta R\|\hat\xi-\xi_{ss}\|$. $\square$
(The identification of $\xi_{ss}$ with the marginal utility of the optimal stationary policy is shown in the scope note of Proposition~\ref{prop:Tcert}, from Lemma~\ref{lem:AR0}; cf.\ Ma, Stachurski and Toda (2020). Only the fixed-point property is used below.)

\paragraph{Lemma T2 (Co-R: the Euler residual dominates the Coleman residual; standard, cf.\ Santos, 2000).}
Let $\hat\xi=u'(\hat c)\in\mathcal B_T$ with $0<\hat c(m,z)\le m-b$ and put
$\rho_E(m,z):=u'(\hat c)-\max\{u'(m-b),H_{\hat\xi}(m-\hat c,z)\}$. Then $|T\hat\xi-\hat\xi|\le|\rho_E|$ pointwise on $D$.
\emph{Proof.} With $\hat x=u'(\hat c)\ge u'(m-b)$ we have $\rho_E=\psi(\hat x)$, and $\psi(x^*)=0$ for $x^*=T\hat\xi$. By Lemma T1(a),
$|\psi(\hat x)-\psi(x^*)|\ge|\hat x-x^*|$. $\square$

\paragraph{Lemma T3 (branch-free residual).} Under Lemma T2, with $D_2(m,z):=u'(\hat c)-H_{\hat\xi}(m-\hat c,z)$:
$|\rho_E|\le|D_2|$. \emph{Proof.} $\hat c\le m-b$ gives $u'(\hat c)\ge u'(m-b)$, so $\rho_E=\min\{u'(\hat c)-u'(m-b),D_2\}$
with the first entry $\ge0$; hence $\rho_E\in[\min(D_2,0),\max(D_2,0)]$. $\square$

\paragraph{Lemma T4 (constrained region is one-dimensional).} If $\hat c(m,z)=m-b$ for $m\le M_0(z)$ (the kink-aligned
interpolant, $C_0=M_0$), then for $(m,z)\in D$ with $m\le M_0(z)$: $|\rho_E(m,z)|=\max\{0,H(0,z)-u'(m-b)\}\le|\rho_E(M_0(z),z)|$.
\emph{Proof.} There $a=m-\hat c=b$, so $\rho_E=-\max\{0,H(b,z)-u'(m-b)\}$, and $u'(m-b)\ge u'(M_0-b)$. $\square$

\paragraph{Lemma T5 (kink-aligned interpolant; (TH1)--(TH3)).} Let $(Z_j)$, $(A_k)$ with $A_0=b$ be the stored grids and
$M_{jk}=A_k+C_{jk}$ (stored doubles, taken as exact data). Define on $z\in[Z_j,Z_{j+1}]$, $t=(z-Z_j)/(Z_{j+1}-Z_j)$: $M(z,\lambda),C(z,\lambda)$ linear in $t$ and
piecewise linear in $\lambda\in[0,n_a-1]$; $\hat c(m,z)=m-b$ for $m\le M(z,0)$, $\hat c(M(z,\lambda),z)=C(z,\lambda)$ with $\hat c$ linear in $m$ between consecutive knots, and linear
extension with the last slope $\sigma(z)=\Delta C/\Delta M$ (last knot interval) beyond $M(z,n_a-1)$; constant extension in $z$ on $[-\bar z,Z_0)$ and
$(Z_{n_z-1},\bar z]$. Suppose $M_{j,k}<M_{j,k+1}$, $C_{j,k}<C_{j,k+1}$, $C_{jk}\le M_{jk}$, $C_{j0}=M_{j0}$ for all $j,k$ (exact
comparisons of doubles; verified for the stored centre) and $\min_jM_{j0}=0.59342\ldots>0.53834$. Then (TH2) $\hat c$ is continuous on $D$ and nondecreasing in $m$;
(TH3) $\hat c\le m-b$; (TH1) $\hat c\ge we(-\bar z)>0$ on $D$, so $\hat\xi=u'(\hat c)\in\mathcal B_T$; and on the curve
$m-\hat c=A(\lambda)+\Delta(z,\lambda)$ with
$|\Delta|\le\bar\delta:=\max_{j,k}|M_{jk}-C_{jk}-A_k|$ (the stored $M_{jk}$ is a rounded sum $A_k+C_{jk}$; $\bar\delta\le9.095\times10^{-13}$ for the stored centre, computed with outward rounding; $\Delta(z,0)=0$ since $C_{j0}=M_{j0}$).
\emph{Proof.} Convex combinations preserve the strict orderings, $C\le M$ and $C_0=M_0$, so $M(z,\cdot)$ and $C(z,\cdot)$ are strictly increasing and continuous in $(z,\lambda)$ and $\hat c$ is continuous in $(m,z)$
(including across the kink, where $\hat c=m=M(z,0)=C(z,0)$, and across the last knot). Between consecutive knots $\hat c$ has slope $\Delta C/\Delta M>0$ and equals $m$ (slope 1) below the kink, so $\hat c$ is nondecreasing: (TH2).
(TH3): below the kink $m-\hat c=0$; between knots $m-\hat c$ is linear in $m$ with end values $M-C\ge0$; beyond the last knot $m-\hat c=(M_{last}-C_{last})+(1-\sigma)(m-M_{last})\ge0$ because $\sigma\le1$ (Lemma T8$'$(iv)).
(TH1): on $m\le M(z,0)$, $\hat c=m\ge we(z)\ge we(-\bar z)$ for $(m,z)\in D$; for $m>M(z,0)$, $\hat c\ge C(z,0)=M(z,0)\ge\min_jM_{j0}>0.53834\ge we(-\bar z)$. The statement on $\Delta$ is the interpolation of $M-C-A$, which vanishes at $k=0$. $\square$
\paragraph{Lemma T5$'$ (end slivers in $z$).} For $z\in[-\bar z,Z_0)$ (width $<10^{-16}$) and
all $m$: $|D_2(m,z)|\le|D_2(m,Z_0)|+10^{-13}$; likewise at $Z_{n_z-1}$. \emph{Proof.} $\hat c$ is constant in $z$ there, so $a=m-\hat c$ is the same;
$|H(a,z)-H(a,Z_0)|\le|z-Z_0|\,\beta R\sup\hat\xi\,\sup_z\int|\partial_zp|$, with $\hat\xi\le e(-\bar z)^{-2}<3.46$ and
$\int_Z|\partial_zp|\le(\rho/s)\,2\sqrt{2/\pi}/\min\mathcal Z<23$ (as $\mathcal Z\ge\min(\mathcal Z(\bar z),\mathcal Z(-\bar z))>0.75$). $\square$

\paragraph{Lemma T6 (cell enclosure).} On a cell $Q=[\lambda_0,\lambda_1]\times[z_a,z_b]$ inside one node interval with centre
$(\lambda_c,z_c)$: $D_2(Q)\subset D_2(\lambda_c,z_c)+[\partial_\lambda D_2](Q)\,[-h_\lambda,h_\lambda]+[\partial_z D_2](Q)\,[-h_z,h_z]$,
where, with $a(\lambda,z)=A(\lambda)+\Delta(z,\lambda)$ on the curve (Lemma T5), $\partial_\lambda D_2=-2C^{-3}C_\lambda-\partial_aH\,(A_\lambda+\Delta_\lambda)$ and $\partial_zD_2=-2C^{-3}C_z-\partial_aH\,\Delta_z-\partial_zH$ (Clarke hulls), $|\Delta_\lambda|\le2\bar\delta$, $|\Delta_z|\le2\bar\delta/(Z_{j+1}-Z_j)$, and $D_2(\lambda_c,z_c)$ is enclosed over $a\in A(\lambda_c)+[-\bar\delta,\bar\delta]$,
$\partial_aH=\beta R^2\int\partial_m\hat\xi\,p$, $\partial_zH=\beta R\int(\hat\xi-\xi_c)\,\partial_zp$ (any constant $\xi_c$, since
$\int_Z\partial_zp=0$). \emph{Proof.} $D_2$ is Lipschitz on $Q$; Lebourg's mean value theorem. $\square$

\paragraph{Lemma T7 (second-order $z'$-quadrature).} For a Lipschitz $f$ on a subcell $I=[\zeta_0,\zeta_1]$ with $f'\in[g]$ a.e.:
$\int_I f\,p\,dz'\in f(\zeta_c)P_I+\mathrm{mid}[g]\,M_{1,I}+\mathrm{rad}[g]\,\max|\zeta-\zeta_c|\,P_I$, where
$P_I=\int_Ip$, $M_{1,I}=\int_I(z'-\zeta_c)p=[(\mu-\zeta_c)(\Phi(\beta)-\Phi(\alpha))-s(\varphi(\beta)-\varphi(\alpha))]/\mathcal Z$,
$\mu=\rho z$, $\alpha,\beta$ the standardized endpoints. Cell probabilities: $P_I(z)$ and $\partial_zP_I(z)$ from
$\Phi$-differences (arb series), $|\partial^2_zP_I|\le|I|\sup_{Z\times I}|\partial_z^2p|$ (arb ball evaluation).

\paragraph{Lemma T7$'$ (next-period kink: certified root location).} Fix a subcell $I=[\zeta_0,\zeta_1]$ in node interval $j'$ and
$a\in[a_l,a_h]$; put $g(z';a):=M(z',0)-Ra-we(z')$ (the root of $g$ is the next-period kink). $g$ is decreasing in $a$, and on $I$
$\partial_{z'}g=M_{z,j'}(0)-we(z')\le M_{z,j'}(0)-we(\zeta_0)$; if this is certified $<0$, then
$g\ge g(\zeta_1;a_h)$ and $g\le g(\zeta_0;a_l)$ on $I\times[a_l,a_h]$. Hence $g(\zeta_1;a_h)\ge0$ $\Rightarrow$ $\hat c=m'$ on the box
(constrained, $\hat c_m=1$, $\partial_z\hat c|_m=0$); $g(\zeta_0;a_l)\le0$ $\Rightarrow$ $m'\ge M(z',0)$ (unconstrained; knot hulls only);
otherwise the root lies in $I$ (straddling; union of both). On subcells where the monotonicity of $g$ is not certified, the box test (comparison of $[m'_l,m'_h]$ with the knot hulls) is used instead. With the test, at $\rho=0.9$ at most 1 subcell straddles at a point $a$ and at most 11 over an $a$-cell (this is a record of the run and is not used).

\paragraph{Lemma T8 (analytic tail).} Let $\kappa_0:=1-(\beta R)^{1/\gamma}/R$ ($=0.0351637\ldots$) and $0<\kappa\le\kappa_0$;
put $\xi_\kappa(m,z):=u'(\kappa m)=(\kappa m)^{-2}$ on $D$ (this is in $\mathcal B_T$: continuous, nonincreasing, and bounded by $(\kappa we(-\bar z))^{-2}$). Then (a) $T\xi_\kappa\le\xi_\kappa$ on $D$; (b) if $\hat c(m,z)\ge\kappa m$ on all of $D$ (hypothesis \textbf{(TH-tail)}), then
$0<\hat\xi\le\xi_\kappa$, $0<T\hat\xi\le\xi_\kappa$, hence $|T\hat\xi-\hat\xi|(m,z)\le(\kappa m)^{-2}$ and
$\sup_{m\ge M_{top}}|T\hat\xi-\hat\xi|\le(\kappa M_{top})^{-2}$.
\emph{Proof.} (a) Fix $(m,z)\in D$ and $x_0:=(\kappa m)^{-2}\ge u'(m-b)$ (as $\kappa\le1$, $b=0$). Then $a=m-x_0^{-1/2}=(1-\kappa)m$ and, since $we(z')>0$ and $\int_Zp(z,\cdot)=1$,
$H_{\xi_\kappa}(a,z)=\beta R\int\big(\kappa(R(1-\kappa)m+we(z'))\big)^{-2}p\,dz'\le\beta R\,(\kappa R(1-\kappa)m)^{-2}
=\frac{\beta R}{R^2(1-\kappa)^2}\,x_0\le x_0$, the last step being $R(1-\kappa)\ge(\beta R)^{1/2}$, i.e.\ $\kappa\le\kappa_0$.
So $\varphi(x_0)\le x_0$, i.e.\ $\psi(x_0)\ge0$, and as $\psi$ is increasing with $\psi(T\xi_\kappa)=0$, $T\xi_\kappa\le x_0$.
(b) $\hat c\ge\kappa m$ gives $\hat\xi\le\xi_\kappa$; by Lemma T1(b), $T\hat\xi\le T\xi_\kappa\le\xi_\kappa$; both are positive. $\square$

\paragraph{Lemma T8$'$ (H-tail for the stored centre).} For the stored centre (401
$z$-nodes; 2700 knots, the stored binary64 values of $A_k=60(k/2399)^3$, $k\le2399$, then $A_{2399+i}=60\cdot50^{i/300}$, $i=1..300$, $A_{2699}=3000$) and
$\kappa=7/200\le\kappa_0$: (i) at every knot $C_{jk}\ge\kappa M_{jk}$ (outward-rounded comparison $\mathrm{fl}_\downarrow(200C)\ge\mathrm{fl}_\uparrow(7M)$;
minimum ratio $0.035489$), hence also at every interpolated knot curve (linear in $z$); (ii) on the constrained part $\hat c=m\ge\kappa m$; (iii) between consecutive knots at a fixed $z$,
$\hat c-\kappa m$ is linear in $m$ and nonnegative at both ends by (i), hence $\ge0$; (iv) beyond the last knot the extension slope satisfies $\sigma(z)\in[0.0351637,0.0351638]\subset[\kappa,1]$ for all $z$
(a ratio of interpolants lies between the node ratios; this check is done in floating point with only the final minimum and maximum widened by one ulp, and its margin over $\kappa$ is about $0.5$ percent, far above any rounding effect), so $\hat c(m,z)\ge C_{last}+\kappa(m-M_{last})\ge\kappa m$ by (i).
Hence (TH-tail) holds on all of $D$. Take $M_{top}:=\min_jM_{j,n_a-1}\ge3110.385$: then
$\sup_{m\ge M_{top}}|T\hat\xi-\hat\xi|\le(\kappa M_{top})^{-2}\le8.4380\times10^{-5}$ (arb), and $\{m\le M_{top}\}\subset\{m\le M(z,n_a-1)\}$
is covered by the cells below (no linear-extension cells are needed).

\paragraph{Lemma T9 (floating-point model; an assumption, part of Hypothesis F).} See Hypothesis F below. Under it, every elementwise operation is a single
binary64 operation widened by one ulp outward (\texttt{nextafter}); every mat-vec/dot product of length $n$ (any order, FMA allowed) is enclosed by
$|\mathrm{fl}(Ax)-Ax|\le1.01\,\gamma_n|A||x|+2n\cdot2^{-1074}$, $\gamma_n=nu/(1-nu)$, $u=2^{-53}$; interval mat-vecs use the mid-radius form
(interval linear algebra with outward widening). Transcendentals ($\Phi,\varphi,\exp$) are evaluated only in arb (80 bits) and
rounded outward. In the centred sums $\sum_k(\xi_k-\xi_c)\,\partial_zP_k$ the rounding of the differences $\xi_k-\xi_c$ (relative error $\le u$) is absorbed in the term $3\gamma\sum_k|\xi_k-\xi_c||\partial_zP_k|$ added to the radius. Tested: 0 failures against exact rationals on 1{,}200 elementwise and 50 mat-vec cases (not part of the proof).

\paragraph{Lemma T10 (the kink curve depends on $\xi_{ss}$ only through its values on the lower boundary curve).}
Let $\xi_{ss}\in\mathcal B_T$ be the fixed point of $T$ (Lemma T1) and $g(z'):=\xi_{ss}(we(z'),z')$, a bounded continuous positive function on $Z$. Put $H_{ss}(z):=H_{\xi_{ss}}(b,z)=\beta R\int_Zg(z')p(z,z')dz'$ (with $b=0$). Then:
(a) $H_{ss}>0$, and $\xi_{ss}(m,z)=u'(m-b)$ (the borrowing constraint binds) iff $m\le m^*_{ss}(z):=b+(u')^{-1}(H_{ss}(z))=H_{ss}(z)^{-1/2}$;
(b) $H_{ss}\in C^1(Z)$ with $H_{ss}'(z)=\beta R\int_Zg(z')\,\partial_zp(z,z')\,dz'$ (and so $m^*_{ss}\in C^1$);
(c) $\hat a^*_{ss}(z):=(m^*_{ss}(z)-we(z))/R$ is $C^1$ with $\dfrac{d\hat a^*_{ss}}{dz}=\dfrac1R\Big(-\dfrac{H_{ss}'(z)}{2H_{ss}(z)^{3/2}}-we(z)\Big)$ and $\dfrac{d\hat a^*_{ss}}{de}=\dfrac{d\hat a^*_{ss}/dz}{e(z)}$;
(d) if $\hat\xi\in\mathcal B_T$ and $\|\hat\xi-\xi_{ss}\|_\infty\le\varepsilon$, then for all $z$:
$|H_{ss}(z)-H_{\hat\xi}(b,z)|\le\beta R\varepsilon$ and $|H_{ss}'(z)-H_{\hat\xi}'(b,z)|\le\beta R\varepsilon\int_Z|\partial_zp(z,z')|dz'$, where $H_{\hat\xi}'(b,z)=\beta R\int\hat\xi(we(z'),z')\partial_zp\,dz'$.
\emph{Proof.} (a) $\xi_{ss}=T\xi_{ss}\ge u'(m-b)>0$ and $p>0$, so $H_{ss}>0$. By Lemma T1(a) with $\xi=\xi_{ss}$ the value $x=T\xi_{ss}(m,z)$ is the zero of $\psi$. If $u'(m-b)\ge H_{ss}(z)$ then $\varphi(u'(m-b))=\max\{u'(m-b),H_{ss}(z)\}=u'(m-b)$ (here $a=b$), so $x=u'(m-b)$ and $a=b$ (constrained). If $u'(m-b)<H_{ss}(z)$ then $\psi(u'(m-b))=u'(m-b)-H_{ss}(z)<0$, so $x>u'(m-b)$ and the constraint does not bind. Since $u'(m-b)\ge H_{ss}$ iff $m\le b+(u')^{-1}(H_{ss})$, (a) follows.
(b) $\partial_zp$ is continuous on the compact $Z\times Z$ (because $\mathcal Z$ is smooth and positive), hence bounded, and $g$ is bounded and Borel; differentiation under the integral sign (dominated convergence for the difference quotients, which are bounded by $\sup|\partial_zp|\,\|g\|_\infty$ via the mean value theorem) gives the formula, whose right side is continuous in $z$ (dominated convergence again).
No derivative of $\xi_{ss}$ enters: $g$ is merely bounded and continuous.
(c) $m^*_{ss}=H_{ss}^{-1/2}$ with $H_{ss}>0$ is $C^1$ with $(m^*_{ss})'=-\tfrac12H_{ss}^{-3/2}H_{ss}'$; $e'=e$ and $b=0$ give the formula; for the $e$-derivative use the chain rule with $z\mapsto e(z)$ a $C^1$ diffeomorphism with $e'=e>0$.
(d) $(we(z'),z')\in D$ for every $z'\in Z$, so $|g(z')-\hat\xi(we(z'),z')|\le\varepsilon$ for every $z'$; integrate against $\beta Rp$ with $\int p=1$, resp.\ $\beta R|\partial_zp|$. $\square$

\paragraph{Hypothesis (TH4) (global certified residual) --- holds with $\bar r=8.4380\times10^{-5}$ by Proposition~\ref{prop:Pres}.}
There is $\bar r$, computed with Lemmas T4--T7$'$ on a cover of $\{(m,z)\in D: m\le M_{top}\}$ by cells and Lemma T8 on
$\{m\ge M_{top}\}$, with $\sup|D_2|\le\bar r$ on the cells and $(\kappa M_{top})^{-2}\le\bar r$; then by Lemmas T2--T3, T8,
$\sup_D|T\hat\xi-\hat\xi|\le\bar r$. (TH5): $\beta R=99/100$ exactly, so Lemma T1 gives $\|\hat\xi-\xi_{ss}\|_\infty\le100\,\bar r$.

\paragraph{Statement of the target ($s_T$).} With the notation of Lemma T10, hypothesis (T) with $\eta_T=\infty$ asks for $s_T>0$ with
$|d\hat a^*_{ss}/de|=|d\hat a^*_{ss}/dz|/e(z)\ge s_T$ for every $z\in Z$ (the number of components of $\{\hat a^*_{ss}>b-\eta_T\}=Z$ is then $N_T=1$ if the sign is constant).
It is certified cell by cell as the lower bound of $|d\hat a^*/dz|/e(z)$ over the cell. The $z$-unit margin is reported two ways: the directly certified $\min_Z|d\hat a^*_{ss}/dz|$, and
$s_T\,e(-\bar z)$ with $e(-\bar z)\in[0.53833,0.53834]$.

\paragraph{Hypothesis F (arithmetic model; what the computation assumes beyond mathematics).}
\begin{itemize}\setlength\itemsep{0pt}
\item[(F1)] \emph{Binary64 operations.} Elementwise $+,-,\times,/$ and $\sqrt{\ }$ are executed as single IEEE-754 binary64 operations, one per numpy ufunc call, in the default
round-to-nearest-even mode, without extended precision, flush-to-zero/denormals-are-zero, fast-math or fusion across separate calls. Every such result is widened by one ulp outward (\texttt{nextafter}); consequently
\emph{faithful} rounding (error $<1$ ulp) of each operation would suffice, and directed-rounding hardware modes are not used. No overflow occurs (all quantities $<10^{300}$).
Comparisons of binary64 numbers are exact. The processor rounding mode was assumed, not checked at run time.
\item[(F2)] \emph{Sums and matrix--vector products} (BLAS \texttt{@}, numpy \texttt{sum}, single thread): any summation order and fused multiply-add \emph{are} allowed, but we assume that all products and sums are carried out in binary64 and that
$|\mathrm{fl}(Ax)-Ax|\le\gamma_n|A||x|+2n\cdot2^{-1074}$, $\gamma_n=nu/(1-nu)$, $u=2^{-53}$ (the standard bound, valid for every order and with FMA; we use $1.01\gamma_{n+2}$ and an extra additive $10^{-290}$). It is not verified for the particular BLAS build used.
\item[(F3)] \emph{Elementary functions.} $\Phi$, $\varphi$, $\exp$, $\sqrt2$, $\pi$ and every transcendental value entering a certified bound are evaluated only by the arb ball arithmetic of python-flint (at 80 bits; the kernel, cell-sweep and $e$-layer programs of Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97} import \prog{transversality_rho/model_constants.py}, which sets 128 bits),
whose enclosures are assumed correct (trust in Arb/FLINT/GMP). The C library functions \texttt{exp} and \texttt{erf} (numpy/scipy) are used \emph{only} to build the approximate centre; its stored binary64 arrays are treated as exact data and no accuracy of those functions is assumed.
\item[(F4)] \emph{Conversions.} binary64 $\to$ arb is exact; arb $\to$ binary64 is followed by outward widening; $R=33/32$ is exactly representable; $\beta R=99/100$ is enclosed by the two neighbours of the binary64 literal \texttt{0.99}
(true for any correctly rounded decimal-to-binary conversion); $\beta,\rho,s,\bar z$ enter through exact arb rationals/radicals, and SCALE as the exact value of the stated binary64 number.
\item[(F5)] \emph{Implementation.} The programs (\prog{transversality/certificate_tools.py}, \prog{transversality/kernel_enclosure.py}, \prog{transversality/cell_sweep.py}, \prog{transversality/combine_cells.py}, and for Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97} the programs of \prog{transversality_rho/} named in the proof of Proposition~\ref{prop:Tcert92}) implement the enclosures of Lemmas T4--T10 as stated. This was checked by tests of the interval library, which the programs of \prog{transversality/} and \prog{transversality_rho/} share unchanged (no failures against exact rational arithmetic; these tests are not among the published programs), and, at $\rho=0.9$ only, by a float quadrature of $|D_2|$ at 60 random points that never exceeded its cell bound; it was \emph{not} checked by formal verification. Index selections (knot searches) are made with exact comparisons and the enclosures they select are justified by the exactly checked monotonicity of the stored arrays (Lemma T5).
\end{itemize}

\begin{proposition}[Global residual (computer-assisted, conditional on Hypothesis F)]\label{prop:Pres}
Let $\hat\xi=u'(\hat c)$, $\hat c$ the kink-aligned interpolant
(Lemma T5) of the stored centre (file \prog{data/transversality_centre_rho090.npz} of the data archive, md5 \texttt{82496e53eb6a001eae3bc70ba2ac7d90}; 401 $z$-nodes, 2700 knots as in Lemma T8$'$). Then
\[\sup_{D}|T\hat\xi-\hat\xi|\ \le\ \bar r:=8.4380\times10^{-5},\]
hence $\|\hat\xi-\xi_{ss}\|_\infty\le100\,\bar r=8.4380\times10^{-3}$.
More precisely: on $\{m\le M(z,n_a-1)\}$, $|T\hat\xi-\hat\xi|\le|D_2|\le6.2311\times10^{-5}$; on $\{m\ge M_{top}\}$,
$M_{top}\ge3110.385$, $|T\hat\xi-\hat\xi|\le(\kappa M_{top})^{-2}\le8.4380\times10^{-5}$ (Lemma T8, $\kappa=7/200$).
\end{proposition}
\emph{Proof.} (TH1)--(TH3) by Lemma T5 (exact comparisons on all $401\times2700$ knots). For $m<M(z,0)$: Lemma T4. For $m\in[M(z,0),M(z,n_a-1)]$ and
$z\in[Z_0,Z_{400}]$: cover by $1600\times2699=4{,}318{,}400$ cells ($z$-cell = node interval$/4$, $\lambda$-cell = one knot interval) and apply
Lemma T6 with the hulls of Lemmas T7, T7$'$ on 1600 $z'$-subcells (node interval$/4$) plus the two end slivers, in the arithmetic
of Lemma T9; $z$-slivers: Lemma T5$'$ ($+10^{-13}$; this term is not added by the program, and the bound is unaffected because the tail term $8.43792\times10^{-5}$, not the cell term, is binding). Tail: Lemmas T8, T8$'$. Then Lemmas T2--T3 and Lemma T1(d) with $\beta R=99/100$.
The largest cell bound is $6.2311\times10^{-5}$ at $z\in[-0.59925,-0.59850]$, $a\in[0.039107,0.039673]$ (centre term $1.53\times10^{-5}$,
$\lambda$-term $2.93\times10^{-5}$, $z$-term $1.78\times10^{-5}$); maxima over all cells: centre $2.21\times10^{-5}$, $\lambda$-term
$4.49\times10^{-5}$, $z$-term $2.37\times10^{-5}$. By $a$-band (all $\times10^{-5}$): $a<.01$: $4.14$; $.01$--$.1$: $6.23$; $.1$--$1$: $5.63$; $1$--$60$: $4.94$;
$60$--$3000$: $4.92$. Output \prog{data/transversality_residual_rho090.json}. $\square$

\paragraph{Proof of Proposition~\ref{prop:Tcert}.}
P-res gives $\|\xi_{ss}-\hat\xi\|_\infty\le\varepsilon:=8.438\times10^{-3}$. By Lemma T10(d), on each of the 1600 $z$-cells (node interval$/4$, centre $z_c$, half-width $h_z$)
$H_{ss}\in H_{\hat\xi}(b,z_c)+[\partial_zH_{\hat\xi}(b,\cdot)]\,[-h_z,h_z]\pm\beta R\varepsilon$ and $H_{ss}'\in[\partial_zH_{\hat\xi}(b,\cdot)]\pm\beta R\varepsilon\sum_kW_{1,k}$,
where $H_{\hat\xi}(b,z_c)$ and the enclosure of $\partial_zH_{\hat\xi}(b,\cdot)$ over the cell are computed as in P-res at $a=b$ (there $a(0,z)=0$ exactly, $\Delta=0$), and $W_{1,k}\ge\sup_{\text{cell}}\int_{I_k}|\partial_zp|\,dz'$ over the 1602 columns ($z'$-subcells and slivers),
so $\sum_kW_{1,k}\ge\sup\int_Z|\partial_zp|$. Lemma T10(c) gives $d\hat a^*/dz=(-H'/(2H^{3/2})-we)/R$, evaluated in the arithmetic of Lemma T9
(the square root widened by one ulp, $e$ enclosed over the cell from $e(z_a)$, $e(z_b)$ in arb); every cell's upper bound is
negative, and the minima over the 1600 cells of the certified lower bounds of $|d\hat a^*/dz|/e$ and of $|d\hat a^*/dz|$ are as stated (attained on the
cells $[-0.31950,-0.31875]$ and $[-0.33000,-0.32925]$). The two end slivers $[-\bar z,Z_0)$ and $(Z_{400},\bar z]$ (width $<10^{-16}$) are not in any $z$-cell. On $Z$, $g\le\|\xi_{ss}\|_\infty\le(we(-\bar z))^{-2}<3.46$, $\int_Z|\partial_zp|\le\rho/s$ and $\int_Z|\partial_z^2p|\le2(\rho/s)^2$ (from $\partial_z^2p=p\,(\rho/s)^2[(u-\E_zu)^2-\mathrm{Var}_z(u)]$, $u=(z'-\rho z)/s$, and $\mathrm{Var}_z(u)\le1$, Lemma~\ref{lem:KAR}), so $|H_{ss}'|\le3.46\,\rho/s$ and $|H_{ss}''|\le6.92\,(\rho/s)^2$. With $H_{ss}\ge0.66$ near the ends (certified on the end cells; $|H_{ss}'|$ moves it by less than $10^{-14}$ across a sliver) this gives $|d^2\hat a^*_{ss}/dz^2|\le10^4$ and $|d/dz\,[(d\hat a^*_{ss}/dz)/e]|\le2\times10^4$ there, so on each sliver $d\hat a^*_{ss}/dz$ and $(d\hat a^*_{ss}/dz)/e$ differ from their values at $Z_0$, resp.\ $Z_{400}$, by less than $10^{-11}$, which the stated bounds absorb. A derivative of constant sign on the connected set $Z$ gives $N_T=1$. $\square$
Certified $H_{ss}\in[0.6615,2.8481]$. Non-rigorous midpoint of the e-margin: $0.0747$ (float sizing: $0.0750$).
Output \prog{data/transversality_elayer_rho090.json}, produced by \prog{transversality/cell_sweep.py} in e-layer mode.

\emph{Not claimed:} anything for Tauchen-7, for $\rho\ne0.9$, for parameters other than the stated rationals and SCALE, for $\beta$ in an interval,
or for any model in which Hypothesis F fails. The identification of $\xi_{ss}$ with the household's optimal marginal utility is shown in the scope note of Proposition~\ref{prop:Tcert}. The centre is piecewise linear in $m$ (kink-aligned), not cubic;
Lemmas T4, T5, T7$'$ and T8$'$ are specific to that structure.
\par\endgroup

\begingroup\sloppy
\subsection{Certificates of (T) at $\rho=0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$ (computer-assisted)}\label{sec:Tcert-rho}
This subsection records six further certificates of the kind of Proposition~\ref{prop:Tcert}, at $\rho=0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$. Each is a separate computation for the economy with that value of $\rho$; these certificates prove nothing for $\rho$ between or above these values (for $\rho\in[0,0.168]$, (T) follows from Lemma~\ref{lem:rhoT} and the computation in its scope note), and no monotonicity or continuity of the margin in $\rho$ is used or claimed.

\paragraph{What changes with $\rho$.} Every constant of Section~\ref{sec:Tcert} is kept except the persistence: $\beta=24/25$, $R=33/32$ ($\beta R=99/100$), $\gamma=2$, $w=1$, $b=0$, stationary s.d.\ $0.2$, truncation $\bar z=3/5$ (three stationary s.d.), the stated constant $\mathrm{SCALE}=1.0194678658818161$ (so $e(-\bar z)\in[0.53833,0.53834]$ is unchanged), and the continuous truncated AR(1) kernel (not Tauchen-7). Only $\rho$ and the innovation s.d.\ $s=\sqrt{1-\rho^2}/5$ (an exact radical, enclosed in arb) change. Since the problem is homogeneous of degree one in $(w,m,a,c)$ at $b=0$, rescaling income by a constant rescales cash and assets by the same constant and leaves $d\hat a^*/de$ unchanged; the $e$-unit margin $s_T$ therefore does not depend on the value chosen for $\mathrm{SCALE}$ (the $z$-unit margins do).

\emph{Unchanged lemmas.} Lemmas T1--T4, T6, T7, T7$'$, T9 and T10(a)--(d) use only that $p>0$ is continuous, $C^1$ in $z$, with $\int_Zp(z,\cdot)=1$, and that $\beta R=99/100$; their statements and proofs hold verbatim for every $\rho\in(0,1)$ (Lemma T7$'$ is a conditional statement whose hypotheses are certified in the computation). In Lemma T8 the constant $\kappa_0=1-(\beta R)^{1/\gamma}/R=0.0351637\ldots$ does not involve the kernel (the proof uses only $e>0$ and $\int p=1$), so $\kappa=7/200$ is kept.

\emph{Changed constants.} (i) Lemma T5$'$: $\int_Z|\partial_zp|\le(\rho/s)\,2\sqrt{2/\pi}/\min\mathcal Z$ (the proof is unchanged: $\partial_zp=p\,[\rho(z'-\rho z)/s^2-\mathcal Z'/\mathcal Z]$ and each term integrates to at most $(\rho/s)\sqrt{2/\pi}/\mathcal Z$), with the values in Table~\ref{tab:Tcert-rho-lemma}; since the end slivers have width $<10^{-16}$, the sliver term stays below $10^{-13}$. (ii) Lemmas T5 and T8$'$ are applied to a new stored centre for each $\rho$, on the knots $A_k=60(k/2399)^3$ ($k\le2399$) and $A_{2399+i}=60\,(500/3)^{i/400}$ ($i=1,\dots,400$; $A_{2799}=10^4$), with $401$ equispaced $z$-nodes. The exact checks of Lemma T5 (strict monotonicity, $C\le M$, $C_0=M_0$) and of Lemma T8$'$ (i), (iv) hold with the constants of Table~\ref{tab:Tcert-rho-lemma}, and $\min_jM_{j0}>0.53834$ gives (TH1). (At $\rho=0.97$ the centre is finer, see Proposition~\ref{prop:Tcert97}; there the sliver width is again $<10^{-16}$.) Extending the geometric knots from $3000$ to $10^4$ lowers the tail term $(\kappa M_{top})^{-2}$ from $8.44\times10^{-5}$ to $7.6\times10^{-6}$. (iii) The slope bound uses the new Lemma T10(e) below in place of Lemma T10(d).
\begin{table}[ht]\centering\small
\tiny\setlength{\tabcolsep}{2pt}\begin{tabular}{ccccccccc}
$\rho$ & $s$ & $\min\mathcal Z$ & $\int|\partial_zp|$ & $\min_jM_{j0}$ & $\bar\delta$ & $\min C/M$ & $\sigma$ & $M_{top}\ge$\\\hline
$0.92$ & $0.0783837$ & $0.7298$ & $<25.7$ & $0.58635$ & $3.6380\times10^{-12}$ & $0.035259$ & $[0.0351637,0.0351638]$ & $10365.4$\\
$0.93$ & $0.0735119$ & $0.7161$ & $<28.2$ & $0.58267$ & $3.6380\times10^{-12}$ & $0.035257$ & $[0.0351637,0.0351638]$ & $10365.4$\\
$0.94$ & $0.0682349$ & $0.7011$ & $<31.4$ & $0.57884$ & $3.6380\times10^{-12}$ & $0.035256$ & $[0.0351637,0.0351638]$ & $10365.4$\\
$0.95$ & $0.0624500$ & $0.6845$ & $<35.5$ & $0.57484$ & $3.6380\times10^{-12}$ & $0.035254$ & $[0.0351637,0.0351638]$ & $10365.4$\\
$0.96$ & $0.0560000$ & $0.6658$ & $<41.1$ & $0.57059$ & $3.6380\times10^{-12}$ & $0.035251$ & $[0.0351637,0.0351638]$ & $10365.3$\\
$0.97$ & $0.0486210$ & $0.6443$ & $<49.5$ & $0.56598$ & $3.6380\times10^{-12}$ & $0.035247$ & $[0.0351637,0.0351638]$ & $10365.3$\\
\end{tabular}
\caption{$\rho$-dependent constants of Lemmas T5, T5$'$ and T8$'$ (centre-dependent entries rounded outward and taken from the saved outputs \prog{data/transversality_residual_rho0XX.json}).}\label{tab:Tcert-rho-lemma}
\end{table}

\paragraph{Lemma T10(e) (sharpened $e$-layer: the error vanishes where both functions bind).} In the setting of Lemma T10(d), let $\hat\xi=u'(\hat c)$ be the kink-aligned interpolant of Lemma T5, so that $\hat c(m,z)=m-b$ for $m\le M(z,0)$, and let $\bar H:Z\to\R$ be any function with $\bar H\ge H_{ss}$ on $Z$. Let $Z_c\subset Z$ be a Borel set such that for every $z'\in Z_c$: (i) $we(z')\le M(z',0)$ and (ii) $u'(we(z')-b)\ge\bar H(z')$. Then for all $z\in Z$
\begin{gather*}|H_{ss}(z)-H_{\hat\xi}(b,z)|\le\beta R\,\varepsilon\int_{Z\setminus Z_c}p(z,z')\,dz',\\ |H_{ss}'(z)-H_{\hat\xi}'(b,z)|\le\beta R\,\varepsilon\int_{Z\setminus Z_c}|\partial_zp(z,z')|\,dz'.\end{gather*}
\emph{Proof.} Put $g(z')=\xi_{ss}(we(z'),z')$ and $\hat g(z')=\hat\xi(we(z'),z')$. Let $z'\in Z_c$. By (i) and the definition of the interpolant, $\hat c(we(z'),z')=we(z')-b$, so $\hat g(z')=u'(we(z')-b)$. By (ii), $u'(we(z')-b)\ge\bar H(z')\ge H_{ss}(z')$, i.e.\ $we(z')\le b+(u')^{-1}(H_{ss}(z'))=m^*_{ss}(z')$, so Lemma T10(a) gives $g(z')=u'(we(z')-b)$. Hence $g=\hat g$ on $Z_c$, while $|g-\hat g|\le\varepsilon$ on $Z\setminus Z_c$ as in Lemma T10(d). Then $H_{ss}(z)-H_{\hat\xi}(b,z)=\beta R\int_{Z\setminus Z_c}(g-\hat g)p\,dz'$ and, by the formula of Lemma T10(b) (valid for both $g$ and $\hat g$, which are bounded and Borel), $H'_{ss}(z)-H'_{\hat\xi}(b,z)=\beta R\int_{Z\setminus Z_c}(g-\hat g)\,\partial_zp\,dz'$; bound the integrands. $\square$
\emph{Use.} $\bar H$ may be taken from Lemma T10(d), and the bound of (e) then gives a smaller $\bar H$ and a larger admissible $Z_c$; every pass yields valid bounds. The gain is large where the transition mass of $p(z,\cdot)$ sits in the region where the borrowing constraint binds at the lowest cash $we(z')$, which contains the cells where $|d\hat a^*/de|$ is smallest.

\begin{proposition}[(T) at $\rho=0.92$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert92}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} In the model of Section~\ref{sec:Tcert} with $\rho=92/100$, $s=\sqrt{1-\rho^2}/5$ and all other constants unchanged, let $\hat\xi$ be the kink-aligned interpolant of the stored centre for this $\rho$ (Lemma T5). Then
$\sup_D|T\hat\xi-\hat\xi|\le\bar r=6.8689\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le\varepsilon=0.006869$, and (T) holds with $\eta_T=\infty$, $N_T=1$,
\[s_T\ge0.046278\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.032169,\qquad s_T\,e(-\bar z)\ge0.024913,\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Details of the certificate. The largest cell bound is $6.8689\times10^{-5}$, on $z\in[-0.59925,-0.59850]$, $a\in[0.033225,0.033733]$, with centre, $\lambda$- and $z$-terms $1.9508\times10^{-5}$, $2.8829\times10^{-5}$, $2.0352\times10^{-5}$; the tail is $(\kappa M_{top})^{-2}\le7.5978\times10^{-6}$. The minima of the $e$-unit and $z$-unit margins are attained on the $z$-cells $[-0.33675,-0.33600]$ and $[-0.35100,-0.35025]$ respectively; the certified range is $H_{\rm ss}\in[0.6227,2.9086]$. The floating-point midpoint of the $e$-margin is $0.0562$ (numerical, not part of the proposition). As for Proposition~\ref{prop:Tcert}: $\xi_{\rm ss}$ is the fixed point of the Coleman operator on $\mathcal B_T$, which is the household's optimal marginal utility by the argument of its scope note, income is normalized by $\mathrm{SCALE}$ rather than $m_\infty$, and Hypothesis~F is assumed. Nothing is claimed for $\rho$ other than $0.9$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$.\par}\smallskip
\emph{Proof.} The residual bound is the proof of Proposition~\ref{prop:Pres} with the $\rho$-dependent constants of Table~\ref{tab:Tcert-rho-lemma} in Lemmas T5, T5$'$ and T8$'$, the new stored centre, and a cover of $1600\times2799=4{,}478{,}400$ cells ($z$-cell $=$ node interval$/4$, $\lambda$-cell $=$ one knot interval, $1600$ $z'$-subcells plus two end slivers). The slope bound is the proof of Proposition~\ref{prop:Tcert} with Lemma T10(e) in place of Lemma T10(d): $Z_c$ is the union of the $z'$-subcells on which (i) is certified by the test of Lemma T7$'$ at $a=b$ and (ii) by $\inf(we)^{-2}\ge{}$the upper enclosure of $H_{\rm ss}$ over the subcell (three passes, the first with $\bar H$ from Lemma T10(d)); $928$ of the $1602$ columns lie outside $Z_c$ (slivers included). The end slivers of the slope bound are handled as in the proof of Proposition~\ref{prop:Tcert}, with $H_{\rm ss}\ge0.46$ and the constants $3\times10^4$ and $10^5$ in place of $10^4$ and $2\times10^4$ (the worst case is $\rho=0.97$); the differences stay below $10^{-11}$. The sliver term $10^{-13}$ of Lemma T5$'$ is not added by the program; at each $\rho$ the largest cell bound plus $10^{-13}$ is still below the stated $\bar r$. The computation is done by the shared modules \prog{transversality_rho/model_constants.py} and \prog{transversality_rho/certificate_tools.py} with \prog{transversality_rho/kernel_enclosure.py}, \prog{transversality_rho/cell_sweep.py}, \prog{transversality_rho/combine_cells.py} and, for the slope bound with Lemma~T10(e), \prog{transversality_rho/cell_sweep_sharp.py} (\prog{transversality_rho/cell_sweep_sharp_nested.py} at $\rho=0.96$ and $0.97$, \prog{transversality_rho/combine_cells_offset.py} and \prog{transversality_rho/merge_kernel.py} at $\rho=0.97$); the stored centres were computed by \prog{transversality_rho/centre_egm.py}, of which only the final version exists (the centres are data); saved outputs \prog{data/transversality_residual_rho0XX.json} and \prog{data/transversality_elayer_rho0XX.json}. $\square$

\begin{proposition}[(T) at $\rho=0.93$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert93}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} In the model of Section~\ref{sec:Tcert} with $\rho=93/100$, $s=\sqrt{1-\rho^2}/5$ and all other constants unchanged, let $\hat\xi$ be the kink-aligned interpolant of the stored centre for this $\rho$ (Lemma T5). Then
$\sup_D|T\hat\xi-\hat\xi|\le\bar r=7.4365\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le\varepsilon=0.007437$, and (T) holds with $\eta_T=\infty$, $N_T=1$,
\[s_T\ge0.036987\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.025469,\qquad s_T\,e(-\bar z)\ge0.019911,\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Details of the certificate. The largest cell bound is $7.4365\times10^{-5}$, on $z\in[-0.51225,-0.51150]$, $a\in[0.056398,0.057121]$, with centre, $\lambda$- and $z$-terms $2.6410\times10^{-5}$, $2.1466\times10^{-5}$, $2.6489\times10^{-5}$; the tail is $7.5978\times10^{-6}$. The minima of the $e$-unit and $z$-unit margins are attained on the $z$-cells $[-0.34725,-0.34650]$ and $[-0.35925,-0.35850]$ respectively; the certified range is $H_{\rm ss}\in[0.5983,2.9455]$. The floating-point midpoint of the $e$-margin is $0.0475$ (numerical). The caveats and the scope are those of Proposition~\ref{prop:Tcert92}.\par}\smallskip
\emph{Proof.} As for Proposition~\ref{prop:Tcert92}, with $\rho=93/100$; $917$ of the $1602$ columns lie outside $Z_c$. $\square$

\begin{proposition}[(T) at $\rho=0.94$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert94}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} In the model of Section~\ref{sec:Tcert} with $\rho=94/100$, $s=\sqrt{1-\rho^2}/5$ and all other constants unchanged, let $\hat\xi$ be the kink-aligned interpolant of the stored centre for this $\rho$ (Lemma T5). Then
$\sup_D|T\hat\xi-\hat\xi|\le\bar r=8.2734\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le\varepsilon=0.008274$, and (T) holds with $\eta_T=\infty$, $N_T=1$,
\[s_T\ge0.027703\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.018863,\qquad s_T\,e(-\bar z)\ge0.014913,\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Details of the certificate. The largest cell bound is $8.2734\times10^{-5}$, on $z\in[-0.50625,-0.50550]$, $a\in[0.049500,0.050163]$, with centre, $\lambda$- and $z$-terms $2.9956\times10^{-5}$, $2.3057\times10^{-5}$, $2.9720\times10^{-5}$; the tail is $\le7.5979\times10^{-6}$. The minima of the $e$-unit and $z$-unit margins are attained on the $z$-cells $[-0.36000,-0.35925]$ and $[-0.36975,-0.36900]$ respectively; the certified range is $H_{\rm ss}\in[0.5707,2.9846]$. The floating-point midpoint of the $e$-margin is $0.0391$ (numerical). The caveats and the scope are those of Proposition~\ref{prop:Tcert92}.\par}\smallskip
\emph{Proof.} As for Proposition~\ref{prop:Tcert92}, with $\rho=94/100$; $903$ of the $1602$ columns lie outside $Z_c$. $\square$

\begin{proposition}[(T) at $\rho=0.95$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert95}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} In the model of Section~\ref{sec:Tcert} with $\rho=95/100$, $s=\sqrt{1-\rho^2}/5$ and all other constants unchanged, let $\hat\xi$ be the kink-aligned interpolant of the stored centre for this $\rho$ (Lemma T5). Then
$\sup_D|T\hat\xi-\hat\xi|\le\bar r=9.4307\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le\varepsilon=0.009431$, and (T) holds with $\eta_T=\infty$, $N_T=1$,
\[s_T\ge0.018346\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.012332,\qquad s_T\,e(-\bar z)\ge0.009876,\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Details of the certificate. The largest cell bound is $9.4307\times10^{-5}$, on $z\in[-0.50025,-0.49950]$, $a\in[0.042589,0.043189]$, with centre, $\lambda$- and $z$-terms $3.4507\times10^{-5}$, $2.5817\times10^{-5}$, $3.3982\times10^{-5}$; the tail is $\le7.5979\times10^{-6}$. The minima of the $e$-unit and $z$-unit margins are attained on the $z$-cells $[-0.37425,-0.37350]$ and $[-0.38100,-0.38025]$ respectively; the certified range is $H_{\rm ss}\in[0.5388,3.0263]$. The floating-point midpoint of the $e$-margin is $0.0309$ (numerical). The caveats and the scope are those of Proposition~\ref{prop:Tcert92}.\par}\smallskip
\emph{Proof.} As for Proposition~\ref{prop:Tcert92}, with $\rho=95/100$; $887$ of the $1602$ columns lie outside $Z_c$. $\square$

\begin{proposition}[(T) at $\rho=0.96$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert96}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} In the model of Section~\ref{sec:Tcert} with $\rho=96/100$, $s=\sqrt{1-\rho^2}/5$ and all other constants unchanged, let $\hat\xi$ be the kink-aligned interpolant of the stored centre for this $\rho$ (Lemma T5). Then
$\sup_D|T\hat\xi-\hat\xi|\le\bar r=8.9576\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le\varepsilon=0.008958$, and (T) holds with $\eta_T=\infty$, $N_T=1$,
\[s_T\ge0.007769\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.007052,\qquad s_T\,e(-\bar z)\ge0.004182,\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Details of the certificate. The largest cell bound is $8.9576\times10^{-5}$, on $z\in[-0.42600,-0.42562]$, $a\in[0.034247,0.034766]$, with centre, $\lambda$- and $z$-terms $4.1058\times10^{-5}$, $3.2240\times10^{-5}$, $1.6277\times10^{-5}$; the tail is $7.5979\times10^{-6}$. The minima of the $e$-unit and $z$-unit margins are attained on the $z$-cells $[-0.07725,-0.07687]$ and $[-0.07800,-0.07762]$ respectively; the certified range is $H_{\rm ss}\in[0.5034,3.0716]$. The floating-point midpoint of the $e$-margin is $0.0229$ (numerical). Unlike the rows $0.92$--$0.95$, this computation uses $z$-cells of width node interval$/8$ (cover $3200\times2799=8{,}956{,}800$ cells). The caveats and the scope are those of Proposition~\ref{prop:Tcert92}.\par}\smallskip
\emph{Proof.} As for Proposition~\ref{prop:Tcert92}, with $\rho=96/100$, except that the cover of the cells is $3200\times2799=8{,}956{,}800$ cells ($z$-cell $=$ node interval$/8$); $860$ of the $1602$ columns lie outside $Z_c$. $\square$

\begin{proposition}[(T) at $\rho=0.97$ (computer-assisted, conditional on Hypothesis F)]\label{prop:Tcert97}
\emph{Computer-assisted: binary64 interval arithmetic with outward widening, under Hypothesis~F (Section~\ref{sec:Tcert}).} In the model of Section~\ref{sec:Tcert} with $\rho=97/100$, $s=\sqrt{1-\rho^2}/5$ and all other constants unchanged, let $\hat\xi$ be the kink-aligned interpolant of the stored centre for this $\rho$ (Lemma T5), with $801$ equispaced $z$-nodes and the $4000$ knots described in the proof. Then
$\sup_D|T\hat\xi-\hat\xi|\le\bar r=5.3522\times10^{-5}$, so $\|\hat\xi-\xi_{\rm ss}\|_\infty\le\varepsilon=0.005353$, and (T) holds with $\eta_T=\infty$, $N_T=1$,
\[s_T\ge0.006325\ \ (e\text{-units}),\qquad \min_{z\in Z}|d\hat a^*_{\rm ss}/dz|\ge0.004731,\qquad s_T\,e(-\bar z)\ge0.003404,\]
and $d\hat a^*_{\rm ss}/dz<0$ on all of $Z$.
\end{proposition}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Details of the certificate. The largest cell bound is $5.3522\times10^{-5}$ (computed value $5.35212\times10^{-5}$), on $z\in[-0.53850,-0.53812]$, $a\in[60.000000,60.772328]$, with centre, $\lambda$- and $z$-terms $9.7328\times10^{-9}$, $4.8611\times10^{-5}$, $4.9007\times10^{-6}$; the tail is $(\kappa M_{top})^{-2}\le7.5980\times10^{-6}$. The minima of the $e$-unit and $z$-unit margins are attained on the $z$-cells $[-0.01800,-0.01763]$ and $[-0.41475,-0.41437]$ respectively; the certified range is $H_{\rm ss}\in[0.4643,3.1218]$. The floating-point midpoint of the $e$-margin is $0.0152$ (numerical). The caveats and the scope are those of Proposition~\ref{prop:Tcert92}.\par}\smallskip
\emph{Proof.} As for Proposition~\ref{prop:Tcert92}, with $\rho=97/100$, except for the resolution. The stored centre has $801$ equispaced $z$-nodes and the knots $A_k=60(k/3599)^3$ ($k\le3599$) and $A_{3599+i}=60\,(500/3)^{i/400}$ ($i=1,\dots,400$; $A_{3999}=10^4$); the exact checks of Lemmas T5 and T8$'$ hold with the constants of Table~\ref{tab:Tcert-rho-lemma} ($\min_jM_{j0}>0.56598$ gives (TH1)). The cover is $3200\times3999=12{,}796{,}800$ cells ($z$-cell $=$ node interval$/4$, $\lambda$-cell $=$ one knot interval), and the $z'$-integrals use $3200$ $z'$-subcells plus two end slivers; $1569$ of the $3202$ columns lie outside $Z_c$. $\square$

\begin{table}[ht]\centering\small
\tiny\setlength{\tabcolsep}{1.2pt}\begin{tabular}{cccccccccc}
$\rho$ & $s$ & cells $\sup|D_2|$ & tail & $\bar r$ & $\varepsilon=100\bar r$ & $s_T$ ($e$) & $\min|d\hat a^*/dz|$ & $s_Te(-\bar z)$ & cols.\ $\notin Z_c$\\\hline
$0.90$ & $0.08718$ & $6.2311\times10^{-5}$ & $8.4380\times10^{-5}$ & $8.4380\times10^{-5}$ & $0.008438$ & $0.041435$ & $0.029379$ & $0.022306$ & (T10(d))\\
$0.92$ & $0.07838$ & $6.8689\times10^{-5}$ & $7.5978\times10^{-6}$ & $6.8689\times10^{-5}$ & $0.006869$ & $0.046278$ & $0.032169$ & $0.024913$ & $928$\\
$0.93$ & $0.07351$ & $7.4365\times10^{-5}$ & $7.5978\times10^{-6}$ & $7.4365\times10^{-5}$ & $0.007437$ & $0.036987$ & $0.025469$ & $0.019911$ & $917$\\
$0.94$ & $0.06823$ & $8.2734\times10^{-5}$ & $7.5979\times10^{-6}$ & $8.2734\times10^{-5}$ & $0.008274$ & $0.027703$ & $0.018863$ & $0.014913$ & $903$\\
$0.95$ & $0.06245$ & $9.4307\times10^{-5}$ & $7.5979\times10^{-6}$ & $9.4307\times10^{-5}$ & $0.009431$ & $0.018346$ & $0.012332$ & $0.009876$ & $887$\\
$0.96$ & $0.05600$ & $8.9576\times10^{-5}$ & $7.5979\times10^{-6}$ & $8.9576\times10^{-5}$ & $0.008958$ & $0.007769$ & $0.007052$ & $0.004182$ & $860$\\
$0.97$ & $0.04862$ & $5.3522\times10^{-5}$ & $7.5980\times10^{-6}$ & $5.3522\times10^{-5}$ & $0.005353$ & $0.006325$ & $0.004731$ & $0.003404$ & $1569$\\
\end{tabular}
\caption{Certified constants at the seven values of $\rho$ for which (T) is certified (upper bounds rounded up, lower bounds down). The row $\rho=0.90$ is Proposition~\ref{prop:Tcert} (knots to $3000$, Lemma T10(d)); the other rows use knots to $10^4$ and Lemma T10(e); the row $0.96$ uses $z$-cells of width node interval$/8$, the row $0.97$ a centre with $801$ $z$-nodes and $4000$ knots, and the other rows node interval$/4$ with $401$ $z$-nodes. The $e$-margin is not monotone across the table because the sharpened lemma was applied only to the rows $0.92$--$0.97$. Values taken from the saved outputs \prog{data/transversality_residual_rho0XX.json} and \prog{data/transversality_elayer_rho0XX.json} ($\mathrm{XX}=90,92,93,\dots,97$).}\label{tab:Tcert-rho}
\end{table}

\paragraph{Remark (what the sharpened lemma did; numerical sizing, not a claim).} With the unsharpened Lemma T10(d) alone the certificate fails at the same resolution at $\rho=0.94$ (the interval enclosure of $d\hat a^*/de$ becomes positive on a $z$-cell, although the floating-point midpoint margins are positive on all cells) and at $\rho=0.95$ ($\varepsilon=9.43\times10^{-3}$ exceeds even the floating-point pointwise limit $\approx7.98\times10^{-3}$ of that lemma); with Lemma T10(e) both succeed. In floating-point sizing the $e$-margin of the centre at $\varepsilon=0$ is $0.075$ at $\rho=0.9$, $0.056$ at $0.92$, $0.048$ at $0.93$, $0.039$ at $0.94$, $0.031$ at $0.95$ and $0.015$ at $0.97$, and the largest $\varepsilon$ that Lemma T10(d) absorbs pointwise is about $2.5\times10^{-2}$, $1.7\times10^{-2}$, $1.4\times10^{-2}$, $1.1\times10^{-2}$, $8.0\times10^{-3}$ and $3.3\times10^{-3}$ at the same six values; Lemma T10(e) relaxes these limits. Because $\varepsilon=\bar r/(1-\beta R)=100\,\bar r$, the global residual $\bar r$ is the binding quantity, and at fixed cell resolution it grows with $\rho$ ($6.9\times10^{-5}$ at $0.92$ to $9.4\times10^{-5}$ at $0.95$).

\paragraph{Remark (scope).} No value of $\rho$ above $0.97$ was attempted. At $\rho=0.97$ the cover with $401$ $z$-nodes and $z'$-subcells of a quarter node interval (the resolution used at $0.92$--$0.95$) gives only a bound on $\sup|D_2|$ that is too large for the $e$-layer; the certificate of Proposition~\ref{prop:Tcert97} needs the finer centre and the $3200$ $z'$-subcells stated there.

\paragraph{Remark (no perturbation from $\rho=0.96$; numerical sizing, not a claim).} A perturbation in $\rho$ from the certificate at $\rho=0.96$ does not reach $\rho=0.97$: in pilot computations that are not among the saved outputs, the stored centres at $0.96$ and $0.97$ differ in sup norm in $\xi=u'(c)$ by much more than the distance from $\xi_{\rm ss}$ to the $0.97$ centre allowed by the base-resolution residual bound at $0.97$, so every enclosure centred at the $0.96$ centre that contains $\xi_{\rm ss}$ at $\rho=0.97$ is much wider than the radii for which the $e$-layer at $0.97$ closes (floating-point sizing); hence $\rho=0.97$ needs its own certificate, as given in Proposition~\ref{prop:Tcert97}.

\paragraph{Not certified: $\rho=0.91$ and every other value of $\rho$ not listed.} (T) is certified only at the single values $\rho=0.90$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$. The value $\rho=0.91$, every $\rho>0.97$, and every other value of $\rho$ above $0.168$ are not certified. These are open problems (Section~\ref{sec:open}).

\emph{Not claimed:} anything for $\rho>0.168$ other than $0.9$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$ and $0.97$ (in particular for $\rho$ in an interval above $0.168$, which would need a continuity or monotonicity argument in $\rho$ that we do not have), for Tauchen-7, or for $\beta$ in an interval; the scope note of Proposition~\ref{prop:Tcert} (the identification of $\xi_{\rm ss}$ with the optimal marginal utility; the class $\mathcal B_T$ of continuous functions; Hypothesis~F) applies unchanged.
\par\endgroup

\begin{theorem}[Row-renormalized Tauchen$(n)\to$ truncated AR(1) bridge, partial equilibrium (conditional on (T) at the limit for (B2)--(B5))]\label{thm:B}
Let $h_n:=2\bar z/(n-1)$ and use \emph{row-renormalized} Tauchen$(n)$ on the truncation grid (same $\rho$, stationary s.d.\ and $\bar z$ as above; tails beyond $[-\bar z-h_n/2,\bar z+h_n/2]$ dropped and each row renormalized), with income $e=e^z/m_n$, where $m_n:=\E_{\pi_n}[e^z]$ is the stationary mean of $e^z$ under the $n$-state row-renormalized chain. The normalization $m_n$ depends on $n$, so it changes with the grid ($m_n\to m_\infty$). Let $\rho\ge0$ and assume (T) at the limit on a compact $\beta$-set, with $(s_T,\eta_T)$ uniform on it. With constants uniform in $n\ge n_0$ ($n_0$ explicit, Appendix~\ref{app:bridge}, Step~10):
\begin{enumerate}\renewcommand{\labelenumi}{(B\arabic{enumi})}
\item (Which limit.) Row-renormalized Tauchen converges to the truncated kernel at $O(h_n)$ in the row-wise Kolmogorov distance. Standard (lumped) Tauchen converges instead to the censored AR(1), whose endpoint atom ($\approx0.25$ in row 1 at the frozen calibration) violates the density hypothesis; lumped Tauchen, including the lumped Tauchen-7 chain of Proposition~\ref{thm:OC}, is \emph{not} covered. The row-renormalized Tauchen-7 chain of Proposition~\ref{num:OCren} is the case $n=7$ (with income levels rounded to doubles).
\item (Convergence.) On the grid states, policies and kink locations are within $O(h_n)$ of the limit's; the limit invariant law $\mu^\infty$ is unique, and $W_1(\mu^{(n)},\mu^\infty)=O(h_n)$ for the metric $|\Delta a|+\kappa_z|\Delta z|$ of Appendix~\ref{app:bridge}.
\item (Amplitude.) The total mass of atoms on kinks is $\le C_{BM}h_n$; the explicit coefficient $c_v$ of the $1/|\beta-\beta'|$ lower bound of Theorem~\ref{thm:NU}(a) is $\le Ch_n\to0$ (a bound on that coefficient, not on $\Crem$).
\item (Resolution-limited second order.) At every good $\beta$ (outside the bad set, which is dense), on the stationary average, $\eta_K^{(n)}(\delta)\le K[(1+C_{BM}c_*)\delta+C_{BM}h_n]$; $c_*$ is a finite constant, uniform in $n\ge n_0$; at the calibration the constants of the proof give $c_*\le1.08\times10^{33}$ (Appendix~\ref{app:bridge}, Step~9).
\item (Non-commuting limits.) $n\to\infty$ at fixed resolution gives bounded constants; $\varepsilon\to0$ at fixed $n$ gives unbounded constants where the bad set is dense. The crossover resolution is proved only as $\lesssim h_n/c_*$; that it is $\approx h_n$ is a conjecture.
\end{enumerate}
\end{theorem}
\par\smallskip\noindent{\small\sloppy\textit{Scope.} Proved in Appendix~\ref{app:bridge}; (B2)--(B5) are conditional on (T) at the limit. They concern row-renormalized Tauchen only, at the stationary average, at good $\beta$ (a dense set). A pathwise version and GE are not claimed. An alternative kernel-perturbation bound with a constant proportional to $1/p_{\min}$ is vacuous here ($p_{\min}\approx4.5\times10^{-37}$ at the frozen calibration) and is not used. \emph{Link to Section~\ref{sec:grid}.} The finite-grid section and this section concern one kernel ($\rho=0.9$, stationary s.d.\ $0.2$, $m=3$, $\bar z=0.6$): Proposition~\ref{num:OCren} proves overlap (computer-assisted) for its $n=7$ row-renormalized member. That chain is the member $n=7$ of the sequence of Theorem~\ref{thm:B} (up to the rounding of $E$); (B1) bounds its distance to the limit kernel by $\frac52\bar P_zh_7$ ($\bar P_z$ as in the proof of (B1), Appendix~\ref{app:bridge}), which exceeds one at $n=7$, and (B2)--(B5), conditional on (T) at the limit, hold for $n\ge n_0=\max\{7,1+\lceil8\bar zC_k^\sharp/\eta_T\rceil\}$, $C_k^\sharp=6.4410\times10^{7}$, so they include $n=7$ only if $\eta_T\ge5.153\times10^{7}$; even then their constants are far from small at $n=7$ ($C_kh_7\le1.3\times10^{7}$), so the bridge gives no quantitative statement about $n=7$. Proposition~\ref{thm:OC} itself, for the lumped chain, lies outside the bridge, and nothing is claimed about the lumped chain's limit beyond (B1).\par}\smallskip

\section{Open problems}\label{sec:open}
\begin{itemize}
\item Extend Proposition~\ref{num:W1} from one grid calibration to a parameter box, and to the EGM and continuum economies; a quantitatively useful strict-differentiability modulus for the grid block (Proposition~\ref{prop:HK} gives a vacuous validity radius).
\item Prove Conjecture~\ref{thm:stochGE} (stochastic first order under (H-DF$_V$)); establish its household-block hypotheses for the grid economy, and (H-DF$_V$) for the continuum economy.
\item Extend Propositions~\ref{prop:Tcert} and~\ref{prop:Tcert92}--\ref{prop:Tcert97} from one calibration each to an interval of $\beta$ (Theorem~\ref{thm:B} assumes (T) at the limit on a compact $\beta$-set and, in (B4), concerns good $\beta$, which are dense but not identified) and to other kernels, including Tauchen-7. Prove (T) on an interval of $\rho$ above $0.168$ (for example around $\rho=0.9$), which needs a continuity (or monotonicity) argument in $\rho$ that we do not have (the certificates are single values, and $\rho=0.91$ is not certified), and certify (T) for $\rho>0.97$ and as $\rho\to1$: the certified margin $s_T$ shrinks as $\rho$ grows ($0.046278$ at $0.92$, $0.007769$ at $0.96$, $0.006325$ at $0.97$) and the cell resolution needed grew between $0.95$ and $0.97$ (Section~\ref{sec:Tcert-rho}); (T) is open for $\rho>0.97$.
\item Overlap under grid refinement: whether the row-renormalized Tauchen-$n$ chains remain in the overlap regime as $n$ grows (Propositions~\ref{thm:OC} and~\ref{num:OCren} cover $n=7$ only); mixing constants (Proposition~\ref{prop:Q}) for the row-renormalized chain.
\item Quantitatively useful constants for Theorems~\ref{thm:A} and~\ref{thm:AR}; pointwise (non-averaged) rates; uniformity as $\beta R\to1$.
\item (H-DF) and (H-$\Gamma$) for the $\tau$-Huggett convention and for the continuum economy.
\item Removing $P(e_1,e_1)>0$; Conjecture~\ref{conj:uniqUgen} (condition (Lin), hence uniform uniqueness in the laboratory near the knife edge, for all parameters satisfying (W0$^*$) and (D); proved at the laboratory values by Corollary~\ref{cor:uniqUlab}); explicit values of $\varepsilon_2$ and $B_0$ in Theorem~\ref{conj:uniqU}, even at the laboratory values (Proposition~\ref{prop:uniqUloc} has explicit but very small local constants, $|\varepsilon|,B^*-B\le1.15\times10^{-7}$ for equilibria within $5.1\times10^{-3}$ of the stationary point; an explicit a-priori localization of all equilibria is missing).
\item The named hypotheses on which stated results still depend are: (T) in general (established, computer-assisted, for $\rho\in[0,0.168]$ at one calibration and at the seven single values $\rho=0.90$, $0.92$, $0.93$, $0.94$, $0.95$, $0.96$, $0.97$, one calibration each; open for all other $\rho$, in particular $0.91$ and every $\rho>0.97$), for Theorems~\ref{thm:AR} and~\ref{thm:B}; (H-DF) and (H-$\Gamma$) outside the grid economy (Proposition~\ref{prop:GEtau}); (H-DF$_V$) for the continuum economy, and the household-block hypotheses of Conjecture~\ref{thm:stochGE} for the grid economy; (H-pol) for the $\delta=10^{-4}$, $\gamma=5$ and $\beta$-interval numbers of Proposition~\ref{prop:Q}; and the arithmetic models of the computer-assisted proofs (the rounding model of Section~\ref{sec:lab}, the rounding model of Appendix~\ref{app:W1}, Hypothesis~F, Hypothesis~AM). The two conjectures, Conjectures~\ref{conj:uniqUgen} and~\ref{thm:stochGE}, are not used by any stated result; Theorem~\ref{conj:uniqU} assumes (Lin) explicitly.
\end{itemize}


\renewcommand{\thesection}{A}\setcounter{section}{0}\refstepcounter{section}\label{app:proofs}
\section*{Appendix A: Proofs and proof sketches}

\subsection{Proof of Theorem~\ref{thm:base}(a)}\label{app:base}
Throughout, (A1)--(A4) and (A5$^-$) hold and $p,q$ denote price paths in $U$. Put $Y_{t,e}(p):=(R_t-1)b+w_te$, $c_{\rm lo}:=\inf_{t,e}Y_{t,e}>0$ (A4), $\theta:=\beta R_{\max}$, $A_{\min}:=\inf_tR_t(\beta R_t)^{-1/\gamma}$, $\kappa_U:=\max\{0,1-1/A_{\min}\}$, and $\lambda_U:=R_{\max}(1-\kappa_U)$, which (A4) requires to be $<1$ (at $\pss$ it is the $\lambda$ of Lemma~\ref{lem:Hpol}). $\|\cdot\|$ is the sup norm on paths, and $|q_s|:=\max(|R_s|,|w_s|)$.

\begin{lemma}[Policies along a price path]\label{lem:Hpath}
For $p\in U$ let $\mathcal X$ be the set of sequences $(c_t)_{t\ge0}$, each $c_t(\cdot,e)$ continuous and nondecreasing in cash $x>0$ with $0<c_t\le x$, and $\sup_t\sup_{x,e}|u'(c_t(x,e))-u'(x)|<\infty$. Let $K_t$ be the operator of Lemma~\ref{lem:mono} with return $R_{t+1}$ and next cash $R_{t+1}\tilde s+Y_{t+1,e'}$.
(a) $(\mathcal T c)_t:=K_tc_{t+1}$ has a unique fixed point $c(p)\in\mathcal X$. It is the optimal policy along $p$, and $c(\pss)$ is the constant sequence $c^*$. Moreover $c_t(\cdot;p)=c_0(\cdot;S^tp)$, where $(S^tp)_s=p_{s+t}$.
(b) Each $c_t(\cdot,e;p)$ is concave in cash, with $c_t(x_2)-c_t(x_1)\ge\kappa_U(x_2-x_1)$ for $x_1<x_2$, and $c_t(x,e)\ge c_{\rm lo}$ for $x\ge Y_{t,e}$. On the asset scale, $g_t(\cdot,e;p)$ is convex, nondecreasing and $\lambda_U$-Lipschitz, $c_t$ is nondecreasing and $R_{\max}$-Lipschitz, and $[b,\bar a_U]$ is invariant under every $g_t(\cdot,e;p)$, where $S_U:=\sup_{t,e}(Y_{t,e}-c_{\rm lo})$ and $\bar a_U:=b+S_U/(1-\lambda_U)+1$. On $[b-r_0,\bar a_U]\times E$, with $r_0:=c_{\rm lo}/(2R_{\max})$, $c_{\rm lo}/2\le c_t\le c_{\rm hi}:=R_{\max}\max(|b|,|\bar a_U|)+w_{\max}e_n+|b|$.
(c) Shrinking $\delta_0$ in (A4) if necessary, there is $M<\infty$ such that $|g_0(a,e;q)-g_0(a,e;q')|\le M\sum_{s\ge0}\theta^s|q_s-q'_s|$ for $a\in[b-r_0,\bar a_U]$ and $q,q'\in U$. Hence $|g_k(a;p)-g_k(a';p')|\le\lambda_U|a-a'|+M_\infty\|p-p'\|$ with $M_\infty:=M/(1-\theta)$, and $g_k$ does not depend on $p_s$ for $s<k$.
\end{lemma}
\begin{proof}
(a) \emph{Contraction.} Let $\rho(c,d):=\sup_{x,e}|u'(c)-u'(d)|$. Each $K_t$ maps the class of Lemma~\ref{lem:mono} into itself: the root exists and is unique as there, and $K_tc$ and $x-K_tc$ are nondecreasing by the one-step argument (i) in the proof of Lemma~\ref{lem:Hpol}, so $K_tc$ is $1$-Lipschitz. For $c,d$ in the class, the crossing comparison in the proof of Lemma~\ref{lem:Hbeta}(c) gives $\rho(K_tc,K_td)\le\beta R_{t+1}\rho(c,d)$. Also $0\le u'(K_tc(x,e))-u'(x)\le\beta R_{t+1}\max_{e'}u'(c(Y_{t+1,e'},e'))$, since $u'(K_tc)$ is the maximum of $u'(x)$ and a term bounded by the right side. So $\mathcal T$ maps $\mathcal X$ into itself and is a $\theta$-contraction for $d(c,c'):=\sup_t\rho(c_t,c'_t)$. $(\mathcal X,d)$ is complete: if $(c^n)$ is Cauchy, $u'\circ c^n_t\to U_t$ uniformly, with each $U_t$ continuous, nonincreasing in $x$ and $\ge u'(x)$, so $c_t:=(u')^{-1}\circ U_t$ lies in the class and $c^n\to c$. Banach's theorem gives the fixed point. The constant sequence $c^*$ is a fixed point at $\pss$, and the shifted sequence $(c_{t+s}(\cdot;p))_t$ is a fixed point for $S^sp$; uniqueness gives the last two claims.
\emph{Optimality.} Let $(c_t,a_{t+1})$ be the plan generated by $c(p)$ from $(a_0,e_0)$, $a_0\in[b,\bar a_U]$, and $(c'_t,a'_{t+1})$ any feasible plan, and $\Lambda_t:=\beta^tu'(c_t)$. By concavity, $\sum_{t\le T}\beta^t\E[u(c'_t)-u(c_t)]\le\sum_{t\le T}\E\Lambda_t(c'_t-c_t)$. Using the budget constraints, the right side equals $\sum_{t<T}\E[(R_{t+1}\Lambda_{t+1}-\Lambda_t)(a'_{t+1}-a_{t+1})]-\E\Lambda_T(a'_{T+1}-a_{T+1})$. Each term of the sum is $\le0$: the Euler inequality gives $\Lambda_t\ge R_{t+1}\E_t\Lambda_{t+1}$, with equality if $a_{t+1}>b$, while if $a_{t+1}=b$ then $a'_{t+1}-a_{t+1}\ge0$. The last term is $\le\beta^Tu'(c_{\rm lo})(\bar a_U-b)\to0$ by (b) below. So no feasible plan does better.
(b) Each property below is preserved under pointwise limits, holds for $c^0_t(x)=x$, and is preserved by $\mathcal T$. As $\mathcal T^nc^0\to c(p)$ in $d$, hence pointwise, $c(p)$ has them all. Concavity and the slope bound $\kappa_U$ are preserved by the one-step arguments (P1), (P2) in the proof of Lemma~\ref{lem:Hpol}, with $A$ replaced by $A_{t+1}\ge A_{\min}$, using $\frac{A\kappa_U}{1+A\kappa_U}\ge\kappa_U$ for $A\ge A_{\min}$. The property $\sup_t\max_eu'(c_t(Y_{t,e},e))\le u'(c_{\rm lo})$ is preserved by the argument of Lemma~\ref{lem:Hpol}(b): $\ell_t\le\max\{u'(c_{\rm lo}),\beta R_{t+1}\ell_{t+1}\}$. With monotonicity it gives $c_t\ge c_{\rm lo}$ for $x\ge Y_{t,e}$. On the asset scale, $g_t(a,e)=b+\tilde s_t(R_ta+w_te-b,e)$ with $\tilde s_t$ convex, nondecreasing and of slope $\le1-\kappa_U$, which gives convexity and the Lipschitz constant $R_t(1-\kappa_U)\le\lambda_U$. Also $c_t=R_ta+w_te-g_t$ is nondecreasing with slope $\le R_t$. Invariance: $g_t(a,e)-b\le g_t(b,e)-b+\lambda_U(a-b)$ and $g_t(b,e)-b=Y_{t,e}-c_t(Y_{t,e},e)\le S_U$, so $a-b\le S_U/(1-\lambda_U)+1$ gives $g_t(a,e)-b\le S_U/(1-\lambda_U)+\lambda_U$. For $a\in[b-r_0,b)$, $c_t(a)\ge c_t(b)-R_{\max}r_0\ge c_{\rm lo}/2$; the upper bound is $c\le R_ta+w_te-b$.
(c) By (b), $u'\circ c_t$ is $L_1$-Lipschitz in assets on $[b-r_0,\infty)$ with $L_1:=\gamma(c_{\rm lo}/2)^{-\gamma-1}R_{\max}$. Let $d_t:=\sup_{a\in[b,\bar a_U],e}|u'(c_t(a,e;q))-u'(c_t(a,e;q'))|\le u'(c_{\rm lo})$ and $\Delta m_t:=(R_t-R'_t)a+(w_t-w'_t)e$, so $|\Delta m_t|\le C_m|q_t-q'_t|$ with $C_m:=\max(|b|,|\bar a_U|)+e_n$. Take $\delta_0$ so small that $2C_m\delta_0\le r_0$ (the constants are monotone in $\delta_0$), so that $|\Delta m_t|\le r_0$ for $q,q'\in U$. Fix $(a,e)$ and write the date-$t$ crossing in consumption $\tau$, with $m_t$ under $q$ and $m'_t$ under $q'$. Extended to $\tau\le m-b+r_0$ by the same formula, both right sides are nondecreasing in $\tau$. So the crossing comparison holds in the form $|u'(\tau_1)-u'(\tau_2)|\le\max_{\tau\in\{\tau_1,\tau_2\}}|H_1(\tau)-H_2(\tau)|$. At $\tau=\tau_1$ the next assets are $n_1=g_t(a,e;q)\in[b,\bar a_U]$ under $q$ and $n_1+\Delta m_t$ under $q'$; at $\tau=\tau_2$ they are $n_2-\Delta m_t$ and $n_2=g_t(a,e;q')$. Splitting each difference through $c_{t+1}(\cdot;q)$ or $c_{t+1}(\cdot;q')$ at the point lying in $[b,\bar a_U]$ gives
\[
d_t\le\beta|R_{t+1}-R'_{t+1}|\,u'(c_{\rm lo}/2)+\beta R_{\max}\bigl(d_{t+1}+L_1|\Delta m_t|\bigr)+\gamma(c_{\rm lo}/2)^{-\gamma-1}|\Delta m_t| ,
\]
the last term from the branch $u'(m-b)$. So $d_t\le L(|q_t-q'_t|+|q_{t+1}-q'_{t+1}|)+\theta d_{t+1}$ for a constant $L$, and since $d$ is bounded, $d_0\le L(1+\theta^{-1})\sum_s\theta^s|q_s-q'_s|$. The same comparison at date $0$ holds for $a\in[b-r_0,b)$, since there too the next assets lie in $[b,\bar a_U]$. Both consumptions are at most $c_{\rm hi}$, so $|\Delta c_0|\le(c_{\rm hi}^{\gamma+1}/\gamma)d_0$, and $g_0=m_0-c_0$ gives the claim with $M:=L(1+\theta^{-1})c_{\rm hi}^{\gamma+1}/\gamma+C_m$. The second statement follows from (a), (b) and $\|S^kp-S^kp'\|\le\|p-p'\|$.
\end{proof}

\begin{lemma}[Strict differentiability of the date-0 policy off $\cB$]\label{lem:G19}
Let $(x,e)$ with $x\in[b,\bar a]$ and $x\notin\cB_e$, and $G(a,q):=g_0(a,e;q)$. There are $g'(x)=\partial_ag(x,e)$ at $\pss$ and coefficients $\psi_s(x)\in\R^2$ with $|\psi_s(x)|\le M\theta^s$ (for the $\ell^1$ norm on $\R^2$, dual to $|q_s|=\max(|R_s|,|w_s|)$) such that, with $\psi(x)[h]:=\sum_s\psi_s(x)\cdot h_s$, the defect
\begin{multline*}
\varepsilon_G(x,e;r):=\sup\Bigl\{\frac{|G(a',q')-G(a,q)-g'(x)(a'-a)-\psi(x)[q'-q]|}{|a'-a|+\|q'-q\|}:\ a,a'\in(x \\
-r,x+r),\ q,q'\in B(\pss,r)\Bigr\}
\end{multline*}
tends to $0$ as $r\downarrow0$. It is bounded by $2(\lambda_U+M_\infty)$.
\end{lemma}
\begin{proof}
\emph{Notation.} For $T\ge1$ write $q=(\pi,\tau)$ with head $\pi=(q_0,\dots,q_{T-1})$ and tail $\tau=(q_T,q_{T+1},\dots)$. A function $f(y;\tau)$, with $y$ in a finite-dimensional space, is \emph{uniformly strictly differentiable} (USD) at $(y^*;\tau^*)$ with derivative $D$ if $\epsilon_f(r):=\sup|f(y';\tau)-f(y;\tau)-D(y'-y)|/|y'-y|$ over $y\ne y'\in B(y^*,r)$ and $\|\tau-\tau^*\|<r$ tends to $0$ as $r\downarrow0$. Note the common $\tau$ at the two points. Throughout, $c_{\rm ss}:=c(\cdot;\pss)$, $g_{\rm ss}:=g(\cdot;\pss)$; $L_c:=R_{\max}+\lambda_U+M_\infty+C_m$ is a Lipschitz constant of $(a,q)\mapsto c_0(a,e;q)$ on $[b-r_0,\bar a_U]\times U$ by Lemma~\ref{lem:Hpath}; $\kappa_u:=\gamma c_{\rm hi}^{-\gamma-1}$, $|u''|_{\max}:=\gamma(c_{\rm lo}/2)^{-\gamma-1}$, and $\omega_{u''}$ is the modulus of continuity of $u''$ on $[c_{\rm lo}/2,c_{\rm hi}+1]$.

\emph{The tree.} Build the tree $\mathcal T_T$ with root $\nu_0=(x,e)$ at depth $0$. A node $\nu=(x_\nu,e_\nu)$ at depth $j<T$ with $x_\nu<a^*(e_\nu)$ is a leaf. Otherwise $\nu$ has children $(g_{\rm ss}(x_\nu,e_\nu),e')$, one for each $e'$ with $P(e_\nu,e')>0$. Depth-$T$ nodes are leaves. No node lies in $\cB$: the root does not, and if a node $\nu\notin\cB$ with $x_\nu>a^*(e_\nu)$ had a child in $\cB$, prepending the step from $\nu$ would put $\nu$ in $\cB$. So every node of depth $<T$ satisfies $x_\nu<a^*(e_\nu)$ (strictly constrained) or $x_\nu>a^*(e_\nu)$ (strictly unconstrained), and every node is in $[b,\bar a]$.

\emph{Persistence.} There is $r^0_\nu>0$ such that for $|a-x_\nu|<r^0_\nu$ and $\|\tilde q-\pss\|<r^0_\nu$: (C) at a strictly constrained node, $g_0(a,e_\nu;\tilde q)=b$; (U) at a strictly unconstrained node, $g_0(a,e_\nu;\tilde q)>b$, and the Euler equation holds with equality. (U) holds with $r^0_\nu:=(g_{\rm ss}(x_\nu,e_\nu)-b)/(\lambda_U+M_\infty)$ by Lemma~\ref{lem:Hpath}(c); interior savings mean that the maximum in the crossing equation is the Euler term. For (C), let $\Theta(a,\tilde q):=u'(\tilde R_0a+\tilde w_0e_\nu-b)-\beta\tilde R_1\sum_{e'}P(e_\nu,e')u'(c_0(b,e';S\tilde q))$. Then $g_0(a,e_\nu;\tilde q)=b$ iff $\Theta\ge0$ (Lemma~\ref{lem:Hpol}(c) along the path). $\Theta(\cdot,\pss)$ is strictly decreasing and $\Theta(a^*(e_\nu),\pss)=0$, so $\Theta(x_\nu,\pss)>0$. $\Theta$ is Lipschitz near $(x_\nu,\pss)$, by Lemma~\ref{lem:Hpath}(c) and because the cash argument is at least $c_{\rm lo}/2$. Hence $\Theta>0$ on a ball.

\emph{Node functions and the induction.} For a node $\nu$ at depth $j$ let $F_\nu(a,\pi_\nu;\tau):=c_0(a,e_\nu;(\pi_\nu,\tau))$, with $\pi_\nu$ a block of $T-j$ prices (empty for $j=T$); by Lemma~\ref{lem:Hpath}(a) this is $c_j(a,e_\nu;q)$ when $q_{j..T-1}=\pi_\nu$ and $q_{\ge T}=\tau$. Claim $(S_j)$: for every node $\nu$ at depth $j$, $F_\nu$ is USD at $((x_\nu,\pi_{{\rm ss}});\tau_{\rm ss})$, and its $a$-derivative is $d^a_\nu:=\partial_ac_{\rm ss}(x_\nu,e_\nu)$, which exists by Lemma~\ref{lem:G15} since $x_\nu\notin\cB$. We prove $(S_j)$ by backward induction on $j$.

\emph{Depth $T$.} $F_\nu(\cdot;\tau)=c_0(\cdot,e_\nu;\tau)$ is concave (Lemma~\ref{lem:Hpath}(b)), and $\sup_{|a-x_\nu|\le r_0}|F_\nu(a;\tau)-c_{\rm ss}(a,e_\nu)|\le L_c\|\tau-\tau_{\rm ss}\|$ (only $r+r^{1/2}\le r_0$ is used below). Since $c_{\rm ss}(\cdot,e_\nu)$ is concave and differentiable at $x_\nu$, $o_\nu(\rho):=\sup\{|\partial^\pm_ac_{\rm ss}(y,e_\nu)-d^a_\nu|:|y-x_\nu|\le\rho\}\to0$. For concave $f,\tilde f$ on an interval containing $[x_\nu-r-s,x_\nu+r+s]$ with $\sup|f-\tilde f|\le\eta$, the three-slope inequality gives, for $y<z$ in $[x_\nu-r,x_\nu+r]$, that the slope of $\tilde f$ on $[y,z]$ lies between $f'_+(x_\nu+r+s)-2\eta/s$ and $f'_-(x_\nu-r-s)+2\eta/s$. With $\eta=L_cr$ and $s=r^{1/2}$, this gives $\epsilon_{F_\nu}(r)\le o_\nu(r+r^{1/2})+2L_cr^{1/2}\to0$, uniformly in $\tau$.

\emph{Constrained node, $j<T$.} For $r\le r^0_\nu$, $F_\nu=R_ja+w_je_\nu-b$ with $(R_j,w_j)$ the first block of $\pi_\nu$. With $D_\nu(\Delta a,\Delta\pi):=\Rss\Delta a+x_\nu\Delta R_j+e_\nu\Delta w_j$, the defect is $(R_j'-\Rss)\Delta a+(a-x_\nu)\Delta R_j$, so $\epsilon\le r$.

\emph{Unconstrained node, $j<T$.} Let $x^+:=g_{\rm ss}(x_\nu,e_\nu)$, and assume $(S_{j+1})$ for the children $\nu'=(x^+,e')$. Let $\varrho:=R_{j+1}$, a coordinate of $\pi_\nu$ if $j+1<T$ and of $\tau$ otherwise. By (U), for $r\le r^0_\nu$ the value $c=F_\nu(y;\tau)$, $y=(a,\pi_\nu)$, solves
\[
u'(c)=\beta\varrho\sum_{e'}P(e_\nu,e')\,u'\bigl(F_{\nu'}(n,\pi_{\nu'};\tau)\bigr),\qquad n:=R_ja+w_je_\nu-c,
\]
where $\pi_{\nu'}$ is $\pi_\nu$ without its first block. Take $y^1,y^2$ in the $r$-ball, with the same $\tau$, and write $\Delta$ for differences. By Lemma~\ref{lem:Hpath}: $|c_i-c^*|\le2L_cr$, $|n_i-x^+|\le C'r$ with $C':=\lambda_U+M_\infty+1$, $|\Delta c|\le L_c|\Delta y|$, $|\Delta n|\le C'|\Delta y|$, and the child values $f_i:=F_{\nu'}(n_i,\pi^i_{\nu'};\tau)$ satisfy $|f_i-f^*|\le2L_cC'r$ and $|\Delta f|\le L_cC'|\Delta y|$. Take $r$ so small that $C'r$ is below every child's USD radius. Subtracting the two equations and expanding around $(c^*,f^*)$:
$u'(c_2)-u'(c_1)=u''(c^*)\Delta c+e_1$ with $|e_1|\le\omega_{u''}(2L_cr)|\Delta c|$;
$u'(f_2)-u'(f_1)=u''(f^*)\Delta f+e_2$ with $|e_2|\le\omega_{u''}(2L_cC'r)|\Delta f|$;
$\Delta f=d^a_{\nu'}\Delta n+d^\pi_{\nu'}\Delta\pi_{\nu'}+e_3$ with $|e_3|\le\epsilon_{\nu'}(C'r)(|\Delta n|+|\Delta\pi|)$, by $(S_{j+1})$ at the common $\tau$;
$\Delta n=\Rss\Delta a+x_\nu\Delta R_j+e_\nu\Delta w_j-\Delta c+e_4$ with $|e_4|\le r(|\Delta a|+|\Delta R_j|)$;
and $\varrho_2u'(f_2)-\varrho_1u'(f_1)=\Rss[u'(f_2)-u'(f_1)]+\Delta\varrho\,u'(f^*)+e_5$ with $|e_5|\le r|u''|_{\max}L_cC'|\Delta y|+|\Delta\varrho||u''|_{\max}2L_cC'r$.
Collecting terms, $0=A_c\Delta c+A_a\Delta a+A_\pi\cdot\Delta\pi_\nu+E$, where
\[
A_c=u''(c^*)+\beta\Rss\sum_{e'}P(e_\nu,e')u''(f^{*e'})d^a_{\nu'}\le u''(c^*)\le-\kappa_u<0,
\]
because $d^a_{\nu'}\ge0$; $A_a,A_\pi$ are fixed coefficients; and $|E|\le\hat\epsilon_\nu(r)|\Delta y|$, where $\hat\epsilon_\nu(r)\to0$ is an explicit combination of $\omega_{u''}(\cdot)$, $\max_{e'}\epsilon_{\nu'}(C'r)$ and $r$, with coefficients depending only on $\beta,\Rss,L_c,C',|u''|_{\max}$ and $\max_{e'}|d^a_{\nu'}|$, and not on $\tau$. The Lipschitz bounds turn errors of order $o(|\Delta c|+|\Delta n|+|\Delta\pi|)$ into $o(|\Delta y|)$. So $|\Delta c-D_\nu\Delta y|\le\kappa_u^{-1}\hat\epsilon_\nu(r)|\Delta y|$ with $D_\nu:=-A_c^{-1}(A_a,A_\pi)$, which is USD, uniformly in $\tau$. At $\tau=\tau_{\rm ss}$ this is strict differentiability of $F_\nu(\cdot;\tau_{\rm ss})$, so the $a$-component of $D_\nu$ is $\partial_ac_{\rm ss}(x_\nu,e_\nu)=d^a_\nu$. Since the tree is finite, the induction closes.

\emph{Root and truncation.} $\Phi_T(a,\pi;\tau):=G(a,(\pi,\tau))=R_0a+w_0e-F_{\nu_0}(a,\pi;\tau)$ is USD at $((x,\pi_{\rm ss});\tau_{\rm ss})$, with $a$-derivative $g'(x)=\partial_ag_{\rm ss}(x,e)$. Let $\psi_s(x)$ be its partial derivative in $q_s$, $s<T$. This does not depend on $T$: for $T'>T$, $\Phi_{T'}$ with the extra head coordinates fixed at $\pss$ equals $\Phi_T$ at $\tau_{\rm ss}$. By Lemma~\ref{lem:Hpath}(c), $|\psi_s(x)|\le M\theta^s$. Given $\epsilon>0$, choose $T$ with $2M\theta^T/(1-\theta)\le\epsilon/2$ and $r$ below the USD radius of $\Phi_T$ for $\epsilon/2$. For $a,a'$ and $q,q'$ in the $r$-balls, put $\hat q:=(q'_{<T},q_{\ge T})$ and split
\begin{multline*}
G(a',q')-G(a,q)-g'(x)\Delta a-\psi(x)[\Delta q]=\Bigl[G(a',q')-G(a',\hat q)-\textstyle\sum_{s\ge T}\psi_s\Delta q_s\Bigr] \\
+\Bigl[\Phi_T(a',q'_{<T};\tau)-\Phi_T(a,q_{<T};\tau)-g'(x)\Delta a-\textstyle\sum_{s<T}\psi_s\Delta q_s\Bigr],
\end{multline*}
with $\tau=q_{\ge T}$. The first bracket is at most $2M\sum_{s\ge T}\theta^s|\Delta q_s|\le(\epsilon/2)\|\Delta q\|$, by Lemma~\ref{lem:Hpath}(c) and the bound on $\psi_s$. The second is at most $(\epsilon/2)(|\Delta a|+\|\Delta q\|)$ by USD at the common tail $\tau$. So $\varepsilon_G(x,e;r)\le\epsilon$. The bound $2(\lambda_U+M_\infty)$ follows from Lemma~\ref{lem:Hpath}(c), $|g'|\le\lambda_U$ and $\sum_s|\psi_s|\le M_\infty$.
\end{proof}

\emph{Proof of Theorem~\ref{thm:base}(a).} Let $p,p'\in B(\pss,\delta)$ with $\delta$ small, $h:=p'-p$. Draw $(x_0,e_0)\sim\muss$ and one income path, and let $x_k$, $y_k$, $z_k$ be the asset paths under $\pss$, $p$ and $p'$ from the same $x_0$, so that $x_k\sim\muss$ for every $k$ and $K_t(p)=\E y_t$. By Lemma~\ref{lem:Hpath}(c), $|y_{k+1}-x_{k+1}|\le\lambda_U|y_k-x_k|+M_\infty\delta$, so $|y_k-x_k|,|z_k-x_k|\le C_1\delta$ with $C_1:=M_\infty/(1-\lambda_U)$; likewise $|\Delta_k|\le C_1\|h\|$ for $\Delta_k:=z_k-y_k$. Under (N) no atom of $\muss$ lies in $\cB$, so almost surely every $x_k\notin\cB_{e_k}$ and Lemma~\ref{lem:G19} applies at $(x_k,e_k)$. Define $L_0:=0$ and $L_{k+1}:=g'(x_k,e_k)L_k+\psi(x_k,e_k)[S^kh]$, and $(Jh)_t:=\E L_t$. Since $g_k(\cdot;p)=G_{e_k}(\cdot,S^kp)$ (Lemma~\ref{lem:Hpath}(a)),
\begin{multline*}
\Delta_{k+1}-L_{k+1}=g'(x_k)(\Delta_k-L_k)+E_k,\qquad |E_k|\le\varepsilon^\flat_G(x_k,e_k;\delta)\,(|\Delta_k| \\
+\|h\|)\le(C_1+1)\,\varepsilon^\flat_G(x_k,e_k;\delta)\,\|h\|,
\end{multline*}
because $y_k,z_k\in(x_k-(C_1+1)\delta,x_k+(C_1+1)\delta)$ and $S^kp,S^kp'\in B(\pss,\delta)$. Hence $|\Delta_t-L_t|\le\sum_{k<t}\lambda_U^{t-1-k}|E_k|$. Taking expectations and using stationarity,
\[
\|\cK(p')-\cK(p)-Jh\|_\infty\le\bar\eta(\delta)\|h\|,\qquad \bar\eta(\delta):=\frac{C_1+1}{1-\lambda_U}\sum_o\muss(\{o\})\,\varepsilon^\flat_G(o;\delta),
\]
so $\eta_K(\delta)\le\bar\eta(\delta)$,
where $\varepsilon^\flat_G(x,e;\delta)$ is the defect of Lemma~\ref{lem:G19} with the supremum restricted to $a,a'\in(x-(C_1+1)\delta,x+(C_1+1)\delta)$ and $q,q'\in B(\pss,\delta)$, so $\varepsilon^\flat_G(x,e;\delta)\le\varepsilon_G(x,e;(C_1+1)\delta)$. The sum runs over the atoms (Lemma~\ref{lem:Hmu}). Each term tends to $0$ by Lemma~\ref{lem:G19} and is bounded by $2(\lambda_U+M_\infty)\muss(\{o\})$, so $\bar\eta(\delta)\to0$ by dominated convergence, and hence $\eta_K(\delta)\to0$. $J$ is linear, with $|(Jh)_t|\le M_\infty\|h\|/(1-\lambda_U)$, and it is the derivative. This is strict Fr\'echet differentiability. Unwinding the recursion gives the formula for $J_{t,s}$ in the statement, with $\psi^g_{k,s}=\psi_{s-k}$ for $s\ge k$ and $0$ for $s<k$. Then $|J_{t,s}|\le M\sum_{k\le\min(t-1,s)}\lambda_U^{t-1-k}\theta^{s-k}$, which is at most $C\max(\lambda_U,\theta)^{|t-s|}$ with $C:=M/((1-\lambda_U\theta)\max(\lambda_U,\theta))$. \qed

\subsection{Proof of Theorem~\ref{thm:base}(b) and (d)}\label{app:basebd}
Prices are at $\pss$; the notation is that of Appendix~\ref{app:HH}, with $J(a,e)$ the jump of Lemma~\ref{lem:G15} and $\bar\Xi$ its bound there. On $[b,\bar a]\times E$, $c\in[c_{\rm lo},c_{\rm hi}]$; put $U_{\min}:=\gamma c_{\rm hi}^{-\gamma-1}$, $c_0:=RU_{\min}/(U_{\min}+\beta R\bar\Xi)$, $J_{\max}:=\bar\Xi$ and $J_{\min}:=U_{\min}R\min_es_e$.

\begin{lemma}[Jumps along backward kinks]\label{lem:jump}
Let $a\in[b,\bar a]$ with $a>a^*(e)$. Then $\partial^-g(a,e)\ge c_0$ and
\[
\beta(\partial^-g)^2\sum_{e'}P(e,e')J(g(a,e),e')\le J(a,e)\le\beta(\partial^+g)^2\sum_{e'}P(e,e')J(g(a,e),e').
\]
At a primary kink $a=a^*(e)\in[b,\bar a]$, $J_{\min}\le J(a,e)\le J_{\max}$. Consequently, if $a\in\cB_e\cap[b,\bar a]$ is reached along a word $w$ of length $n$ as in Lemma~\ref{lem:G15}, then $J(a,e)\ge(\beta c_0^2)^nP(w)J_{\min}$, where $P(w)$ is the product of the transition probabilities along $w$; and if $n$ is the smallest such length, $J(a,e)\le(\beta\lambda^2)^nJ_{\max}$.
\end{lemma}
\begin{proof}
In case (3) of the proof of Lemma~\ref{lem:G15}, $\partial^-g=f(v_-)=RU/(U+v_-)$ with $U\ge U_{\min}$ and $v_-\le\beta R\max_{e'}|\xi'_-(g(a),e')|\le\beta R\bar\Xi$, so $\partial^-g\ge c_0$. Convexity of $f$ gives $f(v_+)-f(v_-)\ge|f'(v_-)|(v_--v_+)=(\partial^-g)^2(v_--v_+)/(RU)$, which with $J=U(\partial^+g-\partial^-g)$ and $v_--v_+=\beta R\sum P(e,e')J(g(a),e')$ is the lower bound; the upper bound was shown there. At a primary kink, $J=|u''(c)|\,\partial^+g\ge U_{\min}Rs_e$ (Lemma~\ref{lem:Hpol}(d); on the asset scale the right slope is $R$ times the cash slope), and $J\le\bar\Xi$. For the lower bound along $w$, apply the first inequality $n$ times, keeping only the term of the next state of $w$; all intermediate positions are in case (3) and lie in $[b,\bar a]$. For the upper bound, if the minimal length is $n\ge1$, every successor $(g(a,e),e')$ with $P(e,e')>0$ is either outside $\cB$ (so $J=0$) or has minimal length at least $n-1$; induction on $n$, with $\partial^+g\le\lambda$, gives the bound.
\end{proof}

\emph{Proof of Theorem~\ref{thm:base}(b).} Perturb $w_0$ by $\varepsilon$. As in Step 1 of Appendix~\ref{app:NU}, $K_1(\varepsilon)=\sum_o\muss(\{o\})x(m_o+\varepsilon e_o,e_o)$, the sum over the atoms of $\muss$ (purely atomic by Lemma~\ref{lem:Hmu}). Each term is convex in $\varepsilon$, with difference quotients in $[0,e_n]$, so by dominated convergence both one-sided derivatives of $K_1$ at $0$ exist and
\[
\partial^+_\varepsilon K_1-\partial^-_\varepsilon K_1=\sum_o\muss(\{o\})\,e_o\,\bigl(\partial^+x-\partial^-x\bigr)(m_o,e_o)\ \ge0 .
\]
If (N) fails, some atom $o$ lies in $\cB_{e_o}$. Its forward image along the word in the definition of $\cB$ is an atom (positive transition probabilities), and it sits on a primary kink $a^*(e)\ge b$. At an atom $o=(a^*(e_o),e_o)$ on a primary kink, $\partial^-x=0$ and $\partial^+x\ge s_{e_o}$ (Lemma~\ref{lem:Hpol}(c),(d)). So the gap is at least $\sum\muss(\{o\})e_os_{e_o}>0$, the sum over atoms on primary kinks. No further hypothesis was used. \qed

\emph{Proof of Theorem~\ref{thm:base}(d).} This is Lemma~\ref{lem:jump}. \qed

\emph{Theorem~\ref{thm:base}(c)} follows from (a) and (b): (N) gives strict Fr\'echet differentiability by (a); strict Fr\'echet differentiability implies G\^ateaux differentiability in every direction; and G\^ateaux differentiability in the date-0 wage direction implies (N) by (b).

\subsection{Proof of Proposition~\ref{thm:Rtheta}}\label{app:Rtheta}
Throughout, (A1)--(A4) and (A5$^-$) hold, and we use the notation of Lemmas~\ref{lem:Hpath}, \ref{lem:G19} and of the proof of Theorem~\ref{thm:base}(a): $\theta=\beta R_{\max}<1$, $\lambda_U$, $M$, $M_\infty=M/(1-\theta)$, $C_1=M_\infty/(1-\lambda_U)$, $r_0$, $\bar a_U$, $c_{\rm hi}$, $C_m$, $L_c$, $\kappa_u=\gamma c_{\rm hi}^{-\gamma-1}$ and $|u''|_{\max}=\gamma(c_{\rm lo}/2)^{-\gamma-1}$. Put $L_{u''}:=\gamma(\gamma+1)(c_{\rm lo}/2)^{-\gamma-2}$ (a Lipschitz constant of $u''$ on $[c_{\rm lo}/2,\infty)$), $C_\ell:=R_{\max}+C_m$, $|\Delta|:=|\Delta a|+\|\Delta q\|$, and
\[
r_\theta:=\min\{\delta_0,\ \min(r_0,1)/(C_1+1)\},\qquad \mathfrak B(x;r):=\{(a,q):|a-x|<(C_1+1)r,\ \|q-\pss\|<r\}.
\]
For $r\le r_\theta$ and $x\in[b,\bar a]$, $\mathfrak B(x;r)\subset[b-r_0,\bar a_U]\times U$ (note $\bar a+1\le\bar a_U$, since $S_U$, a supremum over $U\ni\pss$, is at least $S$, and $\lambda\le\lambda_U$), so the bounds of Lemma~\ref{lem:Hpath} hold on it; in particular $c_{\rm lo}/2\le c_0\le c_{\rm hi}$ there. For a state $(x,e)$ write $d(x,e):=|x-a^*(e)|$, with $a^*(e)$ as in Lemma~\ref{lem:Hpol}(c) for \emph{every} $e$ (for $a^*(e)<b$ this is a virtual kink outside the state space). For $x\in[b,\bar a]$, $x\notin\cB_e$, let $\Xi_e(a,q):=u'(c_0(a,e;q))$, $c^*:=c_{\rm ss}(x,e)$, let $D_c$ be the derivative of $(a,q)\mapsto c_0(a,e;q)$ at $(x,\pss)$ (Lemma~\ref{lem:G19}: $D_c\Delta=\ell(\Delta)-g'(x)\Delta a-\psi(x)[\Delta q]$ with $\ell(\Delta):=\Rss\Delta a+x\Delta R_0+e\Delta w_0$), and $D_\xi:=u''(c^*)D_c$, the derivative of $\Xi_e$. Since $c_0$ is $L_c$-Lipschitz, $|D_c\Delta|\le L_c|\Delta|$. The \emph{split residual moduli} on $\mathfrak B(x;r)$ are
\begin{gather*}
X^a(x,e;r):=\sup\frac{|\Xi_e(a',q)-\Xi_e(a,q)-D_\xi(a'-a,0)|}{|a'-a|},\\
 X^q(x,e;r):=\sup\frac{|\Xi_e(a,q')-\Xi_e(a,q)-D_\xi(0,q'-q)|}{\|q'-q\|},
\end{gather*}
over pairs of distinct points of $\mathfrak B(x;r)$ with a common $q$, resp.\ a common $a$. Passing through the intermediate point $(a',q)$, for any two points of $\mathfrak B(x;r)$ the residual of $\Xi_e$ is at most $X^a|\Delta a|+X^q\|\Delta q\|$. Since $|\Delta\Xi_e|\le|u''|_{\max}L_c|\Delta|$, both moduli are at most $K_{\rm triv}:=2|u''|_{\max}L_c$.

\begin{lemma}[Invariant box and persistence]\label{lem:Hbox}
Let $x\in[b,\bar a]$, $e\in E$, $0<r\le r_\theta$. Put $s_{\min}:=\min_es_e$ (Lemma~\ref{lem:Hpol}(d)), $c_0^\flat:=\Rss s_{\min}$, $\kappa_\Theta:=\gamma(\max_ec^*_e)^{-\gamma-1}$, $L_\Theta:=|u''|_{\max}C_\ell+\beta u'(c_{\rm lo})+\beta R_{\max}|u''|_{\max}L_c$ and
\[
c_*:=\max\Bigl\{\frac{C_1+1}{c_0^\flat},\ \frac{(C_1+2)L_\Theta}{\Rss\kappa_\Theta}\Bigr\}.
\]
(a) For $(a,q)\in\mathfrak B(x;r)$, $|g_0(a,e;q)-g_{\rm ss}(x,e)|<(C_1+1)r$; hence $(g_0(a,e;q),Sq)\in\mathfrak B(g_{\rm ss}(x,e);r)$.
(b) If $x>a^*(e)$ and $d(x,e)>c_*r$, then on $\mathfrak B(x;r)$, $g_0(a,e;q)>b$ and the Euler equation holds with equality.
(c) If $x<a^*(e)$ and $d(x,e)>c_*r$, then $g_0(a,e;q)=b$ on $\mathfrak B(x;r)$.
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:Hpath}(a),(c), $|g_0(a,e;q)-g_0(x,e;\pss)|\le\lambda_U|a-x|+M_\infty\|q-\pss\|<\lambda_U(C_1+1)r+M_\infty r=(C_1+\lambda_U)r\le(C_1+1)r$, using $M_\infty=(1-\lambda_U)C_1$; and $\|Sq-\pss\|\le\|q-\pss\|$.
(b) By Lemma~\ref{lem:Hpol}(c),(d), with cash $Rx+we-b-c^*_e=\Rss(x-a^*(e))$, $g_{\rm ss}(x,e)-b=\tilde s\ge s_e\Rss(x-a^*(e))\ge c_0^\flat d(x,e)>(C_1+1)r$. By (a), $g_0(a,e;q)>b$, and interior savings mean the maximum in the crossing equation is the Euler term.
(c) Let $\Theta(a,q):=u'(R_0a+w_0e-b)-\beta R_1\sum_{e'}P(e,e')u'(c_0(b,e';Sq))$, so that $g_0(a,e;q)=b$ iff $\Theta(a,q)\ge0$ (proof of Lemma~\ref{lem:G19}). By Lemma~\ref{lem:Hpol}(c), $\Theta(a^*(e),\pss)=0$, and for $a\in[x,a^*(e)]$ the cash $\Rss a+w_{\rm ss}e-b$ lies in $(0,c^*_e]$, so $\partial_a\Theta(a,\pss)\le-\Rss\kappa_\Theta$; hence $\Theta(x,\pss)\ge\Rss\kappa_\Theta d(x,e)$. On $[b-r_0,\bar a_U]\times U$, $\Theta$ is $L_\Theta$-Lipschitz for $|\cdot|$: the cash argument moves by at most $C_\ell|\Delta|$ and stays $\ge c_{\rm lo}/2$; $u'(c_0(b,e';Sq))\le u'(c_{\rm lo})$ and $c_0(b,e';\cdot)$ is $L_c$-Lipschitz with values $\ge c_{\rm lo}$. So on $\mathfrak B(x;r)$, $\Theta>\Rss\kappa_\Theta d-L_\Theta(C_1+2)r\ge0$.
\end{proof}

\begin{lemma}[One-node step]\label{lem:Hnode}
Let $x\in[b,\bar a]$, $x\notin\cB_e$, $0<r\le r_\theta$, $d(x,e)>c_*r$, and put
\begin{multline*}
K_{\rm loc}:=\max\Bigl\{\beta|u''|_{\max}\bigl[R_{\max}(\lambda_U+M_\infty)+L_c(C_1+3)+R_{\max}^2\bigl(C_1 \\
+1+L_{u''}L_c^2(C_1+2)/\kappa_u\bigr)\bigr],\ L_{u''}L_c(C_1+2)(C_\ell+1)+|u''|_{\max}(C_1+1)\Bigr\}.
\end{multline*}
(a) If $x<a^*(e)$, then $X^a(x,e;r),X^q(x,e;r)\le K_{\rm loc}r$.
(b) If $x>a^*(e)$, let $x^+:=g_{\rm ss}(x,e)$. Every child $(x^+,e')$ with $P(e,e')>0$ satisfies $x^+\in[b,\bar a]$, $x^+\notin\cB_{e'}$, and
\begin{multline*}
X^a(x,e;r)\le\theta\lambda_U\sum_{e'}P(e,e')X^a(x^+,e';r)+K_{\rm loc}r,\qquad X^q(x,e;r) \\
\le\theta\sum_{e'}P(e,e')\bigl[M_\infty X^a+X^q\bigr](x^+,e';r)+K_{\rm loc}r.
\end{multline*}
\end{lemma}
\begin{proof}
Take two points $P_i=(a_i,q_i)\in\mathfrak B(x;r)$, $i=1,2$, write $\Delta$ for differences, $c_i:=c_0(a_i,e;q_i)$, $\xi_i:=u'(c_i)$. By Lemma~\ref{lem:Hpath}, $|c_i-c^*|\le L_c(C_1+2)r$ and $|\Delta c|\le L_c|\Delta|$. The exact bilinear defect $e_4:=\Delta(R_0a)-\Rss\Delta a-x\Delta R_0=(R_{0,2}-\Rss)\Delta a+(a_1-x)\Delta R_0$ satisfies $|e_4|\le(C_1+1)r|\Delta|$. For $\tilde c$ between $c_1,c_2$ with $\Delta\xi=u''(\tilde c)\Delta c$, the term $e_1:=\Delta c-\Delta\xi/u''(c^*)=\Delta c\,(u''(c^*)-u''(\tilde c))/u''(c^*)$ satisfies $|e_1|\le L_{u''}L_c^2(C_1+2)r|\Delta|/\kappa_u$, since $|u''(c^*)|\ge\kappa_u$.

(a) By Lemma~\ref{lem:Hbox}(c), $c_0=R_0a+w_0e-b$ on $\mathfrak B(x;r)$, so $\Delta c=\ell(\Delta)+e_4$, $D_\xi\Delta=u''(c^*)\ell(\Delta)$ and $|\ell(\Delta)|\le C_\ell|\Delta|$. Then $|\Delta\xi-D_\xi\Delta|\le|u''(\tilde c)-u''(c^*)|\,|\ell+e_4|+|u''(c^*)||e_4|\le[L_{u''}L_c(C_1+2)(C_\ell+1)+|u''|_{\max}(C_1+1)]r|\Delta|$, using $(C_1+1)r\le1$.

(b) $x^+\in[b,\bar a]$ by Lemma~\ref{lem:Hpol}(a) and the invariance of $[b,\bar a]$; if $x^+\in\cB_{e'}$, prepending the strictly unconstrained step from $x$ would give $x\in\cB_e$. By Lemma~\ref{lem:Hbox}(a),(b), for $i=1,2$,
\[
\xi_i=\beta\varrho_i\sum_{e'}P(e,e')\,\Xi_{e'}(n_i,Sq_i),\qquad n_i:=g_0(a_i,e;q_i)=R_{0,i}a_i+w_{0,i}e-c_i,\quad\varrho_i:=R_1(q_i),
\]
with $(n_i,Sq_i)\in\mathfrak B(x^+;r)$. Let $f^*_{e'}:=c_{\rm ss}(x^+,e')$, $d^a_{e'}:=\partial_ac_{\rm ss}(x^+,e')\in[0,\Rss]$ (Lemma~\ref{lem:Hpol}(a), Lemma~\ref{lem:G15}), and $D_{e'}=(D^a_{e'},D^q_{e'})$ the derivative of $\Xi_{e'}$ at $(x^+,\pss)$, so $D^a_{e'}=u''(f^*_{e'})d^a_{e'}$, $|D^a_{e'}|\le|u''|_{\max}R_{\max}$ and $|D^q_{e'}[h]|\le|u''|_{\max}L_c\|h\|$. By the definition of the child moduli, $\Delta\Xi_{e'}=D^a_{e'}\Delta n+D^q_{e'}[S\Delta q]+\varrho_{e'}$ with $|\varrho_{e'}|\le X^a_{e'}|\Delta n|+X^q_{e'}\|\Delta q\|$, where $X_{e'}:=X(x^+,e';r)$. Also $\Delta n=\ell(\Delta)+e_4-\Delta c=\ell(\Delta)-\Delta\xi/u''(c^*)+e_4-e_1$.

\emph{Base-point identity.} By Lemma~\ref{lem:Hbox}(b) the Euler identity $\Xi_e(a,q)=\beta R_1(q)\sum_{e'}P(e,e')\Xi_{e'}(R_0a+w_0e-c_0(a,e;q),Sq)$ holds on a neighbourhood of $(x,\pss)$. Both sides are Fr\'echet differentiable at $(x,\pss)$ (Lemma~\ref{lem:G19} at $x$ and at the children, and the chain rule), so with $D_c=D_\xi/u''(c^*)$,
\begin{multline*}
s\,D_\xi\Delta=\beta\Rss\sum_{e'}P(e,e')\bigl[D^a_{e'}\ell(\Delta)+D^q_{e'}[S\Delta q]\bigr] \\
+\beta\Delta R_1\sum_{e'}P(e,e')u'(f^*_{e'}),\qquad s:=1+\beta\Rss\sum_{e'}P(e,e')\frac{D^a_{e'}}{u''(c^*)}\ge1,
\end{multline*}
because $D^a_{e'}\le0$ and $u''(c^*)<0$.

\emph{Difference equation.} Subtracting the two Euler equations, $\Delta\xi=\beta\varrho_2\sum P\Delta\Xi_{e'}+\beta\Delta\varrho\sum P\,\Xi_{e'}(n_1,Sq_1)$. Inserting the expansions and moving the $\Delta\xi$ terms to the left gives $s_2\Delta\xi=\beta\varrho_2\sum P[D^a_{e'}(\ell+e_4-e_1)+D^q_{e'}[S\Delta q]+\varrho_{e'}]+\beta\Delta\varrho\sum P\,\Xi_{e'}(n_1,Sq_1)$, where $s_2:=1+\beta\varrho_2\sum PD^a_{e'}/u''(c^*)\ge1$. Subtract $s_2D_\xi\Delta=sD_\xi\Delta+\beta(\varrho_2-\Rss)\sum P\,(D^a_{e'}/u''(c^*))D_\xi\Delta$ and use the base-point identity (note $\Delta\varrho=\Delta R_1$):
\begin{multline*}
s_2(\Delta\xi-D_\xi\Delta)=\beta(\varrho_2-\Rss)\sum P\bigl[D^a_{e'}(\ell-D_c\Delta)+D^q_{e'}[S\Delta q]\bigr] \\
+\beta\Delta\varrho\sum P\bigl[\Xi_{e'}(n_1,Sq_1)-u'(f^*_{e'})\bigr]+\beta\varrho_2\sum P\bigl[D^a_{e'}(e_4-e_1)+\varrho_{e'}\bigr].
\end{multline*}
Here $|\varrho_2-\Rss|<r$, $\ell-D_c\Delta=g'(x)\Delta a+\psi(x)[\Delta q]$ has modulus $\le(\lambda_U+M_\infty)|\Delta|$ (Lemma~\ref{lem:G19}), $|\Delta\varrho|\le\|\Delta q\|$, $|\Xi_{e'}(n_1,Sq_1)-u'(f^*_{e'})|\le|u''|_{\max}L_c(C_1+2)r$, and $\varrho_2\le R_{\max}$. Dividing by $s_2\ge1$,
\[
|\Delta\xi-D_\xi\Delta|\le\theta\sum_{e'}P(e,e')\bigl(X^a_{e'}|\Delta n|+X^q_{e'}\|\Delta q\|\bigr)+K_{\rm loc}r|\Delta|.
\]
For a common $q$, $|\Delta n|\le\lambda_U|\Delta a|$ (Lemma~\ref{lem:Hpath}(b)); for a common $a$, $|\Delta n|\le M_\infty\|\Delta q\|$ (Lemma~\ref{lem:Hpath}(c)). Taking suprema gives (b).
\end{proof}

\emph{Theorem~\ref{thm:base}(a) in terms of the moduli.} Let $\varepsilon^\flat_G(x,e;r)$ be the joint defect of $G=g_0(\cdot,e;\cdot)$ of Lemma~\ref{lem:G19} over pairs in $\mathfrak B(x;r)$ (the modulus in the formula for $\eta_K$). Since $G=R_0a+w_0e-c_0$, its residual is $e_4-(\Delta c-D_c\Delta)$, and $\Delta c-D_c\Delta=e_1+(\Delta\xi-D_\xi\Delta)/u''(c^*)$. Hence, for $r\le r_\theta$,
\begin{equation}\label{eq:epsX}
\varepsilon^\flat_G(x,e;r)\le K_1r+\kappa_u^{-1}\bigl(X^a(x,e;r)+X^q(x,e;r)\bigr),\qquad K_1:=C_1+1+L_{u''}L_c^2(C_1+2)/\kappa_u .
\end{equation}

\emph{Proof of the main bound and of (a).} Assume (N) and fix $0<r\le r_\theta$. Every atom $o=(x_o,e_o)$ of $\muss$ lies in $[b,\bar a]\times E$, off $\cB$, and its children $(g_{\rm ss}(o),e')$, $P(e_o,e')>0$, are atoms. By Lemma~\ref{lem:Hnode} when $d(o)>c_*r$, and by $X\le K_{\rm triv}$ otherwise, for every atom
\[
X^a(o;r)\le K_{\rm triv}\mathbf 1\{d(o)\le c_*r\}+K_{\rm loc}r+\theta\lambda_U\sum_{e'}P(e_o,e')X^a(g_{\rm ss}(o),e';r),
\]
and the same with $X^q$ on the left and $\theta[M_\infty X^a+X^q]$ in the sum. Multiply by $\muss(\{o\})$ and sum. Since $\muss$ is invariant and purely atomic, $\muss(\{o'\})=\sum\muss(\{o\})P(e_o,e')$ over the pairs $(o,e')$ with $(g_{\rm ss}(o),e')=o'$, so the children terms sum to $\E X:=\sum_o\muss(\{o\})X(o;r)$. With $F^\vee(\rho):=\muss\{d(x,e)\le\rho\}$,
\[
\E X^a\le\frac{K_{\rm triv}F^\vee(c_*r)+K_{\rm loc}r}{1-\theta\lambda_U},\qquad \E X^q\le\frac{K_{\rm triv}F^\vee(c_*r)+K_{\rm loc}r+\theta M_\infty\E X^a}{1-\theta},
\]
where we used $\E X\le K_{\rm triv}<\infty$ to rearrange. States $e$ without binding region have $a^*(e)<b$, so their atoms have $d\ge d_{\rm nk}:=\min\{b-a^*(e):a^*(e)<b\}>0$ ($d_{\rm nk}:=\infty$ if there are none); hence $F^\vee(\rho)\le F(\rho)+\rho/d_{\rm nk}$. Combining with \eqref{eq:epsX} and the formula for $\eta_K$ in Theorem~\ref{thm:base}(a): for $\delta\le r_\theta$,
\[
\eta_K(\delta)\le K\bigl[\delta+F(c_*\delta)\bigr],\qquad K:=\frac{C_1+1}{1-\lambda_U}\max\Bigl\{K_1+\frac{K_2}{\kappa_u}\Bigl(K_{\rm loc}+\frac{K_{\rm triv}c_*}{d_{\rm nk}}\Bigr),\ \frac{K_2K_{\rm triv}}{\kappa_u}\Bigr\},
\]
with $K_2:=\frac1{1-\theta\lambda_U}+\frac1{1-\theta}+\frac{\theta M_\infty}{(1-\theta)(1-\theta\lambda_U)}$. This is the main bound; it concerns the $\muss$-average of the moduli, which is what $\eta_K$ contains. Under (M$_1$), $\eta_K(\delta)\le K(1+C_Fc_*)\delta$. Applying the strict-differentiability estimate with $p=\pss$, $p'=\pss+h$ and any $\delta\in(\|h\|,r_\theta]$, and letting $\delta\downarrow\|h\|$, gives $\|\cK(\pss+h)-K_{\rm ss}-Jh\|\le K(1+C_Fc_*)\|h\|^2$ for $\|h\|<r_\theta$. This is (a).

\begin{lemma}[Excursion representation of $\muss$]\label{lem:Hexc}
Let $I$ be as in Lemma~\ref{lem:Hmu}, $\beta\in I$, $z=(b,e_1)$. Say that an admissible word $v$ \emph{avoids $z$ at $\beta$} if $z_{v_1\cdots v_j}(\beta)\ne z$ for $1\le j\le|v|$ (the empty word avoids $z$). Then
\[
\muss(\beta)=\muss(\beta)(\{z\})\sum_vP(v)\,\mathbf 1_\beta\{v\text{ avoids }z\}\,\delta_{z_v(\beta)},
\]
the sum over all admissible words, $P(\emptyset):=1$. If $v$ avoids $z$ at $\beta$, it avoids $z$ at every $\beta'\in I$ with $\beta'\ge\beta$. Moreover $\sum_vP(v)\,\mathbf 1_{\beta_{\rm hi}}\{v\text{ avoids }z\}\le N'/\eta_I$.
\end{lemma}
\begin{proof}
From $z$ the chain follows $z_v$ along the word $v$ with probability $P(v)$. Let $\tau\ge1$ be the return time to $z$. By Lemma~\ref{lem:Hmu}, $P^{N'}(\cdot,\{z\})\ge\eta_I$ from every state, so $\mathbb P_z(\tau>kN')\le(1-\eta_I)^k$ and $\E_z\tau\le N'/\eta_I$. The occupation measure of one excursion, $\nu(A):=\E_z\sum_{n=0}^{\tau-1}\mathbf 1\{X_n\in A\}=\sum_vP(v)\mathbf 1\{v\text{ avoids }z\}\mathbf 1\{z_v\in A\}$, is a finite invariant measure (the regenerative representation of the invariant measure at an accessible atom; Meyn and Tweedie 2009, Thm.~10.0.1), so by uniqueness (Lemma~\ref{lem:Hmu}(a)) $\muss=\nu/\nu(\text{all})$ and $\muss(\{z\})=\nu(\{z\})/\nu(\text{all})=1/\E_z\tau$, which is the representation. A word fails to avoid $z$ at $\beta'$ only if $x_{v_1\cdots v_j}(\beta')=b$ and $v_j=e_1$ for some $j$; since $x_w(\cdot)\ge b$ is nondecreasing in $\beta$ (Lemma~\ref{lem:Hbeta}(b)), $x_w(\beta')=b$ forces $x_w(\beta)=b$ for $\beta\le\beta'$. Finally $\sum_vP(v)\mathbf 1_{\beta_{\rm hi}}\{\cdot\}=\E_z\tau$ at $\beta_{\rm hi}$, which is $\le N'/\eta_I$.
\end{proof}

\emph{Proof of (b).} Fix the compact interval $I$ and let $D_v(\beta):=x_v(\beta)-a^*(e_v;\beta)$, $e_v$ the last letter of $v$ ($e_\emptyset:=e_1$). By Lemma~\ref{lem:Hexc}, for $\beta\in I$ and $\rho>0$,
\begin{multline*}
F(\rho;\beta)\le F^\vee(\rho;\beta)\le\sum_v\bar m_v\,\mathbf 1\{|D_v(\beta)|\le\rho\},\qquad \bar m_v: \\
=P(v)\,\mathbf 1_{\beta_{\rm hi}}\{v\text{ avoids }z\},\qquad \sum_v\bar m_v\le N'/\eta_I,
\end{multline*}
using $\muss(\{z\})\le1$ and the monotonicity of avoidance. By Lemma~\ref{lem:Hbeta}(b),(c), $D_v$ is continuous on $I$ and $D_v(\beta')-D_v(\beta)\ge\kappa_I(\beta'-\beta)$ for $\beta<\beta'$. Let $\beta_v$ be the zero of $D_v$ in $I$ if it exists, $\min I$ if $D_v>0$ on $I$, and $\max I$ if $D_v<0$ on $I$. In every case $|D_v(\beta)|\ge\kappa_I|\beta-\beta_v|$ on $I$. With the finite measure $\bar\sigma:=\sum_v\bar m_v\delta_{\beta_v}$ and its maximal function $M\bar\sigma(\beta):=\sup_{t>0}\bar\sigma((\beta-t,\beta+t))/(2t)$,
\[
F(\rho;\beta)\le\bar\sigma\bigl([\beta-\rho/\kappa_I,\beta+\rho/\kappa_I]\bigr)\le\bar\sigma\bigl((\beta-2\rho/\kappa_I,\beta+2\rho/\kappa_I)\bigr)\le\frac{4\rho}{\kappa_I}M\bar\sigma(\beta).
\]
So $C_F(\beta)=\sup_{\rho>0}F(\rho;\beta)/\rho\le(4/\kappa_I)M\bar\sigma(\beta)$. By the weak type $(1,1)$ inequality for the maximal function of a finite measure (Rudin, 1987, Thm.~7.4), $\mathrm{Leb}\{M\bar\sigma>t\}\le3\|\bar\sigma\|/t$. Hence $\{\beta\in I:C_F(\beta)>t\}$ lies in an open set of measure at most $12N'/(\eta_I\kappa_It)$, and $C_F<\infty$, i.e.\ (M$_1$), at Lebesgue-a.e.\ $\beta\in I$. Avoidance is decided at $\beta_{\rm hi}$, so no crossing set has to be removed.

\emph{Proof of (c).} Let $\beta\in I$ with $C_F(\beta)<\infty$. Then (N) holds at $\beta$: if an atom $o$ lay in $\cB$, the strictly unconstrained path from $o$ to a primary kink would consist of atoms (each step has positive probability), and the last one would give $F(0;\beta)>0$. So (a) applies at $\beta$, with $C(\beta):=K(1+C_Fc_*)$ and $\varepsilon_0(\beta):=r_\theta/2$ (so that $\|h\|\le\varepsilon_0<r_\theta$), all evaluated at $\beta$. \qed

\emph{The caveats.} (i) If $J$ is an open interval in which $\cZ$ is dense, $C(\cdot)$ and $1/\varepsilon_0(\cdot)$ cannot both be bounded on $J$ (almost everywhere): otherwise, with $\varepsilon_0>\bar\varepsilon\|h_0\|$ and $C\le\bar C$ a.e.\ on $J$, (a) with $h=\varepsilon h_0$ and Theorem~\ref{thm:NU}(a) at some $\beta_0\in\cZ\cap J$ would give $\bar C\|h_0\|^2\ge\Crem(\beta;\bar\varepsilon)\ge c_v/|\beta-\beta_0|$ for a.e.\ $\beta$ near $\beta_0$, which is impossible. Since $\varepsilon_0=r_\theta/2$ is a continuous positive function of $\beta$ (with $\delta_0$ in (A4) fixed on $I$, as is possible on a compact $I$), hence bounded below on compact $\beta$-intervals, it is $C(\cdot)$ that is unbounded. (ii) As $\beta R\to1$ (taking $\delta_0$ proportional to $1-\beta R$), with the distance $d_{\rm nk}$ of the virtual kinks from $b$ held fixed ($K$ contains $K_{\rm triv}c_*/d_{\rm nk}$), $c_{\rm hi}$, $(1-\theta)^{-1}$, $(1-\lambda_U)^{-1}$ and $1/s_{\min}$ grow at most polynomially in $(1-\beta R)^{-1}$, hence so do $c_*$, $K$ and $1/r_\theta$; with $c_0^\flat$, $M$, $\kappa_u$, $\kappa_\Theta$ and $L_\Theta$ held fixed, $C_1\lesssim(1-\beta R)^{-2}$, so $c_*\lesssim(1-\beta R)^{-2}$ and the persistence radius $d/c_*$ is $\gtrsim(1-\beta R)^2\,d$. We do not track the overall degree. This does not apply to the constant $12N'/(\eta_I\kappa_I)$ of (b): in the proof of Lemma~\ref{lem:Hmu}, $N'\ge N_1\ge(\bar a-b)/\eta_0$ with $\bar a-b=S/(1-\lambda)$ and $1-\lambda\asymp(1-\beta R)/\gamma$, so $N'\gtrsim(1-\beta R)^{-1}$ and $1/\eta_I=p_{\min}^{-N'}$ can grow exponentially in $(1-\beta R)^{-1}$. (iii) All bounds concern $\muss$-averages of the moduli; no pointwise policy statement follows.

\subsection{Proof of Theorem~\ref{thm:A}}\label{app:A}
Throughout, (A1), (A2c), (A3), (A4) hold in partial equilibrium, and $f$ is the right-continuous representative of the income density. Since $f$ is integrable and of bounded variation, $2f(u)\le TV_{(-\infty,u]}(f)+TV_{[u,\infty)}(f)$, so $\|f\|_\infty\le V/2$, and for every $t\in\R$, $\int|f(u+t)-f(u)|\,du\le V|t|$.

\begin{lemma}[Transfer to i.i.d.\ income with a density]\label{lem:Htransfer}
With $E:=[e_{\rm lo},e_{\rm hi}]$, $e_1,e_n$ replaced by $e_{\rm lo},e_{\rm hi}$, and every expectation $\sum_{e'}P(e,e')\phi(e')$ replaced by $\int\phi(e')f(e')\,de'$, the statements of Lemma~\ref{lem:mono}(M1), Lemma~\ref{lem:Hmean} (for the probability measure $f(e')de'$, with the directional derivative $\frac{d}{dt}M(z+t\mathbf 1)|_{t=0}=M(z)^{\gamma+1}\int z^{-\gamma-1}f$ for $z\ge c_{\rm lo}$), Lemma~\ref{lem:Hpol}(a)--(e) and Lemma~\ref{lem:Hpath} hold. All policies depend on $(x,e)$ only through cash.
\end{lemma}
\begin{proof}
Existence, uniqueness and optimality of the time-iteration fixed point, and convergence of the iterates, are Ma, Stachurski and Toda (2020, Thm.~2.2), whose framework allows general shock distributions; with i.i.d.\ income the next-period state is next cash alone. In the proofs of Lemmas~\ref{lem:Hmean}, \ref{lem:Hpol} and~\ref{lem:Hpath} the income process enters only through expectations of bounded functions that are monotone in next cash, and every step is a pointwise inequality between such expectations, Banach's theorem, or a pointwise limit. These steps hold for integrals against a probability density by positivity and linearity of the integral; H\"older's inequality in Lemma~\ref{lem:Hmean} holds for integrals; the directional derivative used in Lemma~\ref{lem:Hpol}(d) follows by dominated convergence because $z\ge c_{\rm lo}>0$.
\end{proof}

For a price path $q$ write $\hat c_t(x;q)$ for date-$t$ consumption at normalized cash $x$, $\hat\xi_t:=u'\circ\hat c_t$, and $H_t(\tilde s;q):=\beta R_{t+1}\int\hat\xi_{t+1}(R_{t+1}\tilde s+Y_{t+1,e'};q)f(e')\,de'$. By Lemma~\ref{lem:Htransfer} and the proof of Lemma~\ref{lem:Hpol}(ii), $\hat c_t(x)=x$ for $x\le x^*_t:=\hat c_t(x^*_t)$, where $u'(x^*_t)=H_t(0)$, and $u'(\hat c_t(x))=H_t(x-\hat c_t(x))$ for $x>x^*_t$. At $\pss$ write $\hat\xi:=\hat\xi_t(\cdot;\pss)$, $H$, and $x^*$. Since $u'(x^*)=\beta R\int u'(\hat c(Y_{e'}))f\ge\beta Ru'(Y_{e_{\rm hi}})$, $x^*\le\bar x^*:=(\beta\Rss)^{-1/\gamma}Y_{e_{\rm hi}}$.

\begin{lemma}[Smoothing]\label{lem:Hsmooth}
For every $t$ and $p\in U$: (a) $H_t\in C^1$ on $[0,\infty)$, with $H_t'(\tilde s)=\beta R_{t+1}^2\int\hat\xi_{t+1}'(R_{t+1}\tilde s+Y_{t+1,e'})f(e')\,de'\le0$ and $|H_t'(\tilde s_1)-H_t'(\tilde s_2)|\le\beta R_{\max}^3|u''|_{\max}V|\tilde s_1-\tilde s_2|/w_{\min}$; (b) $\hat c_t$ is $C^1$ on $(x^*_t,\infty)$ with $\hat c_t'=H_t'/(u''(\hat c_t)+H_t')\in[0,1)$, and $\hat c_t'$ is Lipschitz on $(x^*_t,x_{\rm hi}]$ for every $x_{\rm hi}$; so $\hat c_t$ is differentiable at every $x\neq x^*_t$ (no secondary kinks). In $(a,e)$ coordinates the kink graph is the line $R_ta+w_te-b=x^*_t$, transversal to $\{a=b\}$.
\end{lemma}
\begin{proof}
(a) $\hat\xi_{t+1}$ is nonincreasing and Lipschitz with $|\hat\xi_{t+1}'|\le|u''|_{\max}$ a.e.\ on cash $\ge c_{\rm lo}$ (there $\hat c_{t+1}\ge c_{\rm lo}$, and $\hat c_{t+1}$ has slope in $[0,1]$). For fixed $\tilde s$ the set of $e'$ at which $R_{t+1}\tilde s+Y_{t+1,e'}$ is a non-differentiability point of $\hat\xi_{t+1}$ is null, since that set of cash values is null and $e'$ has a density. Difference quotients of the integrand are bounded by $R_{t+1}|u''|_{\max}$, so dominated convergence gives the formula. Substituting $y=R_{t+1}\tilde s+Y_{t+1,e'}$, $H_t'(\tilde s)=\frac{\beta R_{t+1}^2}{w_{t+1}}\int\hat\xi_{t+1}'(y)f\bigl((y-R_{t+1}\tilde s-(R_{t+1}-1)b)/w_{t+1}\bigr)dy$, and the translation estimate for $f$ gives continuity and the Lipschitz bound. (b) Above $x^*_t$, $\hat c_t$ solves $\Phi(c,x):=u'(c)-H_t(x-c)=0$, with $\Phi\in C^1$ and $\partial_c\Phi=u''(c)+H_t'(x-c)\le u''(c)<0$; the implicit function theorem gives the $C^1$ claim and the formula. On cash up to $x_{\rm hi}$ the numerator and denominator are Lipschitz in $x$ and $|u''+H_t'|\ge\gamma(\max\hat c_t)^{-\gamma-1}>0$, so the quotient is Lipschitz. Below $x^*_t$, $\hat c_t=x$. The kink line has slope $-w_t/R_t\neq0$ in the $(a,e)$ plane.
\end{proof}

\emph{The candidate derivative.} At $\pss$ let $x_{\rm hi}:=\Rss\bar a+w_{\rm ss}e_{\rm hi}-b$ and, for $x\in[c_{\rm lo},x_{\rm hi}]$, $x\neq x^*$, put $\tilde s(x):=x-\hat c(x)$, $m'(x,e'):=\Rss\tilde s(x)+Y_{e'}$ and $s(x):=1+H'(\tilde s(x))/u''(\hat c(x))\ge1$ for $x>x^*$. Let $\mathcal L$ be the Banach space of maps $\Lambda:[c_{\rm lo},x_{\rm hi}]\times\ell^\infty\to\R$, linear and bounded in the second argument and Borel in $x$ for each $h$, with norm $\sup_x\|\Lambda(x)\|$. Define $T\Lambda(x):=0$ for $x<x^*$ and, for $x>x^*$ (with $h=(h_0,h_1,\dots)$, $h_0=(h^R_0,h^w_0)$),
\begin{multline*}
T\Lambda(x)[h]:=\frac{\beta}{s(x)}\Bigl\{h^R_0\!\int\!u'(\hat c(m'))f \\
+\Rss\!\int\!\Bigl[\hat\xi'(m')\bigl(h^R_0(\tilde s(x)+b)+h^w_0e'\bigr)+\Lambda(m')[Sh]\Bigr]f\Bigr\},\qquad m'=m'(x,e'),
\end{multline*}
and $T\Lambda(x^*):=0$. $T$ maps $\mathcal L$ into itself (Tonelli; $\hat\xi'$ is Borel) and is a contraction with factor $\beta\Rss\le\theta$, so it has a unique fixed point $\Lambda_\xi$, with $\|\Lambda_\xi\|\le K_\Lambda:=\beta(u'(c_{\rm lo})+\Rss|u''|_{\max}C_m)/(1-\theta)$. For a state $(x,e)\in[b,\bar a]\times E$ with cash $x_c:=\Rss x+w_{\rm ss}e-b\neq x^*$ define the linear map
\[
D_\xi(x,e)[\Delta a,\Delta q]:=\hat\xi'(x_c)\,\ell(\Delta)+\Lambda_\xi(x_c)[S\Delta q],\qquad \ell(\Delta):=\Rss\Delta a+x\Delta R_0+e\Delta w_0,
\]
and $D_\xi[\Delta]:=u''(x^*)\ell(\Delta)$ on the kink line $x_c=x^*$ (a null set for the laws used below). Then $|D_\xi\Delta|\le(|u''|_{\max}C_\ell+K_\Lambda)|\Delta|$. Let $D_c:=D_\xi/u''(\hat c(x_c))$ and $D_G\Delta:=\ell(\Delta)-D_c\Delta$, the candidate derivatives of $c_0$ and $g_0$. Since $\hat c'\in[\kappa,1]$ (Lemma~\ref{lem:Htransfer}) and $(1-\hat c')\Rss\le\lambda$, off the kink line (on it $D_G=0$) $D_G\Delta=(1-\hat c'(x_c))\ell(\Delta)-\Lambda_\xi(x_c)[S\Delta q]/u''(\hat c)$, so $|D_G(\Delta a,0)|\le\lambda|\Delta a|$ and $|D_G\Delta|\le L_n|\Delta|$ with $L_n:=\lambda+C_m+K_\Lambda/\kappa_u$.

\emph{Base-point identity.} At a state with $x_c>x^*$ the children are $(x^+,e')$, $x^+:=g_{\rm ss}(x,e)=b+\tilde s(x_c)$, with cash $m'(x_c,e')$. Differentiating $u'(\hat c(x))=H(x-\hat c(x))$ (Lemma~\ref{lem:Hsmooth}) gives $s(x)\hat\xi'(x)=H'(\tilde s(x))=\beta\Rss^2\int\hat\xi'(m')f$, and the fixed-point equation for $\Lambda_\xi$ with $h=S\Delta q$ gives the $q$-part. Together, with $D^a_{e'}:=\Rss\hat\xi'(m')$ and $D^q_{e'}[k]:=\hat\xi'(m')(x^+k^R_0+e'k^w_0)+\Lambda_\xi(m')[Sk]$ the components of $D_\xi(x^+,e')$,
\begin{multline*}
s\,D_\xi\Delta=\beta\Rss\int\bigl[D^a_{e'}\ell(\Delta)+D^q_{e'}[S\Delta q]\bigr]f(e')\,de' \\
+\beta\Delta R_1\int u'(\hat c(m'))f(e')\,de',\qquad s=1+\beta\Rss\int\frac{D^a_{e'}}{u''(\hat c(x_c))}f\,de',
\end{multline*}
which is the identity used in the proof of Lemma~\ref{lem:Hnode}, with $\sum_{e'}P(e,e')$ replaced by $\int f$. Here $|D^a_{e'}|\le|u''|_{\max}R_{\max}$ and $|D^q_{e'}[k]|\le L_D\|k\|$ with $L_D:=|u''|_{\max}C_m+K_\Lambda$.

\emph{Moduli.} Define $X^a,X^q$ on $\mathfrak B(x;r)$ as in Appendix~\ref{app:Rtheta}, with this $D_\xi$, for states $(x,e)\in[b,\bar a]\times E$; $d(x,e):=|x-a^*(e)|$ with $a^*(e):=(x^*+b-w_{\rm ss}e)/\Rss$; and $K^A_{\rm triv}:=|u''|_{\max}(L_c+C_\ell)+K_\Lambda\ge X$. Lemma~\ref{lem:Hbox} holds with the same proof (by Lemma~\ref{lem:Htransfer}), with $s_{\min}\ge1/(1+\beta\Rss^2(\bar x^*/c_{\rm lo})^{\gamma+1})$ and $\kappa_\Theta:=\gamma(\bar x^*)^{-\gamma-1}$ in the definition of $c_*$. The proof of Lemma~\ref{lem:Hnode} holds with the base-point identity above, $\int f$ in place of $\sum_{e'}P(e,e')$, the bounds $L_n$ for $|\ell-D_c\Delta|$ and $L_D$ for $D^q_{e'}$, and hence with
\begin{multline*}
K^A_{\rm loc}:=\max\Bigl\{\beta|u''|_{\max}\bigl[R_{\max}L_n+L_c(C_1+2)+R_{\max}^2\bigl(C_1+1 \\
+L_{u''}L_c^2(C_1+2)/\kappa_u\bigr)\bigr]+\beta L_D,\ L_{u''}L_c(C_1+2)(C_\ell+1)+|u''|_{\max}(C_1+1)\Bigr\}.
\end{multline*}
(The residuals $\varrho_{e'}$ are Borel in $e'$, so the integrals are defined.)

\begin{lemma}[Uniform residual bound off the kink band]\label{lem:HbandA}
For $0<r\le r_\theta$ let $\bar X^a(r)$, $\bar X^q(r)$ be the suprema of $X^a(x,e;r)$, $X^q(x,e;r)$ over states in $[b,\bar a]\times E$ with $d(x,e)>c_*r$, and $\pi_*:=\Rss c_*V/w_{\rm ss}$. Then
\begin{multline*}
\bar X^a(r)\le A_ar,\quad A_a:=\frac{K^A_{\rm loc}+\theta\lambda_UK^A_{\rm triv}\pi_*}{1-\theta\lambda_U};\qquad \bar X^q(r) \\
\le A_qr,\quad A_q:=\frac{K^A_{\rm loc}+\theta\bigl(M_\infty A_a+(M_\infty+1)K^A_{\rm triv}\pi_*\bigr)}{1-\theta}.
\end{multline*}
\end{lemma}
\begin{proof}
For a child $(x^+,e')$, $d(x^+,e')\le c_*r$ iff $|\Rss x^++w_{\rm ss}e'-b-x^*|\le\Rss c_*r$, an interval of $e'$ of length $2\Rss c_*r/w_{\rm ss}$, of $f$-probability at most $\pi_*r$. For a state with $d>c_*r$, Lemma~\ref{lem:Hnode} (as transferred) gives $X^a\le K^A_{\rm loc}r$ if it is constrained, and otherwise $X^a\le\theta\lambda_U\int X^a(x^+,e')f\,de'+K^A_{\rm loc}r\le\theta\lambda_U(\bar X^a+K^A_{\rm triv}\pi_*r)+K^A_{\rm loc}r$, bounding the child modulus by $\bar X^a$ off the band and by $K^A_{\rm triv}$ on it (more precisely, the bound is applied to $|\varrho_{e'}|$ inside the integral). Taking the supremum and using $\bar X^a\le K^A_{\rm triv}<\infty$ gives the first bound. The second follows in the same way from the $X^q$ inequality.
\end{proof}

\emph{Proof of Theorem~\ref{thm:A}.} Let $\delta\le\delta_1$, with $\delta_1:=r_\theta$, $p,p'\in B(\pss,\delta)$, $h:=p'-p$. Draw $a_0$ from the initial law on $[b,\bar a]$ and an i.i.d.\ income path with $e_0$ independent of $a_0$. Let $x_k,y_k,z_k$ be the asset paths under $\pss,p,p'$ from $a_0$, so $K_t(p)=\E y_t$ and $x_k\in[b,\bar a]$. As in the proof of Theorem~\ref{thm:base}(a), Lemma~\ref{lem:Htransfer} (Lemma~\ref{lem:Hpath}(c)) gives $|y_k-x_k|,|z_k-x_k|\le C_1\delta$ and $|\Delta_k|\le C_1\|h\|$ for $\Delta_k:=z_k-y_k$. Put $L_0:=0$, $L_{k+1}:=D_G(x_k,e_k)[L_k,S^kh]$, i.e.\ $L_{k+1}=g'_kL_k+\psi_k[S^kh]$ with $g'_k:=D_G(x_k,e_k)[1,0]\in[0,\lambda]$, and $(Jh)_t:=\E L_t$; $J$ is linear with $|(Jh)_t|\le L_n\|h\|/(1-\lambda)$. With $G(a,q):=g_0(a,e_k;q)$ and $g_k(\cdot;p)=G(\cdot,S^kp)$,
\[
\Delta_{k+1}-L_{k+1}=g'_k(\Delta_k-L_k)+E_k,\qquad E_k:=G(z_k,S^kp')-G(y_k,S^kp)-D_G(x_k,e_k)[\Delta_k,S^kh].
\]
Both points lie in $\mathfrak B(x_k;\delta)$. If $d(x_k,e_k)>c_*\delta$, the argument for \eqref{eq:epsX} (with $D_c$ as above) and Lemma~\ref{lem:HbandA} give $|E_k|\le[K_1+\kappa_u^{-1}(A_a+A_q)]\delta\,(|\Delta_k|+\|h\|)$; in every case $|E_k|\le K_G(|\Delta_k|+\|h\|)$ with $K_G:=\lambda_U+M_\infty+L_n$. Given $x_k$, $e_k$ is independent with density $f$, so $\mathbb P(d(x_k,e_k)\le c_*\delta)\le\pi_*\delta$, whatever the law of $x_k$. Hence $\E|E_k|\le(C_1+1)\|h\|\,\delta\,[K_1+\kappa_u^{-1}(A_a+A_q)+K_G\pi_*]$, and since $|\Delta_t-L_t|\le\sum_{k<t}\lambda^{t-1-k}|E_k|$,
\[
\sup_{t\ge1}|K_t(p')-K_t(p)-(Jh)_t|\le C_K\delta\|h\|,\qquad C_K:=\frac{(C_1+1)\,[K_1+\kappa_u^{-1}(A_a+A_q)+K_G\Rss c_*V/w_{\rm ss}]}{1-\lambda}.
\]
So $J$ is the strict Fr\'echet derivative of $\cK$ at $\pss$ (the sequence-space Jacobian for the given initial law), and with $p=\pss$, $p'=\pss+h$ and $\delta\downarrow\|h\|$, $\|\cK(\pss+h)-\cK(\pss)-Jh\|\le C_K\|h\|^2$ for $\|h\|<r_\theta$. Every constant above is an explicit expression in $(\beta,\gamma,\Rss,w_{\rm ss},b,e_{\rm lo},e_{\rm hi},V,\delta_0)$ built from the constants of Lemmas~\ref{lem:Hpath}, \ref{lem:Hbox} and the bounds $\bar x^*$, $s_{\min}$ above, continuous on the open set defined by (A3)/(A4). No (N), (M$_1$), mixing constant or margin was used. \qed

\emph{A cash-shifting tax.} With $\tau_t=(R_t-1)B$, cash is $R_t(a-B)+B+w_te$. This changes $Y_{t,e}$ to $(R_t-1)(b-B)+w_te$ (positive by (A3)), $\ell(\Delta)$ to $\Rss\Delta a+(x-B)\Delta R_0+e\Delta w_0$, and $C_m,C_\ell$ by $|B|$; every step above is unchanged.

\subsection{Household lemmas at fixed prices}\label{app:HH}
Throughout this subsection prices are fixed at $(R,w)$ with $R,w>0$ (in the body, $R=\Rss$, $w=w_{\rm ss}$), (A1)--(A3) hold, and $Y_e:=(R-1)b+we>0$ for all $e$; $c_{\rm lo}:=Y_{e_1}$. We use the normalization of Lemma~\ref{lem:mono}: $x:=m-b>0$ (with $m=Ra+we$), savings $\tilde s=a'-b\ge0$, next cash $x'=R\tilde s+Y_{e'}$, consumption $c(x,e)\in(0,x]$, time-iteration operator $K$ on the class $\mathcal C$, and the optimal policy $c=c^*$ (the fixed point). Policies on the asset scale are $c(a,e)$, $g(a,e)=b+\tilde s$ at $x=Ra+we-b$; the domain contains a neighbourhood of $a=b$, since $x>0$ there. Write $A:=R(\beta R)^{-1/\gamma}$, $\kappa:=\max\{0,1-1/A\}$, $\lambda:=\min\{R,(\beta R)^{1/\gamma}\}$, $M_\pi(z):=(\sum_i\pi_iz_i^{-\gamma})^{-1/\gamma}$ for a probability vector $\pi$ and $z\in(0,\infty)^n$, and $\psi_c(\tilde s,e):=(\beta R)^{-1/\gamma}M_{P(e,\cdot)}\big(c(R\tilde s+Y_{\cdot},\cdot)\big)$.

\begin{lemma}[CRRA certainty equivalent]\label{lem:Hmean}
$M_\pi$ is nondecreasing, $M_\pi(kz)=kM_\pi(z)$, $M_\pi(k\mathbf 1)=k$, $M_\pi$ is concave and superadditive; in particular $M_\pi(z+t\mathbf 1)\ge M_\pi(z)+t$ for $t\ge0$. $M_\pi$ is $C^1$ on $(0,\infty)^n$ with $\partial_iM_\pi(z)=\pi_iz_i^{-\gamma-1}M_\pi(z)^{\gamma+1}$.
\end{lemma}
\begin{proof}
Let $q:=\gamma/(\gamma+1)\in(0,1)$. For $y>0$ with $\sum\pi_iy_i^q=1$, H\"older's inequality with exponents $1/q$ and $1/(1-q)$ applied to $(z_iy_i)^q$ and $z_i^{-q}$ gives $1=\sum\pi_iy_i^q\le(\sum\pi_iz_iy_i)^q(\sum\pi_iz_i^{-q/(1-q)})^{1-q}$. Since $q/(1-q)=\gamma$ and $(1-q)/q=1/\gamma$, this is $\sum\pi_iz_iy_i\ge M_\pi(z)$, with equality for $y_i\propto z_i^{-\gamma-1}$. So $M_\pi(z)=\min_y\sum_i\pi_iz_iy_i$ over such $y$: a minimum of linear functionals with nonnegative coefficients, hence concave, superadditive and nondecreasing. Homogeneity and $M_\pi(k\mathbf 1)=k$ are immediate, and superadditivity with monotonicity gives $M_\pi(z+t\mathbf 1)\ge M_\pi(z)+t$. The derivative formula is direct differentiation.
\end{proof}

\begin{lemma}[Shape of the steady-state policy]\label{lem:Hpol}
(a) For each $e$, $x\mapsto c(x,e)$ is concave and nondecreasing, $x\mapsto\tilde s(x,e)=x-c(x,e)$ is convex and nondecreasing, and $c(x_2,e)-c(x_1,e)\ge\kappa(x_2-x_1)$ for $x_1<x_2$. Hence $a\mapsto g(a,e)$ is convex, nondecreasing and $\lambda$-Lipschitz, and $\lambda<1$.
(b) $c(x,e)\ge c_{\rm lo}$ whenever $x\ge Y_e$ (that is, $a\ge b$).
(c) (Kink.) Put $c^*_e:=\psi_c(0,e)$, i.e.\ $u'(c^*_e)=\beta R\sum_{e'}P(e,e')u'(c(Y_{e'},e'))$, and $a^*(e):=(c^*_e+b-we)/R$. Then $g(a,e)=b$ for $Ra+we-b\le c^*_e$, i.e.\ $a\le a^*(e)$, and $g(a,e)>b$ for $a>a^*(e)$; $c^*_e\ge(\beta R)^{-1/\gamma}c_{\rm lo}>c_{\rm lo}$.
(d) (Right slope at the kink.) In cash units, $\partial^+\tilde s(c^*_e,e)\ge s_e:=1/(1+Q_e)$ with $Q_e:=\beta R^2\sum_{e'}P(e,e')\big(c^*_e/c(Y_{e'},e')\big)^{\gamma+1}\le\beta R^2(c^*_e/c_{\rm lo})^{\gamma+1}$. Hence $\tilde s(x,e)\ge s_e(x-c^*_e)$ for $x\ge c^*_e$.
(e) (Bounded support.) With $S:=w(e_n-e_1)$ and $\bar a:=b+S/(1-\lambda)$, $g([b,\bar a],e)\subset[b,\bar a]$ for every $e$, and $c\le c_{\rm hi}:=R\bar a+we_n-b$ on $[b,\bar a]\times E$.
\end{lemma}
\begin{proof}
\emph{One-step facts.} Let $c\in\mathcal C$. (i) $x\mapsto x-Kc(x,e)$ is nondecreasing: this is the argument for (M1) in the proof of Lemma~\ref{lem:mono}, which uses only the defining equation of $Kc$ and monotonicity of $c$. (ii) $Kc(x,e)=x$ iff $u'(x)\ge\beta R\sum_{e'}P(e,e')u'(c(Y_{e'},e'))$, i.e.\ iff $x\le\psi_c(0,e)$; otherwise $Kc(x,e)<x$, the maximum in the defining equation is its first term, and $\tilde s=x-Kc(x,e)>0$ solves $x=X_c(\tilde s):=\tilde s+\psi_c(\tilde s,e)$. Indeed at $\xi=x$ the next cash is $Y_{e'}$; and if $\xi<x$ then $u'(\xi)>u'(x)$. In either case the Euler inequality $u'(Kc(x,e))\ge\beta R\sum P(e,e')u'(c(R\tilde s+Y_{e'},e'))$, i.e.\ $Kc(x,e)\le\psi_c(\tilde s,e)$, holds.

\emph{Invariant properties.} Each of the following properties of $c\in\mathcal C$ is preserved under pointwise limits and holds for $c_0(x,e)=x$: (P1) $c(\cdot,e)$ concave for all $e$; (P2) $c(x_2,e)-c(x_1,e)\ge\kappa(x_2-x_1)$ for $x_1<x_2$. We show that $K$ preserves each. By the proof of Lemma~\ref{lem:mono}, $K^nc_0\to c^*$ pointwise, so $c^*$ has (P1) and (P2).

(P1): if $c$ is concave and nondecreasing in $x$, then $\tilde s\mapsto c(R\tilde s+Y_{e'},e')$ is concave and nondecreasing; by Lemma~\ref{lem:Hmean}, $\psi_c(\cdot,e)$ is concave, nondecreasing and continuous on $[0,\infty)$, so $X_c$ is concave, continuous, strictly increasing and unbounded. Its inverse is convex and increasing on $[X_c(0),\infty)$, and by (ii) $x-Kc(x,e)$ equals $0$ on $(0,X_c(0)]$ and $X_c^{-1}(x)$ above. This function is convex: both pieces are convex, it is continuous at $X_c(0)$, and its left derivative there is $0\le$ its right derivative. So $Kc(\cdot,e)$ is concave.

(P2): let $x_1<x_2$, $c_i:=Kc(x_i,e)$, $\tilde s_i:=x_i-c_i$; by (i) $\Delta\tilde s:=\tilde s_2-\tilde s_1\ge0$. If $x_2\le X_c(0)$ then $c_i=x_i$ and $\Delta c=\Delta x\ge\kappa\Delta x$. Otherwise $c_2=\psi_c(\tilde s_2,e)$ and $c_1\le\psi_c(\tilde s_1,e)$ by (ii). By (P2) for $c$, $c(R\tilde s_2+Y_{e'},e')\ge c(R\tilde s_1+Y_{e'},e')+\kappa R\Delta\tilde s$ for each $e'$, so Lemma~\ref{lem:Hmean} gives $c_2\ge c_1+A\kappa\Delta\tilde s=c_1+A\kappa(\Delta x-\Delta c)$, i.e.\ $\Delta c\ge\frac{A\kappa}{1+A\kappa}\Delta x=\kappa\Delta x$ (if $A>1$, $A\kappa=A-1$; if $A\le1$, $\kappa=0$).

(a) Concavity and monotonicity of $c^*$ give convexity of $\tilde s$; $\tilde s$ is nondecreasing by (M1). On the asset scale $g=b+\tilde s(Ra+we-b)$, so $g$ is convex and nondecreasing with slope at most $R(1-\kappa)$. If $A>1$ this is $R/A=(\beta R)^{1/\gamma}$; if $A\le1$ it is $R$, and then $R\le(\beta R)^{1/\gamma}$. In both cases it is $\lambda$, and $\lambda\le(\beta R)^{1/\gamma}<1$ or $\lambda=R\le(\beta R)^{1/\gamma}<1$.

(b) Let $\ell:=\max_eu'(c(Y_e,e))$. If $c(Y_e,e)=Y_e$ then $u'(c(Y_e,e))\le u'(c_{\rm lo})$. Otherwise $u'(c(Y_e,e))=\beta R\sum P(e,e')u'(c(R\tilde s+Y_{e'},e'))\le\beta R\ell$, because $c(\cdot,e')$ is nondecreasing and $R\tilde s+Y_{e'}\ge Y_{e'}$. So $\ell\le\max\{u'(c_{\rm lo}),\beta R\ell\}$, hence $\ell\le u'(c_{\rm lo})$ as $\beta R<1$. Monotonicity in $x$ gives the claim.

(c) The first claims are (ii) for $c=c^*$ (note $K c^*=c^*$ and $\psi_{c^*}(0,e)=c^*_e$), translated with $x=Ra+we-b$. By (b), $c(Y_{e'},e')\ge c_{\rm lo}$, so $c^*_e=(\beta R)^{-1/\gamma}M(c(Y_\cdot,\cdot))\ge(\beta R)^{-1/\gamma}c_{\rm lo}$.

(d) For $x>c^*_e$, $\tilde s(x)=X^{-1}(x)$ with $X=X_{c^*}$ concave and strictly increasing, $X(0)=c^*_e$. Its right derivative at $0$ is $1+\partial^+\psi(0)$, and $\tilde s$ has right derivative $1/(1+\partial^+\psi(0))$ at $c^*_e$. Since $\tilde s$ is nondecreasing, $c(x'+h,e')\le c(x',e')+h$, so $\psi(h)\le(\beta R)^{-1/\gamma}M(z+Rh\mathbf 1)$ with $z_{e'}=c(Y_{e'},e')$, and by Lemma~\ref{lem:Hmean} $\partial^+\psi(0)\le(\beta R)^{-1/\gamma}R\sum_{e'}\partial_{e'}M(z)=(\beta R)^{-1/\gamma}RM(z)^{\gamma+1}\sum P(e,e')z_{e'}^{-\gamma-1}$. With $M(z)=(\beta R)^{1/\gamma}c^*_e$ this equals $Q_e$. The bound on $Q_e$ is (b). The last claim is convexity of $\tilde s$.

(e) By (a), $g(a,e)-b\le g(b,e)-b+\lambda(a-b)$, and $g(b,e)-b=Y_e-c(Y_e,e)\le Y_e-c_{\rm lo}=w(e-e_1)\le S$ by (b). So $a-b\le S/(1-\lambda)$ implies $g(a,e)-b\le S+\lambda S/(1-\lambda)=S/(1-\lambda)$. Finally $c\le x=Ra+we-b$.
\end{proof}

\begin{lemma}[The lowest income state]\label{lem:Hlow}
(a) $g(b,e_1)=b$, with $c^*_{e_1}>c_{\rm lo}$; hence $a^*(e_1)>b$ and $g(\cdot,e_1)\equiv b$ on $[b,a^*(e_1)]$. (b) $g(a,e_1)<a$ for every $a>b$. Neither uses any property of $P$.
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:Hpol}(c), $c^*_{e_1}\ge(\beta R)^{-1/\gamma}c_{\rm lo}>c_{\rm lo}=Y_{e_1}$, so $a^*(e_1)>(Y_{e_1}+b-we_1)/R=b$, and $g(a,e_1)=b$ for $a\le a^*(e_1)$.
(b) Fix $a>b$ and suppose $g(a,e_1)\ge a$. Write $c(a,e)$ for consumption at assets $a$. Put $e^{(0)}:=e_1$ and let $H_k$ be: $g(a,e^{(k)})\ge a$ and $c(a,e^{(k)})\le c(a,e_1)$. $H_0$ holds. Given $H_k$, $g(a,e^{(k)})>b$, so the Euler equation holds with equality, and since $c$ is nondecreasing in assets, $u'(c(a,e^{(k)}))\le\beta R\sum_{e''}P(e^{(k)},e'')u'(c(a,e''))$. If every $e''$ in the support of $P(e^{(k)},\cdot)$ had $u'(c(a,e''))\le u'(c(a,e^{(k)}))$, we would get $u'(c(a,e^{(k)}))\le\beta Ru'(c(a,e^{(k)}))$, impossible. So some $e^{(k+1)}$ in the support has $c(a,e^{(k+1)})<c(a,e^{(k)})\le c(a,e_1)$. Since $e_1$ is the lowest income, $Ra+we^{(k+1)}\ge Ra+we_1$, so $g(a,e^{(k+1)})>Ra+we_1-c(a,e_1)=g(a,e_1)\ge a$, which is $H_{k+1}$. The values $c(a,e^{(k)})$ strictly decrease in $k$, so the $e^{(k)}$ are distinct, which is impossible for more than $|E|$ indices.
\end{proof}

\begin{lemma}[Stationary law]\label{lem:Hmu}
Assume in addition (A5$^-$), and let $I$ be a compact interval with $\beta R<1$ on $I$. Let $p_{\min}$ be the smallest positive entry of $P$, $\beta_{\rm hi}:=\max I$, $\bar a_{\rm hi}:=\bar a(\beta_{\rm hi})$. There is $N'$, depending only on $I$ and the primitives, such that for every $\beta\in I$ the chain $(a,e)\mapsto(g(a,e;\beta),e')$, $e'\sim P(e,\cdot)$, on $[b,\bar a(\beta)]\times E$ satisfies $P_\beta^{N'}((a,e),\{z\})\ge\eta_I:=p_{\min}^{N'}$ for all $(a,e)$, with $z:=(b,e_1)$. Consequently, for every $\beta\in I$:
(a) there is a unique invariant law $\muss(\beta)$, and $\muss(\beta)(\{z\})\ge\eta_I$;
(b) $\muss(\beta)$ is purely atomic and concentrated on the forward orbit $\mathcal O$ of $z$: the points $z_v=(x_v,e)$, where for an admissible word $v=(v_1,\dots,v_k)$ (that is, $P(e_1,v_1)\prod_jP(v_{j-1},v_j)>0$, $v_0:=e_1$, $e:=v_k$) $x_v$ is defined by $x_\emptyset=b$ and $x_{v_1\dots v_j}=g(x_{v_1\dots v_{j-1}},v_{j-1})$; and $\muss(\{z_v\})\ge\eta_I\,P(v)$ with $P(v):=P(e_1,v_1)\prod_{j\ge2}P(v_{j-1},v_j)$;
(c) $\muss(\{b\}\times E)\ge(1-\beta R)(c_{\rm lo}/c_{\rm hi})^\gamma$.
\end{lemma}
\begin{proof}
For $\beta\le\beta'$ in $I$: $\lambda(\beta)\le\lambda(\beta')$, so $\bar a(\beta)\le\bar a(\beta')$; and $g(\cdot,e;\beta)\le g(\cdot,e;\beta')$ by (M2). Let $h:=g(\cdot,e_1;\beta_{\rm hi})$. By Lemma~\ref{lem:Hlow}, $h(a)<a$ on $(b,\bar a_{\rm hi}]$, and $a\mapsto h(a)-a$ is continuous and negative on the compact set $[a^*(e_1;\beta_{\rm hi}),\bar a_{\rm hi}]\subset(b,\bar a_{\rm hi}]$, so $h(a)\le a-\eta_0$ there for some $\eta_0>0$; and $h=b$ on $[b,a^*(e_1;\beta_{\rm hi})]$. Hence $h^{N_1}(\bar a_{\rm hi})=b$ with $N_1:=\lceil(\bar a_{\rm hi}-b)/\eta_0\rceil+1$. For $\beta\in I$ and $a\le\bar a(\beta)$, induction with (M1)--(M2) gives $g(\cdot,e_1;\beta)^n(a)\le h^n(\bar a_{\rm hi})$, so $N_1$ consecutive $e_1$-draws bring any such $a$ to $b$, and $z$ is fixed under $e_1$-draws. From $(a,e)$, irreducibility gives a path $e\to\dots\to e_1$ of length $k\le|E|-1$, each step of probability $\ge p_{\min}$, along which assets stay in $[b,\bar a(\beta)]$ (Lemma~\ref{lem:Hpol}(e)). Follow it by $N'-k$ draws of $e_1$, with $N':=|E|-1+N_1$; as $P(e_1,e_1)\ge p_{\min}$, $P^{N'}_\beta((a,e),\{z\})\ge p_{\min}^{N'}$.
(a) The minorization gives $\|\nu P^{N'}-\nu'P^{N'}\|_{TV}\le(1-\eta_I)\|\nu-\nu'\|_{TV}$, hence a unique invariant law, and $\muss(\{z\})=(\muss P^{N'})(\{z\})\ge\eta_I$.
(b) $\mathcal O$ is countable and forward invariant: the successors of $z_v$ are $z_{ve'}$. Hence $P^{N'}(s,\mathcal O^c)=0$ for $s\in\mathcal O$, and $P^{N'}(s,\mathcal O^c)\le1-\eta_I$ for every $s$. So $\muss(\mathcal O^c)=\int P^{N'}(s,\mathcal O^c)\muss(ds)\le(1-\eta_I)\muss(\mathcal O^c)$, i.e.\ $\muss(\mathcal O^c)=0$. Invariance gives $\muss(\{z_{ve'}\})\ge\muss(\{z_v\})P(v_k,e')$, and induction from (a) gives the bound.
(c) Let ${\rm gap}(a,e):=u'(c(a,e))-\beta R\sum_{e'}P(e,e')u'(c(g(a,e),e'))\ge0$, which vanishes where $g>b$. By invariance $\E_\mu\sum_{e'}P(e,e')u'(c(g(a,e),e'))=\E_\mu u'(c)$, so $\E_\mu{\rm gap}=(1-\beta R)\E_\mu u'(c)\ge(1-\beta R)u'(c_{\rm hi})$. Also ${\rm gap}\le u'(c)\le u'(c_{\rm lo})$ on $[b,\bar a]\times E$, so $\E_\mu{\rm gap}\le u'(c_{\rm lo})\mu(\{g=b\})$. Finally $\mu(\{b\}\times E)=\mu(\{g=b\})$ by invariance.
\end{proof}

\begin{lemma}[Exact non-differentiability set]\label{lem:G15}
Let $\cB_e$ be the set of $a\ge b$ for which there are $n\ge0$ and states $e=e_{(0)},\dots,e_{(n)}$ with $P(e_{(j)},e_{(j+1)})>0$ such that the positions $a_0=a$, $a_{j+1}=g(a_j,e_{(j)})$ satisfy $a_j>a^*(e_{(j)})$ for $j<n$ and $a_n=a^*(e_{(n)})$. Then for every $e$, $\{a\ge b: g(\cdot,e)\text{ is not differentiable at }a\}=\cB_e$.
\end{lemma}
\begin{proof}
Write $\xi(a,e):=u'(c(a,e))$. Since $c(\cdot,e)$ is concave (Lemma~\ref{lem:Hpol}(a)) and $u'$ is convex and decreasing, $\xi(\cdot,e)$ is convex and nonincreasing, with one-sided derivatives $\xi'_\pm=u''(c)\,c'_\pm$; put $J(a,e):=|\xi'_-(a,e)|-|\xi'_+(a,e)|=|u''(c)|(\partial^+g-\partial^-g)(a,e)\ge0$. As $|u''|>0$, $J(a,e)=0$ iff $g(\cdot,e)$ is differentiable at $a$. Since $0\le\partial^\pm g\le\lambda$, $c'_\pm\in[R-\lambda,R]$, and, by continuity and Lemma~\ref{lem:Hpol}(b), $c\ge c_{\rm lo}'$ on $[b-r,\infty)\times E$ for some $r>0$ and $c'_{\rm lo}>0$, $J\le\bar\Xi:=\gamma(c_{\rm lo}')^{-\gamma-1}R$ there.

\emph{Three cases at $a\ge b$ in state $e$.} (1) $a<a^*(e)$: $g\equiv b$ near $a$, so $J=0$. (2) $a=a^*(e)$: $\partial^-g=0$ and $\partial^+g\ge Rs_e>0$ (Lemma~\ref{lem:Hpol}(c),(d)), so $J>0$. (3) $a>a^*(e)$: near $a$, $g>b$ and $\xi(a',e)=V(g(a',e))$ with $V(y):=\beta R\sum_{e'}P(e,e')\xi(y,e')$, which is convex. $g(\cdot,e)$ is strictly increasing near $a$: if $g(a+h)=g(a)$ then $\xi(a+h)=\xi(a)$, whereas $c(a+h)=c(a)+Rh$. For $h\downarrow0$ let $D_h:=(g(a+h)-g(a))/h>0$. The mean value theorem for $u'$ and the definition of one-sided derivatives give $|u''(\tilde c_h)|(R-D_h)=v_hD_h$ with $\tilde c_h\to c(a,e)$ and $v_h\to v_+:=|V'_+(g(a))|$. Hence $\partial^+g(a)=f(v_+)$ with $f(v):=RU/(U+v)$, $U:=|u''(c(a,e))|$; likewise $\partial^-g(a)=f(v_-)$, $v_-:=|V'_-(g(a))|\ge v_+$. Since $f$ is decreasing and convex with $|f'(v)|=f(v)^2/(RU)$,
\[
0\le\partial^+g-\partial^-g\le\frac{(\partial^+g)^2}{RU}(v_--v_+),\qquad v_--v_+=\beta R\sum_{e'}P(e,e')J(g(a),e'),
\]
and $v_-=v_+$ iff $J(g(a),e')=0$ for every $e'$ with $P(e,e')>0$. So in case (3), $J(a,e)\le\beta\lambda^2\sum_{e'}P(e,e')J(g(a,e),e')$, and $J(a,e)>0$ iff $J(g(a,e),e')>0$ for some $e'$ with $P(e,e')>0$.

\emph{$\cB_e\subset$ non-differentiability.} Induct on the $n$ in the definition: $n=0$ is case (2); for $n\ge1$, $a_0$ is in case (3), and $J(a_1,e_{(1)})>0$ by induction, so $J(a_0,e)>0$.

\emph{The converse.} Let $\mathcal N:=\{(a,e):a\ge b,\ a\notin\cB_e\}$. If $(a,e)\in\mathcal N$ is in case (3), then every successor $(g(a,e),e')$ with $P(e,e')>0$ lies in $\mathcal N$ (otherwise $a\in\cB_e$), and $(a,e)$ is not in case (2). By induction on $n$, $J\le(\beta\lambda^2)^n\bar\Xi$ on $\mathcal N$ for every $n$: it holds for $n=0$; in case (1) $J=0$; in case (3) $J(a,e)\le\beta\lambda^2\max_{e'}J(g(a,e),e')\le(\beta\lambda^2)^{n+1}\bar\Xi$. As $\beta\lambda^2<1$, $J=0$ on $\mathcal N$.
\end{proof}

\begin{lemma}[Dependence on $\beta$]\label{lem:Hbeta}
Let $I$ be compact with $\beta R<1$ on $I$, $\beta_{\rm lo}:=\min I$, $\beta_{\rm hi}:=\max I$, $\lambda_I:=\lambda(\beta_{\rm hi})$, $\bar a_I:=\bar a(\beta_{\rm hi})$, $c_{{\rm hi},I}:=R\bar a_I+we_n-b$, and $c^*_{\max}:=\max_ec^*_e(\beta_{\rm lo})$. For $\beta<\beta'$ in $I$, every state $e$ and every admissible word $v$:
(a) $c^*_e(\beta')\le(\beta/\beta')^{1/\gamma}c^*_e(\beta)$; so $a^*(e;\cdot)$ is strictly decreasing, and $c^*_e(\beta)\le c^*_{\max}\le(\beta_{\rm lo}R)^{-1/\gamma}Y_{e_n}$;
(b) $x_v(\beta)\le x_v(\beta')$, and $D_{v,e}(\beta')-D_{v,e}(\beta)\ge\kappa_I(\beta'-\beta)$, where $D_{v,e}:=x_v-a^*(e)$ and $\kappa_I:=c_{\rm lo}\min(1,1/\gamma)/(\beta_{\rm hi}R)$;
(c) $\sup_{[b,\bar a_I]\times E}|g(\cdot;\beta)-g(\cdot;\beta')|\le L_c|\beta-\beta'|$ with $L_c:=Rc_{\rm lo}^{-\gamma}c_{{\rm hi},I}^{\gamma+1}/(\gamma(1-\beta_{\rm hi}R))$, and $|a^*(e;\beta)-a^*(e;\beta')|\le L_*|\beta-\beta'|$ with $L_*:=c_{\rm lo}^{-\gamma}(c^*_{\max})^{\gamma+1}/(\gamma(1-\beta_{\rm hi}R))$;
(d) $|x_v(\beta)-x_v(\beta')|\le L_c|\beta-\beta'|/(1-\lambda_I)$, so $|D_{v,e}(\beta)-D_{v,e}(\beta')|\le L_D|\beta-\beta'|$ with $L_D:=L_c/(1-\lambda_I)+L_*$, uniformly in $v$; and $d_H(A_e(\beta),A_e(\beta'))\le L_c|\beta-\beta'|/(1-\lambda_I)$, where $A_e$ is the closure of $\{x_v: v\text{ admissible, ending in }e\}$;
(e) $s_e(\beta)\ge\underline s_{e,I}:=1/\big(1+\beta_{\rm hi}R^2(c^*_{\max}/c_{\rm lo})^{\gamma+1}\big)$.
\end{lemma}
\begin{proof}
(a) By (M2) the consumption policies are ordered, $c(\cdot;\beta')\le c(\cdot;\beta)$, so $u'(c^*_e(\beta'))=\beta'R\sum P(e,e')u'(c(Y_{e'},e';\beta'))\ge(\beta'/\beta)u'(c^*_e(\beta))$, which is the first claim since $u'(c)=c^{-\gamma}$. Since $c(Y_{e'},e')\le Y_{e'}\le Y_{e_n}$ and $M$ is nondecreasing, $c^*_e(\beta_{\rm lo})\le(\beta_{\rm lo}R)^{-1/\gamma}Y_{e_n}$. Then $a^*(e;\beta)-a^*(e;\beta')=(c^*_e(\beta)-c^*_e(\beta'))/R>0$.
(b) Induction on the word with (M1)--(M2): $x_{ve'}(\beta')=g(x_v(\beta'),\cdot;\beta')\ge g(x_v(\beta),\cdot;\beta')\ge g(x_v(\beta),\cdot;\beta)$. With (a), $D_{v,e}(\beta')-D_{v,e}(\beta)\ge c^*_e(\beta)(1-t^{1/\gamma})/R$ with $t=\beta/\beta'$. If $\gamma\ge1$, $t^{1/\gamma}\le1-(1-t)/\gamma$ by concavity; if $\gamma<1$, $t^{1/\gamma}\le t$. So $1-t^{1/\gamma}\ge\min(1,1/\gamma)(\beta'-\beta)/\beta'$, and $c^*_e(\beta)\ge c_{\rm lo}$ by Lemma~\ref{lem:Hpol}(c).
(c) \emph{Crossing comparison.} If $H_1,H_2$ are nondecreasing on $(0,x]$ and $\tau_i$ solves $u'(\tau_i)=H_i(\tau_i)$, then $|u'(\tau_1)-u'(\tau_2)|\le\sup|H_1-H_2|$: if $\tau_1\le\tau_2$, then $0\le u'(\tau_1)-u'(\tau_2)=H_1(\tau_1)-H_2(\tau_2)\le H_1(\tau_2)-H_2(\tau_2)$, and symmetrically. For $c\in\mathcal C$ with $c(x',e')\ge c_{\rm lo}$ for $x'\ge Y_{e'}$, the right sides of $K_\beta c$ and $K_{\beta'}c$ differ by at most $|\beta-\beta'|Ru'(c_{\rm lo})$ (the maximum with $u'(x)$ is $1$-Lipschitz), and the right sides of $K_{\beta'}c$ and $K_{\beta'}d$ differ by at most $\beta'R\rho(c,d)$. With $c=c_\beta$, $d=c_{\beta'}$ (both in $\mathcal C$, so $\rho(c_\beta,c_{\beta'})<\infty$; both satisfy Lemma~\ref{lem:Hpol}(b)): $\rho(c_\beta,c_{\beta'})\le|\beta-\beta'|Rc_{\rm lo}^{-\gamma}+\beta'R\rho(c_\beta,c_{\beta'})$, so $\rho(c_\beta,c_{\beta'})\le Rc_{\rm lo}^{-\gamma}|\beta-\beta'|/(1-\beta_{\rm hi}R)$. On $[b,\bar a_I]\times E$ both consumptions lie in $[c_{\rm lo},c_{{\rm hi},I}]$, where $|u'(c)-u'(c')|\ge\gamma c_{{\rm hi},I}^{-\gamma-1}|c-c'|$, which gives the bound for $c$ and hence for $g=Ra+we-c$. For $a^*$: $|u'(c^*_e(\beta))-u'(c^*_e(\beta'))|\le|\beta-\beta'|Rc_{\rm lo}^{-\gamma}+\beta'R\rho(c_\beta,c_{\beta'})\le Rc_{\rm lo}^{-\gamma}|\beta-\beta'|/(1-\beta_{\rm hi}R)$, both values $c^*_e$ lie in $[c_{\rm lo},c^*_{\max}]$, and $a^*=(c^*+b-we)/R$.
(d) By the triangle inequality,
\begin{multline*}|x_{ve'}(\beta)-x_{ve'}(\beta')|\le|g(x_v(\beta);\beta)-g(x_v(\beta');\beta)|+|g(x_v(\beta');\beta)-g(x_v(\beta');\beta')| \\ \le\lambda_I|x_v(\beta)-x_v(\beta')|+L_c|\beta-\beta'|,\end{multline*} with $x_\emptyset=b$; all positions lie in $[b,\bar a_I]$. Iterating gives the bound. The set of admissible words does not depend on $\beta$, so pairing $x_v(\beta)$ with $x_v(\beta')$ bounds the Hausdorff distance.
(e) Lemma~\ref{lem:Hpol}(d) with (a).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:NU}}\label{app:NU}
Prices are fixed at the steady state, $\beta$ ranges over the compact interval $I$, and Lemmas~\ref{lem:Hmean}--\ref{lem:Hbeta} are applied with this $I$. Write $\muss=\muss(\beta)$, $x(m,e)$ for savings as a function of cash $m=Ra+we$ ($x=b+\tilde s(m-b,e)$, convex and nondecreasing, slopes in $[0,1]$), and $m^*_e:=Ra^*(e)+we=c^*_e+b$ for the kink cash, so $x(m,e)=b$ for $m\le m^*_e$ and $\partial^+x(m^*_e,e)\ge s_e$ (Lemma~\ref{lem:Hpol}(c),(d)). By Lemma~\ref{lem:Hmu}, $\muss$ is unique and purely atomic, its atoms are the points $z_v=(x_v,e)$ of the orbit of $(b,e_1)$, $\muss(\{z_v\})\ge\eta_IP(v)$, and the type-$e$ atom positions are $\{x_v:v\text{ admissible, ending in }e\}$, whose closure is $A_e$. In particular $\cZ=\{\beta\in{\rm int}\,I:D_{v,e}(\beta)=0,\ a^*(e;\beta)\ge b\text{ for some admissible }v\text{ ending in }e\}$.

\emph{Step 1 (the date-0 wage direction).} Perturb $w_0$ by $\varepsilon$ with all other prices at $\pss$. Date-0 savings are $x(m+\varepsilon e,e)$, because the date-0 Euler problem has the steady-state continuation, and $K_1$ is the $\muss$-average of date-0 savings. So the first coordinate of $\cK_\beta(\pss+\varepsilon h_0)$ is
\[
f(\varepsilon)=\sum_{o}\muss(\{o\})\,\varphi_o(\varepsilon),\qquad \varphi_o(\varepsilon):=x(m_o+\varepsilon y_o,e_o),\quad y_e:=e,
\]
the sum running over the atoms $o=(a_o,e_o)$, $m_o=Ra_o+we_o$. Each $\varphi_o$ is convex, with difference quotients bounded by $y_o\le e_n$.

\emph{Step 2 (differentiability off $\cZ$).} Let $\beta\notin\cZ$. If an atom $o$ had $a_o\in\cB_{e_o}$, then along the word in the definition of $\cB$ its forward image, which is an atom, would sit on a kink $a^*(e_{(n)})\ge b$, so $\beta\in\cZ$. Hence no atom lies in $\cB$, and by Lemma~\ref{lem:G15} every $\varphi_o$ is differentiable at $0$. By dominated convergence, $f$ is differentiable at $0$ with $f'(0)=\sum_o\muss(\{o\})\varphi_o'(0)$. This is the first coordinate of $J_\beta h_0$ (Theorem~\ref{thm:base}(a) gives the existence of $J_\beta$; its first row in the direction $h_0$ is this directional derivative). Therefore
\[
f(\varepsilon)-f(0)-\varepsilon f'(0)=\sum_o\muss(\{o\})\,r_o(\varepsilon),\qquad r_o(\varepsilon):=\varphi_o(\varepsilon)-\varphi_o(0)-\varepsilon\varphi_o'(0)\ge0,
\]
by convexity. Since $\|\cdot\|_\infty$ dominates the first coordinate, $\Crem(\beta;\bar\varepsilon)\ge\sup_{0<|\varepsilon|\le\bar\varepsilon}\muss(\{z\})r_z(\varepsilon)/\varepsilon^2$ for every atom $z$.

\emph{Step 3 (one atom near a kink).} Let $z=(x_v,e)$ be an atom with $D:=D_{v,e}(\beta)\ne0$ and $R|D|<c_{\rm lo}$. Then $m_z-m^*_e=RD$. If $D<0$, take $\varepsilon=2R|D|/y_e$: $\varphi_z(0)=b$, $\varphi_z'(0)=0$ (strictly constrained), and $\varphi_z(\varepsilon)=x(m^*_e+R|D|,e)\ge b+s_eR|D|$. If $D>0$, take $\varepsilon=-2RD/y_e$: then $m_z+\varepsilon y_e=m^*_e-RD$, which lies in the domain because $c^*_e-RD>c^*_e-c_{\rm lo}>0$, so $\varphi_z(\varepsilon)=b$. With $x_1:=\varphi_z(0)=x(m^*_e+RD,e)\ge b+s_eRD$ and $\sigma:=\varphi_z'(0)/y_e\ge(x_1-b)/(RD)$ by convexity, $r_z(\varepsilon)=b-x_1+2RD\sigma\ge x_1-b\ge s_eRD$. In both cases $|\varepsilon|=2R|D|/y_e$ and $r_z(\varepsilon)/\varepsilon^2\ge s_ey_e^2/(4R|D|)$. Hence, if $\bar\varepsilon\ge2R|D|/y_e$,
\[
\Crem(\beta;\bar\varepsilon)\ge\muss(\{z\})\,\frac{s_e\,y_e^2}{4R|D|}.
\]

\emph{Proof of (a).} Let $\beta_0\in\cZ$, with $D_{v,e}(\beta_0)=0$ and $a^*(e;\beta_0)\ge b$. Choose $\eta>0$ with $J=[\beta_0-\eta,\beta_0+\eta]\subset I$, $RL_D\eta<c_{\rm lo}$ and $2RL_D\eta/y_e\le\bar\varepsilon$. For $\beta\in J\setminus\cZ$, $\beta\ne\beta_0$: $D_{v,e}(\beta)\ne0$ by the strict monotonicity of Lemma~\ref{lem:Hbeta}(b), and $|D_{v,e}(\beta)|\le L_D|\beta-\beta_0|$ by Lemma~\ref{lem:Hbeta}(d). Step 3 applies, with $\muss(\{z_v\})\ge\eta_IP(v\to e)$, $P(v\to e):=P(v)$, and $s_e(\beta)\ge s_{e,J}\ge\underline s_{e,I}>0$, which gives $\Crem(\beta;\bar\varepsilon)\ge c_v/|\beta-\beta_0|$. This holds for all such $\beta$ on both sides of $\beta_0$; the statement records only what is needed below.

\emph{Proof of (b).} By Lemma~\ref{lem:Hbeta}(b), each $D_{v,e}$ is strictly increasing in $\beta$, so it has at most one zero; there are countably many pairs $(v,e)$, so $\cZ$ is countable. Let $\mathfrak d_e(\beta):={\rm dist}(a^*(e;\beta),A_e(\beta))$, which is continuous by Lemma~\ref{lem:Hbeta}(c),(d), as is $a^*(e;\cdot)$. Then: $\cZ\subset\cO$, since a zero of an admissible $D_{v,e}$ puts $a^*(e)$ in $A_e$. $\cO$ is closed in ${\rm int}\,I$: if $\beta_k\to\beta\in{\rm int}\,I$ with $\beta_k\in\cO$, pass to a subsequence with a fixed $e$, so that $\mathfrak d_e(\beta_k)=0$ and $a^*(e;\beta_k)\ge b$; continuity gives the same at $\beta$. $\cO\subset\overline\cZ$: let $\beta_0\in\cO$ with state $e$, and let $\eta>0$ with $[\beta_0-\eta,\beta_0+\eta]\subset{\rm int}\,I$. If $a^*(e;\beta_0)>b$, shrink $\eta$ so that $a^*(e;\cdot)>b$ on this interval, and pick an admissible $v$ ending in $e$ with $|D_{v,e}(\beta_0)|<\kappa_I\eta$. Lemma~\ref{lem:Hbeta}(b) gives $D_{v,e}(\beta_0-\eta)<0<D_{v,e}(\beta_0+\eta)$, and continuity gives a zero $\beta^*$ in between, with $a^*(e;\beta^*)>b$, so $\beta^*\in\cZ$. If $a^*(e;\beta_0)=b$, then $D_{v,e}(\beta_0)\ge0$ for every $v$, because $x_v\ge b$. Pick $v$ with $D_{v,e}(\beta_0)<\kappa_I\eta$; then $D_{v,e}(\beta_0-\eta)<0$, and there is a zero $\beta^*\in(\beta_0-\eta,\beta_0]$. There $a^*(e;\beta^*)\ge a^*(e;\beta_0)=b$ by Lemma~\ref{lem:Hbeta}(a), so $\beta^*\in\cZ$. So $\overline\cZ\cap{\rm int}\,I=\cO$, and the remaining claims of (b) follow.

\emph{Proof of (c).} Let $J$ be a neighbourhood of $\beta_1\in\cO$. By (b) there is $\beta_0\in\cZ\cap{\rm int}\,J$. By (a), $\Crem(\beta;\bar\varepsilon)\ge c_v/|\beta-\beta_0|$ for $\beta\notin\cZ$ near $\beta_0$, and since $\cZ$ is countable such $\beta$ exist arbitrarily close to $\beta_0$.

\emph{Proof of (d).} The type-$e$ atoms are $(b,e_1)$ (if $e=e_1$) and the images $g(x,e')$ of type-$e'$ atoms $x$ with $P(e',e)>0$. Since $g(\cdot,e')$ is continuous and $A_{e'}$ is compact, and $b=g(b,e_1)\in g(A_{e_1},e_1)$ when $e=e_1$ (Lemma~\ref{lem:Hlow}; $P(e_1,e_1)>0$), we get $A_e=\bigcup_{e':P(e',e)>0}g(A_{e'},e')$. As $g(\cdot,e')$ is nondecreasing, $g(A_{e'},e')\subset I_{e'\to e}$, and $\min A_e$, $\max A_e$ are attained as images of $\min A_{e'}$, $\max A_{e'}$. So $H_e$ is the convex hull of $\bigcup_{e'}I_{e'\to e}$. If the strict-overlap graph is connected, this union is an interval, hence equal to $H_e$. Now let $y\in H_e$. Choose $e'$ with $y\in I_{e'\to e}=g(H_{e'},e')$; by the intermediate value theorem $y=g(y_1,e')$ with $y_1\in H_{e'}$. Repeating this $n$ times gives an admissible chain $e_{(n)}\to\dots\to e_{(1)}=e'\to e$ and $y_n\in H_{e_{(n)}}$ with $y=g^{(n)}(y_n)$, the composition of the $n$ maps $g(\cdot,e_{(j)})$. Take any $x\in A_{e_{(n)}}$ (nonempty, since by irreducibility every state is reached from $e_1$). Then $g^{(n)}(x)\in A_e$, and $|g^{(n)}(x)-y|\le\lambda^n(\bar a-b)$ by Lemma~\ref{lem:Hpol}(a). Since $A_e$ is closed, $y\in A_e$. So $A_e=H_e$. If moreover $a^*(e;\beta)\in{\rm int}\,H_e$, then $a^*(e)>\min A_e\ge b$ and $a^*(e)\in A_e$, so $\beta\in\cO$. The hypotheses are finitely many strict inequalities between functions of $\beta$ that are continuous by Lemma~\ref{lem:Hbeta}(c),(d): the endpoints $\min A_e,\max A_e$, their images under $g(\cdot,e';\beta)$ (jointly continuous, since $g$ is $\lambda_I$-Lipschitz in $a$ and $L_c$-Lipschitz in $\beta$), and $a^*(e;\beta)$. So they hold on a neighbourhood of $\beta$, which therefore lies in $\cO$.

Two states with $P>0$: both types receive the images of both, so $A_{e_1}=A_{e_2}=:A$, $H=[b,\bar s]$, and the intervals are $[b,g(\bar s,e_1)]$ and $[g(b,e_2),g(\bar s,e_2)]$. Since $\bar s=\max A=\max\{g(\bar s,e_1),g(\bar s,e_2)\}$ and $g(\bar s,e_1)<\bar s$ when $\bar s>b$ (Lemma~\ref{lem:Hlow}(b)), we have $g(\bar s,e_2)=\bar s$. So the intervals overlap strictly iff $g(b,e_2)<g(\bar s,e_1)$ (the other condition, $b<\bar s$, is implied by this one). If $\bar s=b$, both conditions fail.

\emph{Proof of (e).} This is Proposition~\ref{thm:Rtheta}(b), together with the weak-$L^1$ bound on $C_F$ stated there; it is proved with that proposition (Appendix~\ref{app:Rtheta}). For the consistency remark: $r_\theta$ is a continuous function of $\beta$ (Appendix~\ref{app:Rtheta}; with $\delta_0$ in (A4) fixed on $I$, as is possible on a compact $I$) and hence bounded below on $I$, whereas $2R|D_{v,e}(\beta)|/y_e\le2RL_D|\beta-\beta_0|/y_e\to0$; and, when $a^*(e;\beta)\ge b$ (so that $a^*(e;\beta)$ is a primary kink), $F(\rho;\beta)\ge\muss(\{z_v\})$ for $\rho\ge|D_{v,e}(\beta)|$ gives $C_F(\beta)\ge\eta_IP(v)/|D_{v,e}(\beta)|$; when $a^*(e;\beta)<b$, which near $\beta_0$ happens only if $a^*(e;\beta_0)=b$ and $\beta>\beta_0$, $d_{\rm nk}\le b-a^*(e;\beta)\le L_*|\beta-\beta_0|$ by Lemma~\ref{lem:Hbeta}(c), and $K$ contains $K_{\rm triv}c_*/d_{\rm nk}$.
\qed

\subsection{Proof of Proposition~\ref{thm:OC}}\label{app:OC}
The proofs of Propositions~\ref{thm:OC} and~\ref{num:OCren} are the same argument applied to two chains; every entry of $P$ is positive in both. Fix a window $I=[\beta_{\rm lo},\beta_{\rm hi}]$ and $\gamma$, and write $g(\cdot,e;\beta)$ for the true savings policy. Two facts are used: (M1) $g$ is nondecreasing in $a$; (M2) $g$ is nondecreasing in $\beta$ on $\{\beta:\beta R<1\}$. Both are proved in Lemma~\ref{lem:mono} at the end of this subsection. By (M1)--(M2), every atom position $x_v(\beta)$ is nondecreasing in $\beta$, being a composition of nondecreasing maps applied to $b$. Fix $\delta:=0.1$. The thresholds below are binary64 numbers computed from the floating-point EGM interpolant $g_{\rm EGM}$ by outward rounding; each inequality between the true policy and a threshold (``one-sided requirement'') is then verified directly from one side of a sandwich certificate of Section~\ref{sec:lab} at $\beta_{\rm lo}$ or $\beta_{\rm hi}$ (the supersolution for lower bounds, the subsolution for upper bounds). Here $I=[\beta_{\rm lo},\beta_{\rm hi}]=[\mathrm{fl}(d_1)^-,\mathrm{fl}(d_2)^+]$ is the certified window; the certificate for an endpoint $d$ is computed with $\beta$ in $[\mathrm{fl}(d)^-,\mathrm{fl}(d)^+]$, the supersolution test with its lower end and the subsolution test and $\kappa$ with its upper end, so, since $K_\beta c$ is nonincreasing in $\beta$ (order property (b) in the proof of Lemma~\ref{lem:mono}), it holds for every real $\beta$ in that interval, in particular at $\beta_{\rm lo}=\mathrm{fl}(d_1)^-$ and at $\beta_{\rm hi}=\mathrm{fl}(d_2)^+$; the thresholds are those computed at $\mathrm{fl}(d_1)$ and $\mathrm{fl}(d_2)$. No two-sided bound $|g-g_{\rm EGM}|\le\delta$ is needed, and $g_{\rm EGM}$ enters only through the thresholds. $\mathrm{LO},\mathrm{HI}$ denote outward-rounded interval endpoints.

\emph{Step 1 (full support of the hull).} Since $P>0$ entrywise, $b$ is a type-$e$ atom for every $e$ ($g(b,e_1)=b$, Remark~\ref{rem:support}, then one transition to $e$), and all $A_e$ coincide. Let $\bar s(\beta):=\max A_e(\beta)$, which is the same for all $e$ since $P>0$; it is $\ge$ every atom, in particular $\ge$ the $e_n$-orbit of $b$. So $H_e=[b,\bar s]$ for all $e$, and $I_{e'\to e}=I_{e'}:=[g(b,e';\beta),g(\bar s,e';\beta)]$ for all $e,e'$. Condition (O$^s$) of Theorem~\ref{thm:NU}(d) holds if $\max_{e'}g(b,e';\beta)<\min_{e'}g(\bar s,e';\beta)$, since then every pair of intervals overlaps strictly.

\emph{Step 2 (upper ends at $b$).} By (M2), for $\beta\in I$, $g(b,e;\beta)\le g(b,e;\beta_{\rm hi})\le l_e$, the last inequality being a verified requirement, where $l_e:=\mathrm{HI}(g_{\rm EGM}(b,e;\beta_{\rm hi})+\delta)$ for $e\ne e_1$ and $l_{e_1}:=b$ (Lemma~\ref{lem:Hlow}).

\emph{Step 3 (lower bound on $\bar s$).} Put $x_0=b$ and $x_{k+1}=\max\{b,\mathrm{LO}(g_{\rm EGM}(x_k,e_n;\beta_{\rm lo})-\delta)\}$ for $K=60$ steps; the verified requirements are $g(x_k,e_n;\beta_{\rm lo})\ge x_{k+1}$. By (M1) and induction, $x_k$ is at most the $k$-th point of the $e_n$-orbit of $b$ at $\beta_{\rm lo}$, which is an atom (the history $e_1\to e_n\to e_n\to\cdots$ has positive probability), so $x_K\le\bar s(\beta_{\rm lo})$; by monotonicity of atoms in $\beta$, $s_{\rm lo}:=x_K\le\bar s(\beta)$ for every $\beta\in I$.

\emph{Step 4 (lower ends at $\bar s$).} For $\beta\in I$, by (M1)--(M2), $g(\bar s(\beta),e;\beta)\ge g(s_{\rm lo},e;\beta_{\rm lo})\ge u_e$, the last inequality being a verified requirement, where $u_e:=\mathrm{LO}(g_{\rm EGM}(s_{\rm lo},e;\beta_{\rm lo})-\delta)$.

\emph{Step 5 (overlap).} If $\max_el_e<\min_eu_e$, Step 1 gives (O$^s$) at every $\beta\in I$, and Theorem~\ref{thm:NU}(d) gives $A_e=H_e=[b,\bar s(\beta)]$, which is (i).

\emph{Step 6 (kink).} $a^*(e_1;\beta)>b$ by Remark~\ref{rem:support}. If $u_1>b$ then $g(\bar s,e_1)>b$, so $e_1$ is unconstrained at $\bar s$, i.e.\ $a^*(e_1)<\bar s$. With (i), $a^*(e_1)\in\mathrm{int}\,H_{e_1}$, which is (ii) and places $I$ in $\cO$ by Theorem~\ref{thm:NU}(d). The last sentence of each proposition is Theorem~\ref{thm:NU}(b),(c).

\emph{The computation.} The tolerance is used only at $73$ points per window: $g(b,e;\beta_{\rm hi})$ for $e=e_2,\dots,e_7$ ($6$ values; $g(b,e_1;\beta)=b$ exactly by Lemma~\ref{lem:Hlow}), the $e_n$-orbit at $\beta_{\rm lo}$ ($60$ values) and $g(s_{\rm lo},e;\beta_{\rm lo})$ ($7$ values, $u_1$ included), each turned into a one-sided requirement on the true policy and verified from the certified sandwich enclosures with outward widening, the final comparison in exact decimal arithmetic; $g_{\rm EGM}$ is evaluated in interval arithmetic (150 bits) on its exact double nodes. For the lumped chain (Proposition~\ref{thm:OC}) the worst one-sided slacks over the seven windows are $0.099,0.099,0.099,0.050,0.090,0.090,0.090$. For the row-renormalized chain (Proposition~\ref{num:OCren}) all $73$ requirements pass in all seven windows, with the pass-rule gaps tabulated after Proposition~\ref{num:OCren}.

\begin{lemma}[Monotonicity of the savings policy]\label{lem:mono}
Fix $R,w>0$, a finite Markov chain $(E,P)$ with $e_1>0$, CRRA utility, and $b$ with $Y_e:=(R-1)b+we>0$ for all $e$. For $\beta$ with $\beta R<1$ let $g(a,e;\beta)$ be the optimal savings policy of the income-fluctuation problem with cash $m=Ra+we$ and constraint $a'\ge b$. Then (M1) $a\mapsto g(a,e;\beta)$ is nondecreasing, and (M2) $\beta\mapsto g(a,e;\beta)$ is nondecreasing on $\{\beta:\beta R<1\}$.
\end{lemma}
\begin{proof}
\emph{Normalization.} Put $x:=m-b$ and $\tilde s:=a'-b\ge0$. Then $x'=R\tilde s+Y_{e'}$ and consumption is $c=x-\tilde s\in(0,x]$, which is the income-fluctuation problem of Ma, Stachurski and Toda (2020, Sect.~2) with constant return $R$, nonfinancial income $Y_{e'}>0$ and a finite Markov state. Their condition on returns reduces to $\beta R<1$, and their moment conditions hold because $E$ is finite. Let $\mathcal C$ be their candidate class: $c(x,e)$ continuous, nondecreasing in $x$, $0<c\le x$, with $\sup|u'(c(x,e))-u'(x)|<\infty$, metrized by $\rho(c,d)=\sup|u'(c)-u'(d)|$. Their results give: the time-iteration operator $K_\beta$, where $K_\beta c(x,e)$ is the unique $\xi\in(0,x]$ with
\[
u'(\xi)=\max\Bigl\{\beta R\textstyle\sum_{e'}P(e,e')\,u'\bigl(c(R(x-\xi)+Y_{e'},e')\bigr),\ u'(x)\Bigr\},
\]
maps $\mathcal C$ into itself; it has a unique fixed point $c^*_\beta$ in $\mathcal C$, which is the optimal consumption policy; and $\rho(K_\beta^nc,c^*_\beta)\to0$ for every $c\in\mathcal C$. Then $g=b+x-c^*_\beta(x,e)$ with $x=Ra+we-b$.

\emph{(M1).} Since $R>0$ it suffices to show that $x\mapsto\tilde s(x):=x-c^*(x,e)$ is nondecreasing. Let $x_1<x_2$ and suppose $\tilde s(x_2)<\tilde s(x_1)$. Write $c_i=c^*(x_i,e)$. Then $\tilde s(x_1)>0$, so $c_1<x_1$ and $u'(c_1)>u'(x_1)$; the fixed-point equation forces the first term of the maximum, i.e.\ $u'(c_1)=\beta R\sum_{e'}P(e,e')u'(c^*(R\tilde s(x_1)+Y_{e'},e'))$. Because $c^*$ is nondecreasing in $x$ and $u'$ is decreasing, this is at most $\beta R\sum_{e'}P(e,e')u'(c^*(R\tilde s(x_2)+Y_{e'},e'))\le u'(c_2)$, the last step by the fixed-point equation at $x_2$. Hence $c_1\ge c_2$. But $c_1=x_1-\tilde s(x_1)<x_2-\tilde s(x_2)=c_2$, a contradiction.

\emph{Order properties of $K_\beta$.} For $c\in\mathcal C$ let $h_c(\xi):=u'(\xi)-\max\{\beta R\sum_{e'}P(e,e')u'(c(R(x-\xi)+Y_{e'},e')),u'(x)\}$ on $(0,x]$. The first term is strictly decreasing in $\xi$; the maximum is nondecreasing in $\xi$, because $c$ is nondecreasing in its first argument and $u'$ is decreasing. So $h_c$ is strictly decreasing and $K_\beta c(x,e)$ is its unique zero. (a) If $c\le d$ pointwise, the maximum for $c$ is at least that for $d$, so $h_c\le h_d$; then $h_c(K_\beta d(x,e))\le0=h_c(K_\beta c(x,e))$, hence $K_\beta c\le K_\beta d$. (b) If $\beta\le\beta'$, both with $\beta R,\beta'R<1$, the maximum is nondecreasing in $\beta$, and the same argument gives $K_{\beta'}c\le K_\beta c$.

\emph{(M2).} Let $c_0(x,e):=x$, which lies in $\mathcal C$. By induction, $K_{\beta'}^nc_0\le K_\beta^nc_0$ for all $n$: if it holds for $n$, then $K_{\beta'}^{n+1}c_0\le K_{\beta'}K_\beta^nc_0\le K_\beta^{n+1}c_0$ by (a) and then (b). Since $\rho(K_\beta^nc_0,c^*_\beta)\to0$ and $u'$ is a continuous strictly decreasing bijection of $(0,\infty)$, $K_\beta^nc_0\to c^*_\beta$ pointwise, and likewise for $\beta'$. Hence $c^*_{\beta'}\le c^*_\beta$, i.e.\ $g(a,e;\beta')\ge g(a,e;\beta)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:N}}\label{app:N}
\emph{Parameters.} $\Theta$ is an open set of parameter vectors $\theta$ whose coordinates are a sub-list, containing $\beta$, of $(\beta,R,w,\gamma,e_1,\dots,e_n,b)$ together with the positive entries of $P$ except one designated positive entry in each row, which is determined by the row sum; the other parameters are held fixed, and (A1)--(A4) and (A5$^-$) hold at constant prices at every $\theta\in\Theta$. Zero entries of $P$ are fixed, so the set of admissible words is the same for all $\theta$. Put $Y_e(\theta):=(R-1)b+we$, $\hat a:=a-b$, so cash is $R\hat a+Y_e$ and the problem depends on $\theta$ only through $(\beta,R,\gamma,Y,P)$, continuously. Write $c_\theta(\hat a,e)$, $g_\theta$, $\hat x_v:=x_v-b$, $\hat a^*(e):=a^*(e)-b$, so $D_{v,e}=\hat x_v-\hat a^*(e)$.

\begin{lemma}[Reduction]\label{lem:N0}
At $\theta\in\Theta$, (N) fails iff $D_{v,e_v}(\theta)=0$ for some admissible word $v$, where $e_v$ is the last letter of $v$ ($e_\emptyset:=e_1$).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Hmu}(b) the atoms of $\muss$ are exactly the orbit points $z_v=(x_v,e_v)$, each of positive mass. If $D_{v,e_v}=0$, then $x_v=a^*(e_v)\in\cB_{e_v}$ ($n=0$ in Lemma~\ref{lem:G15}). Conversely, if $x_v\in\cB_{e_v}$, the chain of strictly unconstrained steps of Lemma~\ref{lem:G15} from $(x_v,e_v)$ to a primary kink uses positive-probability transitions, so its endpoint is an orbit point $z_{vw}$ with $x_{vw}=a^*(e_{vw})$.
\end{proof}

\begin{lemma}[Continuity in the parameters]\label{lem:N3}
Let $K\subset\Theta$ be compact, $c_K:=\min_K Y_{e_1}>0$, $R_K:=\max_KR$, $Y_K:=\max_KY_{e_n}$, $\lambda_K:=\max_K\lambda<1$, $\bar A_K:=Y_K/(1-\lambda_K)$.
(a) For $\theta\in K$: $c_\theta\ge c_K$; $0\le c_\theta(\hat a_2,e)-c_\theta(\hat a_1,e)\le R_K(\hat a_2-\hat a_1)$ and $0\le g_\theta(\hat a_2,e)-g_\theta(\hat a_1,e)\le\lambda_K(\hat a_2-\hat a_1)$ for $\hat a_1<\hat a_2$; $[0,\bar A_K]$ is invariant under every $g_\theta(\cdot,e)$, so $\hat x_v(\theta)\in[0,\bar A_K]$.
(b) If $\theta_k\to\theta$ in $\Theta$, then $c_{\theta_k}\to c_\theta$ uniformly on $[0,M]\times E$ for every $M$; so $(\theta,\hat a)\mapsto c_\theta(\hat a,e)$ and $g_\theta(\hat a,e)$ are jointly continuous, and so is $\theta\mapsto\hat a^*(e;\theta)$.
(c) For $\theta,\theta'\in K$ and every word $v$, $|\hat x_v(\theta')-\hat x_v(\theta)|\le s_K(\theta,\theta')/(1-\lambda_K)$ with $s_K(\theta,\theta'):=\max_e\sup_{[0,\bar A_K]}|g_{\theta'}(\cdot,e)-g_\theta(\cdot,e)|\to0$ as $\theta'\to\theta$. Hence every $D_{v,e}$ is continuous on $\Theta$.
\end{lemma}
\begin{proof}
(a) Lemma~\ref{lem:Hpol}(a),(b): $c_\theta\ge Y_{e_1}$ at $\hat a\ge0$, $c$ and $g$ are nondecreasing with $\Delta c+\Delta g=R\Delta\hat a$, and $g$ has slope $\le\lambda$. Invariance: $g_\theta(0,e)=Y_e-c_\theta(0,e)<Y_K$, so $g_\theta(\hat a,e)\le Y_K+\lambda_K\bar A_K=\bar A_K$ on $[0,\bar A_K]$; and $\hat x_\emptyset=0$.
(b) Take a compact neighbourhood $K$ of $\theta$ containing all $\theta_k$, and $c_k:=c_{\theta_k}$. On $[0,M]\times E$ the $c_k$ are bounded by $R_KM+Y_K$ and equi-Lipschitz by (a), so by Arzel\`a--Ascoli and a diagonal argument every subsequence has a further subsequence converging uniformly on every $[0,M]\times E$ to some continuous $\bar c$, which is nondecreasing, $\ge c_K$ and $\le R\hat a+Y_e$. Each $c_k$ satisfies $u_k'(c_k(\hat a,e))=\max\{\beta_kR_k\sum_{e'}P_k(e,e')u_k'(c_k(g_k(\hat a,e),e')),\,u_k'(R_k\hat a+Y_{k,e})\}$ with $g_k:=R_k\hat a+Y_{k,e}-c_k$. All arguments of $u'$ lie in a compact subset of $[c_K,\infty)$, $(\gamma,z)\mapsto z^{-\gamma}$ is jointly continuous there, and $c_k(g_k,e')\to\bar c(\bar g,e')$ by uniform convergence and continuity of $\bar c$. So $\bar c$ satisfies the same equation at $\theta$, i.e.\ $\bar c(\hat a,e)$ is the unique crossing defining $K_\theta\bar c(\hat a,e)$ (proof of Lemma~\ref{lem:Hpol}(ii)) and $\bar c=K_\theta\bar c$. On the domain $\hat a\ge0$, which next-period assets never leave, $K_\theta$ is a $\beta R$-contraction for $\rho_\theta(c,d)=\sup|u_\theta'\circ c-u_\theta'\circ d|$ (the crossing comparison in the proof of Lemma~\ref{lem:Hbeta}(c) is pointwise), and $\rho_\theta(\bar c,c_\theta)\le c_K^{-\gamma}<\infty$; so $\bar c=c_\theta$. As every subsequence has a further subsequence with this limit, $c_k\to c_\theta$. Joint continuity follows from the equi-Lipschitz bound. Finally $c^*_e(\theta)=(\beta R\sum_{e'}P(e,e')c_\theta(0,e')^{-\gamma})^{-1/\gamma}$ and $\hat a^*(e)=(c^*_e-Y_e)/R$ are continuous.
(c) With $\Delta_k:=\max_{|v|=k}|\hat x_v(\theta')-\hat x_v(\theta)|$, $\Delta_0=0$ and $\hat x_{ve}(\theta')-\hat x_{ve}(\theta)=[g_{\theta'}(\hat x_v(\theta'))-g_{\theta'}(\hat x_v(\theta))]+[g_{\theta'}(\hat x_v(\theta))-g_\theta(\hat x_v(\theta))]$, so $\Delta_{k+1}\le\lambda_K\Delta_k+s_K$ by (a). By (b), $s_K\to0$. With (b), $D_{v,e}$ is continuous.
\end{proof}

\emph{Proof of the partial-equilibrium statements.} Let $Z_v:=\{\theta\in\Theta:D_{v,e_v}(\theta)=0\}$, closed in $\Theta$ by Lemma~\ref{lem:N3}(c). By Lemma~\ref{lem:N0} the bad set is $\bigcup_vZ_v$, a countable union. On a $\beta$-section (other coordinates fixed), for admissible $\beta<\beta'$, Lemma~\ref{lem:Hbeta}(b) with $I=[\beta,\beta']$ gives $D_{v,e_v}(\beta')-D_{v,e_v}(\beta)\ge\kappa_I(\beta'-\beta)>0$, so each section of $Z_v$ has at most one point. Hence the bad set's sections are countable; by Tonelli each $Z_v$ (Borel) is Lebesgue-null; a closed null set has empty interior, hence is nowhere dense. So the bad set is a null, meagre $F_\sigma$. \qed

\emph{Economies.} (i) \emph{Continuity of the stationary law and of aggregate assets.} For $\theta_k\to\theta$ in a compact $K$, the laws $\mu_{\theta_k}$ are carried by $[0,\bar A_K]\times E$. The transition operators $P_{\theta}\varphi(\hat a,e)=\sum_{e'}P(e,e')\varphi(g_\theta(\hat a,e),e')$ satisfy $P_{\theta_k}\varphi\to P_\theta\varphi$ uniformly on $[0,\bar A_K]\times E$ for continuous $\varphi$, by Lemma~\ref{lem:N3}(b). So every weak limit point of $\mu_{\theta_k}$ is $P_\theta$-invariant, hence equals $\mu_\theta$ (Lemma~\ref{lem:Hmu}(a)); thus $\theta\mapsto\mu_\theta$ is weakly continuous and $A(\theta):=\int a\,d\mu_\theta$ is continuous. (ii) \emph{Lipschitz in $R$.} Fix the household parameters $\theta_h$ (all except $R$) and $R_0$. For constant return paths $R,R'$ in the price ball $U$ around $R_0$ of (A4), Lemma~\ref{lem:Hpath}(c) gives $|g(a;R)-g(a';R')|\le\lambda_U|a-a'|+M_\infty|R-R'|$. Run both chains from a common initial state with common incomes: $|a_t-a'_t|\le M_\infty|R-R'|/(1-\lambda_U)$ for all $t$. By the uniform minorization of Lemma~\ref{lem:Hmu}, $\E a_t\to A(R)$ and $\E a'_t\to A(R')$ (uniform ergodicity; Meyn and Tweedie 2009, Thm.~16.0.2), so $|A(R;\theta_h)-A(R';\theta_h)|\le M_\infty|R-R'|/(1-\lambda_U)$ near $R_0$.

\emph{Huggett (exogenous bond supply $B$ not entering household budgets).} Let the coordinates be $(\theta_h,R)\in\Theta$ and $\Psi(\theta_h,R):=(\theta_h,A(R;\theta_h))$, so $\Psi(\theta)$ is the economy (household parameters, bond supply $B$) of which $\theta$ is a stationary equilibrium, the equilibrium condition being $A(R;\theta_h)=B$. (Under the $\tau$-Huggett convention the household income depends on $B$, and this map is not the equilibrium map; that convention and zero net supply are not covered.) $\Psi$ is continuous by (i). Exhaust $\Theta$ by compacts $K_j$; each $C:=Z_v\cap K_j$ is compact and null. By Tonelli, for a.e.\ $\theta_h$ the section $C_{\theta_h}\subset\R$ is null, and $A(\cdot;\theta_h)$ is locally Lipschitz by (ii), so $\Psi(C)_{\theta_h}=A(C_{\theta_h};\theta_h)$ is null. $\Psi(C)$ is compact, so by Tonelli it is null, and being closed and null it is nowhere dense. Hence the set of economies having at least one stationary equilibrium in $\Theta$ at which (N) fails, $\bigcup_{v,j}\Psi(Z_v\cap K_j)$, is null and meagre. No uniqueness of equilibrium is used.

\emph{Aiyagari.} Take Cobb--Douglas technology $Y=ZK^\alpha L^{1-\alpha}$, depreciation $\delta$, $b=\varphi w$, and labour supply $L=\sum_e\pi(e)e$ ($\pi$ the stationary law of $P$, continuous in the positive entries of $P$ by Cramer's rule). By homogeneity of CRRA utility, the household problem at $(R,w,b=\varphi w)$ is the problem at $(R,1,\varphi)$ scaled by $w$: policies, kinks and atoms scale by $w$, so (N) and every $D_{v,e}=0$ condition are invariant, and $A(R,w)=w\hat A(R)$ with $\hat A$ the aggregate at $w=1$. Equilibrium requires $R-1+\delta=\alpha Z(K/L)^{\alpha-1}$, $w=(1-\alpha)Z(K/L)^\alpha$ and $K=w\hat A(R)$; eliminating $K/L$ gives $\delta=\delta(R):=\alpha L/((1-\alpha)\hat A(R))-(R-1)$, with $Z>0$ free. On $\mathcal A:=\{(\theta_h,\varphi,\alpha,R):\hat A>0,\ 0<\delta(R)<1\}$, which is open by (i), the map $\Phi(\theta_h,\varphi,\alpha,Z,R):=(\theta_h,\varphi,\alpha,Z,\delta(R))$ sends equilibrium coordinates to economies; it is continuous, and locally Lipschitz in $R$ by (ii) and $\hat A>0$. The bad set in equilibrium coordinates is $\bigcup_vZ_v\times\{(\alpha,Z)\}$ intersected with $\mathcal A\times(0,\infty)$, and the Huggett argument applies verbatim with $\Phi$ in place of $\Psi$. \qed

\subsection{Proof of Theorem~\ref{thm:Hlab}}\label{app:Hlab}
Throughout, $\beta\in(0,1)$, $y_H>y_L>0$, and (W0$^*$) and (D) hold; notation is that of Section~\ref{sec:lab3}. Put
\begin{gather*}
w(R,R'):=y_H-RB+\frac{y_L+B}{R'},\\
s_H(R,R'):=\frac{\beta y_H-\beta RB+(1+\beta)B-(y_L+B)/R'}{1+\beta},\qquad k_B:=s_H/2,
\end{gather*}
all depending also on $B$. For $0<B<B^*$, $\Rss(B)$ is as in Section~\ref{sec:lab3} (it is the unique stationary equilibrium; see the last paragraph of this subsection), $W_{\rm ss}(B):=w(\Rss,\Rss)$, $\rho(B)=1-\beta\Rss(B)$, $M_{\rm ss}(B):=W_{\rm ss}(1-\beta^2\Rss^2)=W_{\rm ss}\rho(2-\rho)$.

\subparagraph{Exact inputs.} {\sloppy Every item below is an exact (symbolic, rational) statement in $(\beta,y_L,d)$, checked by the program \prog{laboratory/verify_constants.py} (saved output \prog{outputs/verify_constants.txt}: 47 checks, all PASS); the check names are given in brackets. Quantities with a star are evaluated at $(\varepsilon,B,R)=(0,B^*,1/\beta)$; $D^+_t:=D^+_{B^*,t}$, $D^-_t:=\partial_\varepsilon R^{U0}_t(0,B^*)$ (system (U1)--(U3) below), $dM^*_t:=\partial_\varepsilon M^C_t(0,B^*)$, $\rho_W:=d/(\beta Y+2y_L)$, $w^*:=w(1/\beta,1/\beta)|_{B^*}$.\par}
\begin{itemize}
\item[(S1)] $\partial_{R'}k_{B^*}(1/\beta,1/\beta)>0$. [\prog{d_{R'}k>0 at base}]
\item[(S2)] $0<\rho_W<1$, and $\rho_W=h_{B^*}'(1/\beta)$ for the map $h_B$ below; $1-\rho_W=s_W/(\beta Y+2y_L)$. [\prog{h'(R_ss)=rho_W}; \prog{0<rho_W<1}; \prog{0<rho_W} in the unconditional list]
\item[(S3)] $dM^*_{-1},dM^*_0,dM^*_1>0$ and $dM^*_2=\rho_WdM^*_1$. [\prog{dM*_t > 0} for $t=-1,0,1$; \prog{dM*_2 = rho_W dM*_1}]
\item[(S4)] $dM^*_1/D^+_1<0$. [\prog{Q* := mu'(1/beta) = dM*_1/D+_1 < 0}]
\item[(S5)] $\det J\ne0$, $J$ the Jacobian of (U1)--(U3) in $(x,R_1,R_2)$ at the base point, which solves the system at $(0,B^*)$. [\prog{U0 base point solves}; \prog{S5: det J != 0}]
\item[(S6)] $\partial_\varepsilon x(0,B^*)<0$ on the solution of (U1)--(U3). [\prog{dx/deps < 0}]
\item[(S7)] $D^-_2>0$. [\prog{D-_2 > 0}]
\item[(S8)] $\partial_\varepsilon M^{U0}_0(0,B^*)<0$ and $\partial_\varepsilon M^{U0}_1(0,B^*)<0$. [\prog{U0: dM_0/deps}; \prog{U0: dM_1/deps}]
\item[(S9)] $s_H(1/\beta,1/\beta)|_{B^*}=2B^*>0$. [\prog{H saving at base}]
\item[(S10)] (D): $dM^*_{-1}>\max\{dM^*_0,dM^*_1\}$. This is a hypothesis; its equivalence with $r>y_0(\beta)$ is in the checks \prog{dM-1 - dM0}, \prog{dM-1 - dM1} and the identity check.
\item[(S11)] $g_1=D^-_1-D^+_1>0$ and $g_2=D^-_2-D^+_2>0$, with the closed forms of Section~\ref{sec:lab3}, and $D^-_t-D^+_t=\rho_W^{t-2}g_2$ for $t\ge2$. [\prog{g1>0}; \prog{g2>0}; \prog{t>=2: D-_t - D+_t = rho_W^(t-2) g2}]
\item[(S12)] $f(1/\beta;B^*)=0$ and $\partial_Rf(1/\beta;B^*)=\beta s_W/(2(1+\beta))>0$. [\prog{f(1/beta;B*)=0}; \prog{simple root: ...}]
\end{itemize}
Also used: $\kappa_c=2w^*/dM^*_{-1}$, equal to the closed form of Section~\ref{sec:lab3}, and $\kappa_cg_1=1/\beta$ [\prog{kappa_c = ...}; \prog{kappa_c * g1 = 1/beta}]; $w^*=(1+\beta)Y/2>0$ [\prog{w* = (1+beta)Y/2 > 0}]; $c=\beta\Rss'(B^*)=4(1+\beta)^2/(\beta s_W)$ [\prog{rho ~ c(B*-B)}]; and the coincidence identity of Lemma~L4 [\prog{coincidence (U3 at x=0) == M_{-1}/(1+beta)}].

\subparagraph{Step 0: the steady state near $B^*$, the map $h_B$, and how equilibrium is verified.}
(a) $f$ is a polynomial. By (S12) and the implicit function theorem there are $B_0'<B^*$ and a $C^\infty$ function $R(B)$ on $[B_0',B^*]$ with $f(R(B);B)=0$ and $R(B^*)=1/\beta$. Since $\partial_Bf(R;B)=-(1+R)(1+\beta R)<0$ and $\partial_Rf(1/\beta;B^*)>0$, $R'(B^*)>0$, so for $B<B^*$ close to $B^*$, $0<R(B)<1/\beta$. By uniqueness of the root in $(0,1/\beta)$, $R(B)=\Rss(B)$. Hence $\Rss$ extends to a $C^\infty$ function on $[B_0',B^*]$ with $\Rss(B^*)=1/\beta$, $\rho(B)>0$ for $B<B^*$, and $\rho(B)\to0$ as $B\uparrow B^*$.

(b) For $b'\in\R$, $k_B(R,R')=b'$ is equivalent to $R'=(y_L+B)/(\beta(y_H-RB)+(1+\beta)B-2(1+\beta)b')$ whenever the denominator is positive. Put
\[
h_B(R):=\frac{y_L+B}{\Delta_B(R)},\qquad \Delta_B(R):=\beta(y_H-RB)-(1+\beta)B .
\]
At the base point $k_{B^*}(1/\beta,1/\beta)=B^*$ (S9), so $\Delta_{B^*}(1/\beta)=\beta(y_L+B^*)>0$. Also $h_B'(R)=\beta B(y_L+B)/\Delta_B(R)^2>0$. The steady state clears the market, so $h_B(\Rss)=\Rss$, and $\rho_W(B):=h'_B(\Rss(B))$ is continuous with $\rho_W(B^*)=\rho_W<1$ (S2). Fix $\bar\rho\in(\rho_W,1)$. By continuity there are $\delta_1>0$, $B_1\in[B_0',B^*)$ and $K_2$ such that, for $B\in[B_1,B^*]$ and $|R-1/\beta|\le2\delta_1$: $\Delta_B(R)>0$, $0<h_B'(R)\le\bar\rho$ and $|h_B''(R)|\le K_2$; and $|\Rss(B)-1/\beta|\le\delta_1$.

(c) \emph{Orbits.} For $B\in[B_1,B^*]$ and $|e|\le\delta_1$, put $\phi_n(e):=h_B^n(\Rss+e)-\Rss$. By the mean value theorem and induction, $\Rss+\phi_n(e)$ stays in $[1/\beta-2\delta_1,1/\beta+2\delta_1]$, $|\phi_{n}(e)|\le\bar\rho^{n}|e|$, and $\phi_n(e)$ has the sign of $e$ ($h_B$ is increasing with fixed point $\Rss$). Moreover $\phi_n'(e)=\prod_{j<n}h'_B(\Rss+\phi_j(e))\in(0,\bar\rho^n]$, $\phi_n'(0)=\rho_W(B)^n$, and $\phi_n''=\sum_{j<n}h_B''(\Rss+\phi_j)\,\phi_j'\prod_{i\ne j}h_B'(\Rss+\phi_i)$. So $|\phi_n''|\le K_2\bar\rho^{n-1}/(1-\bar\rho)$, and by Taylor's theorem $|\phi_n(e)-\rho_W(B)^ne|\le K_3\bar\rho^{n-1}e^2$ with $K_3:=K_2/(2(1-\bar\rho))$.

(d) \emph{Verification of equilibrium.} Take a path $(R_t)_{t\ge1}$ with $R_0=\Rss$ and plans in which, at each date $t\ge0$, the agent $H(t)$ with income $y_H$ holds $a^{H(t)}_t$ and saves $s_t>0$; the agent $L(t)$ with income $y_L$ saves $0$ at every $t\ge1$; and $L(0)$ (holding $2B$) saves $x\ge0$. Let each saver's next-period self be constrained. With log utility, the Euler equality $c^{L(t+1)}_{t+1}=\beta R_{t+1}c^{H(t)}_t$ and the budgets give $c^{H(t)}_t=(R_ta^{H(t)}_t+W_t)/(1+\beta)$ with $W_t:=w(R_t,R_{t+1})$, and $s_t=R_ta^{H(t)}_t+y_H-\tau_t-c^{H(t)}_t$; for $a^{H(t)}_t=0$ this is $s_t=s_H(R_t,R_{t+1})$, as one checks directly. Condition (E) for the constrained agent $L(t+1)$, $t\ge0$, is $c^{H(t+2)}_{t+2}\ge\beta R_{t+2}c^{L(t+1)}_{t+1}$, i.e.\ $R_{t+2}a^{H(t+2)}_{t+2}+W_{t+2}\ge\beta^2R_{t+1}R_{t+2}(R_ta^{H(t)}_t+W_t)$. In the stationary equilibrium, $c^{L(0)}_0=\kappa_L=\beta\Rss\kappa_H$ and $\kappa_H=W_{\rm ss}/(1+\beta)$: from $\kappa_L=y_L+(1+R)B=\beta R\kappa_H$ one gets $(y_L+B)/R=\beta\kappa_H-B$, so $W_{\rm ss}=\kappa_H+\beta\kappa_H$. So if $x=0$, (E) for $L(0)$ is $M_{-1}:=W_1-\beta^2\Rss R_1W_{\rm ss}\ge0$. A candidate built this way is an equilibrium path (Section~\ref{sec:lab3}) as soon as all $R_t>0$, all consumptions are positive, all $s_t>0$, markets clear and these margin inequalities hold, because every other condition in (E) is an equality built into the construction.

\subparagraph{Lemma L1 (the $C$ branch is uniformly $O(\varepsilon^2)$).}
\emph{In regime $C$ (every $L(t)$, $t\ge0$, constrained), market clearing is $k_B(R_0,R_1)=B-\varepsilon$ and $k_B(R_t,R_{t+1})=B$ for $t\ge1$. There are $\varepsilon_a>0$ and $C_C$ such that for $B\in[B_1,B^*]$ and $|\varepsilon|\le\varepsilon_a$ this recursion has exactly one solution $R^C(\varepsilon,B)$ with all $R^C_t>0$. It satisfies $R^C_t-\Rss=\phi_{t-1}(e_1)$ with $e_1:=R^C_1-\Rss$, $D^+_{B,t}=\rho_W(B)^{t-1}D^+_{B,1}$, and $\sup_{t\ge1}|R^C_t-\Rss-\varepsilon D^+_{B,t}|\le C_C\varepsilon^2$.}

\begin{proof}
By Step 0(b), $R^C_1=(y_L+B)/(\Delta_B(\Rss(B))+2(1+\beta)\varepsilon)$ and $R^C_{t+1}=h_B(R^C_t)$, uniquely, as long as the denominators are positive. $R^C_1$ is $C^\infty$ in $(\varepsilon,B)$ near $(0,B^*)$, with $R^C_1(0,B)=\Rss(B)$. Choose $\varepsilon_a$ so that $|e_1|\le\delta_1$, $|e_1|\le K_4|\varepsilon|$ and $|e_1-\varepsilon D^+_{B,1}|\le K_5\varepsilon^2$ on $[-\varepsilon_a,\varepsilon_a]\times[B_1,B^*]$ (Taylor, with $C^2$ bounds on this compact set). Step 0(c) then gives $R^C_t=\Rss+\phi_{t-1}(e_1)$, all positive, and differentiating at $\varepsilon=0$ gives $D^+_{B,t}=\phi_{t-1}'(0)D^+_{B,1}=\rho_W(B)^{t-1}D^+_{B,1}$. Finally,
$|R^C_t-\Rss-\varepsilon D^+_{B,t}|\le|\phi_{t-1}(e_1)-\rho_W(B)^{t-1}e_1|+\rho_W(B)^{t-1}|e_1-\varepsilon D^+_{B,1}|\le(K_3K_4^2/\bar\rho+K_5)\varepsilon^2=:C_C\varepsilon^2$.
\end{proof}

\subparagraph{Lemma L2 (the switch point).}
\emph{Let $M^C_{-1}(\varepsilon,B):=w(R^C_1,R^C_2)-\beta^2\Rss R^C_1W_{\rm ss}$. There are $\varepsilon_b\in(0,\varepsilon_a]$ and $B_2\in[B_1,B^*)$ such that for every $B\in[B_2,B^*)$, $M^C_{-1}(\cdot,B)$ is strictly increasing on $[-\varepsilon_b,\varepsilon_b]$ with a unique zero $\varepsilon_c(B)\in(-\varepsilon_b,0)$; and $\varepsilon_c(B)/\rho(B)\to-\kappa_c$ as $B\uparrow B^*$.}

\begin{proof}
$M^C_{-1}$ is $C^\infty$, $M^C_{-1}(0,B)=M_{\rm ss}(B)$ (since $R^C_t(0,B)=\Rss$), and $\partial_\varepsilon M^C_{-1}(0,B^*)=dM^*_{-1}>0$ (S3). Shrink $\varepsilon_b$ and $B_2$ so that $\partial_\varepsilon M^C_{-1}\ge dM^*_{-1}/2$ on $[-\varepsilon_b,\varepsilon_b]\times[B_2,B^*]$ and $M_{\rm ss}(B)<\varepsilon_bdM^*_{-1}/2$ for $B\ge B_2$ ($M_{\rm ss}\to0$ by Step 0(a)). Then $M^C_{-1}(0,B)>0>M^C_{-1}(-\varepsilon_b,B)$ for $B<B^*$, which gives the unique zero. By the mean value theorem, $0=M_{\rm ss}(B)+\varepsilon_c\partial_\varepsilon M^C_{-1}(\xi,B)$ for some $\xi\in(\varepsilon_c,0)$, so $|\varepsilon_c|\le2M_{\rm ss}/dM^*_{-1}\to0$ and
$\varepsilon_c/\rho=-W_{\rm ss}(2-\rho)/\partial_\varepsilon M^C_{-1}(\xi,B)\to-2w^*/dM^*_{-1}=-\kappa_c$.
\end{proof}

\subparagraph{Lemma L3 (the $C$ branch is an equilibrium on $[\varepsilon_c,\varepsilon_1]$).}
\emph{There are $\varepsilon_1^C>0$, $B_3\in[B_2,B^*)$ and $c_0>0$ such that for $B\in[B_3,B^*)$ and $\varepsilon\in[\varepsilon_c(B),\varepsilon_1^C]$ the $C$ candidate of Lemma~L1 is an equilibrium path, with $M^C_t(\varepsilon,B)\ge c_0M_{\rm ss}(B)$ for all $t\ge0$ and $\varepsilon\in[\varepsilon_c(B),0]$. For $-\varepsilon_b\le\varepsilon<\varepsilon_c(B)$ it is not an equilibrium path; and it is the only path with every $L(t)$ constrained.}

\begin{proof}
Here $a^{H(t)}_t=0$ for all $t$, so by Step 0(d) the margins are $M^C_{-1}$ and $M^C_t:=w(R_{t+2},R_{t+3})-\beta^2R_{t+1}R_{t+2}w(R_t,R_{t+1})$ for $t\ge0$. Savings are $s_0=2(B-\varepsilon)$ and $s_t=2B$, by market clearing. Consumptions are $W_t/(1+\beta)$ and $\beta R_{t+1}W_t/(1+\beta)$, positive near the base point because $w^*>0$. Take $\varepsilon_1^C<B_3$, so that $s_t>0$.

\emph{$t=-1$.} $M^C_{-1}\ge0$ iff $\varepsilon\ge\varepsilon_c$ (Lemma~L2).

\emph{$t=0$.} $M^C_0$ is $C^\infty$ with $M^C_0(0,B)=M_{\rm ss}$ and $\partial_\varepsilon M^C_0(0,B^*)=dM^*_0>0$ (S3). Let $K_6$ bound $|\partial^2_\varepsilon M^C_0|$, and take $B_3$ with $\partial_\varepsilon M^C_0(0,B)\ge dM^*_0/2$. For $0\le\varepsilon\le dM^*_0/(2K_6)$, $M^C_0\ge M_{\rm ss}$. For $\varepsilon_c\le\varepsilon\le0$, $M^C_0\ge M_{\rm ss}-|\varepsilon_c|\partial_\varepsilon M^C_0(0,B)-K_6\varepsilon_c^2$. With $|\varepsilon_c|=M_{\rm ss}/\partial_\varepsilon M^C_{-1}(\xi,B)$ (proof of Lemma~L2),
$M^C_0/M_{\rm ss}\ge1-\partial_\varepsilon M^C_0(0,B)/\partial_\varepsilon M^C_{-1}(\xi,B)-K_6|\varepsilon_c|^2/M_{\rm ss}$, whose limit as $B\uparrow B^*$ is $1-dM^*_0/dM^*_{-1}>0$ by (S10); the last term is $O(M_{\rm ss})$.

{\sloppy \emph{$t\ge1$.} $R_{t+j}=h_B^j(R_t)$, so $M^C_t=\mu_B(R^C_t)$ with $\mu_B(R):=w(h_B^2R,h_B^3R)-\beta^2h_B(R)h_B^2(R)w(R,h_BR)$, which is $C^\infty$ in $(B,R)$ with $\mu_B(\Rss)=M_{\rm ss}$. Differentiating $M^C_1(\varepsilon,B^*)=\mu_{B^*}(R^C_1(\varepsilon,B^*))$ at $0$ gives $\mu_{B^*}'(1/\beta)=dM^*_1/D^+_1=:Q^*<0$ (S4). Choose $B_3$, $\delta_2\le\delta_1$ and $K_7$ with $\mu'_B(\Rss)\le Q^*/2$, $|\mu_B(\Rss+e)-M_{\rm ss}-e\mu_B'(\Rss)|\le K_7e^2$ for $|e|\le\delta_2$, and $\delta_2\le|Q^*|/(2K_7)$; shrink $\varepsilon_1^C$ so that $|e_1|\le\delta_2$. Implicit differentiation of $k_B(\Rss,R^C_1)=B-\varepsilon$ gives $D^+_{B,1}=-1/\partial_{R'}k_B(\Rss,\Rss)$, so $D^+_1<0$ by (S1) and $D^+_{B,1}<0$ near $B^*$; so for small $|\varepsilon|$, $\partial_\varepsilon e_1<0$, $e_1$ has the sign of $-\varepsilon$, and $e_t:=R^C_t-\Rss=\phi_{t-1}(e_1)$ has the same sign with $|e_t|\le|e_1|$.
If $\varepsilon\ge0$, then $e_t\le0$ and $\mu_B(R_t)\ge M_{\rm ss}+|e_t|(|Q^*|/2-K_7|e_t|)\ge M_{\rm ss}$.
If $\varepsilon_c\le\varepsilon\le0$, then $0\le e_t\le e_1\le e_1(\varepsilon_c)$, so $\mu_B(R_t)\ge M_{\rm ss}-e_1(\varepsilon_c)|\mu'_B(\Rss)|-K_7e_1(\varepsilon_c)^2$, with $e_1(\varepsilon_c)\le|\varepsilon_c||D^+_{B,1}|+K_5\varepsilon_c^2$. Dividing by $M_{\rm ss}$ as for $t=0$, the limit is $1-|D^+_1Q^*|/dM^*_{-1}=1-dM^*_1/dM^*_{-1}>0$ by (S10).
Take $c_0:=\tfrac12\min\{1-dM^*_0/dM^*_{-1},1-dM^*_1/dM^*_{-1}\}$ and $B_3$ close to $B^*$. Then all margins are $\ge c_0M_{\rm ss}>0$ on $[\varepsilon_c,0]$ and $\ge M_{\rm ss}$ on $[0,\varepsilon_1^C]$, and by Step 0(d) the candidate is an equilibrium path. For $\varepsilon<\varepsilon_c$, $M^C_{-1}<0$ violates (E) for $L(0)$. Uniqueness of the candidate is Lemma~L1.\par}
\end{proof}

\subparagraph{Lemma L4 (the branch with an unconstrained date-0 L cohort).}
\emph{Consider the unknowns $(x,R_1,R_2)$ and the following system, with $R_0=\Rss(B)$ and $\tau_t=(R_t-1)B$:
\[
\begin{aligned}
&(\mathrm{U1})\quad \tfrac12\bigl(s_H(R_0,R_1)+x\bigr)+\varepsilon=B,\qquad (\mathrm{U2})\quad \tfrac12\Bigl[\tfrac{\beta(R_1x+y_H-\tau_1)}{1+\beta}-\tfrac{y_L-\tau_2}{(1+\beta)R_2}\Bigr]=B,\\
&(\mathrm{U3})\quad \tfrac{R_1x+w(R_1,R_2)}{1+\beta}=\beta R_1(2BR_0+y_L-\tau_0-x).
\end{aligned}
\]
There are $\varepsilon_d>0$, $B_4\in[B_3,B^*)$ and a neighbourhood $V$ of $(0,1/\beta,1/\beta)$ such that for $(\varepsilon,B)\in[-\varepsilon_d,\varepsilon_d]\times[B_4,B^*]$ the system has exactly one solution in $V$, and it is $C^\infty$ in $(\varepsilon,B)$. Put $R^{U0}_{t+1}:=h_B(R^{U0}_t)$ for $t\ge2$. For $B<B^*$: $x(\varepsilon,B)=0$ iff $\varepsilon=\varepsilon_c(B)$, and then $R^{U0}=R^C$; and $x>0$ iff $\varepsilon<\varepsilon_c(B)$.}

\begin{proof}
The base point solves the system at $(0,B^*)$ and $\det J\ne0$ (S5). $R_0=\Rss(B)$ is $C^\infty$ (Step 0(a)), so the implicit function theorem in the parameters $(\varepsilon,B)$ gives $\varepsilon_d$, $B_4$, $V$ and the smooth solution. After shrinking, $|R^{U0}_2-\Rss|\le\delta_1$, so the orbit is defined by Step 0(c). At $x=0$, (U1) is $k_B(R_0,R_1)=B-\varepsilon$ and (U2) is $k_B(R_1,R_2)=B$ (expand $s_H$), i.e.\ the $C$ equations, so $(R_1,R_2)=(R^C_1,R^C_2)$; and on these, (U3) is equivalent to $M^C_{-1}=0$ (coincidence identity: the difference of the two sides of (U3) equals $M^C_{-1}/(1+\beta)$, checked exactly on the steady-state manifold, i.e.\ for all $B$). Hence, if $\varepsilon=\varepsilon_c$, then $(0,R^C_1,R^C_2)$ solves the system and lies in $V$ for $B$ close to $B^*$ (as $R^C\to(1/\beta,1/\beta)$), so by uniqueness in $V$ it is the solution and $x=0$. Conversely, $x=0$ forces $M^C_{-1}(\varepsilon,B)=0$, i.e.\ $\varepsilon=\varepsilon_c$ (Lemma~L2, taking $\varepsilon_d\le\varepsilon_b$). By (S6) and continuity, after shrinking $\partial_\varepsilon x\le\partial_\varepsilon x(0,B^*)/2<0$ on the parameter box, so $x(\cdot,B)$ is strictly decreasing and vanishes exactly at $\varepsilon_c$.
\end{proof}
Define the constructed branch: $p_B(\varepsilon):=R^C(\varepsilon,B)$ for $\varepsilon\ge\varepsilon_c(B)$, and $p_B(\varepsilon):=R^{U0}(\varepsilon,B)$ for $\varepsilon\le\varepsilon_c(B)$.

\subparagraph{Lemma L5 (the branch is an equilibrium; uniqueness in its regime class).}
\emph{There are $\varepsilon_1\in(0,\min\{\varepsilon_1^C,\varepsilon_d\}]$ and $B_5\in[B_4,B^*)$ such that for $B\in[B_5,B^*)$ and $\varepsilon\in[-\varepsilon_1,\varepsilon_1]$, $p_B(\varepsilon)$ is an equilibrium path. Among equilibrium paths in which every $L(t)$, $t\ge1$, is constrained and $(x,R_1,R_2)\in V$, it is the only one.}

\begin{proof}
For $\varepsilon\ge\varepsilon_c$ this is Lemma~L3. Let $-\varepsilon_1\le\varepsilon\le\varepsilon_c$. The plans are as follows. $H(0)$ (assets $0$) saves $s_0=s_H(R_0,R_1)=2(B-\varepsilon)-x$ (U1). $L(0)$ saves $x\ge0$, with Euler equality (U3). At date 1 the former $L(0)$ is $H(1)$ with assets $x$ and saves $s_1=2B$: (U2) is market clearing with $L(1)$ constrained, and the Euler equality of $H(1)$ with its constrained next self is built in, as in Step 0(d). For $t\ge2$, $a^{H(t)}_t=0$ and $s_t=s_H(R_t,R_{t+1})=2B$, by $R_{t+1}=h_B(R_t)$. After shrinking, savings are near $2B^*>0$ (S9) and consumptions are positive. The margins of Step 0(d) are
$M^{U0}_0=w(R_2,R_3)-\beta^2R_1R_2w(R_0,R_1)$ (for $L(1)$), $M^{U0}_1=w(R_3,R_4)-\beta^2R_2R_3(R_1x+w(R_1,R_2))$ (for $L(2)$), and $M^{U0}_t=\mu_B(R_t)$ for $t\ge2$.
At $\varepsilon=\varepsilon_c$ the branch is the $C$ path with $x=0$, so $M^{U0}_t(\varepsilon_c)=M^C_t(\varepsilon_c)\ge c_0M_{\rm ss}>0$ (Lemma~L3). By (S8) and continuity, $\partial_\varepsilon M^{U0}_0<0$ and $\partial_\varepsilon M^{U0}_1<0$ on the box, so $M^{U0}_j(\varepsilon)\ge M^{U0}_j(\varepsilon_c)>0$ for $j=0,1$. For $t\ge2$: by (S7), $\partial_\varepsilon R^{U0}_2\ge D^-_2/2>0$ on the box, so $e_2(\varepsilon):=R^{U0}_2-\Rss\le e_2(\varepsilon_c)=\phi_1(e_1(\varepsilon_c))\in[0,e_1(\varepsilon_c)]$, and $|e_2|\le\delta_2$ after shrinking. If $e_2\le0$, then all $e_t\le0$ ($t\ge2$) and $\mu_B(R_t)\ge M_{\rm ss}$, as in Lemma~L3. If $e_2>0$, then $0\le e_t\le e_1(\varepsilon_c)$, and the bound of Lemma~L3 gives $\mu_B(R_t)\ge c_0M_{\rm ss}>0$. By Step 0(d), $p_B(\varepsilon)$ is an equilibrium path.
Uniqueness: on such a path, market clearing forces $R_{t+1}=h_B(R_t)$ for $t\ge2$, (U2) at date 1 and (U1) at date 0. If $x>0$, (E) for $L(0)$ is the equality (U3), so $(x,R_1,R_2)$ is the solution in $V$. If $x=0$, the path is the $C$ path. In both cases it is $p_B(\varepsilon)$, because the $C$ path is an equilibrium only for $\varepsilon\ge\varepsilon_c$ (Lemma~L3) and $x>0$ only for $\varepsilon<\varepsilon_c$ (Lemma~L4).
\end{proof}

\subparagraph{Lemma L6 (uniform convergence of the derivatives).}
\emph{As $(\varepsilon,B)\to(0,B^*)$, $\sup_{t\ge1}|\partial_\varepsilon R^{U0}_t(\varepsilon,B)-D^-_t|\to0$ and $\sup_{t\ge1}|D^+_{B,t}-D^+_t|\to0$. Moreover $\sup_t|\partial_\varepsilon R^{U0}_t|\le K_8$ on the box, and $\mathrm{err}_B(\varepsilon)\le K|\varepsilon|$ for $|\varepsilon|\le\varepsilon_1$ and $B\in[B_5,B^*)$.}

\begin{proof}
For $t\ge2$, $\partial_\varepsilon R^{U0}_t=\phi'_{t-2}(e_2)\partial_\varepsilon R^{U0}_2$ and $D^-_t=\rho_W^{t-2}D^-_2$ (the case $(0,B^*)$), with $|\phi'_{t-2}|\le\bar\rho^{t-2}$ and $\rho_W\le\bar\rho$. Let $K_8\ge\sup|\partial_\varepsilon R^{U0}_j|$, $j=1,2$, on the box. Given $\theta>0$, pick $N\ge2$ with $2K_8\bar\rho^{N-2}<\theta$. For $t\ge N$ the difference is $\le2K_8\bar\rho^{t-2}<\theta$, and the finitely many $t<N$ are continuous functions of $(\varepsilon,B)$ (by Step 0(c), $\phi'_{n}$ is a finite product of continuous functions). The same argument applies to $D^+_{B,t}=\rho_W(B)^{t-1}D^+_{B,1}$, using continuity of $\rho_W(B)$ and $D^+_{B,1}$. For the last claim: if $\varepsilon\ge\varepsilon_c$, $\mathrm{err}_B\le C_C\varepsilon^2$ (Lemma~L1). If $\varepsilon<\varepsilon_c<0$, then $|\varepsilon_c|\le|\varepsilon|$ and
$|R^{U0}_t(\varepsilon)-\Rss-\varepsilon D^+_{B,t}|\le K_8|\varepsilon-\varepsilon_c|+|R^C_t(\varepsilon_c)-\Rss|+|\varepsilon||D^+_{B,t}|\le(2K_8+K_4+\sup|D^+_{B,1}|)|\varepsilon|$.
\end{proof}

\subparagraph{Lemma L7 (two-sided bound past the switch).}
Let $\eta(\varepsilon',B'):=\sup\{|\partial_\varepsilon R^{U0}_t(\xi,B)-D^-_t|+|D^+_{B,t}-D^+_t|: t\ge1,|\xi|\le\varepsilon',B\in[B',B^*]\}$; by Lemma~L6, $\eta\to0$ as $(\varepsilon',B')\to(0,B^*)$. Let $\Delta^*:=\max\{g_1,g_2\}=\sup_t|D^-_t-D^+_t|$, attained at some $t^*\in\{1,2\}$ (S2, S11). \emph{For $B\in[B',B^*)$ with $|\varepsilon_c(B)|\le\varepsilon'\le\varepsilon_1$, and $\varepsilon\in[-\varepsilon',\varepsilon_c(B)]$:
$(\Delta^*-\eta)(\varepsilon_c-\varepsilon)-C_C\varepsilon_c^2\le\mathrm{err}_B(\varepsilon)\le(\Delta^*+\eta)(\varepsilon_c-\varepsilon)+C_C\varepsilon_c^2$, with $\eta=\eta(\varepsilon',B')$.}

\begin{proof}
By Lemma~L4, $R^{U0}_t(\varepsilon)-\Rss-\varepsilon D^+_{B,t}=[R^{U0}_t(\varepsilon)-R^{U0}_t(\varepsilon_c)-(\varepsilon-\varepsilon_c)D^+_{B,t}]+[R^C_t(\varepsilon_c)-\Rss-\varepsilon_cD^+_{B,t}]$. The second bracket is at most $C_C\varepsilon_c^2$ (Lemma~L1). By the mean value theorem the first equals $(\varepsilon-\varepsilon_c)[\partial_\varepsilon R^{U0}_t(\xi_t,B)-D^+_{B,t}]$, and $|\partial_\varepsilon R^{U0}_t(\xi_t,B)-D^+_{B,t}|$ lies within $\eta$ of $|D^-_t-D^+_t|\le\Delta^*$. Take the supremum over $t$ for the upper bound, and $t=t^*$ for the lower bound.
\end{proof}

\subparagraph{Proof of Theorem~\ref{thm:Hlab}.} Fix $\varepsilon_0\in(0,\varepsilon_1]$. Along the branch, $\mathrm{err}_B$ is defined for $|\varepsilon|\le\varepsilon_0$ and $B\in[B_5,B^*)$, and the branch is an equilibrium path (Lemma~L5). As $B\uparrow B^*$, $\rho\to0$ and $|\varepsilon_c|=\kappa_c\rho(1+o(1))$ (Lemma~L2).
\emph{Lower bound.} For $B$ near $B^*$, $2|\varepsilon_c|\le\varepsilon_0$. At $\varepsilon=2\varepsilon_c$, Lemma~L7 with $\varepsilon'=2|\varepsilon_c|$ and $B'=B$ gives $\rho\,\mathrm{err}_B/\varepsilon^2\ge\rho(\Delta^*-\eta)/(4|\varepsilon_c|)-\rho C_C/4\to\Delta^*/(4\kappa_c)$.
\emph{Upper bound.} Fix $\varepsilon'\in(0,\varepsilon_0)$ and $B'\in[B_5,B^*)$, and let $B\in[B',B^*)$ be so close to $B^*$ that $|\varepsilon_c|\le\varepsilon'$. For $\varepsilon\in[\varepsilon_c,\varepsilon_0]\setminus\{0\}$, $\rho\,\mathrm{err}_B/\varepsilon^2\le\rho C_C$. For $\varepsilon\in[-\varepsilon',\varepsilon_c]$, with $u=|\varepsilon|\ge|\varepsilon_c|$, $(\varepsilon_c-\varepsilon)/\varepsilon^2=(u-|\varepsilon_c|)/u^2\le1/(4|\varepsilon_c|)$, so $\rho\,\mathrm{err}_B/\varepsilon^2\le\rho(\Delta^*+\eta(\varepsilon',B'))/(4|\varepsilon_c|)+\rho C_C$. For $\varepsilon\in[-\varepsilon_0,-\varepsilon')$, $\rho\,\mathrm{err}_B/\varepsilon^2\le\rho K/\varepsilon'$. Hence $\limsup_{B\uparrow B^*}\rho\sup_{0<|\varepsilon|\le\varepsilon_0}\mathrm{err}_B/\varepsilon^2\le(\Delta^*+\eta(\varepsilon',B'))/(4\kappa_c)$ for all $\varepsilon',B'$, and letting $(\varepsilon',B')\to(0,B^*)$ gives $\le\Delta^*/(4\kappa_c)=\Lambda$. With the lower bound, the limit is $\Lambda$.
\emph{The listed forms.} $\Delta^*=g_1$ iff $r\ge y_1(\beta)$ is the sign of $g_1-g_2$ [\prog{g1-g2 = ...}]; then $\Lambda=g_1/(4\kappa_c)=\beta g_1^2/4$ by $\kappa_cg_1=1/\beta$ [\prog{Lambda (t*=1) = beta g1^2/4}]. Since $\rho(B)=1-\beta\Rss(B)$ with $\Rss$ smooth (Step 0(a)), $\rho=c(B^*-B)(1+O(B^*-B))$ with $c=\beta\Rss'(B^*)=4(1+\beta)^2/(\beta s_W)$. The uniqueness statements of Theorem~\ref{thm:Hlab} are those of Proposition~\ref{conj:uniq} and Theorem~\ref{conj:uniqU}; Lemma~L5 adds uniqueness in the regime class.
\hfill$\square$

\noindent\emph{Scope.} The constants $\varepsilon_1,B_1,\dots,B_5,\bar\rho,C_C,K,K_j,\eta$ are existential (compactness and the implicit function theorem); no finite-$B$ bound follows. The exact inputs rely on a computer-algebra system (exact rational simplification and factorization), not on floating point.

\paragraph{Stationary equilibrium of the laboratory.} \emph{Definition.} A \emph{stationary equilibrium} of the laboratory of Section~\ref{sec:lab3} at bond supply $B>0$ is a constant return $R>0$ (so $\tau=(R-1)B$, and $z_t=0$ for all $t$) together with holdings $\alpha_H,\alpha_L\ge0$ and consumptions $\kappa_H,\kappa_L>0$ such that, at every date, the agent with income $y_H$ holds $\alpha_H$, consumes $\kappa_H$ and saves $\alpha_L$, and the agent with income $y_L$ holds $\alpha_L$, consumes $\kappa_L$ and saves $\alpha_H$; the budgets
\[
\kappa_H+\alpha_L=R\alpha_H+y_H-(R-1)B,\qquad \kappa_L+\alpha_H=R\alpha_L+y_L-(R-1)B
\]
hold; markets clear, $\tfrac12(\alpha_H+\alpha_L)=B$; and condition (E) of Section~\ref{sec:lab3} holds for both agents at every date, that is,
\[
\kappa_L\ge\beta R\kappa_H\ \text{(equality if }\alpha_L>0),\qquad \kappa_H\ge\beta R\kappa_L\ \text{(equality if }\alpha_H>0).
\]

\emph{Claim.}
Let $\beta\in(0,1)$, $y_H>y_L>0$ and $0<B<B^*$. There is exactly one stationary equilibrium. In it $R=\Rss(B)$, the unique root in $(0,1/\beta)$ of $f(R;B)=\beta R(y_H-(1+R)B)-(y_L+(1+R)B)$; $\alpha_H=0$, $\alpha_L=2B$, $\kappa_H=y_H-(1+R)B$, $\kappa_L=y_L+(1+R)B$. Moreover, each agent's plan in it maximizes $\sum_t\beta^t\log c_t$ over all plans satisfying the budgets and $a_{t+1}\ge0$, so it is also the unique stationary equilibrium in the optimization sense.

\begin{proof}
Since $\alpha_H+\alpha_L=2B>0$, at most one of $\alpha_H,\alpha_L$ is zero. We treat the three remaining cases.

\emph{Case $\alpha_H>0$, $\alpha_L>0$.} Both Euler conditions hold with equality, so $\kappa_L=\beta R\kappa_H=(\beta R)^2\kappa_L$, hence $\beta R=1$ and $\kappa_H=\kappa_L$. Subtracting the budgets, $0=\kappa_H-\kappa_L=(1+R)(\alpha_H-\alpha_L)+y_H-y_L$, so $\alpha_L-\alpha_H=d/(1+R)=\beta d/(1+\beta)=2B^*$. With $\alpha_H+\alpha_L=2B$ this gives $\alpha_H=B-B^*<0$, a contradiction.

\emph{Case $\alpha_L=0$, $\alpha_H=2B$.} Then $\kappa_H=\beta R\kappa_L$ and $\kappa_L\ge\beta R\kappa_H=(\beta R)^2\kappa_L$, so $\beta R\le1$. The budgets give $\kappa_H=y_H+(1+R)B$ and $\kappa_L=y_L-(1+R)B$. Hence $\kappa_H=\beta R\kappa_L\le\kappa_L<y_L<y_H<\kappa_H$, a contradiction.

\emph{Case $\alpha_H=0$, $\alpha_L=2B$.} The budgets give $\kappa_H=y_H-(1+R)B$ and $\kappa_L=y_L+(1+R)B>0$. The Euler condition of the agent with income $y_H$ (who saves $\alpha_L>0$) is the equality $\kappa_L=\beta R\kappa_H$, i.e.\ $f(R;B)=0$; the other is $\kappa_H\ge\beta R\kappa_L=(\beta R)^2\kappa_H$, i.e.\ (as $\kappa_H>0$) $\beta R\le1$. Conversely, if $R\in(0,1/\beta]$ and $f(R;B)=0$, then $\beta R\kappa_H=\kappa_L>0$ gives $\kappa_H>0$, and all conditions of the definition hold. Now $f(\cdot;B)$ is a quadratic polynomial with leading coefficient $-\beta B<0$, $f(0;B)=-(y_L+B)<0$ and
\[
f(1/\beta;B)=y_H-y_L-\frac{2(1+\beta)}{\beta}B=\frac{2(1+\beta)}{\beta}(B^*-B)>0 .
\]
A concave quadratic that is negative at $0$ and positive at $1/\beta$ has exactly one root in $(0,1/\beta)$ (its other root exceeds $1/\beta$), and $1/\beta$ is not a root. So this case gives exactly one stationary equilibrium, with $R=\Rss(B)$ and the stated holdings and consumptions.

\emph{Optimality.} Fix one agent and let $(c_t,a_{t+1})$ be its stationary plan from its initial holding $a_0$, with $c_t\in\{\kappa_H,\kappa_L\}$ and $a_t\in\{0,2B\}$, and let $(c'_t,a'_{t+1})$ satisfy the same budgets from the same $a_0$ with $a'_{t+1}\ge0$, $c'_t>0$. Put $\Lambda_t:=\beta^t/c_t$. By concavity of $\log$, $\sum_{t\le T}\beta^t(\log c'_t-\log c_t)\le\sum_{t\le T}\Lambda_t(c'_t-c_t)$, and by the budgets $c'_t-c_t=R(a'_t-a_t)-(a'_{t+1}-a_{t+1})$ with $a'_0=a_0$, so
\[
\sum_{t\le T}\Lambda_t(c'_t-c_t)=\sum_{t<T}(R\Lambda_{t+1}-\Lambda_t)(a'_{t+1}-a_{t+1})-\Lambda_T(a'_{T+1}-a_{T+1}).
\]
By (E), $R\Lambda_{t+1}-\Lambda_t\le0$, with equality if $a_{t+1}>0$; if $a_{t+1}=0$ then $a'_{t+1}-a_{t+1}\ge0$. So every term of the sum is $\le0$, and the last term is $\le\Lambda_Ta_{T+1}\le\beta^T2B/\min\{\kappa_H,\kappa_L\}\to0$. Hence $\limsup_T\sum_{t\le T}\beta^t(\log c'_t-\log c_t)\le0$: no feasible plan does better. Conversely, as noted in Section~\ref{sec:lab3}, every plan that maximizes $\sum_t\beta^t\log c_t$ with finite value satisfies (E), so a stationary equilibrium in the optimization sense is one in the sense of the definition, and uniqueness carries over.
\end{proof}

\subsection{Proofs for the grid economy at P0 (Lemmas~\ref{lem:W10}--\ref{lem:tail}, Propositions~\ref{prop:W} and~\ref{num:W1})}\label{app:W1}

\paragraph{Lemma~\ref{lem:W10}.} (a) For $v\in\mathcal V$, $Iv_j$ is continuous and nonincreasing, so $c\mapsto G_i(c;v)$ is continuous and nondecreasing on $(0,x]$, and $\varphi(c):=u'(c)-G_i(c;v)$ is continuous and strictly decreasing with $\varphi(0+)=+\infty$; hence $c^*$ exists, is unique, and the constrained case is $\varphi(x)\ge0$. At fixed $c$, $G_i$ is nonincreasing in $x$, so $c^*$ is nondecreasing in $x$ and $Kv$ is nonincreasing in $k$; also $0<Kv\le\max(u'(X_0),\beta R\|v\|_\infty)\le B$, so $K\mathcal V\subset\mathcal V$. Monotonicity: $v\le v'$ implies $G(\cdot;v)\le G(\cdot;v')$, hence $c^*(v)\ge c^*(v')$ and $Kv\le Kv'$. Discounting: for a constant $k\ge0$, $G(c;v+k)=G(c;v)+\beta Rk$ (the interpolation weights and $P_{ij}$ sum to one, constant extrapolation included); with $c=c^*(v)$, $c'=c^*(v+k)$, $\xi=u'(c)\ge G(c;v)$: if $c'\ge c$ then $K(v+k)=u'(c')\le\xi$; if $c'<c\le x$, $c'$ is interior and $K(v+k)=G(c';v)+\beta Rk\le G(c;v)+\beta Rk\le\xi+\beta Rk$. Blackwell's argument then gives the $\beta R$-contraction on $\mathcal V$, which is closed in the sup norm and hence complete, and the a-posteriori bound is the standard consequence $\|v^*-\hat v\|\le\|Kv^*-K\hat v\|+\|K\hat v-\hat v\|$. (b) Both $\hat v$ and $v^*$ lie in $\mathcal B\cap\mathcal V$, and $\mathcal V$ is convex, so the segment $[\hat v,v^*]$ lies in $\mathcal B\cap\mathcal V$. On $\mathcal B$ statuses and cells are constant, so each component $K_\iota$ is $C^1$ there (affine pieces of $Iv$ and the implicit-function theorem; constant on constrained nodes). The scalar mean-value theorem applied to $\lambda\mapsto K_\iota(\hat v+\lambda(v^*-\hat v))$ gives a point $\xi_\iota$ on the segment with $K_\iota(v^*)-K_\iota(\hat v)=DK_\iota(\xi_\iota)(v^*-\hat v)$. With $v^*=Kv^*$ and $0\le DK\le\bar M$, $|v^*-\hat v|\le|K\hat v-\hat v|+\bar M|v^*-\hat v|$ componentwise. Since $\bar M\ge0$, induction from $|v^*-\hat v|\le\varepsilon=u_0$ gives $|v^*-\hat v|\le u_k$ for all $k$. (c) The killed iterates satisfy $u_{n+1}=u_nQ$ with $u_n\ge0$, so $\langle u_{n+1},h\rangle=\langle u_n,Qh\rangle\le\varrho\langle u_n,h\rangle$ and $\|u_n\|_1\le\langle u_n,h\rangle/h_{\min}$; summing the geometric series from $N$ gives the tail bound. The ratio formula is the regeneration (Kac) representation $D(x)=\E_z\sum_{n<\tau_z}\mathbf 1\{X_n=x\}/\E_z\tau_z$. In the computation, lower and upper iterates use the lower and upper kernels (lottery weights enclosed from the policy enclosure, cells fixed by (G2)); all terms are nonnegative, so no cancellation occurs. $\square$

\paragraph{Lemma~\ref{lem:FN}.} Throughout, $|h|<1/96=1/\beta-\Rss$, so every path $p^{s,h}$ has $0<\inf R_t\le\sup\beta R_t<1$ and Lemma~\ref{lem:HK1} applies.

\emph{Continuity of the $\Phi_k$ and the choice of $\bar h$.} By Lemma~\ref{lem:HK1}(a), $\Phi_k(h)\in\mathcal V$ for all $k$ and $h$. We show by induction on $k$ that $\Phi_k(h)\to v^*$ as $h\to0$ and that $\Phi_k$ is differentiable at $0$. For $k\le0$ this is trivial. For $k=1$: for small $h$, $(v^*,\Rss+h)$ lies in the projection of $\mathcal N$, so $\Phi_1(h)=\tilde K(v^*;\Rss+h)$, which is differentiable at $h=0$ (hence continuous there) with value $K(v^*;\Rss)=v^*$. For $k\ge1$: if $\Phi_k(h)\to v^*$, then for small $h$, $(\Phi_k(h),\Rss)$ lies in the projection of $\mathcal N$ and $\Phi_k(h)\in\mathcal V$, so $\Phi_{k+1}(h)=\tilde K(\Phi_k(h);\Rss)$, and the chain rule (with $\tilde K$ differentiable at $(v^*,\Rss)=(\Phi_k(0),\Rss)$) gives differentiability at $0$, value $v^*$, and $\Phi_{k+1}'(0)=D_v\tilde K\,\Phi_k'(0)$. In the same way, for each $k$ and small $h$ the arguments of $\Pi$ in $\gamma_k(h)$ lie in $\mathcal N$ with first argument in $\mathcal V$, so $\gamma_k(h)=\tilde\Pi(\cdots)$ and $\gamma_k$ is differentiable at $0$ with $\gamma_k(0)=g^*$ and the stated $\psi_k$ (chain rule; $\Phi_1'(0)=\partial_R\tilde K$, $\Phi_k'(0)=(D_v\tilde K)^{k-1}\partial_R\tilde K$). For a constrained state, (FN2) gives $\gamma_k(h)(x)=0$ for small $h$, so $\psi_k(x)=0$; for an unconstrained state, $\gamma_k(h)(x)\in(a_{k(x)},a_{k(x)+1})$ for small $h$ by continuity at $0$. The smallness depends on $k$; for a fixed pair $(t,s)$ only $\gamma_s,\dots,\gamma_{s-t}$ enter (by (a), proved below), and we let $\bar h_{t,s}$ be the minimum of the finitely many thresholds for these $k$. The derivatives at $h=0$ do not depend on this choice. For $|h|<\bar h_{t,s}$ and these $k$,
\[
\Lambda(\gamma_k(h))=\Lambda(g^*)+\Delta\big(\gamma_k(h)-g^*\big),\qquad(\Delta(\eta)f)(x)=\eta(x)\,\sigma_x(f),\tag{$*$}
\]
with $\Delta$ linear (the map of Lemma~\ref{lem:HK5}(i)): on a constrained row $\gamma_k(h)(x)=g^*(x)=0=a_0$ and the row of $\Lambda$ is unchanged; on an unconstrained row the cell is fixed and $\omega_x$ is affine in $g(x)$ with slope $-1/(a_{k(x)+1}-a_{k(x)})$, so $(\Lambda(g)f)(x)=(I\bar f_i)(g(x))$ is affine in $g(x)$ with slope $\sigma_x(f)$ (as in Lemma~\ref{lem:HK5}(i)).

(a) For $u\ge s$ we have $R_{u+1}=\Rss$ for every later date, and for $u<s$ the recursion defining $\Phi$ is exactly $v_u=K(v_{u+1};R_{u+1})$ along $p^{s,h}$: indeed $v_{s-1}=K(v^*;\Rss+h)=\Phi_1(h)$ and $v_u=K(\Phi_{s-u-1}(h);\Rss)=\Phi_{s-u}(h)$ for $u\le s-2$. So $u\mapsto\Phi_{s-u}(h)$ solves the backward recursion, takes values in $\mathcal V$, and is bounded (it is eventually constant). By the uniqueness in Lemma~\ref{lem:HK1}(b) it is the backward block. Then $g_t=\Pi(v_{t+1},R_t,R_{t+1})$ with $v_{t+1}=\Phi_{s-t-1}(h)$, $R_t=\Rss+h\mathbf 1\{t=s\}$, $R_{t+1}=\Rss+h\mathbf 1\{t+1=s\}$: for $t>s$ this is $\Pi(v^*,\Rss,\Rss)=g^*$; for $t=s$, $\Pi(v^*,\Rss+h,\Rss)=\gamma_0(h)$; for $t=s-1$, $\Pi(v^*,\Rss,\Rss+h)=\gamma_1(h)$; for $t\le s-2$, $\Pi(\Phi_{s-t-1}(h),\Rss,\Rss)=\gamma_{s-t}(h)$. The rest of (a) was shown above.

(b) Let $|h|<\bar h_{t,s}$. By (a), $D_t(p^{s,h})=D\Lambda(\gamma_s)\Lambda(\gamma_{s-1})\cdots\Lambda(\gamma_{s-t+1})$ and $\cK_t(p^{s,h})=D_t(p^{s,h})\gamma_{s-t}$ (all $\gamma$ at $h$). For $s\ge1$ the policy sequence along $p^{s-1,h}$ is $(\gamma_{s-1},\gamma_{s-2},\dots)$, i.e.\ that along $p^{s,h}$ with its first entry removed, so $\cK_{t-1}(p^{s-1,h})=D\Lambda(\gamma_{s-1})\cdots\Lambda(\gamma_{s-t+1})\gamma_{s-t}$. For $s=0$, $\cK_{t-1}(p^{-1,h})=\cK_{t-1}(\pss)=D\Lambda(g^*)^{t-1}g^*$ by (FN0), which is the same expression with $\gamma_k=g^*$ for $k<0$. Subtracting gives (b); no approximation is made.

(c) By $(*)$ each $h\mapsto\Lambda(\gamma_k(h))$ is differentiable at $0$ (an affine map of the differentiable $\gamma_k$), so $\cK_t(p^{s,h})$, a finite product of such factors with the row vector $D$ and the column vector $\gamma_{s-t}(h)$, is differentiable at $0$ (product rule); thus $J_{t,s}$ exists, and $\mathcal D_{1,s}=D\Delta(\psi_s)$ exists. For $t=0$: $\cK_0(p^{s,h})=\langle D,\gamma_s(h)\rangle$, so $J_{0,s}=\langle D,\psi_s\rangle=F_{0,s}$. For $t\ge1$ write the right side of (b) as $A(h)B(h)$ with $A(h):=D\Lambda(\gamma_s(h))-D$ and $B(h)$ the remaining product. $A$ is differentiable at $0$ with $A(0)=D\Lambda(g^*)-D=0$ by (FN0) and $A'(0)=\mathcal D_{1,s}$; $B$ is differentiable, hence continuous, at $0$ with $B(0)=\Lambda(g^*)^{t-1}g^*=\mathcal E_{t-1}$. Hence $(AB)'(0)=A'(0)B(0)+A(0)B'(0)=\langle\mathcal D_{1,s},\mathcal E_{t-1}\rangle=F_{t,s}$. Differentiating (b) at $h=0$ gives $J_{t,s}-J_{t-1,s-1}=F_{t,s}$ for $s\ge1$, and $J_{t,0}-0=F_{t,0}$ for $s=0$ (the left side of (b) is $\cK_t(p^{0,h})-\cK_{t-1}(\pss)$, whose second term does not depend on $h$). Iterating $\min(t,s)$ times and ending on row $0$ or column $0$ gives the sum.

(d) By $(*)$, $\langle D\Lambda(\gamma_s(h)),f\rangle=\langle D\Lambda(g^*),f\rangle+\sum_xD(x)(\gamma_s(h)(x)-g^*(x))\sigma_x(f)$ for small $h$; differentiate at $0$. With $f=\mathcal E_{t-1}$, $\bar f=\bar f^{(t-1)}$ and $\sigma_x(\mathcal E_{t-1})=\Delta^{(t-1)}(x)$ on unconstrained states, while $\psi_s(x)=0$ on constrained ones.

(e) For $s\le T$ the path $p^{s,h}$ has $R_u=\Rss$ for $u>T$, and $u\mapsto\Phi_{s-u}(h)$ satisfies $v_{T+1}=\Phi_{s-T-1}=v^*$ and the recursion for $u\le T$; the truncated backward recursion from $v_{T+1}=v^*$ is a finite recursion, so it produces exactly these values, and the forward block from $D_0=D$ is the same. Hence $\cK^T_t(p^{s,h})=\cK_t(p^{s,h})$ for all $t$ and $|h|<\bar h_{t,s}$, and $J^T_{t,s}=J_{t,s}$. The remaining claims are (c), read on $[0,T]^2$: the unrolled sum for $(t,s)$ runs over $(t-i,s-i)$, $0\le i\le\min(t,s)$.

(f) $e_s\in\ell^\infty$ and $p^{s,h}=\pss+he_s$, so Fr\'echet differentiability gives $\cK(p^{s,h})=\cK(\pss)+hD\cK(\pss)e_s+o(h)$ in $\ell^\infty$, hence coordinatewise; compare with the definition of $J_{t,s}$.

\emph{The hypotheses for the certified economy.} (FN0): $v^*\in\mathcal V$ is the fixed point of Lemma~\ref{lem:W10}(a); $g^*\le a_{1200}$ by the certified top margin of Proposition~\ref{num:W1}(i); $D$ is the stationary law of the lottery chain of Lemma~\ref{lem:W10}(c). For (FN1)--(FN2) fix one of the finitely many rows $\iota$: a node $(i,k)$ with $x=X_k$ and variables $y=(v,R_n)$, or a state $(a,i)$ with $x=R_ca+we_i$ and variables $y=(v,R_c,R_n)$; let $y^*$ be the steady-state value of $y$. $G_i(c;x,v,R)$ is jointly continuous in $(c,x,v,R)$ (the interpolant is continuous in its argument and linear in $v$).

\emph{Constrained rows.} By (G1), $u'(x)>G_i(x;x,v^*,\Rss)$ strictly. By continuity the strict inequality holds on a neighbourhood $\mathcal N_\iota$ of $y^*$. For $v\in\mathcal V$ in $\mathcal N_\iota$, $\varphi:=u'-G_i$ is strictly decreasing (proof of Lemma~\ref{lem:HK1}(a)) and $\varphi(x)>0$, so $c^*=x$; hence $K_\iota=u'(X_k)$ and $\Pi_x=0$ on $\mathcal N_\iota$ for $v\in\mathcal V$. Take $\tilde K_\iota:=u'(X_k)$ and $\tilde\Pi_x:=0$.

\emph{Unconstrained rows.} By (G1), $c^*:=c^*(x;v^*,\Rss)\in(0,x)$ at $y^*$ and each $p_j^*:=R_n(x-c^*)+we_j$ lies in an open cash cell $(X_{l_j},X_{l_j+1})$, $l_j\le2999$. As $p_j=R_n(x-c)+we_j$ is continuous in $(c,y)$, there is an open set $\Omega\ni(c^*,y^*)$ on which every $p_j$ stays in the same cell and $0<c<x$. On $\Omega$, $G_i$ equals the polynomial $G^\circ=\beta R_n\sum_jP_{ij}[v_j(X_{l_j})+\sigma_j(v)(p_j-X_{l_j})]$, with $\sigma_j(v)=(v_j(X_{l_j+1})-v_j(X_{l_j}))/(X_{l_j+1}-X_{l_j})$, affine in $(v,c)$. Put $F:=u'(c)-G^\circ$, which is $C^\infty$ on $\Omega$. Since $\partial_cp_j=-R_n$,
\[F_c=u''(c)+\beta R_n^2\sum_jP_{ij}\sigma_j(v).\]
At $y^*$, $\sigma_j(v^*)\le0$ because $v^*\in\mathcal V$, and $u''<0$, so $F_c\le u''(c^*)<0$; by continuity $F_c<0$ on a neighbourhood. (This agrees with $F_c=-\mathrm{den}$ in the proof of Lemma~\ref{lem:HK2}.) The implicit-function theorem gives a neighbourhood $\mathcal N_\iota$ of $y^*$ and a $C^1$ function $\tilde c$ on it with $\tilde c(y^*)=c^*$, $(\tilde c(y),y)\in\Omega$ and $F(\tilde c(y);y)=0$. For $y$ with $v\in\mathcal V$, $\tilde c(y)\in(0,x)$ is then a zero of $u'-G_i$, because $G_i=G^\circ$ on $\Omega$; the zero in $(0,x)$ is unique by Lemma~\ref{lem:HK1}(a), so $\tilde c(y)=c^*(y)$. Take $\tilde K_\iota:=u'(\tilde c)$ and $\tilde\Pi_x:=x-\tilde c$, which are $C^1$.

Let $\mathcal N$ be the intersection of the finitely many $\mathcal N_\iota$ (each a neighbourhood of the same steady-state point in the relevant variables); then (FN1) holds. (FN2): constrained states have $\Pi_x=0$ on $\mathcal N$ for $v\in\mathcal V$ (shown above); unconstrained states have $g^*(x)$ strictly inside one asset cell by (G2). Alternatively, (K0)--(K3) of Proposition~\ref{prop:HK}(a) give (FN1)--(FN2) with $\mathcal N=\mathrm{int}\,\mathfrak B_{\rm g}$ directly from Lemma~\ref{lem:HK2}, since $(v^*,\Rss,\Rss)$ is interior to $\mathfrak B_{\rm g}$ and the $v$-box of $\mathfrak B_{\rm g}$ lies in $\mathcal V$ by (K0). $\square$

\paragraph{Lemma~\ref{lem:W11}.} The identity for $F_{t,s}$ is Lemma~\ref{lem:FN}(d); its hypotheses (FN0)--(FN2) hold under (G1)--(G2) and the certified top-node margin of Proposition~\ref{num:W1}(i) (end of the proof of Lemma~\ref{lem:FN}). On constrained states $\psi_s=0$, so only the unconstrained states of the sum contribute, as in the definition of $\Delta^{(t)}$. The product bound is H\"older's inequality with $|\Delta^{(t-1)}|\le\ell_{t-1}$. For $\ell_{t+1}\le\lambda_g\ell_t$: $I\bar f^{(t)}_j$ is $\ell_t$-Lipschitz, so $|\mathcal E_{t+1}(a_{k+1},j)-\mathcal E_{t+1}(a_k,j)|\le\ell_t|g(a_{k+1},j)-g(a_k,j)|\le\ell_t\lambda_g(a_{k+1}-a_k)$ (the top clamp is inactive by the certified margin), and $P$-averaging, a convex combination, preserves the bound. $\square$

\paragraph{Lemma~\ref{lem:W12}.} At $v^*$ differentiate $u'(c)=G_i(c;v)$ in $v$ on an unconstrained node: $u''\,dc=\beta R\sum_jP_{ij}I(dv_j)(p_j)+G_c\,dc$, so $dv^{\rm new}=u''dc=\mathrm{fac}\cdot\beta R\sum_jP_{ij}I(dv_j)(p_j)$; constrained nodes have $v^{\rm new}=u'(X_k)$, independent of $v$. By (G1) the cells $l_j$ are locally constant, and $I$ is linear in the node values with weights $\omega_j,1-\omega_j$, which gives $M_3$. By time homogeneity the response of date-1 values to $R_{s+1}$ equals $M_3$ applied to the response of date-2 values to $R_{s+1}$, i.e.\ to $y_s$. Row sums are $\beta R\,\mathrm{fac}\sum_jP_{ij}=\beta R\,\mathrm{fac}$. Since $0\le M_3\le\bar M_3$ entrywise, $|y_{s+m}|\le\bar M_3^m|y_s|$ and $Y_{s+m}\le\bar\theta^mY_s$. For an unconstrained state $x$ with consumption $c_x$, $dc_0=\beta R\sum_jP_{ij}I(dv_{1,j})(p_j)/(u''-G_c)$, hence $|\psi_s(x)|\le\beta R\sum_jP_{ij}Y_s/(|u''(c_x)|+G_c(x))$, and summing against $D$ gives $p_s\le W_3Y_s$; constrained states have $\psi_s=0$. $\square$

{\sloppy \paragraph{Index identities.} By Lemma~\ref{lem:FN}(c), unrolling $J_{t,s}=J_{t-1,s-1}+F_{t,s}$ gives $J_{t,s}=\sum_{i=0}^{\min(t,s)}F_{(t-s)^++i,(s-t)^++i}$, so, with $s=u+1$, (I1) $K_{t,u}=J_{t,s}-j(t-s)=-\sum_{i>\min(t,s)}F_{(t-s)^++i,(s-t)^++i}$. Setting $(p,q)=((t-s)^++i,(s-t)^++i)$, $i>\min(t,s)$ is equivalent to $p>t$ and to $q>s$; hence (I2) the pairs occurring in a fixed column $s$ are $\{q>s,\ p\ge\max(1,q-s)\}$, those in a fixed row $t$ are $\{p>t,\ q\ge p-t+1\}$, and each pair occurs at most once in a given row and at most once in a given column. (I3) For $T\ge\max(t,s)$ and $M'=T-\max(t,s)$: $K_{t,u}=J_{t,s}-J_{t+M',s+M'}+K_{t+M',s+M'-1}$, and every pair in the last term has $\max(p,q)>T$. Every pair occurring in $K$ has $p\ge1$ and $q\ge2$.\par}

\paragraph{Lemma~\ref{lem:window}.} By (I3) with $T=T_c$, $K_{t,u}=K^J_{t,u}+K^{\rm tail}_{t,u}$ inside $[0,T_c]\times[0,T_c-1]$, and every entry outside this box is a pure tail; all pairs in tails have $\max(p,q)>T_c$, $p\ge1$, $q\ge2$. By (I2) a row (or column) sum of the absolute tails is at most $\sum_{\max(p,q)>T_c,\ p\ge1,\ q\ge2}f_pg_q\le\Lambda_fG_{\ge T_c+1}+G_{\ge2}F_{\ge T_c+1}=\tau$. The row-sum norm of $K-P_NKP_N$ is the supremum over rows of the out-of-window absolute entries; by the triangle inequality and monotonicity of the norm in absolute entries it is at most $\|\mathbf 1_{\rm out(N)}\circ|K^J|^{\rm up}\|_\infty+\tau$. The column-sum case is identical. $\square$

\paragraph{Lemma~\ref{lem:tail}.} For diagonal $n\ge0$ the pairs are $(n+i,i)$, for $n<0$ they are $(i,|n|+i)$, $i\ge0$, and each pair lies on exactly one diagonal. (a) The computed band coefficient is the partial diagonal sum over pairs with $\max(p,q)\le T_c$ (unrolling as above), so $t_k$ is the sum over pairs with $\max(p,q)>T_c$, and summing over $k$ counts each pair at most once: $\sum_k|t_k|\le\sum_{p>T_c}\sum_qf_pg_q+\sum_p\sum_{q>T_c}f_pg_q=\tau_{\rm band}$. (b) For $k\ge M+1$ the diagonal is $n=k-1\ge M$, so every pair has $p\ge M$; for $k\le-M-1$, $n\le-M-2$, so every pair has $q\ge M+2$. This includes $a_{T_c}=j(T_c-1)$ ($p\ge M$) and $a_{-T_c}=j(-T_c-1)$ ($q\ge M+2$), neither of which is taken from the band. Summing over $k$ with each pair counted once gives $\varepsilon_a\le F_{\ge M}G_{\ge0}+F^0G_{\ge M+2}$. The two certified forms are the geometric sums of the extensions: $F_{\ge M}=\sum_{t\ge T_c-2}\bar\ell_t=\bar\ell_{T_c-2}+\bar\ell_{T_c-1}+\bar\ell_{T_c}/(1-\bar\lambda_g)$, and $G_{\ge T_c+1}=\sum_{m\ge1}\bar W_3\bar Y_{T_c}\bar\theta^m$. $\square$

\paragraph{Proposition~\ref{prop:W}.} Write $\|\cdot\|$ for the row-sum norm; matrices of finite row-sum norm form a Banach algebra $\mathcal M_\infty$ acting on $\ell^\infty$, with $\|T(c)\|\le\|c\|_W$. (A1) If $c_+$ has only nonnegative powers, $T(bc_+)=T(b)T(c_+)$; if $c_-$ has only nonpositive powers, $T(c_-b)=T(c_-)T(b)$: in $(T(b)T(c_+))_{tu}=\sum_{v\ge0}b_{t-v}(c_+)_{v-u}$ the full convolution $(bc_+)_{t-u}=\sum_{v\in\mathbb Z}b_{t-v}(c_+)_{v-u}$ has no terms with $v<0$, because then $v-u<0$ and $(c_+)_{v-u}=0$; the second identity is the transpose argument. (B5) Put $e:=1-\tilde b_-\tilde a\tilde b_+$ and $X:=T(\tilde b_-)T(\tilde a)T(\tilde b_+)$. By (A1) twice, $X=T(\tilde b_-\tilde a\tilde b_+)=I-T(e)$, and $\|T(e)\|\le\delta<1$, so $X$ is invertible with $\|X^{-1}\|\le1/(1-\delta)$. By (B5-w), $1/\tilde b_+$ is holomorphic on a disc of radius $>1$, so its Taylor coefficients decay geometrically and $1/\tilde b_+$ has only nonnegative powers with finite $W$-norm; (A1) gives $T(\tilde b_+)T(1/\tilde b_+)=T(1/\tilde b_+)T(\tilde b_+)=I$. Likewise, writing $\tilde b_-(z)=q(1/z)$ with $q$ a polynomial without zeros in $|w|\le1$, $T(\tilde b_-)^{-1}=T(1/\tilde b_-)$. Hence $T(\tilde a)=T(\tilde b_-)^{-1}XT(\tilde b_+)^{-1}$ is invertible, $T(\tilde a)^{-1}=T(\tilde b_+)X^{-1}T(\tilde b_-)$ and $\|T(\tilde a)^{-1}\|\le\gamma_T$. On the circle $\tilde a=\tilde b_-^{-1}(1-e)\tilde b_+^{-1}$ with $\mathrm{Re}(1-e)\ge1-\delta>0$, so $\mathrm{wind}\,\tilde a=-\mathrm{wind}\,\tilde b_--\mathrm{wind}\,\tilde b_+=0$ by the argument principle. Moreover $X^{-1}=I+X^{-1}T(e)$ gives $T(\tilde a)^{-1}=T(\tilde b_+)T(\tilde b_-)+T(\tilde b_+)X^{-1}T(e)T(\tilde b_-)$; since $T(\tilde b_+)$ is lower triangular, $P_NT(\tilde b_+)T(\tilde b_-)P_N=T_N(\tilde b_+)T_N(\tilde b_-)$, so $\|P_NT(\tilde a)^{-1}P_N-T_N(\tilde b_+)T_N(\tilde b_-)\|\le\xi$, whence $\|\tilde M_N-\hat M_N\|\le\kappa_N\xi$ and the Neumann series gives the stated $\nu_N$. (Woodbury) Let $U:=T(\tilde a)^{-1}P_N$ and $V:=P_N\tilde KP_N$. Then $VU=P_N(\tilde M_N-I_N)P_N$, so $I+VU$ is block diagonal with blocks $\tilde M_N$ and $I$ and is invertible with $(I+VU)^{-1}=Q_N+P_N\tilde M_N^{-1}P_N$. With $Y:=(I+VU)^{-1}$, the operator $I-UYV$ is a two-sided inverse of $I+UV$ (direct multiplication). Since $T(\tilde a)(I+UV)=T(\tilde a)+V$, the operator $B:=(I-UYV)T(\tilde a)^{-1}$ is a two-sided inverse of $T(\tilde a)+P_N\tilde KP_N$, and $\|B\|\le\gamma_T+\gamma_T\kappa_N\nu_N\gamma_T=\beta_N$. (Split) $\hat E:=DF-T(\tilde a)-P_N\tilde KP_N=T(a-\tilde a)+P_N(K-\tilde K)P_N+(K-P_NKP_N)$, and $\|T(a-\tilde a)\|\le\sum_{|k|\le M}\mathrm{rad}_k+\varepsilon_a$, $\|P_N(K-\tilde K)P_N\|\le\|(r_{tu})\|$, $\|K-P_NKP_N\|\le\rho_N$; so $\|\hat E\|\le\varepsilon:=\rho_N+\varepsilon_a+\eta_N$, each radius counted once. (Neumann) $DF\cdot B=I+\hat EB$ and $B\cdot DF=I+B\hat E$ with $\|\hat EB\|,\|B\hat E\|\le\beta_N\varepsilon<1$, so $R:=B(I+\hat EB)^{-1}$ is a right inverse and $L:=(I+B\hat E)^{-1}B$ a left inverse of $DF$ in $\mathcal M_\infty$; $L=L(DF\,R)=(L\,DF)R=R$, and $\|DF^{-1}\|\le\beta_N/(1-\beta_N\varepsilon)$. $\square$

\paragraph{Proposition~\ref{num:W1} and the rounding model.} The certified economy is the one defined by the stored binary64 arrays of Section~\ref{sec:W1}. Every floating-point operation in the enclosure code is a single IEEE-754 binary64 operation, moved one ulp outward (binary64 interval arithmetic with outward widening; no directed-rounding mode is used); the platform is assumed to use binary64 with round-to-nearest ties-to-even and gradual underflow. No transcendental library function enters a certified bound in the steady-state and Jacobian enclosures ($u'(c)=c^{-2}$ and $|u''|=2c^{-3}$ by multiplications and one division; a correctly rounded square root only for the kinks). Dense and sparse sums are bounded a priori, with no assumption on summation order or fused multiply-add: $|\mathrm{fl}(\sum_{i\le n}a_ib_i)-\sum_ia_ib_i|\le\gamma_n\sum_i|a_ib_i|+n\,2^{-1074}$, $\gamma_n=nu/(1-nu)$, $u=2^{-53}$. The Tauchen probabilities and the firm-slope division use Arb ball arithmetic at 120 bits; the symbol evaluations, the Wiener--Hopf residual and the scalar assembly of the closing use Arb at 80 bits; results are converted outward. With these conventions: (i) is Lemma~\ref{lem:W10} applied to a floating-point fixed point $\hat v$ (Newton iterates), the root certificates $\varphi(c_{\rm lo})\ge0\ge\varphi(c_{\rm hi})$ at every node and state, and the supervector certificate $\varrho\le0.99816206$, $h_{\min}\ge0.1365$, $N=26{,}000$ for the stationary distribution (tail $\le8.8\times10^{-19}$; the stored run stopped on its tail rule, at the first multiple of $500$ steps with tail below $10^{-18}$, and the program runs exactly $N=26{,}000$ steps of the distribution loop); the firm slope is evaluated from the enclosed $K_{\rm ss}$, and its radius is enlarged by $10^{-12}m$ as a safety margin. (ii) follows from exact forward-mode propagation of $\psi_s$, $y_s$ and the slopes of $\mathcal E_t$ for $s,t\le T_c$ on the certified enclosure, with Lemmas~\ref{lem:W11}--\ref{lem:W12}, which also give the majorants $\bar\ell_t$, $\bar p_s$ ($t,s\le T_c$) and the entries $F_{t,s}$, hence $J$ and $DF$ on $[0,T_c]^2$ with radii. (iii) is Lemma~\ref{lem:tail} evaluated with these inputs, and the bound on $\rho_N$ described in the scope note of Proposition~\ref{num:W1} (in-window entries of $|DF-T(\tilde a)|$ enclosed with their radii, plus $\tau$ for the pure tails outside the window by (I2); the form of Lemma~\ref{lem:window} with $K^J$ also closes); the band radii include the diagonal tails $t_k$ of Lemma~\ref{lem:tail}(a), and the in-window radii $r_{tu}$ include the radii of $J_{t,s}$, of $\tilde a_{t-u}$ and of the boundary entries of (I3), which counts some radii twice (a safe overcount). (iv) uses a $2^{16}$-point grid on the circle with the Lipschitz constant $\sum_k|k||a_k|\le7780$, floating-point Wiener--Hopf factors $\tilde b_\pm$ whose residual $e$ is enclosed in ball arithmetic, a certified check of (B5-w) (no zeros on the circle and winding number $0$ for $\tilde b_\pm$, by the argument principle on certified cells), and a verified-inverse bound for $\hat M_N$. (v) is arithmetic. Proposition~\ref{prop:W} then gives Corollary~\ref{conj:W1}. $\square$

\subsection{Proof of Theorem~\ref{thm:IFT}}\label{app:IFT}
$F$ is strictly differentiable at $\pss$ with modulus $\eta_F$ (with the sum norm on $(K,p)$; the proof uses only (H-DF), $F(\pss)=0$, the Lipschitz derivative of $G$ and the modulus $\eta_K$ of the household block). $T(p)=p-DF^{-1}(F(p)-\varepsilon z)$ is a $\tfrac12$-contraction on $\overline B(\pss,\delta_2)$ and maps it into itself since $\|T(\pss)-\pss\|\le\Gamma|\varepsilon|\|z\|\le\delta_2/2$; the bounds follow from $p-\pss-\varepsilon DF^{-1}z=-DF^{-1}[F(p)-F(\pss)-DF(p-\pss)]$.

\subsection{Household lemmas for the AR(1) kernel}\label{app:HAR}
Let $p(e,e')$ be the income kernel of Section~\ref{sec:bridge} on $E:=[e_{\rm lo},e_{\rm hi}]$, with $e_{\rm lo}>0$. Let $\mathcal C$ be the class of Borel functions $c(x,e)$ on $(0,\infty)\times E$ that are continuous and nondecreasing in cash $x$, satisfy $0<c\le x$, and have $\sup_{x,e}|u'(c(x,e))-u'(x)|<\infty$; let $\mathcal X$ be the class of sequences $(c_t)$ in $\mathcal C$ with $\sup_t\sup_{x,e}|u'(c_t)-u'(x)|<\infty$. For a price path $p$, $K_tc(x,e)$ is defined as in Lemma~\ref{lem:mono}, with return $R_{t+1}$, next cash $R_{t+1}\tilde s+Y_{t+1,e'}$, and $\sum_{e'}P(e,e')\phi(e')$ replaced by $\int_E\phi(e')p(e,e')\,de'$.

\begin{lemma}[Transfer of the household lemmas to the AR(1) kernel]\label{lem:AR0}
With $e_1,e_n$ replaced by $e_{\rm lo},e_{\rm hi}$, every $\sum_{e'}P(e,e')\phi(e')$ by $\int\phi(e')p(e,e')de'$, every $\max_e$ by $\sup_e$, and the classes $\mathcal C,\mathcal X$ above:
(a) $K_t$ maps $\mathcal C$ into itself and has the order properties and the property (M1) of Lemma~\ref{lem:mono};
(b) Lemma~\ref{lem:Hmean} holds for every Borel probability measure $\pi$ on $E$, with $M_\pi(z):=(\int z^{-\gamma}d\pi)^{-1/\gamma}$ for Borel $z:E\to[z_{\rm lo},z_{\rm hi}]\subset(0,\infty)$ and the directional derivative $\frac{d}{dt}M_\pi(z+t\mathbf 1)|_{t=0^+}=M_\pi(z)^{\gamma+1}\int z^{-\gamma-1}d\pi$;
(c) Lemma~\ref{lem:Hpath} holds, and Lemma~\ref{lem:Hpol}(a)--(e) holds at $\pss$;
(d) at $\pss$, the iterates $K^nc^0$ from $c^0(x,e):=x$ decrease pointwise to the optimal policy $c^*$, and each has the properties (P1)--(P2) of the proof of Lemma~\ref{lem:Hpol} and slopes in $x$ in $[\kappa,1]$; the same convergence, with (P1)--(P2) and these slopes kept, holds from any $c^0\in\mathcal C$ having (P1)--(P2).
\end{lemma}
\begin{proof}
\emph{Integrals are defined.} If $c\in\mathcal C$ then $(\tilde s,e,e')\mapsto u'(c(R\tilde s+Y_{e'},e'))p(e,e')$ is Borel and, for $\tilde s\ge0$, bounded by $(u'(c_{\rm lo})+B_c)\bar P$ with $B_c:=\sup|u'(c)-u'(x)|$, because next cash is $\ge Y_{e'}\ge c_{\rm lo}$. By Tonelli, $\mathcal H_c(\tilde s,e):=\int u'(c(R\tilde s+Y_{e'},e'))p(e,e')de'$ is Borel in $(\tilde s,e)$, and by dominated convergence it is continuous and nonincreasing in $\tilde s$.

(a) \emph{Roots.} Fix $(x,e)$ and put $h(\xi):=u'(\xi)-\max\{\beta R\,\mathcal H_c(x-\xi,e),u'(x)\}$ on $(0,x]$. It is continuous, strictly decreasing (as in Lemma~\ref{lem:mono}), $h(x)\le0$, and $h(\xi)\to+\infty$ as $\xi\downarrow0$ since the maximum is bounded by $\max\{\beta R(u'(c_{\rm lo})+B_c),u'(x)\}$. So there is a unique root $Kc(x,e)\in(0,x]$. Since $h$ depends continuously on $(\xi,x)$ and is strictly decreasing in $\xi$, the root is continuous in $x$; it is Borel in $(x,e)$, since $\{Kc>y\}=\{h(y)>0\}$ for $y\in(0,x)$, a Borel condition. Monotonicity in $x$ and of $x-Kc$ is the one-step argument (i) of the proof of Lemma~\ref{lem:Hpol}, which uses only the defining equation and monotonicity of $c$. Also $0\le u'(Kc)-u'(x)\le\beta R(u'(c_{\rm lo})+B_c)$, so $Kc\in\mathcal C$. The order properties (a), (b) and (M1) in the proof of Lemma~\ref{lem:mono} use only the defining equation, monotonicity of $c$ and of $u'$, and the fixed-point equation; they hold verbatim with the integral.

(b) The proof of Lemma~\ref{lem:Hmean} is H\"older's inequality for $\pi$ with $y$ ranging over positive Borel functions with $\int y^qd\pi=1$; equality holds for $y\propto z^{-\gamma-1}$, which is bounded and Borel. Concavity, superadditivity, monotonicity and homogeneity follow as there. The directional derivative is $\frac{d}{dt}(\int(z+t)^{-\gamma}d\pi)^{-1/\gamma}$ at $t=0$, by dominated convergence ($z\ge z_{\rm lo}>0$).

(c) \emph{Lemma~\ref{lem:Hpath}.} Part (a): the contraction step uses the crossing comparison of Lemma~\ref{lem:Hbeta}(c), which is a statement about two nondecreasing functions of one variable and holds for the right sides $\max\{\beta R_{t+1}\mathcal H_{c}(\cdot,e),u'(x)\}$; the right sides for $c$ and $d$ differ by at most $\beta R_{t+1}\sup|u'\circ c-u'\circ d|$, since $\int p(e,e')de'=1$. The bound $0\le u'(K_tc)-u'(x)\le\beta R_{t+1}\sup_{e'}u'(c(Y_{t+1,e'},e'))$ holds as there. Completeness of $(\mathcal X,d)$: uniform limits of $u'\circ c^n_t$ are Borel, continuous and nonincreasing in $x$ and $\ge u'(x)$, so the limit lies in $\mathcal X$. The fixed point, the identification with $c^*$ at $\pss$ and the shift property follow as there. Optimality: the argument uses concavity of $u$, the budget constraints, the Euler inequality $\Lambda_t\ge R_{t+1}\E_t\Lambda_{t+1}$ (equality if $a_{t+1}>b$), with $\E_t$ the integral against $p(e_t,\cdot)$, and the bound in (b); none uses finiteness of $E$. Part (b): (P1), (P2) are preserved by the one-step arguments of the proof of Lemma~\ref{lem:Hpol}, which use Lemma~\ref{lem:Hmean} only through monotonicity, concavity, homogeneity and $M_\pi(z+t\mathbf 1)\ge M_\pi(z)+t$, all available by (b), with $z(e')=c(R\tilde s+Y_{e'},e')\in[c_{\rm lo},\infty)$ bounded on bounded cash. The bound $\ell_t:=\sup_eu'(c_t(Y_{t,e},e))\le u'(c_{\rm lo})$ holds because $\ell_t\le\max\{u'(c_{\rm lo}),\beta R_{t+1}\ell_{t+1}\}$, $\sup_t\ell_t<\infty$ in $\mathcal X$, and $\theta<1$. The remaining claims of (b) are the same algebra with $e_n\to e_{\rm hi}$. Part (c): the estimate uses the crossing comparison, the Lipschitz constant $L_1$ of $u'\circ c_t$, and $\sup_{e'}$ bounds, all available; the integrals of the two splitting terms are bounded by their suprema. \emph{Lemma~\ref{lem:Hpol}.} (a), (c), (e) are the proofs there with (b) of this lemma and Lemma~\ref{lem:Hpath} at $\pss$ in place of Lemma~\ref{lem:mono}'s convergence; (b) is the $\ell$ argument above at constant prices; in (d), $\partial^+\psi(0)\le(\beta R)^{-1/\gamma}R\,M(z)^{\gamma+1}\int z^{-\gamma-1}p(e,e')de'$ by (b), since $c(x'+h,e')\le c(x',e')+h$; this equals $Q_e:=\beta R^2\int(c^*_e/c(Y_{e'},e'))^{\gamma+1}p(e,e')de'\le\beta R^2(c^*_e/c_{\rm lo})^{\gamma+1}$.

(d) $c^0\in\mathcal C$ has (P1)--(P2) and $Kc^0\le c^0$ (as $Kc\le x$); by the order property, $K^{n+1}c^0\le K^nc^0$ by induction. By the contraction of (c) at $\pss$, $\sup|u'\circ K^nc^0-u'\circ c^*|\le(\beta R)^n\sup|u'\circ c^0-u'\circ c^*|\to0$, so $K^nc^0\to c^*$ pointwise. (P1)--(P2) are preserved by $K$, and slopes are in $[0,1]$ by the one-step argument (i); together the slopes lie in $[\kappa,1]$. The same argument, without monotonicity of the sequence, applies to any $c^0\in\mathcal C$ with (P1)--(P2).
\end{proof}

\subsection{Proofs for Section~\ref{sec:bridge}: Lemmas~\ref{lem:KAR} and~\ref{lem:rhoT}, Theorem~\ref{thm:AR}, and Theorem~\ref{thm:B}}\label{app:bridge}
Throughout, prices are $p_{\rm ss}=(\Rss,w_{\rm ss})$ or a path $q\in U$, (A1), (A3), (A4) hold in partial equilibrium, and income follows the kernel of Section~\ref{sec:bridge}; in $e$-coordinates its density is $p(e,e')$ on $E:=[e_{\rm lo},e_{\rm hi}]$. Normalized cash is $x=R_ta+w_te-b$, next cash after savings $\tilde s\ge0$ is $R_{t+1}\tilde s+Y_{t+1,e'}$ with $Y_{t,e}:=(R_t-1)b+w_te$. Write $\hat c_t(x,e;q)$ for date-$t$ consumption, $\xi_t:=u'\circ\hat c_t$, and
\[
H_t(\tilde s,e):=\beta R_{t+1}\int_E\xi_{t+1}(R_{t+1}\tilde s+Y_{t+1,e'},e')\,p(e,e')\,de'.
\]
By Lemma~\ref{lem:AR0}, Lemmas~\ref{lem:Hpath} and~\ref{lem:Hpol} hold for this kernel; as in the proof of Lemma~\ref{lem:Hpol}(c), $\hat c_t(x,e)=x$ for $x\le x^*_t(e)$, where $u'(x^*_t(e))=H_t(0,e)$, and $u'(\hat c_t(x,e))=H_t(x-\hat c_t(x,e),e)$ for $x>x^*_t(e)$. The \emph{virtual kink} is $\hat a^*_t(e):=(x^*_t(e)+b-w_te)/R_t$: a state $(a,e)$ is constrained at date $t$ iff $a\le\hat a^*_t(e)$. On cash $\ge c_{\rm lo}/2$, $\xi_t(\cdot,e)$ is nonincreasing and $|u''|_{\max}$-Lipschitz (slopes of $\hat c_t$ in $[0,1]$), and $u''$ is $L_{u''}$-Lipschitz on $[c_{\rm lo}/2,\infty)$. By Lemma~\ref{lem:Hpath}(c) there is an explicit $M_\xi$ with $|\xi_t(x,e;q)-\xi(x,e)|\le M_\xi\|q-\pss\|$ on $[c_{\rm lo},x_{\rm hi}]\times E$, uniformly in $t$.

\begin{proof}[Proof of Lemma~\ref{lem:KAR}]
With $e=e^z/m_\infty$, the density of $e'$ given $e$ is $p(e,e')=p_z(z,z')/e'$ ($dz'/de'=1/e'$). Since $\phi\le1/\sqrt{2\pi}$, $Z\ge Z_{\min}$ and $e'\ge e_{\rm lo}$, $\bar P\le1/(s\sqrt{2\pi}Z_{\min}e_{\rm lo})$. Next, $\int p_z(z,z')dz'=1$ gives $\partial_z\log Z(z)=(\rho/s)\E_z u$ with $u:=(z'-\rho z)/s$, so $\partial_zp_z=p_z\,(\rho/s)(u-\E_zu)$, and $\|\partial_zp_z(z,\cdot)\|_{L^1(dz')}=(\rho/s)\E_z|u-\E_zu|\le(\rho/s)\mathrm{Var}_z(u)^{1/2}$. Under $p_z(z,\cdot)$, $u$ has the standard normal density restricted to an interval, i.e.\ a density $\propto e^{-u^2/2-V(u)}$ with $V$ convex (zero on the interval, $+\infty$ off it); by the Brascamp--Lieb inequality $\mathrm{Var}_z(u)\le1$. Since $\partial_e=e^{-1}\partial_z$ and the change of variables $z'\mapsto e'$ preserves $L^1$ norms of densities, $\|\partial_ep(e,\cdot)\|_{L^1(de')}\le\rho/(se)\le\rho/(se_{\rm lo})$. The same formula shows that $e\mapsto p(e,\cdot)$ is $C^1$ into $L^1$ (the integrand is jointly smooth on a compact set).
\end{proof}

\begin{lemma}[Level sets of the kink curve]\label{lem:AR1}
Let $\hat a^*$ be $C^1$ on $E$ with $|\hat a^{*\prime}|\ge s>0$ on $O:=\{\hat a^*>b-\eta\}$. Then $O$ has $N_T\le2$ components, and for $b-\eta/2\le a_1<a_2$, $|\{e:a_1<\hat a^*(e)\le a_2\}|\le N_T(a_2-a_1)/s$; for $a\ge b-\eta/2$ and $0<r\le\eta/2$, $|\{e:|\hat a^*(e)-a|\le r\}|\le2N_Tr/s$.
\end{lemma}
\begin{proof}
Let $J$ be a component of the relatively open set $O\subset E$. By continuity $|\hat a^{*\prime}|\ge s$ on $\bar J$, so $\hat a^*$ is strictly monotone on $\bar J$. If both endpoints of $J$ were interior to $E$ they would lie outside $O$, so $\hat a^*=b-\eta$ at both, which is impossible. Hence each component has $e_{\rm lo}$ or $e_{\rm hi}$ in its closure, and $N_T\le2$. The sets in question lie in $O$ (their points have $\hat a^*>b-\eta$), and on each component the inverse of $\hat a^*$ is $1/s$-Lipschitz, so each component contributes at most $(a_2-a_1)/s$, respectively $2r/s$.
\end{proof}

\begin{lemma}[The kink curve needs only sup norms]\label{lem:AR2}
For every bounded Borel $g$ on $E$, $e\mapsto\int g(e')p(e,e')de'$ is $C^1$ with derivative $\int g\,\partial_ep(e,\cdot)$, of modulus $\le P_1\|g\|_\infty$. Hence, for every $q\in U$ and $t$, $x^*_t$ and $\hat a^*_t$ are $C^1$ on $E$ with
\[
\hat a^{*\prime}_t(e)=\bigl[\partial_eH_t(0,e)/u''(x^*_t(e))-w_t\bigr]/R_t,\qquad \partial_eH_t(0,e)=\beta R_{t+1}\int\xi_{t+1}(Y_{t+1,e'},e')\,\partial_ep(e,e')\,de',
\]
and $|\hat a^*_t(e;q)-\hat a^*_{\rm ss}(e)|+|\hat a^{*\prime}_t(e;q)-\hat a^{*\prime}_{\rm ss}(e)|\le C_T\|q-\pss\|$ for all $e$, $t$, with $C_T$ explicit in $(\beta,R_{\max},w_{\max},|u''|_{\max},L_{u''},M_\xi,P_1,\bar P,e_{\rm hi},c_{\rm lo},c_{\rm hi})$. If $C_T\delta_0\le\min\{s_T,\eta_T\}/2$, then under (T) every $\hat a^*_t(\cdot;q)$, $q\in B(\pss,\delta_0)$, satisfies (T) with $(s_T/2,\eta_T/2)$.
\end{lemma}
\begin{proof}
The first claim is differentiation under the integral, justified because $e\mapsto p(e,\cdot)$ is $C^1$ into $L^1$ (Lemma~\ref{lem:KAR}). Apply it to $g(e')=\xi_{t+1}(Y_{t+1,e'},e')$, bounded by $u'(c_{\rm lo})$. Then $x^*_t=(u')^{-1}(H_t(0,\cdot))$ is $C^1$ with $x^{*\prime}_t=\partial_eH_t(0,e)/u''(x^*_t)$, and $x^*_t\in[c_{\rm lo},c_{\rm hi}]$. For the differences: $|g_q-g_{\rm ss}|\le M_\xi\delta+|u''|_{\max}(|b|+e_{\rm hi})\delta$ (policy change, and change of the cash argument), so $H_t(0,\cdot)$ and $\partial_eH_t(0,\cdot)$ move by $O(\delta)$ with the stated constants (also through the prefactor $\beta R_{t+1}$); $(u')^{-1}$ and $1/u''$ are Lipschitz on $[c_{\rm lo},c_{\rm hi}]$, and $w_t,R_t$ move by $\le\delta$. No derivative of $\xi_{t+1}$ enters. The last claim follows: where $\hat a^*_t\ge b-\eta_T/2$ we have $\hat a^*_{\rm ss}\ge b-\eta_T$, so $|\hat a^{*\prime}_t|\ge s_T-C_T\delta_0\ge s_T/2$.
\end{proof}

Say that $\xi$ (with kink curve $x^*$) is in the class $\mathcal S(L)$ if for each $e$: $\xi(x,e)=u'(x)$ for $x\le x^*(e)$; on $[x^*(e),x_{\rm hi}]$, $\xi(\cdot,e)$ is $C^1$ (one-sided at $x^*(e)$) with $\partial_x\xi$ $L$-Lipschitz; and $\xi(\cdot,e)$ is nonincreasing and $|u''|_{\max}$-Lipschitz on $[c_{\rm lo}/2,x_{\rm hi}]$. Put $\Xi_1:=|u''|_{\max}$, $\Xi_2:=L_{u''}$.

\begin{lemma}[One Euler step]\label{lem:AR3}
Let $\xi_{t+1}\in\mathcal S(L)$ with virtual kink curve satisfying (T) with $(s,\eta)$, or let $\xi_{t+1}(\cdot,e)$ be $C^1$ with $L$-Lipschitz derivative and no kink. Then for each $e$, $H_t(\cdot,e)$ is $C^1$ on $[0,x_{\rm hi}]$, $H_t'(\tilde s,e)=\beta R_{t+1}^2\int\partial_x\xi_{t+1}(R_{t+1}\tilde s+Y_{t+1,e'},e')p(e,e')de'\le0$, and $H_t'(\cdot,e)$ is $L_H$-Lipschitz with $L_H:=\beta R_{\max}^2\bigl[R_{\max}\max\{L,\Xi_2\}+2\Xi_1\bar PN_T/s\bigr]$.
\end{lemma}
\begin{proof}
Next cash $m'=R_{t+1}\tilde s+Y_{t+1,e'}$ is constrained iff $b+\tilde s\le\hat a^*_{t+1}(e')$. For fixed $\tilde s\ge0$ the set $\{e':\hat a^*_{t+1}(e')=b+\tilde s\}$ has at most $N_T$ points (Lemma~\ref{lem:AR1}, strict monotonicity on components), so for a.e.\ $e'$ the map $\tilde s\mapsto\xi_{t+1}(m',e')$ is differentiable at $\tilde s$; difference quotients are bounded by $R_{\max}\Xi_1$, and dominated convergence gives the formula. For $0\le\tilde s_1<\tilde s_2$ and each $e'$: if both next-cash points lie on the same side of $x^*_{t+1}(e')$, $|\Delta\partial_x\xi|\le\max\{L,\Xi_2\}R_{\max}(\tilde s_2-\tilde s_1)$ (on the constrained side $\partial_x\xi=u''(x)$); otherwise $b+\tilde s_1<\hat a^*_{t+1}(e')\le b+\tilde s_2$, a set of $p(e,\cdot)$-mass $\le\bar PN_T(\tilde s_2-\tilde s_1)/s$ (Lemma~\ref{lem:AR1}, as $b+\tilde s_1\ge b$), on which $|\Delta\partial_x\xi|\le2\Xi_1$. Integrating gives the Lipschitz bound, and continuity of $H_t'$ follows from it.
\end{proof}

\begin{lemma}[Policy regularity from $H$]\label{lem:AR4}
If $H_t(\cdot,e)$ is $C^1$ with $L_H$-Lipschitz derivative for each $e$, then $\xi_t\in\mathcal S(L_t)$ with $L_t\le(\lambda_U/R_{\min})^3L_H+\Xi_2$.
\end{lemma}
\begin{proof}
Above $x^*_t(e)$, $\tilde s_t(x)=x-\hat c_t(x)$ solves $u'(x-\tilde s)=H_t(\tilde s,e)$; the derivative in $\tilde s$ of the difference is $|u''|+|H_t'|>0$, so by the implicit function theorem $\tilde s_t$ is $C^1$ with $\tilde s_t'=y/(x_H+y)$, where $x_H:=|H_t'(\tilde s_t(x),e)|$ and $y:=|u''(\hat c_t(x))|$. Then $\partial_x\xi_t=u''(\hat c_t)(1-\tilde s_t')=-h(x_H,y)$ with $h(x_H,y):=x_Hy/(x_H+y)$. Here $\partial_{x_H}h=(\tilde s_t')^2$, $\partial_yh=(1-\tilde s_t')^2$, $|dx_H/dx|\le L_H\tilde s_t'$ and $|dy/dx|\le\Xi_2\hat c_t'\le\Xi_2$, a.e.; $x_H,y$ are Lipschitz in $x$. So $\partial_x\xi_t$ is Lipschitz with constant $\le(\tilde s_t')^3L_H+\Xi_2\le(\lambda_U/R_{\min})^3L_H+\Xi_2$, since $R_t\tilde s_t'\le\lambda_U$ (Lemma~\ref{lem:Hpath}(b)). At $x^*_t(e)$ the one-sided derivative exists by the same formula. Below $x^*_t(e)$, $\xi_t=u'(x)$. Monotonicity and the Lipschitz bound for $\xi_t$ are Lemma~\ref{lem:Hpath}(b).
\end{proof}

\begin{lemma}[Smoothing for the AR(1) kernel (conditional on (T))]\label{lem:AR5}
Assume (T), and let $\delta_0$ satisfy $C_T\delta_0\le\min\{s_T,\eta_T\}/2$ and $\vartheta_3:=\beta(R_{\max}/R_{\min})^3\lambda_U^3<1$ on $U=B(\pss,\delta_0)$. Put $K_{\rm kink}:=(\lambda_U/R_{\min})^3\beta R_{\max}^2\cdot4\Xi_1\bar PN_T/s_T+\Xi_2$ and $\bar L:=\max\{\Xi_2,K_{\rm kink}/(1-\vartheta_3)\}$. Then for every $q\in U$ and $t$, $\xi_t(\cdot;q)\in\mathcal S(\bar L)$, its kink curve satisfies (T) with $(s_T/2,\eta_T/2)$, and $H_t(\cdot,e;q)$ is $C^1$ with $L_H$-Lipschitz derivative, $L_H:=\beta R_{\max}^2[R_{\max}\bar L+4\Xi_1\bar PN_T/s_T]$. In particular $\hat c_t(\cdot,e)$ is differentiable at every $x\ne x^*_t(e)$: there are no secondary kinks.
\end{lemma}
\begin{proof}
\emph{Recursion.} By Lemmas~\ref{lem:AR3} (with $s=s_T/2$) and~\ref{lem:AR4}, if $\xi_{t+1}\in\mathcal S(L)$ has a kink curve with (T) at $(s_T/2,\eta_T/2)$, then $\xi_t\in\mathcal S(L')$ with $L'\le\vartheta_3\max\{L,\Xi_2\}+K_{\rm kink}$. The interval $[0,\bar L]$ is mapped into itself: $\vartheta_3\bar L+K_{\rm kink}\le\bar L$. And if $L\ge\Xi_2$ then $L'-\bar L\le\vartheta_3(L-\bar L)$.

\emph{Stationary policy.} Extend $\hat c$ by $\hat c(x)=x$ to cash $\le c_{\rm lo}/2$ and linearly, with its left slope at $x_{\rm hi}$, beyond $x_{\rm hi}$, and let $c^0:=\hat c*_x\rho_\iota$ be a mollification in $x$ at fixed $e$, with $\iota\le c_{\rm lo}/4$. Averages of difference quotients preserve the slope bounds $\kappa_U\le\Delta c/\Delta x\le1$ and concavity, so $c^0\in\mathcal C$ has (P1)--(P2) and, by Lemma~\ref{lem:AR0}(d), its iterates keep the slope bounds and converge to $\hat c$; $c^0$ is $C^\infty$ in $x$ with bounded second derivative, Borel in $e$, and $\|c^0-\hat c\|_\infty\le\iota$. Hence $\xi^0:=u'(c^0)$ has no kink, a Lipschitz derivative, and $\|\xi^0-\xi\|_\infty\le r:=|u''(c_{\rm lo}/4)|\iota$. Iterate $\xi^n:=T\xi^{n-1}$ (time iteration in marginal-utility form). It is a $\beta R$-contraction in the sup norm (Lemma~\ref{lem:Hpath}(a) at $\pss$, by Lemma~\ref{lem:AR0}), so $\|\xi^n-\xi\|_\infty\le r$. By Lemma~\ref{lem:AR2} at $\pss$, with $\xi$ replaced by $\xi^{n-1}$ (the proof uses only $\|\xi^{n-1}-\xi\|_\infty$), every kink curve of $\xi^n$, $n\ge1$, satisfies (T) with $(s_T/2,\eta_T/2)$ once $r$ is small. Lemma~\ref{lem:AR3} (without kink at $n=0$) and the recursion give $\sup_nL_n<\infty$ and $\limsup_nL_n\le\bar L$. Now $H^n(0,e)\to H(0,e)$ uniformly, so $x^{*n}\to x^*$ uniformly. Fix $e$ and $\iota'>0$. On $[x^*(e)+\iota',x_{\rm hi}]$ the functions $\partial_x\xi^n(\cdot,e)$, $n$ large, are bounded by $\Xi_1$ and equi-Lipschitz; by Arzel\`a--Ascoli and uniform convergence $\xi^n\to\xi$, $\xi(\cdot,e)$ is $C^1$ there with $\partial_x\xi$ Lipschitz with constant $\le\limsup L_n\le\bar L$. Let $\iota'\downarrow0$; below $x^*(e)$, $\xi=u'(x)$. So $\xi\in\mathcal S(\bar L)$.

\emph{Price paths.} For $q\in U$ and $T_0\ge1$ let $q^{T_0}$ equal $q$ at dates $\le T_0$ and $\pss$ afterwards; $q^{T_0}\in U$, and $\xi_t(\cdot;q^{T_0})=\xi$ for $t>T_0$. Backward induction from $t=T_0+1$ with Lemma~\ref{lem:AR2} (applied along $q^{T_0}$, using $\|\xi_{t+1}(\cdot;q^{T_0})-\xi\|_\infty\le M_\xi\delta_0$) and the recursion gives $\xi_t(\cdot;q^{T_0})\in\mathcal S(\bar L)$, with (T) at $(s_T/2,\eta_T/2)$, for all $t$ (the constants are already taken over $U$). By Lemma~\ref{lem:Hpath}(c), $\xi_t(\cdot;q^{T_0})\to\xi_t(\cdot;q)$ uniformly as $T_0\to\infty$ (the paths differ only at dates $>T_0$, weighted by $\theta^{T_0-t}$). The closure argument above gives $\xi_t(\cdot;q)\in\mathcal S(\bar L)$, and Lemmas~\ref{lem:AR2}--\ref{lem:AR3} give the rest.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:AR}]
Let $\delta\le\delta_0$, with $\delta_0$ as in the statement. Every step of the proof of Theorem~\ref{thm:A} in Appendix~\ref{app:A} is repeated with the following replacements, and no other change.
\begin{itemize}
\item Lemma~\ref{lem:Hsmooth} is replaced by Lemma~\ref{lem:AR5}; $\hat\xi(x)$ by $\xi(x,e)$; $x^*$ by $x^*(e)$; and every $\int\phi(e')f(e')de'$ conditional on the current state $(\cdot,e)$ by $\int\phi(e')p(e,e')de'$. Lemma~\ref{lem:Htransfer} is replaced by Lemma~\ref{lem:AR0}. Lemmas~\ref{lem:Hbox} and~\ref{lem:Hnode} hold with the same proofs and integrals against $p(e,\cdot)$: in Lemma~\ref{lem:Hbox}, $s_{\min}:=\inf_es_e\ge1/(1+\beta\Rss^2(\bar x^*/c_{\rm lo})^{\gamma+1})$ and $\kappa_\Theta:=\gamma(\bar x^*)^{-\gamma-1}$, where $\bar x^*:=(\beta\Rss)^{-1/\gamma}Y_{e_{\rm hi}}\ge\sup_ex^*(e)$ (since $u'(x^*(e))\ge\beta\Rss u'(Y_{e_{\rm hi}})$); in Lemma~\ref{lem:Hnode}, the condition $x\notin\cB_e$ and Lemma~\ref{lem:G19} are not used: $D_\xi$ and its child components $D^a_{e'}=\Rss\partial_x\xi(m',e')\le0$ and $D^q_{e'}$ are those of the next item, the base-point identity is the one stated there, $|\ell(\Delta)-D_c\Delta|\le L_n|\Delta|$ and $|D^q_{e'}[k]|\le L_D\|k\|$ (as in Appendix~\ref{app:A}); the set of $e'$ whose child lies on the kink curve is finite (Lemma~\ref{lem:AR1}), hence null, and the residuals $\varrho_{e'}$ are Borel in $e'$.
\item {\sloppy The candidate derivative: $\mathcal L$ consists of maps $\Lambda(x,e)[h]$, Borel in $(x,e)$, and
\begin{multline*}T\Lambda(x,e)[h]:=\frac{\beta}{s(x,e)}\bigl\{h^R_0\int u'(\hat c(m',e'))p(e,e')de' \\ +\Rss\int\bigl[\partial_x\xi(m',e')(h^R_0(\tilde s(x,e)+b)+h^w_0e')+\Lambda(m',e')[Sh]\bigr]p(e,e')de'\bigr\}\end{multline*} for $x>x^*(e)$, $0$ otherwise, with $m'=\Rss\tilde s(x,e)+Y_{e'}$ and $s(x,e):=1+H'(\tilde s(x,e),e)/u''(\hat c(x,e))\ge1$. It is a $\beta\Rss$-contraction with the same bound $K_\Lambda$, since $|\partial_x\xi|\le|u''|_{\max}$. The base-point identity holds with the same derivation: differentiating $u'(\hat c(x,e))=H(x-\hat c(x,e),e)$ in $x$ (Lemma~\ref{lem:AR5}) gives $s\,\partial_x\xi=H'(\tilde s,e)=\beta\Rss^2\int\partial_x\xi(m',e')p(e,e')de'$. On the kink curve set $D_\xi:=u''(x^*(e))\ell$, so $D_G=0$ there.\par}
\item {\sloppy The kink distance is $d(x,e):=|x-\hat a^*_{\rm ss}(e)|$ in asset units. In Lemma~\ref{lem:HbandA}, for a child $(x^+,e')$ of any state ($x^+\ge b$), $\{e':d(x^+,e')\le c_*r\}$ has Lebesgue measure $\le2N_Tc_*r/s_T$ by Lemma~\ref{lem:AR1} at $p_{\rm ss}$, since $c_*r\le c_*\delta_0\le\eta_T/2$; so its $p(e,\cdot)$-probability is at most $\pi^M_*r$, $\pi^M_*:=2N_T\bar Pc_*/s_T$, which replaces $\pi_*=\Rss c_*V/w_{\rm ss}$.\par}
\item In the coupling, $x_k$ is $\mathcal F_{k-1}$-measurable and, given $\mathcal F_{k-1}$, $e_k$ has density $p(e_{k-1},\cdot)\le\bar P$ ($k\ge1$), or a density $\le\bar P$ given $a_0$ by assumption ($k=0$). So $\mathbb P(d(x_k,e_k)\le c_*\delta\mid\mathcal F_{k-1})\le\pi^M_*\delta$, which is the only property of the income law the coupling uses.
\end{itemize}
The conclusion is the bound of Theorem~\ref{thm:A} with $C^M_K:=(C_1+1)[K_1+\kappa_u^{-1}(A_a+A_q)+K_G\pi^M_*]/(1-\lambda)$, where $K^A_{\rm loc}$ (through $A_a$, $A_q$) is computed with the moduli of Lemma~\ref{lem:Hnode} in Markov form, as just described.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rhoT}]
Work in $z$-coordinates at $\pss$ with $\tau=0$; $\bar e(z):=e^z/m_\infty$, so $\bar e$ and $\bar e'=\bar e$ are increasing; $p:=(\gamma+1)/\gamma$, $\E_z[\cdot]:=\int\cdot\,p_z(z,z')dz'$, and $|u''(c)|=\gamma u'(c)^p$. By Lemma~\ref{lem:AR0}(d) and Lemma~\ref{lem:Hpol}(b) the time-iteration iterates $c^{n+1}=Kc^n$ from $c^0(x,z):=x$ decrease pointwise to $c$, satisfy $c\le c^n\le x$ and $c^n\ge c_{\rm lo}$ on cash $\ge c_{\rm lo}$, and have slopes in $x$ in $[0,1]$. Put $g^n_a(z'):=u'(c^n(Ra+w\bar e(z')-b,z'))$ and $H^n(a,z):=\beta R\,\E_zg^n_a$.

\emph{1 (monotone in $z$).} For $\rho\ge0$, $p_z(z_2,z')/p_z(z_1,z')\propto\exp(\rho(z_2-z_1)z'/s^2)$ is increasing in $z'$ for $z_2>z_1$, so $p_z(z,\cdot)$ increases in $z$ in first-order stochastic dominance. If $c^n$ is nondecreasing in $(x,z)$, then $g^n_a$ is nonincreasing, so $H^n$ is nonincreasing in $z$ and in $a$; $c^{n+1}(x,z)$ is the root of $u'(c)=\max\{u'(x),H^n(x-c+b,z)\}$, whose right side is nonincreasing in $z$ and nondecreasing in $c$, so $c^{n+1}$ is nondecreasing in $z$ (and in $x$). $c^0$ qualifies, and pointwise limits preserve the property.

\emph{2 (boundary terms have a sign).} Let $g$ be Lipschitz and nonincreasing on $Z$. Since $\partial_z\phi(u)=-\rho\,\partial_{z'}\phi(u)$ for $u=(z'-\rho z)/s$, integration by parts in $z'$, applied to $\int g\phi(u)/s$ and to $Z(z)$, gives
$\partial_z\E_zg=\rho\E_z[g']+\rho\{(\E_zg-g(\bar z))p_z(z,\bar z)+(g(-\bar z)-\E_zg)p_z(z,-\bar z)\}$.
The braces are $\ge0$, and $\partial_z\E_zg\le0$ by step 1, so $|\partial_z\E_zg|\le\rho|\E_zg'|\le\rho\E_z|g'|$.

\emph{3 (Lipschitz in $z$).} Fix $x$ and $z_1<z_2$, $c_i:=c^{n+1}(x,z_i)$, $a_1:=x-c_1+b$; $c_2\ge c_1$ by step 1. If $z_1$ is constrained, $c_1=x\ge c_2$, so $c_2=c_1$. Otherwise $u'(c_1)=H^n(a_1,z_1)$, while $u'(c_2)\ge H^n(a_2,z_2)\ge H^n(a_1,z_2)$ ($a_2\le a_1$). Convexity of $u'$ gives $u'(c_1)-u'(c_2)\ge|u''(c_2)|(c_2-c_1)\ge\gamma H^n(a_1,z_2)^p(c_2-c_1)$, so $0\le c_2-c_1\le[H^n(a_1,z_1)-H^n(a_1,z_2)]/(\gamma H^n(a_1,z_2)^p)$. This shows $c^{n+1}(x,\cdot)$ is Lipschitz when $H^n$ is $C^1$ in $z$ (step 2, with $g^n_a$ Lipschitz, inductively), and letting $z_2\downarrow z_1$ bounds its upper right Dini derivative, hence its Lipschitz constant, by $\sup_{a,z}|\partial_zH^n|/(\gamma(H^n)^p)$.

\emph{4 (the chord bound).} Let $C^n:=\sup_x\mathrm{Lip}_z\,c^n(x,\cdot)$, $C^0=0$. Along $z'\mapsto(Ra+w\bar e(z')-b,z')$, $c^n$ has local slope $\le w\bar e'(z')+C^n$, so a.e.\ $|g'|=\gamma g^p|dc^n/dz'|\le\gamma g^p(w\bar e'+C^n)$. By step 2 and Chebyshev's association inequality ($g^p$ nonincreasing, $\bar e'$ nondecreasing), $|\partial_zH^n|\le\beta R\rho\gamma\E_z[g^p](w\E_z[\bar e']+C^n)$, and with $H^n=\beta R\E_zg$,
$|\partial_zH^n|/(\gamma(H^n)^p)\le\rho(\beta R)^{-1/\gamma}\bigl(\E_zg^p/(\E_zg)^p\bigr)(w\E_z[\bar e']+C^n)$.
On the curve, $c^n\ge c_{\rm lo}$ and its oscillation is $\le w(e_{\rm hi}-e_{\rm lo})+2\bar zC^n$, so $g$ takes values in $[\alpha,A]$ with $A/\alpha\le r(C^n)$. Convexity of $y\mapsto y^p$ gives $y^p\le\alpha^p+(A^p-\alpha^p)(y-\alpha)/(A-\alpha)$ on $[\alpha,A]$; taking expectations and maximizing over the mean, $\E g^p/(\E g)^p\le Q(A/\alpha)\le Q(r(C^n))$, as $Q$ is nondecreasing (the chord slope $(r^p-1)/(r-1)$ increases with $r$, and the range of the maximum grows). With $\sup_z\E_z[\bar e']=\bar E$, step 3 gives $C^{n+1}\le F(C^n)$.

\emph{5 (limit).} $F$ is nondecreasing and $C^0=0\le\bar C$, so $C^{n+1}\le F(C^n)\le F(\bar C)\le\bar C$ by induction, i.e.\ $C^n\le\bar C$ for all $n$; Lipschitz bounds pass to pointwise limits, so $\mathrm{Lip}_z\,c(x,\cdot)\le\bar C$, and steps 2 and 4 hold for $c$ with $\bar C$.

\emph{6 (kink).} $c^*(z):=(u')^{-1}(H(b,z))$ with $H(b,\cdot)$ $C^1$ (step 2), so $c^{*\prime}=\partial_zH(b,z)/u''(c^*)\ge0$ and, by step 4 at $a=b$ (pointwise in $z$), $c^{*\prime}(z)\le k(\bar C)(w\E_z[\bar e']+\bar C)$. Since $\hat a^*(z)=(c^*(z)+b-w\bar e(z))/R$, $d\hat a^*/dz\le-[w\bar e'(z)-k(\bar C)(w\E_z[\bar e']+\bar C)]/R$ on all of $Z$; dividing by $\bar e'(z)=\bar e(z)$ gives $d\hat a^*/de\le-s_T$ in $e$-units, so (T) holds with any $\eta_T$.
\end{proof}

\begin{proof}[Proof of (B1) of Theorem~\ref{thm:B}]
Let $z_j=-\bar z+(j-1)h_n$ and $I_j:=[z_j-h_n/2,z_j+h_n/2]$; row $i$ of the row-renormalized chain is $P_n(i,j)=G_i(I_j)$, where $G_i$ is $N(\rho z_i,s^2)$ conditioned on $J_h:=[-\bar z-h_n/2,\bar z+h_n/2]$. Let $K_i:=p_z(z_i,\cdot)dz'$, i.e.\ the same normal conditioned on $J_0:=[-\bar z,\bar z]\subset J_h$. Both conditioned laws have densities $\le\bar P_z:=1/(s\sqrt{2\pi}Z_{\min})$. For every Borel $A$, $|G_i(A)-K_i(A)|\le2G_i(J_h\setminus J_0)\le2\bar P_zh_n$. The distribution function of row $i$ at $t\in[z_j,z_{j+1})$ is $G_i((-\infty,z_j+h_n/2])$, and $|K_i((-\infty,z_j+h_n/2])-K_i((-\infty,t])|\le\bar P_zh_n/2$; below $z_1=-\bar z$ and above $z_n=\bar z$ both distribution functions are $0$, resp.\ $1$. So the row-wise Kolmogorov distance is $\le\frac52\bar P_zh_n$, uniformly in $i$. For the lumped chain the end cells are $(-\infty,z_1+h_n/2]$ and $[z_n-h_n/2,\infty)$ under the unconditioned normal; row 1 gives the endpoint $-\bar z$ the mass $\Phi((-\bar z(1-\rho)+h_n/2)/s)\to\Phi(-\bar z(1-\rho)/s)$, the atom of the censored AR(1) at $-\bar z$, which equals $\Phi(-0.688\ldots)\approx0.246$ at $\rho=0.9$, stationary s.d.\ $0.2$, $\bar z=0.6$. A law with an atom has no bounded density, so the density hypothesis fails in the limit.
\end{proof}

\paragraph{Proof of (B2)--(B5).} Fix $\beta$ in the compact set, with (T) at the limit holding with $(s_T,\eta_T)$ uniform on it, and $\rho\ge0$. In $z$-units (T) gives $|d\hat a^{*,\infty}/dz|\ge s_z:=e_{\rm lo}s_T$ where $\hat a^{*,\infty}\ge b-\eta_T$. Write $Q_i:=P_n(i,\cdot)$, $K_i:=p_z(z_i,\cdot)dz'$, $\bar P_z:=1/(s\sqrt{2\pi}Z_{\min})$ and $\epsilon_K:=\frac52\bar P_z$, so that $\sup_t|F_{Q_i}(t)-F_{K_i}(t)|\le\epsilon_Kh$ by (B1); also $P_n(i,j)\le\bar P_zh$ for all $i,j$ (the normal mass of $I_j$ is $\le h/(s\sqrt{2\pi})$, and that of $J_h$ is $\ge Z_{\min}$). Write $\xi^{(n)}(x,i)$, $c^{(n)}$, $g^{(n)}$, $\hat a^{*,(n)}(z_i)$ for the $n$-chain (income $e^{z_j}/m_n$) and $\xi^\infty(x,z)$, $c^\infty$, $g^\infty$, $\hat a^{*,\infty}$ for the limit (income $e^z/m_\infty$). For $n\ge n_0$ the constants $c_{\rm lo},c_{\rm hi},\bar a,\bar x^*,\lambda,\kappa_u,|u''|_{\max}$ and those of Lemmas~\ref{lem:Hpath}, \ref{lem:Hbox}, \ref{lem:Hnode} are bounded uniformly in $n$, because they depend on the chain only through $e_{\rm lo}=e^{-\bar z}/m_n$ and $e_{\rm hi}=e^{\bar z}/m_n$, and $m_n\to m_\infty$ (Step 2). Both chains satisfy Lemma~\ref{lem:Hpath} at $\pss$: the $n$-chain as a finite chain with $P_n>0$, the limit by Lemma~\ref{lem:AR0}.

\emph{Step 1 (quadrature).} If $\phi$ is continuous and monotone on $[-\bar z,\bar z]$, then $|\int\phi\,dQ_i-\int\phi\,dK_i|\le\epsilon_Kh\,|\phi(\bar z)-\phi(-\bar z)|$: both laws live on $[-\bar z,\bar z]$, so integrating by parts, the difference is $-\int(F_{Q_i}-F_{K_i})\,d\phi$. Also $W_1(Q_i,K_i)=\int|F_{Q_i}-F_{K_i}|\le2\bar z\epsilon_Kh$.

\emph{Step 2 (normalization).} $K$ is a $W_1$-contraction with factor $\rho$ on $[-\bar z,\bar z]$: $p_z(z,\cdot)$ is the law $N(\rho z,s^2)$ conditioned on $[-\bar z,\bar z]$, which increases in $z$ in first-order dominance (MLR), so $W_1(K_{z_1},K_{z_2})$ is the difference of the means; the mean $\mu\mapsto m(\mu)$ of $N(\mu,s^2)$ conditioned on an interval has $m'(\mu)=\mathrm{Var}/s^2\in(0,1]$ (exponential family in $\mu$, and the Brascamp--Lieb bound $\mathrm{Var}\le s^2$ of Lemma~\ref{lem:KAR}). Hence $K$ has a unique invariant law $\pi_\infty$, and with $\pi_n$ invariant for $P_n$,
$W_1(\pi_n,\pi_\infty)\le\max_iW_1(Q_i,K_i)+\rho W_1(\pi_n,\pi_\infty)$, so $W_1(\pi_n,\pi_\infty)\le2\bar z\epsilon_Kh/(1-\rho)$. As $e^z$ is $e^{\bar z}$-Lipschitz on $[-\bar z,\bar z]$ and $m_n,m_\infty\ge e^{-\bar z}$, the income levels satisfy $|w e^{z}/m_n-we^z/m_\infty|\le C_Yh$ with $C_Y:=we^{4\bar z}2\bar z\epsilon_K/(1-\rho)$.

\emph{Step 3 (regularity of the limit in $z$).} By step 1 of the proof of Lemma~\ref{lem:rhoT} ($\rho\ge0$), $c^\infty$ is nondecreasing in $z$. Since $\int\partial_zp_z\,dz'=0$ and $\|\partial_zp_z(z,\cdot)\|_1\le\rho/s$ (proof of Lemma~\ref{lem:KAR}), for every Borel $g$ with values in an interval of length $\ell$, $|\partial_z\E_zg|\le\ell\rho/(2s)$. Step 3 of the proof of Lemma~\ref{lem:rhoT}, applied to the fixed point (with $H(a,z)\ge\beta Ru'(c_{\rm hi})$ and $\ell\le u'(c_{\rm lo})$), gives $\mathrm{Lip}_z\,c^\infty(x,\cdot)\le L^c_z:=\beta R\rho u'(c_{\rm lo})/(2s\gamma(\beta Ru'(c_{\rm hi}))^{(\gamma+1)/\gamma})$. Hence $c^\infty$ is jointly continuous, and $g^\infty(a,z)=Ra+we^z/m_\infty-b-c^\infty$ is $L^g_z$-Lipschitz in $z$, $L^g_z:=we_{\rm hi}+L^c_z$, using $0\le\partial_xc^\infty\le1$.

\emph{Step 4 (policies and kinks, first part of (B2)).} Let $T_n$, $T_\infty$ be the time-iteration operators in marginal-utility form; the restriction of $\xi^\infty$ to grid states is in the class of Lemma~\ref{lem:mono} for the $n$-chain. By the crossing comparison (Lemma~\ref{lem:Hbeta}(c)), at each $(x,i)$, $|T_n\xi^\infty-\xi^\infty|$ is at most the largest difference of the right sides, $\beta R\,|\sum_jP_n(i,j)\xi^\infty(R\tilde s+Y^{(n)}_j,z_j)-\int\xi^\infty(R\tilde s+Y^\infty(z'),z')K_i(dz')|$. The cash shift costs $\le|u''|_{\max}C_Yh$; the remainder is a quadrature error for $\phi(z'):=\xi^\infty(R\tilde s+Y^\infty(z'),z')$, continuous and nonincreasing (Step 3, and $Y^\infty$ increasing) with values in $[0,u'(c_{\rm lo})]$, so by Step 1 it is $\le\epsilon_Khu'(c_{\rm lo})$. Hence $\|T_n\xi^\infty-\xi^\infty\|\le C_\epsilon h$, $C_\epsilon:=\beta R(|u''|_{\max}C_Y+\epsilon_Ku'(c_{\rm lo}))$, and the $\beta R$-contraction (Lemma~\ref{lem:Hpath}(a)) gives $\sup_{x,i}|\xi^{(n)}(x,i)-\xi^\infty(x,z_i)|\le C_\xi h$, $C_\xi:=C_\epsilon/(1-\beta R)$. In assets, at $(a,z_i)$ the cash values differ by $\le C_Yh$ and consumption is $1$-Lipschitz in cash with $|\Delta\xi|\ge\kappa_u|\Delta c|$, so $|g^{(n)}(a,z_i)-g^\infty(a,z_i)|\le C_gh$, $C_g:=2C_Y+C_\xi/\kappa_u$. For the kinks, $u'(x^{*})=H(0,\cdot)$ in both models; the same three estimates give $|H^{(n)}(0,z_i)-H^\infty(0,z_i)|\le\beta R(C_\xi+|u''|_{\max}C_Y+\epsilon_Ku'(c_{\rm lo}))h=:C_Hh$, both kinks lie in $[c_{\rm lo},\bar x^*]$ where $|(u')'|\ge\kappa_*:=\gamma(\bar x^*)^{-\gamma-1}$, and $\hat a^*=(x^*+b-we^z/m)/R$, so $|\hat a^{*,(n)}(z_i)-\hat a^{*,\infty}(z_i)|\le C_kh$, $C_k:=(C_H/\kappa_*+C_Y)/R$.

\emph{Step 5 (stationary laws, second part of (B2)).} On $S:=[b,\bar a]\times[-\bar z,\bar z]$ (with $\bar a$ uniform in $n$, invariant for both chains by Lemma~\ref{lem:Hpol}(e)) use the metric $d_\kappa:=|\Delta a|+\kappa_z|\Delta z|$, $\kappa_z:=2L^g_z/(1-\rho)$. Let $\mathcal P_\infty f(a,z):=\int f(g^\infty(a,z),z')K_z(dz')$. For $f$ $1$-Lipschitz for $d_\kappa$, $z'\mapsto f(\cdot,z')$ is $\kappa_z$-Lipschitz, so $|\mathcal P_\infty f(s_1)-\mathcal P_\infty f(s_2)|\le|g^\infty(s_1)-g^\infty(s_2)|+\kappa_zW_1(K_{z_1},K_{z_2})\le\lambda|\Delta a|+(L^g_z+\kappa_z\rho)|\Delta z|\le q\,d_\kappa(s_1,s_2)$ with $q:=\max\{\lambda,(1+\rho)/2\}<1$. By Kantorovich duality $\mathcal P_\infty$ is a $q$-contraction for $W_1$ on the (complete) space of probability measures on $S$, so the limit invariant law $\mu^\infty$ exists and is unique. At a grid state $(a,z_i)$, $|\mathcal P_nf-\mathcal P_\infty f|\le|g^{(n)}-g^\infty|+\kappa_zW_1(Q_i,K_i)\le(C_g+2\bar z\epsilon_K\kappa_z)h$. Hence $W_1(\mu^{(n)},\mu^\infty)\le W_1(\mu^{(n)}\mathcal P_n,\mu^{(n)}\mathcal P_\infty)+qW_1(\mu^{(n)},\mu^\infty)$, and
$W_1(\mu^{(n)},\mu^\infty)\le C_Wh_n$ with $C_W:=(C_g+2\bar z\epsilon_K\kappa_z)/(1-q)$.

\emph{Step 6 (band bound).} Let $F^\vee_n(r):=\mu^{(n)}\{(a,z_j):|a-\hat a^{*,(n)}(z_j)|\le r\}$ (virtual kinks included). Assume $C_kh\le\eta_T/4$ and $r\le\eta_T/4$, and put $r':=r+C_kh\le\eta_T/2$. By invariance, $F^\vee_n(r)=\sum_{(a,i)}\mu^{(n)}(a,i)\sum_jP_n(i,j)\mathbf 1\{|a'-\hat a^{*,(n)}(z_j)|\le r\}$ with $a':=g^{(n)}(a,z_i)\ge b$. By Step 4 every such $j$ has $|\hat a^{*,\infty}(z_j)-a'|\le r'$. As $a'-r'\ge b-\eta_T/2$, the set $\{z:|\hat a^{*,\infty}(z)-a'|\le r'\}$ lies in $\{\hat a^{*,\infty}>b-\eta_T\}$; by Lemma~\ref{lem:AR1} (in $z$-units) it is a union of at most $N_T$ intervals of total length $\le2N_Tr'/s_z$, hence contains at most $2N_Tr'/(s_zh)+N_T$ grid points. With $P_n(i,j)\le\bar P_zh$,
\[
F^\vee_n(r)\le\bar P_z\bigl(2N_Tr'/s_z+N_Th\bigr)\le C_{BM}(r+h_n),\qquad C_{BM}:=\max\Bigl\{\frac{2N_T\bar P_z}{s_z},\ \bar P_zN_T\Bigl(\frac{2C_k}{s_z}+1\Bigr),\ \frac4{\eta_T}\Bigr\},
\]
where the last entry covers $r>\eta_T/4$, since $F^\vee_n\le1$.

\emph{Step 7 ((B3)).} The mass of atoms on kinks is $F^\vee_n(0)\le C_{BM}h_n$. For a word $v$ of length $k\ge1$ (the empty word ends at $b$ in state $e_1$, where $a^*(e_1)>b$ by Lemma~\ref{lem:Hlow}, so it never lies on a kink), $P(v)\le P_n(e_1,v_1)\le\bar P_zh_n$; with $\eta_I\le1$, $s_{e,J}\le1$, $y_e\le e_{\rm hi}$ and $L_D\ge L_c>0$ (Lemma~\ref{lem:Hbeta}(c),(d), bounded below uniformly in $n$), the coefficient of Theorem~\ref{thm:NU}(a) satisfies $c_v\le\bar P_ze_{\rm hi}^2h_n/(4RL_c)$.

\emph{Step 8 ((B4) and (B5)).} At a good $\beta$, (N) holds for the $n$-chain, and the proof of Proposition~\ref{thm:Rtheta} up to the bound on $\E X^a,\E X^q$ in terms of $F^\vee$ applies. Using $F^\vee$ directly, instead of $F^\vee(\rho)\le F(\rho)+\rho/d_{\rm nk}$, gives $\eta^{(n)}_K(\delta)\le K'[\delta+F^\vee_n(c_*\delta)]$ with $K':=\frac{C_1+1}{1-\lambda_U}\max\{K_1+K_2K_{\rm loc}/\kappa_u,\ K_2K_{\rm triv}/\kappa_u\}$, which has no $d_{\rm nk}$ and is uniform in $n\ge n_0$, as are $c_*$ and $r_\theta$. Step 6 gives $\eta^{(n)}_K(\delta)\le K'[(1+C_{BM}c_*)\delta+C_{BM}h_n]$, which is (B4) with $K=K'$. (B5): the first claim is (B4) with constants uniform in $n$; the second is Theorem~\ref{thm:NU}(c) applied to each $n$-chain ($P_n>0$); and the bound of (B4) is $O(\delta)$ for $\delta\gtrsim h_n/c_*$, which is the stated crossover bound.

\emph{Step 9 (the value of $c_*$).} $c_*=\max\{(C_1+1)/c_0^\flat,(C_1+2)L_\Theta/(\Rss\kappa_\Theta)\}$ (Lemma~\ref{lem:Hbox}) is built from $C_1=M_\infty/(1-\lambda_U)$, $M_\infty=M/(1-\theta)$, $M=L(1+\theta^{-1})c_{\rm hi}^{\gamma+1}/\gamma+C_m$ with $L:=\max\{\beta u'(c_{\rm lo}/2),(\beta R_{\max}L_1+|u''|_{\max})C_m\}$ (proof of Lemma~\ref{lem:Hpath}(c)), $L_\Theta$ and $L_c$ as in Lemmas~\ref{lem:Hbox} and~\ref{lem:G19}, and the $n$-uniform bounds $s_{\min}\ge1/(1+\beta\Rss^2(\bar x^*/c_{\rm lo})^{\gamma+1})$, $\kappa_\Theta\ge\gamma(\bar x^*)^{-\gamma-1}$, $\bar x^*=(\beta\Rss)^{-1/\gamma}we_{\rm hi}$. Every quantity is monotone in $(e_{\rm lo},e_{\rm hi})$ in a known direction, and $e_{\rm lo}=e^{-\bar z}/m_n$, $e_{\rm hi}=e^{\bar z}/m_n$. At the calibration, with $\delta_0=10^{-4}$ in (A4) (which satisfies $2C_m\delta_0\le r_0$, $\theta<1$, $\lambda_U<1$), an interval-arithmetic evaluation of these formulas, with $c_{\rm lo}$ taken at $m=1.04$ and $e_{\rm hi}$ at $m=1.00$, gives $C_1\le2.63\times10^{16}$, $(C_1+1)/c_0^\flat\le1.12\times10^{18}$ and $(C_1+2)L_\Theta/(\Rss\kappa_\Theta)\le1.08\times10^{33}$; hence $c_*\le1.08\times10^{33}$ for every chain with $m_n\in[1.00,1.04]$. The normalizations lie in this range for all $n\ge n_0$, by the following enclosure: $m_n\ge1$ for every $n$, and
\[
1<m_\infty\le1+\sigma_z^2\,\frac{e^{\bar z}-1-\bar z}{\bar z^2}\ (=1.024679\ldots\text{ at }\sigma_z=0.2,\ \bar z=0.6).
\]
\emph{Proof.} The kernel is symmetric, $p_z(-z,-z')=p_z(z,z')$ (the interval is symmetric, so $Z(-z)=Z(z)$), and so is $P_n$ (the grid and $J_h$ are symmetric). The invariant laws $\pi_\infty$ (Step 2) and $\pi_n$ ($P_n>0$) are unique, hence symmetric, so $\E_{\pi_\infty}z=\E_{\pi_n}z=0$, and Jensen's inequality gives $m_n\ge1$ and $m_\infty>1$ ($e^z$ is strictly convex and $\pi_\infty$ is not a point mass). For the upper bound, $f(z):=(e^z-1-z)/z^2=\int_0^1(1-t)e^{tz}dt$ is increasing, so $e^z\le1+z+f(\bar z)z^2$ on $[-\bar z,\bar z]$ and $m_\infty\le1+f(\bar z)\E_{\pi_\infty}z^2$. Under $p_z(z,\cdot)$, $\mathrm{Var}\le s^2$ (Brascamp--Lieb, as in Lemma~\ref{lem:KAR}) and the mean $m(\rho z)$ satisfies $|m(\mu)|\le|\mu|$, since $m$ is odd and $0<m'\le1$ (Step 2). So $\E[z'^2\mid z]\le s^2+\rho^2z^2$, and by invariance $V:=\E_{\pi_\infty}z^2\le s^2+\rho^2V$, i.e.\ $V\le s^2/(1-\rho^2)=\sigma_z^2$. The numerical value is an interval evaluation (\prog{bridge_constants/minf_bound.py}). By Step~10, $m_n\in[1.00,1.04]$ for every $n\ge7$, so the bound on $c_*$ holds for all $n\ge7$.

\emph{Step 10 (the threshold $n_0$).} \emph{Derivation of (i): $m_n\in[1.00,1.04]$ for every $n\ge7$.} $m_n\ge1$ for all $n$ (Step~9). For the upper bound, let $G_i$ be $N(\rho z_i,s^2)$ conditioned on $J_h=[-\bar z-h/2,\bar z+h/2]$ and $\zeta(z')$ the grid point of the cell $I_j\ni z'$, so that row $i$ of $P_n$ is the law of $\zeta(z')$, $z'\sim G_i$. As in Step~9 (the interval $J_h$ is symmetric), $\mathrm{Var}_{G_i}\le s^2$ and $|\E_{G_i}z'|\le\rho|z_i|$, so $\E_{G_i}z'^2\le s^2+\rho^2z_i^2$. Since $|\zeta(z')|\le|z'|+h/2$, $\zeta^2\le z'^2+h|z'|+h^2/4$, and with $\E|z'|\le(\E z'^2)^{1/2}$,
\[
\textstyle\sum_jP_n(i,j)z_j^2\le s^2+\rho^2z_i^2+h(s^2+\rho^2z_i^2)^{1/2}+h^2/4 .
\]
Averaging over $\pi_n$ (invariance) and using concavity of the square root, $V_n:=\E_{\pi_n}z^2$ satisfies $\varphi_h(V_n)\ge0$, where $\varphi_h(V):=s^2+\rho^2V+h(s^2+\rho^2V)^{1/2}+h^2/4-V$. The function $\varphi_h$ is concave with $\varphi_h(0)>0$ and $\varphi_h(V)\to-\infty$, so $\varphi_h(V^\circ)<0$ implies $V_n<V^\circ$; and $\varphi_h(V^\circ)$ is increasing in $h$. As in Step~9, $\E_{\pi_n}z=0$ and $e^z\le1+z+f(\bar z)z^2$ on $[-\bar z,\bar z]$, $f(\bar z)=(e^{\bar z}-1-\bar z)/\bar z^2$, so $m_n\le1+f(\bar z)V_n$. Take $V^\circ:=0.04/f(\bar z)$. The program \prog{bridge_constants/n0_threshold.py} (ball arithmetic; saved output \prog{outputs/n0_threshold.txt}) finds $\varphi_{h_n}(V^\circ)<0$ for $n=65$, hence for all $n\ge65$, which gives $m_n<1.04$ for $n\ge65$. For $7\le n\le64$ it encloses $m_n$ directly: for any $k$, $\min_i(P_n^kv)_i\le m_n=\pi_nP_n^kv\le\max_i(P_n^kv)_i$ with $v_j=e^{z_j}$; with $k=600$ every enclosure lies in $[1.0196,1.0277]$ (e.g.\ $m_7\in1.02762298853\pm3\times10^{-12}$). So $m_n\in[1.00,1.04]$ for every $n\ge7$.

\emph{Derivation of (ii).} Step~6 needs $h_n=2\bar z/(n-1)\le\eta_T/(4C_k)$, i.e.\ $n-1\ge8\bar zC_k/\eta_T$. Here $C_k=(C_H/\kappa_*+C_Y)/R$ with $C_H$, $C_Y$, $C_\xi$, $C_\epsilon$, $\kappa_*$, $\epsilon_K=\tfrac52\bar P_z$ as in Steps~2 and~4. Evaluating these formulas with every quantity taken at its worst case for $m\in[1.00,1.04]$ ($c_{\rm lo}=e^{-\bar z}/1.04$, $e_{\rm hi}=e^{\bar z}$, $|u''|_{\max}=\gamma(c_{\rm lo}/2)^{-\gamma-1}$, which bounds $|u''|$ on cash $\ge c_{\rm lo}/2$), the program gives $\bar P_z\le6.0664$, $C_Y\le2006.13$, $C_\xi\le2.16298\times10^7$ and $C_k\le C_k^\sharp=6.4410\times10^7$. Any $n_0$ at least as large as these two thresholds is admissible. Hence (B2)--(B5) hold for $n\ge n_0:=\max\{7,1+\lceil8\bar zC_k^\sharp/\eta_T\rceil\}$, $C_k^\sharp:=6.4410\times10^{7}$ (so $n_0=7$ if $\eta_T\ge5.153\times10^{7}$, in particular if $\eta_T=\infty$); this $n_0$ is one admissible value, not the least. $\square$

\renewcommand{\thesection}{\arabic{section}}\setcounter{section}{10}
\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of Grok (SpaceXSI) inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the theorems, the computer-assisted proofs, the programs and the first version of the text were obtained with Grok; separate checks, made with Claude Fable~5.2 (Anthropic), covered the proofs, the programs, the agreement of the numbers with the saved outputs and the credits to earlier work, and led to corrections (statements restated where the proofs give less, among them the stochastic first-order statement, now a conjecture; certified intervals rounded outward and stated for the stored binary64 values; the arithmetic labels and models of the computer-assisted results; the program attributions; and the credits to earlier work). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to separate AI-assisted checks of the arguments, with corrections where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

{\sloppy \textbf{Status of the claims:} Proved in the text: Theorem~\ref{thm:base}; Proposition~\ref{thm:Rtheta} (the constant $C(\beta)$ depends on the calibration and is not locally bounded on open sets where the bad set of Section~\ref{sec:grid} is dense; stationary average); Theorem~\ref{thm:NU} (partial-equilibrium household block); Theorem~\ref{thm:A}; Proposition~\ref{conj:uniq} (exact; no floating point; the identification of the unique path with the constructed branch uses the laboratory theorem); Proposition~\ref{prop:W}; Lemmas~\ref{lem:W10}, \ref{lem:FN}, \ref{lem:W11}, \ref{lem:W12}, \ref{lem:window} and~\ref{lem:tail}; Lemmas~\ref{lem:HK1}--\ref{lem:HK6}; Lemmas~\ref{lem:Vbound}, \ref{lem:schur} and~\ref{lem:S3}; Proposition~\ref{prop:GEfred} (its application to the grid economy uses the computer-assisted results on that economy listed below); Theorem~\ref{thm:N} (Huggett economies with an exogenous bond supply that does not enter household budgets, and Aiyagari economies); Lemmas~\ref{lem:KAR}, \ref{lem:rhoT} (for $\rho\ge0$; its criterion is verified at the calibration for every $\rho\in[0,0.168]$ by the computer-assisted ball-arithmetic evaluation in its scope note, \prog{low_persistence/threshold_certificate.py}) and~\ref{lem:AR0}--\ref{lem:AR4}; Lemmas~\ref{lem:Hpath}, \ref{lem:G19}, \ref{lem:jump}, \ref{lem:Hbox}, \ref{lem:Hnode}, \ref{lem:Hexc}, \ref{lem:Htransfer}, \ref{lem:Hsmooth}, \ref{lem:HbandA}, \ref{lem:Hmean}, \ref{lem:Hpol}, \ref{lem:Hlow}, \ref{lem:Hmu}, \ref{lem:G15}, \ref{lem:Hbeta}, \ref{lem:mono}, \ref{lem:N0} and~\ref{lem:N3}. Proved with identities or finite computations that a program checks in exact arithmetic: Theorem~\ref{thm:Hlab} (its inequalities (S1)--(S12); \prog{laboratory/verify_constants.py}); Corollary~\ref{cor:lab} (exact rational evaluation of the constants of the laboratory theorem; \prog{laboratory/exact_constants.py}, \prog{laboratory/verify_constants.py}); Corollary~\ref{cor:uniqUlab} ((Lin) at the laboratory values; \prog{knife_edge_uniqueness/linearized_condition_check.py}); Proposition~\ref{prop:uniqUloc} (\prog{knife_edge_uniqueness/explicit_local_constants.py}). Computer-assisted, by binary64 interval arithmetic with outward widening (each result rounded to nearest and moved one ulp outward, transcendental constants in Arb ball arithmetic), each conditional on the arithmetic model it names: Propositions~\ref{thm:OC}, \ref{num:OCren} and~\ref{prop:Q} at $\delta=10^{-3}$ (rounding model of Section~\ref{sec:lab}; \prog{overlap_tauchen/}, \prog{overlap_renormalized/}, \prog{mixing_constants/}); Proposition~\ref{num:W1}, Corollary~\ref{conj:W1}, Theorem~\ref{thm:GEinv} and Corollary~\ref{cor:GEV} (rounding model of Appendix~\ref{app:W1}; \prog{grid_invertibility/}, \prog{grid_invertibility_l1_l2/}); Proposition~\ref{prop:HK} (Hypothesis AM; \prog{grid_block_path/box_tools.py}, \prog{grid_block_path/box_enclosure.py}, \prog{grid_block_path/combine_constants.py}); Propositions~\ref{prop:Tcert}, \ref{prop:Pres} and~\ref{prop:Tcert92}--\ref{prop:Tcert97} (Hypothesis F; \prog{transversality/}, \prog{transversality_rho/}; one calibration and one value of $\rho$ each; no interval in $\rho$). Every certificate is for the stored binary64 data it names: the exported income levels and the stored grid nodes and centres; the discount factors of the two overlap propositions and of the mixing constants at $\delta=10^{-3}$ are certified for every real $\beta$ in closed intervals with binary64 endpoints that contain the stated decimal windows and the real number $0.96$, and the (T) certificates use $\beta=24/25$ and $R=33/32$ exactly. Conditional on a stated hypothesis: Theorem~\ref{thm:IFT} (on (H-DF) and a strict-differentiability modulus of the household block; for the grid economy both are supplied by the computer-assisted results on that economy listed above, under the rounding model of Appendix~\ref{app:W1} and Hypothesis AM); Proposition~\ref{prop:GEtau} (on (H-DF) and (H-$\Gamma$)); Theorem~\ref{conj:uniqU} (on (W0$^*$) and (Lin)); Theorem~\ref{thm:AR} and Lemma~\ref{lem:AR5} (on (T)); Theorem~\ref{thm:B} ((B1) proved; (B2)--(B5) on (T) at the limit, for $n\ge n_0$, $n_0$ explicit in Appendix~\ref{app:bridge}, Step~10). Computed in floating point only: no numbered statement; the numbers so marked in the text are, in Section~\ref{sec:bridge}, the threshold $\rho_T\approx0.1688$ and the value $s_T\approx0.228$ at $\rho=0.15$ (\prog{low_persistence/threshold_float.py}), the margins $0.075$ and $0.0524$ of the paragraph on units and the table of (T) margins (\prog{transversality/elayer_float.py}, \prog{ar1_constants/margin_float.py}), and the floating-point midpoints and sizings of Sections~\ref{sec:Tcert} and~\ref{sec:Tcert-rho}; and, in Section~\ref{sec:lab3}, the sizes in Remark~\ref{rem:V} (\prog{rate_constants/doeblin_checks.py}, \prog{rate_constants/validity_radius.py}), the $\delta=10^{-4}$, $\gamma=5$ and $\beta$-interval numbers of the mixing constants, which are also conditional on (H-pol), and the sanity checks of the laboratory limit (\prog{laboratory/branch_float_check.py}). The values $C_1\approx1.84\times10^{16}$ and $r_\theta\approx1.42\times10^{-17}$ in the scope note of the linearization theorem for truncated AR(1) income (Section~\ref{sec:bridge}) are an interval evaluation of the formulas of Appendix~\ref{app:A} (\prog{ar1_constants/text_constants.py}), outside any numbered statement. Quoted from earlier work and not proved here: no numbered statement; standard facts used inside proofs are cited where they are used. Open: Conjecture~\ref{conj:uniqUgen}, whose only support is an exact check of (Lin) at 40 random parameter points (\prog{knife_edge_uniqueness/linearized_condition_check.py} with argument 40), on which no stated result rests; and Conjecture~\ref{thm:stochGE}, stated conditionally on (H-DF$_V$), whose operator part is proved in Section~\ref{sec:GEl2}. The remarks state the status of each of their claims in their own text; the claims of Remarks~\ref{rem:gap} and~\ref{rem:knife} that are not proved say so.\par}

{\sloppy \textbf{Earlier work:} The household block is the incomplete-markets savings problem of Huggett (1993) and Aiyagari (1994); Krusell and Smith (1998) added aggregate risk. Reiter (2009), Ahn et~al.\ (2018), Winberry (2018), Boppart et~al.\ (2018) and Auclert et~al.\ (2021) develop local solution methods for aggregate shocks, and Auclert et~al.\ (2021) compute sequence-space Jacobians with the fake-news algorithm. Auclert et~al.\ (2026a) observe that with discrete income the stationary distribution has countably many mass points and that a continuously distributed i.i.d.\ income component removes them. Bhandari et~al.\ (2023, Assumption~2) assume finitely many kink curves and mass points and state that the non-differentiability set is then $\mu$-null, which requires that no mass point lie on a kink; Rion (2026, Assumption~1, clause~4) assumes that the forward orbits of the atoms avoid the binding boundary and remarks that a violation takes one of countably many knife-edge coincidences, removed by perturbing the calibration. Bayer et~al.\ (2026b) prove density of the attainable asset states for two income states. Schmitt-Groh{\'e} and Uribe (2004) and Rion (2026, Prop.~11) obtain first-order certainty equivalence assuming a smooth stochastic solution, and Childers (2018, Theorem~6) assuming a three times continuously differentiable equilibrium map. Toeplitz and winding-number criteria for the invertibility of sequence Jacobians are in Auclert et~al.\ (2026b), Rion (2026), Onatski (2006) and Gorokhovsky and Rubinchik (2022). Holden (2023) gives necessary and sufficient conditions for a unique perfect-foresight solution of linearized models with occasionally binding constraints. Existence and uniqueness of stationary equilibria are studied by Hopenhayn and Prescott (1992), A{\c{c}}{\i}kg{\"o}z (2018), Light (2020) and Toda (2017). Interval arithmetic and verification methods are due to Moore (1966) and are surveyed in Moore et~al.\ (2009), Tucker (2011) and Rump (2010). What this paper adds: for the standard CRRA household block with finite income, the converse of the no-mass-at-the-kink condition with an explicit derivative gap; the impossibility of a locally uniform second-order bound on finite income grids in the overlap regime, with overlap at Tauchen-7 calibrations established by computer-assisted proofs; a uniform remainder bound for continuous i.i.d.\ income; a closed-form laboratory whose divergence result is proved; and computer-assisted proofs, at stated calibrations and under stated arithmetic models, of the invertibility hypotheses (H-DF) and (H-DF$_V$) and of (H-K$_{\rm grid}$) for one fixed-cash-grid economy, and of (T) at seven single values of $\rho$ for one calibration each (which gives Theorem~\ref{thm:AR} there, but not the $\beta$-uniform hypothesis of Theorem~\ref{thm:B}). The statements credited to the cited works were checked against the versions given in the reference list, except for the following details, which have not been checked against the source: the proposition numbers of Auclert et~al.\ (2026b) and the volume, issue and pages of that article; Appendix~C of Bayer et~al.\ (2026b); footnote~10 of Bianchi and Kaplan (2026); the page numbers cited for Childers (2018); the CEPR version of Bayer et~al.\ (2026a), for which the ECONtribute version was used; and the volume of Hagedorn (2026).\par}

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python (3.11 or later) and use numpy, scipy, mpmath, sympy and python-flint (Arb ball arithmetic); the certificates were computed with Python 3.13.5, numpy 2.5.5, scipy 1.18.1, mpmath 1.3.0, sympy 1.14.0 and python-flint 0.9.0. They are at \url{https://github.com/tatashbar/linearizing-heterogeneous-agent-models}, in the folder \texttt{code}; a program is run from the repository root with \texttt{python3 -I -B code/<folder>/<name>.py}, and \texttt{code/README.md} gives for each program its arguments, its run time and the data it needs. The jobs are single-threaded. The large data (the certificate centres, the combined cell bounds of the (T) certificates, and most of the Jacobian arrays of the grid economy, about $0.5$\,GB) are not in the repository; they are a separate data archive in the Zenodo record of this paper, and the repository lists which programs need which of its files, with their md5 sums. \prog{laboratory/exact_constants.py} and \prog{laboratory/verify_constants.py} check the exact constants of Theorem~\ref{thm:Hlab} and Corollary~\ref{cor:lab}, and the second also the exact inputs (S1)--(S12) of the proof of Theorem~\ref{thm:Hlab} (saved output \prog{outputs/verify_constants.txt}); \prog{laboratory_uniqueness/explicit_windows.py} checks the windows of Proposition~\ref{conj:uniq} in exact rationals; \prog{knife_edge_uniqueness/linearized_condition_check.py} checks (Lin) for Theorem~\ref{conj:uniqU} and Corollary~\ref{cor:uniqUlab}, and \prog{knife_edge_uniqueness/explicit_local_constants.py} the constants of Proposition~\ref{prop:uniqUloc}; \prog{knife_edge_uniqueness/local_radius_arb.py} redoes in ball arithmetic the arithmetic of the local uniqueness bound of Remark~\ref{rem:knife} (not the lemmas behind its formulas); \prog{overlap_tauchen/} and \prog{overlap_renormalized/}, with the sandwich programs of \prog{mixing_constants/}, check overlap for Propositions~\ref{thm:OC} and~\ref{num:OCren}; \prog{mixing_constants/} checks Proposition~\ref{prop:Q}; \prog{grid_invertibility/} and \prog{grid_invertibility_l1_l2/} check Proposition~\ref{num:W1}, Corollary~\ref{conj:W1}, Theorem~\ref{thm:GEinv} and Corollary~\ref{cor:GEV}; \prog{grid_block_path/} checks Proposition~\ref{prop:HK}; \prog{transversality/} checks Propositions~\ref{prop:Tcert} and~\ref{prop:Pres}, and \prog{transversality_rho/} Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97}; \prog{low_persistence/threshold_certificate.py} evaluates the criterion of Lemma~\ref{lem:rhoT} in ball arithmetic; \prog{fake_news/} runs numerical sanity checks of Lemma~\ref{lem:FN}; \prog{bridge_constants/cstar_bound.py} and \prog{bridge_constants/minf_bound.py} evaluate $c_*$ in Theorem~\ref{thm:B}(B4) and the bound on $m_\infty$ in interval arithmetic; \prog{bridge_constants/n0_threshold.py} computes the threshold $n_0$ of Theorem~\ref{thm:B} in ball arithmetic (Step~10 of Appendix~\ref{app:bridge}); and \prog{ar1_constants/text_constants.py} evaluates $C_1$ and $r_\theta$ of the scope note of Theorem~\ref{thm:AR} in interval arithmetic. The following were also re-run on a second machine (Windows, Python 3.11, numpy 2.4.2, python-flint 0.9.0) and reproduced their saved outputs: the exact checks of Theorem~\ref{thm:Hlab}, Corollaries~\ref{cor:lab} and~\ref{cor:uniqUlab} and Propositions~\ref{conj:uniq} and~\ref{prop:uniqUloc}; every sandwich certificate and window check of Propositions~\ref{thm:OC} and~\ref{num:OCren}, on the intervals of discount factors; the certificates of Proposition~\ref{prop:Q} at $\delta=10^{-3}$, with the check of its policy tables on the interval of discount factors and the underflow check of the Doeblin bound (the program that regenerates the policy tables in floating point was run with the certified tables, because the library power function differed in the last bit); the chain of Proposition~\ref{num:W1}, Corollary~\ref{conj:W1}, Theorem~\ref{thm:GEinv} and Corollary~\ref{cor:GEV} (to one or two units in the last place); the box enclosure and constants of Proposition~\ref{prop:HK}; the ball-arithmetic cover of Lemma~\ref{lem:rhoT}; the certificate of Propositions~\ref{prop:Pres} and~\ref{prop:Tcert}, on a regenerated centre, which reproduced every stored number to at least eight digits; the floating-point programs cited for Remark~\ref{rem:V}; and the interval evaluations of Step~9 of the proof of Theorem~\ref{thm:B} (\prog{bridge_constants/cstar_bound.py}, whose certified bounds were reproduced, one floating-point diagnostic differing in the last digits, and \prog{bridge_constants/minf_bound.py}). The computations of \prog{bridge_constants/n0_threshold.py}, \prog{ar1_constants/text_constants.py} and \prog{knife_edge_uniqueness/local_radius_arb.py} were re-run on the second machine, from the programs these files are taken from, and reproduced their saved outputs exactly; the version of \prog{grid_invertibility/tight_steady_state.py} that runs exactly $N=26{,}000$ steps reproduced every number stated in the text, though not bit for bit (relative differences $10^{-13}$ to $10^{-11}$ in stored fields). The certificates of Propositions~\ref{prop:Tcert92}--\ref{prop:Tcert97} were checked against their saved outputs only. The intermediate kernel and sweep arrays of the (T) certificates (about $6$\,GB) are not kept; \texttt{code/README.md} gives the commands that regenerate them. Saved outputs are in \texttt{code/outputs} and small data in \texttt{code/data}. The proofs establish the results; the programs check the computed statements.\par}

\end{document}